\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{Algebraic independence of $p$-adic periods of elliptic curves and $p$-adic multiple zeta values}
\hypersetup{
  pdftitle={Algebraic independence of p-adic periods of elliptic curves and p-adic multiple zeta values},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Preprint v1},
  pdfkeywords={p-adic periods, elliptic curves, mixed Tate motives, p-adic multiple zeta values, algebraic independence}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\numberwithin{equation}{section}

\crefname{hypothesis}{Hypothesis}{Hypotheses}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Cp}{\mathbb{C}_7}
\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathfrak{X}}

\makeatletter
\newenvironment{abstractflow}{
  \par\vskip20\p@\relax
  \normalfont\Small
  \list{}{\labelwidth\z@
    \leftmargin3pc \rightmargin\leftmargin
    \listparindent\normalparindent \itemindent\z@
    \parsep\z@ \@plus\p@
    }
  \item[\hskip\labelsep\scshape\abstractname.]
}{\endlist}
\makeatother

\title{\papertitle}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{December 31, 2026}
\subjclass[2020]{Primary 11J81, 11G07; Secondary 11M32, 14F30, 14G20}
\keywords{$p$-adic periods, elliptic curves, mixed Tate motives, $p$-adic multiple zeta values, algebraic independence}

\begin{document}

\maketitle

\begin{abstractflow}
Let $p$ be an odd prime, fix an embedding of $\overline{\mathbb{Q}}$ into $\mathbb{C}_p$, and let $E$ be an elliptic curve over $\overline{\mathbb{Q}}$ without complex multiplication, with $|j(E)|\le1$ at the induced place and ordinary reduction there. Let $P_E$ be the field generated over $\overline{\mathbb{Q}}$ by Andr\'e's $p$-adic periods of $E$, the readings of algebraic cycle classes on powers of the reduction through the Berthelot--Ogus comparison; by earlier work of the author it has transcendence degree $2$. We prove that $P_E$ is linearly disjoint over $\overline{\mathbb{Q}}$ from the field generated by any finite set of $p$-adic iterated integrals from $0$ to $1$ of the forms $dt/t$ and $d\log(1-at)$, with $a$ algebraic and $|a|<1$, whose first letter at $0$ is not $dt/t$; more generally, from the field generated by any finite set of $p$-adic periods of mixed Tate motives over number fields, evaluated at the $p$-adic period point with an algebraic branch of $\log p$. This can fail for a transcendental branch. In particular, if $z_3$, $z_5$, $z_{35}$ are the logarithmic coordinates of the Heisenberg quotient of the motivic Galois group of mixed Tate motives over $\mathbb{Z}$ on its generators of degrees $3$ and $5$, where $z_3$ and $z_5$ are nonzero rational multiples of $\zeta_p(3)$ and $\zeta_p(5)$, then $P_E(z_3,z_5,z_{35})$ has transcendence degree $5$. For $E\colon y^2+y=x^3-x$ and $p=7$, the two coordinates of the reading of Frobenius and $z_3$, $z_5$, $z_{35}$ are algebraically independent over $\overline{\mathbb{Q}}$. The proof uses the OpenAI preprints on adelic comparison for tensors and Hodge filtrations, on monodromy and algebraic relations among periods, and on the $p$-adic Schanuel conjecture, S.~Chen's numerical $p$-adic period injectivity for mixed Tate motives, and the author's paper on Andr\'e's $p$-adic periods. No further hypothesis is made.
\end{abstractflow}
\section{Introduction}\label{sec:intro}

\subsection{The theorem}
Let $p$ be an odd prime, $\iota\colon\Qbar\hookrightarrow\C_p$ an embedding, $v$ the place it induces, and $k_0=\iota(\Qbar)$. Let $E$ be an elliptic curve over $\Qbar$ without complex multiplication, with $|j(E)|_v\le1$ and ordinary reduction at $v$ (over a finite extension). Andr\'e's $p$-adic periods of $E$ are the numbers obtained by reading the classes of algebraic cycles on powers of the reduction through the Berthelot--Ogus comparison in algebraic de~Rham frames \cite{BO83,And03}; let $P_E$ be the field they generate over $k_0$. By \cite[Theorem~A, Theorem~13.2]{PI}, $\trdeg_{k_0}P_E=2$, and $P_E=k_0(c,t)$ (\Cref{thm:Aprime}(1)), where $c$ and $t$ are the two coordinates of the reading of the $q$-Frobenius of the reduction (\S\ref{subsec:gensetting}).

On the mixed Tate side, a \emph{retained Tate reading} at $\iota$ is a $p$-adic iterated integral $\int_0^1w$ of a word $w$ in the forms $dt/t$ and $d\log(1-at)$, $a\in\Qbar^\times$ with $|\iota(a)|_p<1$, whose first chronological letter is not $dt/t$, evaluated by its convergent power series. More generally one may take the values $f(u_{v,L})$ of elements $f$ of the graded coordinate algebras $A_{F'}=\mathcal O(U_{F'})$ of the pro-unipotent radicals $U_{F'}$ of the motivic Galois groups of mixed Tate motives over number fields $F'$, at the $p$-adic period point $u_{v,L}$ with a branch $\log p=L$ (the point $u_{v,\log}$ of \cite[\S2]{Chen} for the branch of the $p$-adic logarithm with $\log p=L$).

\begin{theoremA}
In this setting:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $c\neq0$, $P_E=k_0(c,t)$ and $\trdeg_{k_0}P_E=2$.
\item For retained Tate readings $\tau_1,\dots,\tau_n$ at $\iota$, the fields $P_E$ and $k_0(\tau_1,\dots,\tau_n)$ are linearly disjoint over $k_0$, so $\trdeg_{k_0}P_E(\tau_1,\dots,\tau_n)=2+\trdeg_{k_0}k_0(\tau_1,\dots,\tau_n)$.
\item The same holds for every finite set $S$ of values $f(u_{v,L})$, $f\in A_{F'}$, with an algebraic branch $L\in\Qbar$ of $\log p$; it can fail for a transcendental branch, for instance $\log p=c$.
\item For the logarithmic coordinates $z_3,z_5,z_{35}$ of the Heisenberg quotient of the motivic Galois group of $\mathrm{MT}(\Z)$ on its generators of degrees $3$ and $5$ (\Cref{def:heis}, and \Cref{def:z} with the $p$-adic crystalline period point $u_v$ in place of $u_7$), $\trdeg_{k_0}P_E(z_3,z_5,z_{35})=5$.
\end{enumerate}
\end{theoremA}

Theorem~A is \Cref{thm:Aprime}. Part~(1) follows from \cite[Theorem~13.2]{PI} (\S\ref{sec:general}); parts (2)--(4) are proved here. In (3) the branch enters only through the Kummer coordinate of $p$: the short coordinates take the same values at all the points $u_{v,L}$, and the Kummer coordinate of $p$ takes the value $L$ \cite[Lemmas~6.1 and 6.2]{Chen}. In (4), $z_3$ and $z_5$ are nonzero rational multiples of $\zeta_p(3)$ and $\zeta_p(5)$ (\Cref{rem:zeta}), and $z_{35}$ is the central coordinate, of weight $8$; so $P_E(\zeta_p(3),\zeta_p(5))$ has transcendence degree $4$ and $z_{35}$ is transcendental over it.

The example worked out in full is the curve $E_0\colon y^2+y=x^3-x$ of conductor $37$ at $p=7$ (\Cref{lem:E0}).

\begin{theoremB}
For $E_0$ at $7$, the five numbers $c,t,z_3,z_5,z_{35}$ are algebraically independent over $k_0$. Equivalently, $\trdeg_{k_0}P_E(z_3,z_5)=4$ and $z_{35}$ is transcendental over $P_E(z_3,z_5)=k_0(c,t,z_3,z_5)$.
\end{theoremB}

Theorem~B is \Cref{thm:main}, proved in \S\ref{sec:columns}; \S\ref{sec:general} gives the changes for general $E$ and $p$. Both rest on a rank criterion, \Cref{thm:criterion}: for every degree $D$
\[
  \dim_{k_0}\spn\{\text{entries of }Y^{\otimes D}\}=\dim C_D ,
\]
where $Y$ is the actual numerical column and $C_D$ the span of the $D$-th powers of the orbit of the joint Galois group of the elliptic and the mixed Tate systems. By Serre's open image theorem, the density of the mixed Tate Galois image and Goursat's lemma this orbit is the product $X_E\times T\cdot v$ of the elliptic and the mixed Tate orbits (\S\ref{subsec:bracket}), so the numerical column is a generic point of that product.

The proof uses, as published and without change, results of three OpenAI preprints, \cite{AC} on adelic comparison for tensors and Hodge filtrations, \cite{MON} on monodromy and algebraic relations among periods and \cite{PS} on the $p$-adic Schanuel conjecture; S.~Chen's numerical $p$-adic period injectivity for mixed Tate motives \cite{Chen}; and results of the author's paper \cite{PI} on Andr\'e's $p$-adic periods. The statements used are listed in \S\ref{sec:inputs}. All other steps are proved here.

\subsection{Relation to earlier results}
Theorem~B is an instance of the $p$-adic period conjecture in the formulation of Ancona and Fr\u{a}\c{t}il\u{a} \cite[Conjecture~8.3 and \S9]{AF22}, which is stated there for motives with good reduction, unramified above $p$ (the mixed case is outlined in \cite[\S9]{AF22}); so is Theorem~A(4) when $E$ has good reduction over a field unramified at $v$. Parts (2) and (3) of Theorem~A also concern periods of mixed Tate motives with bad reduction at $v$, read at a chosen branch of $\log p$. The complex analogue of the linear disjointness in Theorem~A is a theorem of Goel \cite[Theorem~1.1, Lemma~2.1]{Goe26}: inside $\C$ the period fields of abelian varieties and of mixed Tate motives are linearly disjoint over $\Qbar(\pi)$. That argument works over $\C$, through the bound for complex period orbits of \cite[Theorem~7.3]{MON}. No $p$-adic bound for period orbits is used here, and Theorem~A is not obtained by transcribing that argument: the proof runs through the comparison argument of \S\S\ref{sec:geometry}--\ref{sec:columns}. Nor does the proof use the $p$-adic Schanuel statement of \cite{PS}: from \cite{PS} only the three-flag size formula of \cite[Proposition~9.1]{PS} enters (\S\ref{subsec:inputsAC}).

The two factors are known separately. The pure part is \cite[Theorem~13.2]{PI}; outside work gives parts of it: Fan and Wan \cite[Corollary~10.2]{FW26} prove the joint algebraic independence of the unit-root coordinate of a non-CM elliptic curve at a good ordinary prime with the $p$-adic logarithms of points on the curve and on its universal vector extension and the coordinates $g_{ij}$ of the associated extension, without mixed Tate values, and Mohajer \cite[Proposition~10.10]{Moh26} treats the two Frobenius eigenline coordinates conditionally on the ordinary case of \cite[Conjecture~8.3]{AF22}; his unconditional results concern the full comparison matrix in $B_{\dR}$. The algebraic independence of $\zeta_p(3)$ and $\zeta_p(5)$ over $k_0$ is \cite[Theorem~1.2(i)]{Dav26}; it also follows from Chen's injectivity theorem \cite[Theorem~2.1]{Chen}, which is one of the inputs of the proof (\S\ref{subsec:inputsChen}) and gives the algebraic independence of $z_3$, $z_5$ and $z_{35}$ over $k_0$. Chen \cite[Theorem~14.2]{Che26b} proves, under the short-path orbit bound \cite[Hypothesis~14.1]{Che26b} and the inputs of \cite[Theorem~1.1]{Che26b}, that the $p$-adic logarithms of an algebraic lift of a point generating a Zariski-dense cyclic subgroup of an abelian variety are algebraically independent over the field $k_{\mathrm{sh}}$ of $p$-adic short-path values; it concerns logarithms of points rather than the periods of $E$ and involves no zeta values, and no bound of that kind is assumed here. Asai \cite[Theorem~3.4.3]{Asa26} shows that the $p$-adic Hodge-theoretic form of the period conjecture for $\mathrm{MT}(\Z)$, with periods in Fontaine's ring $B_{\mathrm{cris}}^+$, holds if and only if $L_p(n,\omega^{1-n})\neq0$ for all odd $n\ge3$; this nonvanishing holds at every prime $p$ by \cite[Theorem~1.1]{Dav26}, under the comparison results of \cite[\S1.1]{Dav26}. The content of Theorem~A is the joint statement: the two fields are linearly disjoint over $k_0$, so in particular neither factor loses transcendence degree over the field of the other.

The author's paper \cite{PI} contains joint statements of a different kind. \cite[Lemma~74.4]{PI} is a dimension count: for $M$ a $1$-motive, or a sum of $1$-motives and of $h^1$ of abelian varieties, the predicted transcendence degree of $M\oplus Z_J$ is that of $M$ plus $|J|$. \cite[Theorem~75.11, Remark~75.12]{PI} treat an elliptic curve $E$ with potentially good reduction together with the depth-one object attached to $\zeta_p(3)$, under the assumption of a conjugate $E^\sigma$, $\sigma$ in the decomposition group at $\iota$, not isogenous to $E$, and a genericity hypothesis on $E\times E^\sigma$; this does not apply to a curve defined over $\Q$, such as $E_0$. \cite[Corollary~75.18]{PI} shows that for an abelian variety $A$ with potentially good reduction the values $\zeta_p(n)$, $n\in J$, are algebraically independent over the field $K_A$ of $p$-adic periods of $A$ for every finite set $J$ of odd integers $n\ge3$ disjoint from an exceptional set of at most $t_A$ elements, which is not determined; for a non-CM elliptic curve with ordinary reduction $t_E=2$ ($t_E\le t(E)=2$ by \cite[Lemma~75.1(b)]{PI}, with equality by \cite[Theorem~13.2(b)]{PI}), so this allows up to two exceptional values. Theorem~A(3) gives $\trdeg_{k_0}P_E(\zeta_p(n):n\in J)=t_E+|J|$ for every such $J$ directly, with no exceptional set: each $\zeta_p(n)$ is a nonzero rational multiple of the value at $u_v$ of the degree-$n$ generator $f_n$ of the shuffle algebra $\mathcal O(U)=\Q\langle f_3,f_5,\dots\rangle$, which is primitive, dual to $\sigma_n$ and a nonzero multiple of the image of $\zeta^{\mathfrak m}(n)$ \cite[Lemma~3.2 and (3.6)]{Bro12} (the argument of \Cref{rem:zeta}, written there in weights $3$ and $5$, applies in every odd weight $n\ge3$), and the $\zeta_p(n)$ are algebraically independent over $k_0$ \cite[Theorem~1.2(i)]{Dav26}. Theorem~A also reaches depth two, for instance $z_{35}$, where \cite{PI} proves no transcendence.

\subsection{Outline of the proof}
The rank criterion is proved by comparing two measurements of one finite tensor diagram. At a complex place the diagram is built from variations of Hodge structure on a punctured line, and Hodge theory computes the lengths of its flags exactly. At the $p$-adic place the same diagram, with the same algebraic coefficients, is evaluated on the actual $p$-adic column, and only upper bounds are available. The comparison between the two is the product formula for the local functionals of \cite[Theorem~A.1]{AC}. A putative missing row in the de~Rham dual of $C_D$ would force the $p$-adic side to be strictly shorter than the complex side; the comparison rules this out.

\S\ref{sec:setup} fixes the example $E_0$, the comparison point and the five numbers. \S\ref{sec:inputs} states the results used. \S\ref{sec:geometry} constructs the geometric models: every input is a subquotient $B_1/B_0$ of the middle cohomology of a smooth affine family with full numerator, and the whole endomorphism algebra is detected by finitely many small motions of a hyperplane section (\Cref{prop:motion}, \Cref{lem:5arch}). \S\ref{sec:clock} removes the auxiliary quotient register by an exact Taylor correction at the common end. \S\ref{sec:oneoperand} gives the comparison with one varying operand, through a valuation calculus on presentations and a midpoint inequality. \S\ref{sec:coefficient} moves the coefficient test off the singular specialization. \S\ref{sec:rows} proves the positive-row comparison at bounded aspect, including the bound on the discarded archimedean places. \S\ref{sec:realize} realizes the rows on the actual systems, \S\ref{sec:subgroup} prices the subgroup measurements, and \S\S\ref{sec:letters}--\ref{sec:prep} prepare the pure letters, with the recentering of register states on a CAT(0) space. \S\ref{sec:criterion} assembles the rank criterion, \S\ref{sec:columns} applies it to $E_0$ at $7$, and \S\ref{sec:general} treats general $E$ and $p$. Appendix~\ref{sec:appendix} contains the comparison lemmas on the energy of holes, centred intervals, caps, meromorphic transport, the retained finite-prime inequality and completions.

The proof of \Cref{thm:criterion} combines \Cref{prop:E}, \Cref{prop:F}, \Cref{cor:F31}, \Cref{prop:G}, \Cref{thm:row}, \eqref{F50}--\eqref{F52}, \eqref{F21} and \Cref{prop:supply}, with the geometric inputs of \S\ref{sec:geometry} listed after \Cref{thm:criterion}; \Cref{prop:supply} rests on \Cref{prop:recenter}, \Cref{lem:holes}, \Cref{lem:capA} and \Cref{prop:merotransport}. Registers, wires, templates, caps and the pad are the objects of \cite[\S\S B--H]{AC}, recalled in \S\ref{subsec:inputsAC}.

\subsection*{Conventions}
Throughout, $k_0=\iota(\Qbar)\subset\C_p$, and from \S\ref{sec:clock} on the letter $k$ denotes a positive integer scale that tends to infinity. We write $r=\log k$ and $\mathcal R=k\sqrt r$. The auxiliary coefficient prime is $\ell=2$. All algebraic groups are over fields of characteristic zero. The word \emph{ordinary} has four meanings, fixed in \S\ref{subsec:gensetting}: ordinary reduction, ordinary tip, ordinary letter and ordinary input. In \S\S\ref{sec:setup}--\ref{sec:columns} the prime is $p=7$, except where a statement is made for a general odd prime.
\section{The curve, the comparison point and the five numbers}\label{sec:setup}

\subsection{The curve}
\begin{lemma}\label{lem:E0}
Let $E_0$ be the curve $y^2+y=x^3-x$ over $\Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c_4(E_0)=48$, $\Delta(E_0)=37$ and $j(E_0)=48^3/37$. In particular $E_0$ has good reduction at $7$, and it has no complex multiplication.
\item The reduction $\bar E_0$ over $\F_7$ has $9$ points, so $a_7=-1$ and the Frobenius endomorphism $\pi$ of $\bar E_0$ satisfies $\pi^2+\pi+7=0$. The reduction is ordinary.
\item If $\lambda_1,\lambda_2$ are the roots of $X^2+X+7$, then $\lambda_1/\lambda_2+\lambda_2/\lambda_1=-13/7$; so $\lambda_1/\lambda_2$ is not a root of unity.
\item The endomorphism $f=1+7\pi$ of $\bar E_0$ has degree $337$, which is prime to $7$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With $a_1=a_2=a_6=0$, $a_3=1$, $a_4=-1$ one has $b_2=0$, $b_4=-2$, $b_6=1$, $b_8=-1$, so $c_4=b_2^2-24b_4=48$ and $\Delta=-b_2^2b_8-8b_4^3-27b_6^2+9b_2b_4b_6=64-27=37$. Hence $j=c_4^3/\Delta=48^3/37$. The $j$-invariant of an elliptic curve with complex multiplication is an algebraic integer, and $48^3/37$ is not.
(b) Modulo $7$ the values of $x^3-x$ at $x=0,\dots,6$ are $0,0,6,3,4,1,0$, and the values of $y^2+y$ at $y=0,\dots,6$ are $0,2,6,5,6,2,0$. So each of $x=0,1,6$ gives two points, $x=2$ gives two points ($y=2,4$), and $x=3,4,5$ give none. With the point at infinity there are $9$ points, and $a_7=7+1-9=-1$. Since $a_7\not\equiv0\pmod 7$ the reduction is ordinary.
(c) $\lambda_1/\lambda_2+\lambda_2/\lambda_1=((\lambda_1+\lambda_2)^2-2\lambda_1\lambda_2)/\lambda_1\lambda_2=(1-14)/7$. If $\lambda_1/\lambda_2=\zeta$ were a root of unity, $\zeta+\zeta^{-1}$ would be an algebraic integer.
(d) $\deg(1+7\pi)=(1+7\pi)(1+7\bar\pi)=1+7\operatorname{tr}\pi+49\deg\pi=1-7+343=337$.
\end{proof}

\subsection{\texorpdfstring{The comparison point and the coordinates $c,t$}{The comparison point and the coordinates c, t}}
Write $V_\dR=H^1_\dR(E_0/\Q)^\vee\otimes_\Q k_0$ for de~Rham homology and $V_\cris$ for the dual of the crystalline cohomology $H^1_\cris(\bar E_0/\Z_7)[1/7]$. Let $\sigma\colon H^1_\dR(E_0/\Q_7)\to H^1_\cris(\bar E_0/\Z_7)[1/7]$ be the comparison isomorphism of Berthelot and Ogus \cite[(2.4.2), Corollary~2.5]{BO83} for the smooth model of $E_0$ over $\Z_7$, and $c_E=(\sigma^{-1})^\vee$, extended $\Cp$-linearly, the covariant comparison $V_\dR\otimes\Cp\to V_\cris\otimes\Cp$. The Frobenius endomorphism $\pi$ of $\bar E_0$ acts on $V_\cris$ by $\pi_*$.

\begin{definition}\label{def:ct}
Fix a $k_0$-basis $(e_1,e_2)$ of $V_\dR$, and let $F\in M_2(\Cp)$ be the matrix of $c_E^{-1}\pi_*c_E$ in this basis. Put $c=F_{21}$ and, when $c\neq0$, $t=-F_{11}/c$.
\end{definition}

Since $F$ is conjugate to $\pi_*$, it has trace $-1$ and determinant $7$, so
\begin{equation}\label{eq:chart}
  F_{21}=c,\qquad F_{11}=-ct,\qquad F_{22}=-1+ct,\qquad F_{12}=(F_{11}F_{22}-7)/c .
\end{equation}
The numbers $c,t$ depend on the basis $(e_1,e_2)$; the field $k_0(c,t)$ does not (\Cref{prop:PE}).

Let $P_E$ be the field of fractions of the $k_0$-algebra $\mathcal P(E_0)$ generated by the readings of all special tensors of $E_0$ at $7$, in the sense of \cite[\S13]{PI}. By \cite[Lemma~13.1]{PI}, $\mathcal P(E_0)$ is also the $k_0$-algebra generated by the periods of the classes of all algebraic cycles on all powers of $\bar E_0$.

\begin{proposition}\label{prop:PE}
$c\neq0$ and $P_E=k_0(c,t)$. Moreover $\trdeg_{k_0}P_E=2$.
\end{proposition}

\begin{proof}
By \Cref{lem:E0}(a) the Mumford--Tate group of $E_0$ is $\GL_2$. By \Cref{lem:E0}(c), and since $\lambda_1,\lambda_2$ are multiplicatively independent (if $\lambda_1^a\lambda_2^b=1$ then $a+b=0$, both having absolute value $\sqrt7$ at every complex embedding, and then $(\lambda_1/\lambda_2)^a=1$ forces $a=0$), the Zariski closure of the powers of $\pi$ in $\GL(V_\cris\otimes\Q_7)$ has identity component the centralizer torus $H$ of $\pi$, of dimension $2$. The map $g\mapsto g^{-1}\pi_*g$ identifies $H\backslash\GL_2$ with the variety $X_E$ of $2\times2$ matrices of trace $-1$ and determinant $7$, which is irreducible of dimension $2$. By \cite[Theorem~13.2(a)]{PI}, the image of the comparison point is generic over $k_0$ in $H\backslash\GL_{2,k_0}$; in the frame $(e_1,e_2)$ this says that $F$ is a generic point of $X_E$ over $k_0$. The function $M\mapsto M_{21}$ does not vanish identically on $X_E$, since $\pi$ is not scalar and so fails to preserve some line. Hence $c\neq0$. The equations \eqref{eq:chart} show that $k_0(c,t)$ is the field generated by the entries of $F$.

A special tensor of $E_0$ in $T^{a,a}(V_\cris)$ is a rational combination of classes of algebraic cycles and is fixed by a power of $\pi$ \cite[Lemma~15.19(a)]{PI}. By \Cref{lem:E0}(c) a tensor in $T^{a,a}$ fixed by a power of $\pi$ is fixed by $H$. With duals identified through the polarization, the $H$-invariants of $T^{a,a}$ are spanned by the images of permutations of tensor factors, pairings, and the eigenprojectors of $\pi$, which are polynomials in $\pi$ with coefficients in $k_0$. The reading of such a tensor in the frame $(e_1,e_2)$ is the same expression with $\pi_*$ replaced by $F$, so it lies in $k_0[F_{ij}]\subset k_0(c,t)$. Conversely $\pi$ itself is a special tensor in $T^{1,1}$, so the entries of $F$ are readings. Thus $P_E=k_0(c,t)$, and in particular the field does not depend on the basis. Finally $\trdeg_{k_0}P_E=\dim\GL_2-\dim H=2$ by \cite[Theorem~13.2(b)]{PI}.
\end{proof}

\begin{remark}
Only $c\ne0$ is used in the proof of Theorem~B; the transcendence degree $2$ is recovered from the rank criterion (\Cref{thm:main}).
\end{remark}

\subsection{Mixed Tate motives and the Heisenberg quotient}\label{subsec:heis}
Let $\mathrm{MT}(\Z)$ be the Tannakian category of mixed Tate motives over $\Z$ of Deligne and Goncharov \cite[\S1]{DG05}, with its canonical fibre functor $\omega$ (the associated graded for the weight filtration). Its fundamental group is $U\rtimes\Gm$, where $\Gm$ acts on $\omega(\Q(n))$ by the $n$-th power, and $U$ is pro-unipotent. The graded Lie algebra $\Lie U$ is free, with one generator $\sigma_{2n+1}$ in each degree $2n+1\ge3$ \cite[\S2]{DG05} (with Borel's computation of the ranks of $K_{4n+1}(\Z)\otimes\Q$).

\begin{definition}\label{def:heis}
In degrees at most $8$, $\Lie U$ has the basis $\sigma_3,\sigma_5,\sigma_7,[\sigma_3,\sigma_5]$. The subspace $\mathfrak n=\Q\sigma_7\oplus\Lie U_{\ge9}$ is a graded ideal, and $H=U/\exp\mathfrak n$ is the \emph{Heisenberg quotient}; $\Lie H$ has the basis $\sigma_3,\sigma_5,[\sigma_3,\sigma_5]$ in degrees $3,5,8$. Fix rational generators $\sigma_3,\sigma_5$. The homomorphism $\Lie H\to\mathfrak{gl}_3$, $\sigma_3\mapsto A=E_{32}$, $\sigma_5\mapsto C=E_{21}$, is injective, since $AC=E_{31}$ and $CA=0$, so $[\sigma_3,\sigma_5]\mapsto E_{31}$. The \emph{logarithmic coordinates} of $h\in H$ are the $(y,x,z)$ with $h=\exp(yA+xC+zE_{31})$. Since $(yA+xC)^2=yx\,E_{31}$ and higher powers vanish,
\begin{equation}\label{eq:heis}
  \exp(yA+xC+zE_{31})=1+yE_{32}+xE_{21}+(z+yx/2)E_{31},
\end{equation}
so the corner entry is $w=z+yx/2$.
\end{definition}

The category $\mathrm{MT}(\Z)$ is unramified at $7$, and the comparison between the de~Rham and the crystalline realizations at $7$, both identified with $\omega$, defines the $7$-adic crystalline period point $u_7\in U(\Q_7)$, the image of the point $u_v$ of \cite[\S2]{Chen} for $F=\Q$ and $v=7$.

\begin{definition}\label{def:z}
$z_3$, $z_5$ and $z_{35}$ are the logarithmic coordinates $y$, $x$, $z$ of the image of $u_7$ in $H(\Q_7)$, viewed in $\Cp$. By \eqref{eq:heis}, $z_{35}=w-z_3z_5/2$, where $w$ is the corner entry of the image of $u_7$.
\end{definition}

A change of the rational generators $\sigma_3,\sigma_5$ multiplies $z_3$, $z_5$ and $z_{35}$ by nonzero rational numbers, so the statement of Theorem~B\ does not depend on it.

\begin{remark}\label{rem:zeta}
The degree-$3$ and degree-$5$ parts of the coordinate ring $\mathcal O(U)$ are one-dimensional, spanned by the coordinates dual to $\sigma_3$ and $\sigma_5$. The motivic zeta values $\zeta^{\mathfrak m}(3)$ and $\zeta^{\mathfrak m}(5)$ restrict to nonzero elements of these spaces \cite[Lemma~3.2]{Bro12} (numbering of arXiv:1102.1312v1), and their $7$-adic periods, computed with the de~Rham--crystalline comparison for $\mathrm{MT}(\Z)$ at $7$ \cite[Theorems~4.2 and 4.6]{Yam10}, are nonzero rational multiples of Furusho's $7$-adic zeta values $\zeta_7(3)$ and $\zeta_7(5)$ \cite[Definition~2.17]{Fur04}: in weight $k$ the coefficient is $-\zeta_p(k)$ in Furusho's normalization and $(1-p^{-k})\zeta_p(k)$ in Deligne's \cite[\S3.3 and Example~2(3), p.~705]{Yam10}, after \cite[Theorems~2.5 and 2.8]{Fur07}; the point $u_7=s_H^{-1}s_\varphi$ of \cite[\S2]{Chen} takes the Hodge lift of a graded vector to its Frobenius lift, as Furusho's $\gamma_{\mathrm{dR}}^{-1}\gamma_{\mathrm{crys}}$ does \cite[\S3.3]{Yam10}. On the extension of $\Q(0)$ by $\Q(k)$, with $e_0$ the Hodge lift of the degree-$0$ vector and $e_k$ a basis of $\Q(k)$, write $\varphi(e_0)=e_0+ae_k$ and $\varphi(e_k)=p^{-k}e_k$; the Frobenius-fixed lift is $e_0+ce_k$ with $a+p^{-k}c=c$, that is, $a=(1-p^{-k})c$. So the coefficients of the three normalizations differ by nonzero rational factors, the inversion in \cite[\S2]{Chen} changing only the sign; this is all that is used, and the statements about $\zeta_7(3)$ and $\zeta_7(5)$ need only $k_0(z_3,z_5)=k_0(\zeta_7(3),\zeta_7(5))$. Hence $z_3\in\Q^\times\zeta_7(3)$ and $z_5\in\Q^\times\zeta_7(5)$. The coordinate $z_{35}$ is the $7$-adic period of a motivic period of $\mathrm{MT}(\Z)$ of weight $8$.
\end{remark}
\section{Results used}\label{sec:inputs}

This section lists the results of other papers that the proof uses, in the form in which they are used. Standard results are cited where they occur.

\subsection{Andr\'e's periods of abelian varieties}\label{subsec:inputsPI}
From \cite{PI} we use:
\begin{enumerate}[label=(PI\arabic*)]
\item \cite[Theorem~13.2(a),(b)]{PI}: for an abelian variety $A$ over $k_0$ with potentially good reduction at the place of $\iota$, the image of the comparison point in $H_C\backslash G_{A,k_0}$ is generic over $k_0$, and the readings of the special tensors generate a field of transcendence degree $\dim G_A-\dim H_C$; here $G_A$ is the Mumford--Tate group and $H_C$ the connected Frobenius torus of the reduction.
\item \cite[Lemma~13.1]{PI}: the readings of the special tensors and the periods of the classes of all algebraic cycles on all powers of the reduction span the same $k_0$-spaces.
\item \cite[Lemma~15.19(a)]{PI} (algebraic classes on powers of the reduction) and \cite[Lemmas~15.20, 15.21, Proposition~15.22, Corollary~15.23]{PI} (the constant $\nu_0$ normalizing crystalline cycle classes, and the unique good theory of rational Tate classes): in codimension $r$ the comparison of Berthelot and Ogus carries de~Rham cycle classes to $\nu_0^r$ times the crystalline classes of the specialized cycles, and the trace is normalized by $\nu_0^{-\dim}$.
\item \cite[Lemma~4.1, Remark~4.2, Lemma~4.4]{PI} (marked crystalline transport on a residue disc): for an abelian scheme over a smooth affine base over the integers of a finite extension of $\Q_p$, of arbitrary ramification, and two integral points with the same reduction, the horizontal Lie transport $L$ along the scaled disc through the two points converges on the open disc $|u|<1$, with $L(\lambda t)$ and its inverse in $\GL_{2g}(K'\langle t\rangle)$, the parameter $u_*$ of the second point satisfying $|u_*/\lambda|_p<1$, and $L(u_*)$ identifies the Berthelot--Ogus comparisons at the two points (Lemma~4.1); a finite list of pairs may be treated on one product path (Remark~4.2); and on the same disc the torsion sections of order prime to $p$ with prescribed reductions are unique and horizontal (Lemma~4.4).
\end{enumerate}

\subsection{Mixed Tate motives}\label{subsec:inputsChen}
From Chen \cite{Chen} we use, for a number field $F$ and the place $v$ of $F$ induced by $\iota$:
\begin{enumerate}[label=(Ch\arabic*)]
\item \cite[Theorem~2.1(1)]{Chen}: evaluation at the crystalline period point $u_v$ is injective, with algebraic coefficients, on the graded coordinate algebra $A_{F,v}$ of the pro-unipotent radical of the motivic Galois group of the mixed Tate motives over $F$ unramified at $v$;
\item \cite[\S3, Proposition~4.1, with Lemmas~6.1 and 6.2]{Chen}, the analytic identification of short coordinates: for a short path $0\to x$ on $\mathbb A^1$ minus a finite set $\Sigma$ of nonzero points, with $|x|_v<|a|_v$ for all $a\in\Sigma$, the coordinates of the words whose first chronological letter (the letter at the end $0$; in the convention of \S\ref{subsec:ordinaryline} the earliest letter is the rightmost) is not $dt/t$, evaluated at $u_{v,L}$ for any branch $L$, equal the values of the corresponding convergent power series at $x$;
\item \cite[Proposition~5.3]{Chen}, generation: the coordinate algebra of the direct limit over number fields is generated by the short coordinates and the Kummer coordinate $\ell(p)$ of $p$;
\item \cite[Lemmas~6.1 and 6.2]{Chen}, the branch: there is a derivation $D$ of the coordinate algebra of the direct limit whose kernel is the algebra generated by the short coordinates, with $D\ell(p)=1$; the period points satisfy $u_{v,L}=u_{v,0}\exp(L\nu)$, so that every short coordinate has the same value at all $u_{v,L}$, and $\ell(a)(u_{v,L})=\log_0(a)+v(a)L$, in particular $\ell(p)(u_{v,L})=L$ \cite[Lemma~6.2, p.~17]{Chen}; the branch independence of the short coordinates is stated in \cite[\S6, p.~18]{Chen}.
\end{enumerate}
We also use the structure of $\mathrm{MT}$ of a ring of $S$-integers: its Lie algebra is free on homogeneous generators dual to the Tate extension groups, which are $\mathcal O^\times_{S}\otimes\Q$ in degree one and $K_{2j-1}\otimes\Q$ in degree $j\ge2$, with Borel's ranks \cite{DG05,Bor74}; and the injectivity of the rational $\ell$-adic Chern classes on $K_{2j-1}$ of a number field, $j\ge2$ \cite{Sou79}.

\subsection{The comparison calculus}\label{subsec:inputsAC}
The comparison between the complex and the $7$-adic place uses the calculus of \cite{AC}, with \cite[Theorem~5.2, Lemmas~9.1--9.3]{MON} and \cite[Proposition~9.1]{PS}. We recall the objects and the statements used; definitions are those of the cited sections. All statement locators in this subsection refer to the December~11, 2026 repository editions at commit \texttt{0a7d702}.

\paragraph{Local functionals (\cite[Theorem~A.1]{AC}).}
Let $K$ be a totally imaginary number field, $n_v=[K_v:\Q_{v_0}]/[K:\Q]$, and let placed tensors be tensors over $K$ whose legs sit at points of $\R^2$. For a finite set $S$ of sites, $W(S)=\sqrt{2\pi}\,\mathbb E\max_{x\in S}\langle x,g\rangle$, $g$ a standard Gaussian vector in the plane, is its mean width, normalized so that a segment has $W$ equal to its length \cite[\S A1]{AC} (for sites in $\R^2$, half the perimeter of their convex hull; for two sites this is also forced by (Ax3) and the wire formula below, since a wire of dimension $a$ is the direct sum of $a$ wires of dimension one), and $L_w(a_i)=w\log\sum_i e^{a_i/w}$. There is a functional $H$ on placed tensors over $K$ and, at each place $v$ and each parameter $\theta>0$, a translation-invariant law of local functionals $P=P_{v,\theta}$, such that, with $\iota_v=1$ if $v\mid\infty$ and $0$ otherwise:
\begin{enumerate}[label=(Ax\arabic*)]
\item $P$ is additive on tensor products, $P(cT)=\theta\log|c|_v+P(T)$ for $c\in K_v^\times$, and $P(0)=-\infty$.
\item $P$ does not increase under a linear map of norm at most one applied at one site (Euclidean operator norm at infinity, maximum norm at a finite place).
\item If $T_1,\dots,T_N$ have labels disjoint at every site of $S$, then $P(\bigoplus T_i)=L_w(P(T_i))$ with $w=W(S)+\iota_v\theta/2$.
\item $e^P$ is continuous on the tensors of a given format; at an archimedean place $P$ is plurisubharmonic in holomorphic families.
\item Moving a leg of dimension $a$ by a distance $u$ changes $P$, and $H$, by at most $u\log a$.
\item For a nonzero tensor $C$ over $K$: $P(C)\le H(C)+\theta\log F_v(C)$, where $F_v$ is the maximum entry norm at a finite place and the Euclidean norm of the whole array at infinity; and $\sum_wn_w\,\mathbb E\{P_{w,\theta}(C)-H(C)\}\ge0$.
\end{enumerate}
\begin{enumerate}[label=(AxH)]
\item $H$ is invariant under nonzero scalars, homogeneous of degree one in the placement, additive on products, and does not increase under linear maps at the sites. A matrix of rank $\rho$ on two sites at distance $D$ has $H=D\log\rho$.
\end{enumerate}
A wire of dimension $a$ between two points at distance $\delta$ has $P=(\delta+\theta/2)\log a$ at an archimedean place.

\paragraph{Register spaces (\cite[\S\S B, D1--D2]{AC}).}
\begin{enumerate}[label=(S\arabic*)]
\item For each finite list of registers the centred points form a complete CAT(0) space $\cX$ with an origin $O$ \cite[Theorem~B.7, Theorem~B.12]{AC}.
\item $\otimes$ is defined on centred points and squared distances of tensor factors add; so $x\mapsto x\otimes s$ is an isometric embedding, and the geodesic between $x\otimes y$ and $x'\otimes y'$ is the product of the factor geodesics \cite[Theorem~B.12 and the remark after Proposition~B.11]{AC}.
\item A unitary acting on the hub leg of one register is an isometry of $\cX$ fixing $O$, and $(g\otimes1)(x\otimes y)=gx\otimes y$ \cite[\S\S B3, B5]{AC}. (It preserves centred points; see \Cref{lem:S3}.)
\item The stabilized spaces of \cite[\S D1]{AC}, with auxiliary registers, replicas and spectators and their completions, are again complete CAT(0) and satisfy (S2) and (S3).
\end{enumerate}
\begin{enumerate}[label=(T\arabic*)]
\item \emph{Forward apartment.} For a register with alphabet $X$ and $b\le t$ there is a point $R(b,t)$, centred after tensoring with an auxiliary register \cite[Theorem~B.13(2)]{AC}, independent of intermediate taps, with $d(R(b,t),R(b',t'))^2=w_X[(b-b')^2+(t-t')^2]$, $w_X=c_X/2$, where $c_X=\lim\log|X|/B$. $Q(t)=R(t,t)$ is the wire \cite[Theorem~B.13(1)--(3)]{AC}.
\item \emph{Product alphabets.} Under a bijection $X\cong X_1\times X_2$, $R_X(b,t)=R_{X_1}(b,t)\otimes R_{X_2}(b,t)$ and $w_X=w_{X_1}+w_{X_2}$ \cite[\S B5, \S B6]{AC}.
\item \emph{Control.} (i) If $I'\subset I$, a label permutation of a register on $I'$ controlled by the label of a register on $I$ fixes the product point. (ii) If $u\in I$, an arbitrary unitary on a wire $Q(u)$ controlled by the label of a register on $I$ fixes the product point \cite[Theorem~B.13(4)]{AC}.
\item \emph{The reversed apartment at the base radix.} For the alphabet $(\Z/\ell)^{\mathrm{positions}}$ and its character matrix $W$ (the Walsh matrix at $\ell=2$), $d(R(t-s,t),W R(t,t+s'))=\sqrt w\,(s+s')$ for $s,s'\ge0$ \cite[Theorem~B.13(2),(3) and \S B6]{AC}.
\end{enumerate}
\begin{enumerate}[label=(E\arabic*)]
\item \emph{Convexity of energy.} For boundary data bounded by a fixed origin bound, the transport energy $J$ of a finite tuple is convex along geodesics of the data, continuous in the finite list of data, and zero on constant data \cite[Definition~C.1, Proposition~C.6, \S H4c]{AC}.
\item \emph{Realization.} A finite diagram of recentered states, with finitely many distances, cap and exchange tests, tensor products, label permutations on the finite-bottom registers, fixed geodesic operations and transport energies, is realized to any tolerance at every sufficiently high dyadic replica level \cite[\S H4c]{AC}.
\end{enumerate}

\paragraph{Caps, lengths and grades (\cite[\S\S D3--D9]{AC}).}
A centred state $x$ is \emph{capped} on $[l,u]$ if adding its label to a fresh lower anchor $c_l$ fixes the product and adding a fresh upper anchor's label to it fixes the product \cite[Definition~D.5]{AC}; controlled permutations are free by the control rules of \cite[\S D4]{AC}. We use: the shear test $d^2_{\mathrm{disp}}\le2(u-l)e_f(x\to y)$ \cite[Proposition~D.6]{AC}; projection onto products is nonexpansive \cite[Proposition~D.8]{AC}; graded states inherit caps, with $e_{f_Q}+e_{f_K}\le e_f$ \cite[Theorem~D.9]{AC}; objects form a modular lattice with valuation $\ell$, and $D(a,b)=\ell(a)-\ell(a\wedge b)=\ell(a\vee b)-\ell(b)$ \cite[Proposition~D.11]{AC}; the metric formula $d(a,b)^2=2\int_0^T(D(a-s,b)+D(b-s,a))\,ds$ \cite[Theorem~D.12]{AC}; and if a residue preserves the endpoint length difference on an interval, it preserves lengths (up to an additive constant), defects, distances, meets and joins there, for local pairs \cite[Lemma~D.13]{AC}.

\paragraph{The pad and Maxwell states (\cite[\S\S E, G]{AC})}
Localized points are within $Ce^{-cn}$ of capped states on the band of radius $n$ \cite[Definition~E.1]{AC}. Real changes of basis act by isometries on the pad, with $\ell(gx)=\ell(x)-T\log|\det g|$, and integral matrices act exactly on bands \cite[Theorem~E.6]{AC}. Defects on the pad are limits, lower semicontinuous, convex and invariant under common linear changes \cite[Proposition~E.10]{AC}. Shears of Maxwell states satisfy $D(g_ta,g_va)=mT\log(\sqrt{e^{2t}+e^{2v}}/e^t)$ and the shear displacement is at most $mT^2\log(1+|z|^2)$ \cite[Lemma~E.12]{AC}. We also use the full-band convention and the restriction bounds for $\GL_m(\Z[1/2])$ \cite[\S E8, Lemma~E.14]{AC} and the transport energy on finite bands \cite[Theorem~E.15]{AC}. The Hodge grid $W_{ij}$, $-N\le i,j\le N$, of \cite[Theorem~G.9, Corollary~G.11]{AC}; the transport energy of a variation \cite[Theorem~G.12]{AC}: on an integral polarized variation of pure Hodge structure of bounded rank on a hyperbolic curve of finite type, placing $W_{ij}$ on each Hodge vector of type $(i,j)$ in a Hodge-orthonormal frame gives an equivariant field with Lipschitz constant at most $e^{C_0k}$ and transport energy $o(r/k)$ per unit of hyperbolic area, uniformly over variations of bounded rank for a fixed grid, with Hodge types in the range of \cite[Theorem~G.9]{AC}; and ``the same estimates hold for canonical restriction to any common digit band'' (the last sentence of \cite[Theorem~G.12]{AC}); and the separation of the two flags, $d(x,y)^2=d(x^+,y^+)^2+d(x^-,y^-)^2$ and $d(x,gx)^2=2d(x^+,gx^+)^2$ for conjugate flags and real $g$ \cite[Lemma~G.13]{AC}.

\paragraph{Transport of modes and recentering (\cite[\S\S C, H]{AC})}
We use the composition rules for block injections and projections with zero leak and scalar mode cost $\lambda\log^+\|\cdot\|$ per output dimension \cite[Lemma~C.28 and the paragraph after it]{AC}; the energy bound for the transport of a finite list of modes between two disjoint coordinate disks on a finite cover of a closed surface \cite[Theorem~C.29]{AC}, whose hypotheses are listed where it is used (\Cref{tab:C2}); the standard profile on a cusp arc \cite[Theorem~H.1(3)]{AC}; the recentering of capped states at dyadic label groups \cite[Lemma~H.2]{AC}; the realization of finite diagrams at every sufficiently high dyadic replica level \cite[\S H4c]{AC}; and the simultaneous selection of template tests over a field fixed through the cloud limit \cite[\S B10, \S H10a]{AC}.

\paragraph{Flag states (\cite[Theorem~5.2, Lemmas~9.1--9.3]{MON}, \cite[Proposition~9.1]{PS}).}
For a rational space $V$ with lattice, weights and two descending flags $F$ (active) and $G$ (dormant) on $V_\C$ there is an object $L(V,F;G)$ on every band, with an active length $\eta$, $0<\eta_0(\beta_+)\le\eta\le1$, such that on bands containing $[-R_0,R_0]$ with right end tending to $R$,
\[
  \operatorname{size}L(V,F;G)=2R\dim V-\operatorname{wt}(V)+2\eta\,h(F)+2(1-\eta)\,h(G),
\]
stable under perturbing $F$ by $e^{-C_0k}$ and $G$ by $t^\varepsilon$, with arrows for integral maps respecting weights and both flags, and residues computed by tempered adapted frames \cite[Theorem~5.2]{MON}. For $t=\exp(-k^\beta)$ at a continuity point, the interval $[A,B]$ between extreme grid nodes splits as a lattice product $x\mapsto(x\wedge I,x\wedge K)$ with $I=A\vee tB$ and $K=t^{-1}A\wedge B$ \cite[Lemma~9.1]{MON}; the active increment is one number $\eta$ bounded below independently of ranks and grid \cite[Lemma~9.2]{MON}; and a $t$-tempered frame suffices for the active projections \cite[Lemma~9.3]{MON}. The three-flag form with integer markers $m_i$, increments $\eta_s$, $\eta_a-\eta_s$, $1-\eta_a$ and frame bounds $\exp(O(k^s))$, $\exp(O(k^a))$, $k^{o(1)}$ is \cite[Proposition~9.1]{PS}: on bands containing $[-J_0,J_0]$ with right end tending to $J$ the size is
\[
  2\sum_i(J-m_i)+2\bigl[\eta_sh(F_1)+(\eta_a-\eta_s)h(F_2)+(1-\eta_a)h(F_3)\bigr].
\]

\paragraph{Further statements used.}
From \cite{AC}: the sign operation in the proof of \cite[Proposition~A.12]{AC}, which inserts a midpoint bit $c\in\{0,1\}$ between matched bits $a,b$ and multiplies by $2^{-1}(-1)^{c(a+b)}$, at a cost of at most $g\log2$ in $H$ for a separation $g$, the inverse operation costing the same; the two-chain model \cite[Lemma~B.6]{AC}, in which lattice expressions in shifts $A[s]$, $C[t]$ are represented by the functions $s$ and $\xi+t$ with $\xi$ of law $X_{AC}$, joins and meets are pointwise maxima and minima, volume differences are expectations and distances are $L^2$ distances; the geodesic $I_u$ from $A$ to $C$, of height $u\xi$ in that model, approximated by finite joins of $A[s]\wedge C[t]$ with $(1-u)s+ut=0$ \cite[Theorem~B.7 and its proof]{AC}; the interchange rule \cite[Proposition~B.11]{AC}, by which either order of imposing the subquotients of a product presentation gives the same lattice, with $v(A\otimes A')=v(A)+v(A')$; the product on origin components, isometric in each slot \cite[the paragraph after the proof of Proposition~B.11]{AC}; the harmonicity of the centre of a $W$ map \cite[\S C4, after Theorem~C.5]{AC}; the local transport energy $J=\mathcal E+\beta$ for a local primitive $\beta$ with $|\beta|\le\operatorname{area}\le\mathcal E$, so that $0\le J\le2\mathcal E$ \cite[Proposition~C.16 and its proof]{AC}; and the relative law of the wire $Q(t)$ against the origin, which is the wire at temperature zero \cite[\S B2]{AC}, is $N(0,ct^2)$ \cite[Theorem~B.13(1)]{AC}.
From \cite{MON}: for a wire homomorphism $f$, $0\le\operatorname{size}(x)-\operatorname{size}(f_!x)\le\lim\log|\ker f|/r$ and $0\le s^c(y)-s^c(f^!y)\le\lim\log|\operatorname{coker} f|/r$, and if both are $o(r)$ then $f_!$ and $f^!$ are mutually inverse and preserve size \cite[Lemma~5.1]{MON}; and at a cusp, the rescaled flag $D_Y^{-1}F(w,b)$ tends to $e^{iM_0}F_0$, the two limiting flags are opposite on each primitive string, and the limiting Hermitian metric is nondegenerate and positive definite \cite[\S9.3a]{MON}.
From \cite{PS}: on bands containing $[-J_0,J_0]$, with $J_0$ depending only on the fixed bounds, the size is given by the three-flag formula above, and the flag of index zero in all three positions on one wire gives the step from cold to hot at the marker position \cite[Proposition~9.1(1)]{PS}; for $V'\subset V$ of subpower height and frames adapted to each flag and to $V'_\C$ with the bounds of the proposition, the subgroup and quotient residues are the assignments to $V'$ and $V/V'$ with the induced flags \cite[Proposition~9.1(4)]{PS}; and repeating a flag reduces the three-flag assignment to the two-flag one of \cite[Theorem~5.2]{MON} \cite[Proposition~9.1, closing paragraph]{PS}.
\section{Geometric models}\label{sec:geometry}

This section constructs the geometric presentations of the inputs. Everything here is characteristic-zero geometry in the three realizations (rational Betti, filtered algebraic de~Rham with connection, rational $\ell$-adic), with their comparison maps; it has no arithmetic content at $7$.

\subsection{Statements}
At a tip $X=a$ of a base curve take a relative group $E$ with quotient $\pi\colon E\to U$, distinguished flags $H_y$ in a horizontal frame of a smooth hyperplane family, and $H=H_0$. For an endomorphism $B$ of $E$ put
\begin{equation}\label{F1}
  \cL_y(B)=\bigl(B\colon H_y\to E/H_y\bigr),\qquad \cB(B)=\pi B|_H \bmod \spn(\pi|_H).
\end{equation}
The first map vanishes when $B$ preserves $H_y$; the second tests whether the visible columns of $B$ are one scalar times the original projection. The construction needs a simultaneous lift through finitely many small algebraic motions $y=ud$, including $d=0$:
\begin{equation}\label{F2}
  u^M\cB=C(X,u)\,(\cL_{ud})_d ,
\end{equation}
with $C$ regular at $u=0$ and at each tip, and the analogous vector condition for intersections.

\begin{definition}\label{def:ordinary}
Fix a finite list of input families over a base curve. A point of the base is an \emph{ordinary tip} if every input family of the list is smooth projective over it, with relative simple normal crossings boundary and faces, and the endpoints of every path input are distinct from one another and from the poles. A \emph{geometric subspace} of a realization of such an input is an image, kernel or preimage under a map induced by the listed algebraic operations (sums, twists, duals, products, subquotients, Künneth, restriction, residue and trace), taken in all three realizations.
\end{definition}

\begin{proposition}[the model statement]\label{prop:model}
Work on one open subset of the base curve containing a specified finite list of algebraic ordinary tips. Let the finite inputs be obtained by sums, twists, duals, products and subquotients from relative cohomology of smooth projective families with a relative simple normal crossings divisor, some components removed and the rest relative; sectional charts of smooth projective families and ordinary path modules (\S\ref{subsec:pairs}) are allowed. Then every fixed such input $U$ is $B_1/B_0$ for geometric subspaces $B_0\subset B_1$ of one $H^m(A)(i)$, with $m\ge2$ even and $F^{1-i}B_1=B_1$. Here $A$ has connected smooth affine fibres of dimension $m$ with a smooth projective completion whose relative simple normal crossings boundary supports an effective relatively ample divisor with full support. A finite extension of constants and shrinking away from the tips are allowed.
\end{proposition}

\begin{proposition}[the motion and order statement]\label{prop:motion}
In the situation of \Cref{prop:model} let $E$ be the inverse image of $B_1$ in $H^m(A,H'\cap A)(i)$ for a moving high projective section $H'$, with $\pi$ the projection to $U$, and let $H_y=F^{1-i}E$ in horizontal coordinates for the motion of $H'$. For a sufficiently general algebraic base section, the integer grid $\{0,\dots,M\}^n$ in the $n$ section coordinates and $M=(\rank E)^2-1$, \eqref{F2} holds at all tips, with $\cB$ replaced by the quotient map $\End(E)\to\End(E)/\text{scalars}$. The vector test for a vector lying in every $H_y$ has the identity as detected map. The same bound works through any order in the base coordinate, and in \eqref{F2} one may take power series in $u$ over the semilocal ring of the base at the tips.
\end{proposition}

The generic order produced by the proof is at most $(\rank E)^2-2$, and $M=(\rank E)^2-1$ is the bound used. A Hodge subspace means a subobject with its induced filtration. The model statement supplies morphisms in realizations; it does not upgrade a Hodge subobject to a motivic one, and no new algebraic cycle is constructed.

\subsection{Preparing the pairs}\label{subsec:pairs}
Write $(Z,D,F)$ for a smooth projective family, a boundary to be removed and a union of relative faces, with $D+F$ a relative simple normal crossings divisor without common components, and put $Y=Z\smallsetminus D$. The groups used are $H^j(Y,F\cap Y)$. The dual is the relative group in the complementary degree with the two divisors interchanged and the dimension twist. Products are available by Künneth with the two pulled-back lists of divisors. One may retain a subquotient throughout; no splitting of a quotient is needed.

\emph{Paths.} For a path on a finitely punctured line use the path realization dual to $H^h$ of the $h$-fold open product relative to the two endpoint faces and the consecutive equalities, the endpoints being distinct from one another and from the poles. The finite relative bar comparison identifies the dual relative group with the groupoid algebra modulo the $(h+1)$-st power of the augmentation ideal, compatibly with path composition \cite[Propositions~2.14, 3.4, 3.10, \S\S2.15, 4.2, Th\'eor\`eme~4.4]{DG05}. For $h=0$ take the unit. When the endpoints $0,t$ coalesce, choose an auxiliary point $c'$ distinct from the poles and outside the parameter disc, and use the two modules $c'\to0$ and $c'\to t$ over the truncated loop algebra at $c'$. Their module $\Hom$ is the kernel of the intertwining equations; after choosing paths both are right regular modules of rank one, and composition gives the isomorphism from the module $0\to t$, since a module homomorphism is determined by its value on one generator. At $t=0$ the mark is the identity, the two distinct-end modules are regular there, and the whole system is retained before any projection.

In the $h$-fold projective compactification blow up the coordinate boundary strata of codimension at least two, deepest first, using proper transforms. Near a boundary point use parameters $x_j$ at the missing points in their copies; in a permutation chart they are the successive products $t_1,t_1t_2,\dots,t_1\cdots t_s$. At a collision at one pole use the same local parameter in the two copies. A proper transform of an equality is a product of consecutive ratios equal to $1$, and these ratios are units on it. On each interval between nonunit ratios the logarithmic differentials are differences of partial sums; the equality edges form a forest, and rooting it gives independent differences, also after deleting the common scaling variable of each interval. So they are independent on the boundary stratum. Different missing points cannot be equal, and at ordinary coordinates an equality tree can be pinned at only one end since the endpoints are distinct. This proves simultaneous normal crossings, also with infinity as a pole.

For the pure inputs the source and target elliptic families are smooth at the two tips; use their first cohomology, duals and $\Hom$. Any other sheet of a finite direct image used must also be regular at the tips.

\emph{Constant pairs.} For a constant quasi-projective pair $(V,W)$ with $W$ closed: after a tower of affine bundles one may suppose $V$ affine (embed a projective closure into projective space, remove the incidence with a variable hyperplane, then add the equation $\sum a_jf_j=1$ for equations $f_j$ of the omitted locus, pulling $W$ back each time). Homotopy invariance applies to the pair. Embed $V$ in $\mathbb A^n$ and put $C=(V\times\{0\})\cup(W\times\mathbb A^1)\cup(\mathbb A^n\times\{1\})\subset\mathbb A^{n+1}$. Relative to the last affine space the cylinder with its end contributes zero, so closed Mayer--Vietoris gives $H^j(C,\mathbb A^n\times\{1\})=H^j(V,W)$, also for $W$ empty, and the triple gives $H^{j+1}(\mathbb A^{n+1},C)$. Resolve the projective closure of $C$ together with infinity by a log resolution that is an isomorphism over $\mathbb A^{n+1}\smallsetminus C$, and remove the full inverse image of infinity, using the remaining inverse image of $C$ as relative divisor; the relative cohomology is unchanged by proper base change for the extension by zero.

\subsection{Affine models with a divisor supported on the whole boundary}
Embed $Z$ by a relatively very ample line bundle, replace it by its product with the dual projective space, and add the incidence divisor to the omitted list. The incidence divisor is relatively ample, transverse to every pulled-back stratum, and its complement is an affine bundle over the old $Z$. A large multiple plus every old omitted component is relatively ample with the desired support, and pulling back the faces preserves the relative cohomology.

For each face $F_j$ with canonical section $s_j$ add the equation $u_jv_j=s_j$, with $u_j$ a scalar and $v_j$ in the line bundle, and take the fibre product over the open of all the additions. It is smooth by the coordinate form of transverse faces and affine. Compactify one addition by the blowup of the product with $\mathbb P^1$ along $F_j\times\{0\}$, and remove the strict zero, the strict infinity and the inverse image of the old boundary. The charts are independent at intersections of faces, which proves smoothness and normal crossings. The sum of the two removed sections in one factor is relatively ample: on a smooth fibre it has degree two, and on a broken fibre each of the two lines meets one section once. Summing the pullbacks and adding a high pullback of the old ample divisor gives a relatively ample divisor with support exactly the new missing locus.

For one addition over $Y$ with total space $Z'$, the closed subset $u=0$ is the line bundle over $F_j\cap Y$ and $u\ne0$ is $Y\times\Gm$. The residue triangle realizes $R\Gamma(Z')$ as the fibre of
\[
  R\Gamma(Y)\oplus R\Gamma(Y)(-1)[-1]\to R\Gamma(F_j\cap Y)(-1)[-1],
\]
the arrow being zero on the first summand and restriction on the second (use the map to $Y\times\mathbb A^1$ by $u$; the residue of $d\log u$ is $1$ and $u=1$ splits the projection). This identifies the second part with $R\Gamma(Y,F_j\cap Y)(-1)[-1]$. Applying this morphism of localization triangles on the whole intersection diagram of the other faces, and taking the total fibre, gives the same identification relative to the remaining faces. By induction on the faces, the initial group after $r$ faces is a summand in degree $j+r$ with twist $r$.

For a permuted list of geometric faces first work over a splitting finite étale cover, and include all sheets in the product construction of \S\ref{subsec:positive}. Galois permutes whole blocks of degree $(m,0,\dots,0)$, so no Koszul sign arises, and the original object is a summand of the direct image of its pullback, by pullback and the trace divided by the degree.

\subsection{Making the whole numerator positive}\label{subsec:positive}
For a summand in degree $j$ with twist $c$ choose integers $r,s$ with
\[
  r+2s=m-j,\qquad r+s=i-c,\qquad r\ge1,\ s\ge0;
\]
this is possible simultaneously for a finite list by taking $i$ large and $m$ even within bounded distance of $3i/2$. Multiply by the top cohomology of $r$ copies of $\Gm$ and $s$ copies of $(\mathbb P^1\times\mathbb P^1)\smallsetminus\Delta$. Both top groups are $\Q(-1)$, in degrees one and two (by the affine-bundle projection in the second case), and their compactifications have ample boundary support. Use separate factors for different summands and $H^0$ on unused factors. In a family with a finite étale set of connected components do this on every component and take the product over that set; over a splitting cover the Künneth summands give the direct sum and are permuted under descent, so the product, the summed divisor and the subquotient descend as for Weil restriction. The product has geometrically connected fibres.

Take as numerator only the preimage inside the positive Künneth summands of the desired subquotient: a subobject of a quotient lifts to its inverse image, sums and tensors are exact on the underlying spaces, and duals are first written by the dual relative pair. Every untwisted ambient summand used has first Hodge index at least one, by the positive padding and effectivity of ordinary cohomology, and subobjects inherit this by strictness \cite{Del71}. This covers $B_0$ as well.

Cut the connected product down to dimension $m$ by successive general very ample sections of its completion, using high powers of the ample boundary. The affine inclusion into a hyperplane complement given by the section at infinity is closed. Affine weak Lefschetz gives isomorphisms in degree $m$ before the last cut and an injection at the last cut. Use Bertini with all boundary strata. The choices can be made simultaneously on the listed fibres: restriction of high powers to these fibres gives the full systems by relative Serre vanishing and base change, with independent sections by the Chinese remainder theorem on an affine neighbourhood. Smoothness and transversality hold after shrinking away from the tips, the restricted ample divisor keeps full support on the induced boundary, and the injection keeps the whole numerator positive by strictness. This proves \Cref{prop:model}. \qed

\subsection{The whole endomorphism at the ordinary fibres}\label{subsec:whole}
The geometric inputs here are weak and hard Lefschetz, the global invariant cycle theorem for a smooth open part of a projective family with smooth total space, Picard--Lefschetz for a single node, and strictness and weight bounds for cohomology of smooth varieties \cite{Del71,Lam81}. All monodromy arguments are complex.

\emph{High sections and the relative kernel.} Use a compactification $Z$ as in \Cref{prop:model}, with ample boundary divisor $D_+$ and reduced support $D$. At a listed fibre use the full system of a high multiple of $D_+$; write $Y^+$ for a section, $Y=Y^+\cap A$, and $S$ for the open of smooth sections transverse to all boundary strata. Suppressing the twist, put
\[
  E^\circ=H^m(A,Y),\qquad P=H^{m-1}(Y^+)_{\mathrm{van}},\qquad V_0=H^{m-1}(Y)/\operatorname{im}H^{m-1}(A).
\]
So $V_0$ is the kernel of the surjection $E^\circ\to H^m(A)$, since $Y$ is affine. The vanishing part $P$ is the orthogonal complement of the ambient restriction, nondegenerate by hard Lefschetz and alternating since $m$ is even. It contains a nonzero $(m-1,0)$ part: the adjunction sequence gives at least $h^0(K_Z+Y^+)-h^0(K_Z)$ sections on $Y^+$, while the ambient contribution stays bounded.

High powers separate a two-jet at a point, first jets at two distinct points, and first jets along each smooth boundary stratum independently of an assigned distinct point, by Serre vanishing uniformly on the parameter spaces of bounded-length subschemes. The incidence of a singularity is an irreducible projective bundle over $Z$ of dimension one less than the system; a degenerate quadratic part, a point in $D$, or two distinct singular points each cost at least one further dimension, and so does failure of transversality on a stratum at another point. Thus the discriminant is an irreducible hypersurface with a dense open of single ordinary interior nodes at which all boundary tests hold, and it is smooth there.

Let $N$ be generated normally in $\pi_1(S)$ by these interior meridians. It maps onto the fundamental group for smooth projective sections, since a bounding disc in the projective space of sections can meet the discriminant transversely away from the codimension-two exceptional set. The vanishing cycles span $P$, because their orthogonal complement is invariant by Picard--Lefschetz and global invariant cycles are ambient (the universal incidence variety is smooth, a projective bundle over $Z$). All meridians are conjugate, so the vanishing cycles are nonzero and the action of $N$ on $P$ is absolutely irreducible: an invariant subspace containing a nonzero vector contains, after applying a transvection minus the identity, a vanishing cycle, hence all of $P$.

The lowest weight $m-1$ of $H^{m-1}(Y)$ comes from $Y^+$; its kernel there has positive coniveau, hence no type $(m-1,0)$, and the part of the image from $A$ in that weight comes from $Z$ by strictness. So $P\to V_0$ is nonzero, hence injective by irreducibility, and it is the whole lowest weight of $V_0$. All Hodge indices of $V_0/P$ are positive, since its weights are at least $m$ and both indices in $H^{m-1}(Y)$ are at most $m-1$.

Take $E$ above $B_1$ as in \Cref{prop:motion}. Restoring the twist $i$ and writing $P$ also for its twist, put $Q'=E/P$. Then
\begin{equation}\label{F3}
  F^{1-i}Q'=Q',\qquad H_y\twoheadrightarrow Q',\qquad P\cap H_y\neq P,\qquad F^{-i}E=E ;
\end{equation}
the second uses strictness and the third the type $(0,m-1)$ before the twist.

\emph{The translations occur.} For an interior meridian use a Milnor ball disjoint from $D$. Outside it the pair is trivial along the small transverse disc, relative to a collar of the Milnor boundary, by a proper stratified submersion argument (lift the parameter vector fields tangent to the divisor strata and the sphere). So on $H_m(A,Y)$ the variation is supported in the ball and lies in the image of the local group generated by a thimble $\tau$, whose boundary $\delta$ generates the reduced middle homology of the Milnor fibre. Projective Picard--Lefschetz determines the multiple. Dually the image of the variation lies in $P$, and $N$ acts trivially on $E^\circ/P$.

To see the full span on relative homology take $s_\infty$ cutting out the chosen multiple of $D_+$ and the pencil $s_0-ts_\infty$ with $s_0$ general; it avoids the codimension-two exceptions away from infinity, its finite singularities are simple critical points with distinct critical values of $f=s_0/s_\infty$ on $A$, and on a boundary stratum the restrictions for finite $t$ are those of $s_0$. Retracting the base outside a large disc to its boundary, then the remaining part onto a tree of arcs from a regular value to small discs around the critical values, each piece contributes one thimble by the nodal attachment, so these thimbles span $H_m(A,Y)$, with no contribution from the boundary. For each $\tau$ choose $n\in N$ with $\langle n\delta,\delta\rangle\neq0$; then $n\tau$ is a relative filling of $n\delta$, whose variation by the meridian of $\tau$ is a nonzero multiple of $\tau$. So the coinvariants of relative homology vanish, and $E^\circ$ has no $N$-fixed vectors.

In the Zariski closure on $E^\circ$, the kernel of the action on $P$ is a vector group in $\Hom(E^\circ/P,P)$, and the image on $P$ is reductive. The kernel has the form $P\otimes T$ for a subspace $T$ of $(E^\circ/P)^\vee$, because the second representation is trivial and $P$ is absolutely irreducible. If $T$ were proper, a nonzero vector annihilating $T$ would give an extension of a trivial line by $P$ for the reductive image; splitting it gives a nonzero invariant in $E^\circ$, which is impossible. So the kernel is the whole translation group, and on $E$ the translations give every element of $\Hom(Q',P)$.

\emph{All endomorphisms.} Decompose $E=P\oplus Q'$ as vector spaces. If $B$ preserves the horizontal $H_y$ over a germ in $y$, it preserves its analytic continuations, in particular all $N$-translates of $H=H_0$, and, preservation being a closed condition, all translates under the Zariski closure. Fix one of the subspaces $S'=P\cap nH$. By \eqref{F3} and the translations, the tested flags include $S'+\operatorname{graph}(F)$ for every $F\colon Q'\to P$. The intersection over $F$ is $S'$, and the intersection of these $S'$ over $n$ is zero by irreducibility and properness; this proves the vector assertion. Write $B=\begin{pmatrix}A_B&C_B\\ D_B&G_B\end{pmatrix}$. Preservation of each $S'$ and of each graph gives, modulo $S'$,
\begin{equation}\label{F4}
  A_BF+C_B=FD_BF+FG_B .
\end{equation}
Scaling $F$: the constant term gives $\operatorname{im}C_B\subset S'$; for $p'\notin S'$ and $F=p'\otimes\varphi$ the quadratic term gives $\varphi(D_Bp')=0$ for every $\varphi$, so $D_B=0$; and the linear term says that $A_B\bmod S'$ intertwines every map $Q'\to P/S'$ with $G_B$, which forces both to be the same scalar, independent of $S'$ by $G_B$. Intersecting over $n$ gives $C_B=0$ and $A_B$ scalar. So the preserving algebra on $E$ is the scalars.

\emph{Finitely many derivatives.} In algebraic de~Rham frames use the bundle of rows of $\cL$ in \eqref{F1}, with the induced connection on the dual of $\End(E)/\text{scalars}$, and generate rows by all covariant derivatives in the section variables $y$, using local algebraic frames for $H_y$ and its quotient. Changing frames does not change the spans through a given order, by the product rule; in horizontal coordinates these are the spans of the rows of the successive Taylor coefficients. The algebraicity uses the Gauss--Manin connection only. On a fixed ordinary fibre, over the function field of the parameter open, the cumulative spans increase strictly until they are full, since a span stable under all coordinate derivatives contains all later derivatives; and an annihilator of all derivatives at a regular complex point preserves $H_y$ on a germ, so vanishes in $\End(E)/\text{scalars}$. Starting from a nonzero row this gives generic order at most $\rank(\End(E)/\text{scalars})-1=(\rank E)^2-2$. For the vector test use the same argument on $E^\vee$; it needs order at most $\rank E-1$. Choose the base section in these open sets on every listed fibre and in the good projective and pencil loci; this is possible simultaneously, over a fixed number field. Put
\[
  M=(\rank E)^2-1 .
\]
Let $R$ be the semilocal ring of the base at the tips, and take algebraic frames there. Use the horizontal Taylor expansions in $y$ only, equal to the identity at $y=0$. The matrix $L$ of all row coefficients through degree $M$ has a left inverse over $R$ on the quotient, since its maximal minors generate the unit ideal (combine adjugates with an expression of $1$ in that ideal); this uses full rank at each tip.

Evaluate at $y=ud$, $d\in\Gamma=\{0,\dots,M\}^n$, as unnormalized integer vectors including $d=0$. Interpolation on this grid through degree $M$ gives, for each coefficient index $\alpha$ with $|\alpha|\le M$, a fixed combination of the rows equal to $u^{|\alpha|}$ times that coefficient modulo $u^{M+1}$. Multiplying by $u^{M-|\alpha|}$ and applying the left inverse gives
\begin{equation}\label{F5}
  C_0(u)\,(\cL_{ud})_{d\in\Gamma}=u^M\bigl(I+uD(u)\bigr)\pr,\qquad \pr\colon\End(E)\to\End(E)/\text{scalars},
\end{equation}
where all higher rows kill the identity, so $D(u)$ is defined on the quotient. Inverting $I+uD(u)$ over $R[[u]]$ gives \eqref{F2}. The vector calculation has $\pr=I$. Every step survives reduction modulo any power of any tip ideal, and the argument works over a smooth higher-dimensional base. This proves \Cref{prop:motion}. \qed

Explicitly, write $\cL_{T,y}=\sum_\beta\cL^{(\beta)}(T)y^\beta$, let $\Lambda=(\Lambda_\alpha)_{|\alpha|\le M}$ be the left inverse over $R$ of the matrix of the rows $\cL^{(\alpha)}$, $|\alpha|\le M$, on $\End(E)/\text{scalars}$, and let $(c_{\alpha,d})$ be the interpolation matrix of the grid, $\sum_{d\in\Gamma}c_{\alpha,d}d^\beta=\delta_{\alpha\beta}$ for $\alpha,\beta\in\Gamma$. Then
\begin{equation}\label{eq:5explicit}
  C_0(u)=\Bigl(\sum_{|\alpha|\le M}\Lambda_\alpha u^{M-|\alpha|}c_{\alpha,d}\Bigr)_d,\qquad
  D(T,u)=\sum_{|\alpha|\le M}\sum_{\beta\notin\Gamma}\kappa_{\alpha\beta}u^{|\beta|-|\alpha|-1}\Lambda_\alpha\cL^{(\beta)},\quad \kappa_{\alpha\beta}=\sum_dc_{\alpha,d}d^\beta ;
\end{equation}
for $\beta\notin\Gamma$ some $\beta_i\ge M+1$, so $|\beta|-|\alpha|-1\ge0$.

Identity \eqref{F5} is an identity of formal series. Only $C_0$ is needed for the finite congruence of \S\ref{subsec:kummer}. The norm bounds of \S\ref{sec:coefficient} also use $(I+uD)^{-1}$, as follows. No $7$-adic form of \eqref{F5} is stated or used.

\begin{lemma}\label{lem:5arch}
Fix a complex embedding. Let $a$ be an ordinary tip, with the base section in the good open sets above, and $\Gamma$, $C_0$ and $D$ as in \eqref{eq:5explicit}. Choose a compact neighbourhood $\cU_a$ of $a$ and a finite $\rho>0$ such that, on a neighbourhood of $\cU_a\times\{|y|_\infty\le\rho\}$, the section $y$ is in the good open set, the $y$-horizontal transports $h_j(T,y)$ of a frame of $H=F^{1-i}E$ and $\eta_l(T,y)$ of a frame of its annihilator $H^\perp\subset E^\vee$ are holomorphic, and $\Lambda$ is holomorphic on a neighbourhood of $\cU_a$. Put $\cL_{T,y}(B)=(\eta_l(T,y)(Bh_j(T,y)))_{l,j}$, $\mathbb L_T(u)=(\cL_{T,ud})_{d\in\Gamma}$ and $\mathbb L^{\mathrm v}_T(u)w=((\eta_l(T,ud)(w))_l)_{d\in\Gamma}$. Put
\[
  r_1=\rho/(2M),\qquad S_*=\sup\{\|D_T(u)\|:T\in\cU_a,\ |u|\le r_1\},\]
\[ r_0=\min(r_1,1/(2S_*)),\qquad K=2\sup\{\|C_{0,T}(u)\|:T\in\cU_a,\ |u|\le r_1\},
\]
and the same for the vector test; take the smaller radius and the larger constant. Then $S_*<\infty$, and for $T\in\cU_a$ and $0<|u|<r_0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\|(I+uD_T(u))^{-1}\|\le2$, and $G_T(u)=u^{-M}(I+uD_T(u))^{-1}C_{0,T}(u)$ satisfies $G_T\mathbb L_T=\pr$ and $\|G_T\|\le K|u|^{-M}$; likewise for vectors, with $\pr=I$;
\item $\bigcap_{d\in\Gamma}H_{T,ud}=0$, and $\|w\|\le K|u|^{-M}\max_d\|(\eta_l(T,ud)(w))_l\|$;
\item every $B$ preserving all $H_{T,ud}$ is scalar, and $\operatorname{dist}(B,\C I)\le K|u|^{-M}\max_d\|\cL_{T,ud}(B)\|$.
\end{enumerate}
Norms are taken in a fixed algebraic frame of $E$ over $R$ and in the frames above, the stacked spaces $\bigoplus_{d\in\Gamma}$ carry the maximum norm over $d$; a change to frames of bounded condition number on $\cU_a$ changes $K$ by a fixed factor. The numbers $r_0$ and $K$ depend only on $E$, the base section, the frames, $M$, $n$, $\cU_a$ and $\rho$.
\end{lemma}

\begin{proof}
By Cauchy's estimate on the polydisc of polyradius $\rho$, $\|\cL_T^{(\beta)}\|\le C\rho^{-|\beta|}$ uniformly on $\cU_a$, where $C=\sup\|\eta\|\sup\|h\|$. Since $|ud|_\infty\le M|u|$, the series $\mathbb L_T(u)$ converges for $|u|<\rho/M$ and equals its formal expansion. By \eqref{F5} at each $T\in\cU_a$, the function $C_{0,T}(u)\mathbb L_T(u)-u^M\pr$ is holomorphic and vanishes to order $M+1$ at $u=0$, so $D_T$ is holomorphic on $|u|<\rho/M$ and continuous in $T$, and $S_*$ is finite by compactness. Explicitly, with $c_\Gamma=\max_\alpha\sum_d|c_{\alpha,d}|$ and $|\kappa_{\alpha\beta}|\le c_\Gamma M^{|\beta|}$, for $|u|\le r_1$ the general term of $D$ is at most
\[
  \|\Lambda\|c_\Gamma C(M/\rho)^{|\alpha|+1}(M|u|/\rho)^{|\beta|-|\alpha|-1}\le\|\Lambda\|c_\Gamma C\max(1,M/\rho)^{M+1}2^{-(|\beta|-M-1)},
\]
which is summable over $\beta$. For $|u|\le r_0$, $\|uD\|\le1/2$, so the Neumann series gives $\|(I+uD)^{-1}\|\le2$, and $G_T\mathbb L_T=\pr$. Since $C_0$ is a polynomial in $u$ and $r_0\le r_1$, $\|G_T\|\le K|u|^{-M}$. Applying $G$ to $w$ and to $B$ gives (ii) and (iii).
\end{proof}

The radius is a genuine constraint: for $H_y=\C\varphi(y)$ with $\varphi(y)=(1,e^{iy},e^{2iy})$ the endomorphism test (iii) degenerates at $u=2\pi/3$, where the points $\varphi(ud)$, $d\in\Gamma$, take only the three values $\varphi(0),\varphi(u),\varphi(2u)$ and every matrix diagonal in that basis passes, inside the disc of convergence. If ``$w$ modulo $H$'' is measured by a quotient norm of a Hermitian metric, $\|\eta(T,y)w\|\le\sup\|\eta\|\cdot\operatorname{dist}(w,H_{T,y})$, so (ii) holds with $K$ multiplied by $\sup\|\eta\|$; likewise $\operatorname{dist}(B,\C I)$ is comparable to $\|\pr B\|$ uniformly on $\cU_a$.

\subsection{The first Hodge step and the Kummer calculation}\label{subsec:kummer}
Use $R$ from \S\ref{subsec:whole} and the auxiliary parameter $u$. All lifts are over $R[[u]]$. The filtered calculation takes the image for the lower coordinates of each Kummer scalar gate on $u\neq0$ first, and keeps the coefficient wires and witnesses in all later equations.

\emph{Scalar convention.} The Kummer extension with lower unit $e$ and upper $\Q(-1)$ has step zero full and step one spanned, in horizontal coordinates, by $f+\log(1+s)e/(2\pi i)$, with $f$ a lift of the upper basis. Use the endpoints $1$ and $\alpha(1+s)$ with a fixed torsion point $\alpha\neq1$ of order prime to $p\ell$, and subtract the rational turn of $\alpha$; integration of $dt/t$ gives the entry. At $s=0$ the extension splits rationally. Take two such objects for $s=u$ and $s=v$, identify the upper entries and project to the two lower entries. Away from $u=0$ the image has step zero full, step one the graph of
\[
  L(v,u)=\log(1+v)/\log(1+u),
\]
and step two zero; at the split centre the induced step one is zero. All shifts below refer to these projected filtrations, which are not Hodge filtrations.

Use $v=u^2$, $Xu$ and $cu$ for finitely many algebraic integers $c$, and put $\vartheta=L(u^2,u)=u+O(u^2)$. When the arithmetic axis is a line, or on a fixed étale chart with the regular coefficients supplied, rational arithmetic in these scalar graphs realizes the Taylor polynomial through order $M$ of any regular coefficient over $R$, up to $O(u^{M+1})$: $\vartheta$ has a polynomial inverse under composition to that order, and
\[
  \bigl((1+u)^L-1\bigr)/u=\sum_{j\ge1}\binom Lj u^{j-1}
\]
recovers $X$ or $c$ to that order for $L=L(Xu,u)$ or $L(cu,u)$, with no negative powers. Inverting a unit in the scalar construction means interchanging input and output on its graph. So every rational operation on coefficients is performed by linear equations on transported vectors with intermediate variables, and no product of two unknown vector entries is used.

Set $j_0=1-i$. For a pair $z,z'$ with values in $E$, step $j_0$ of its tensor with the projected two-entry graph, for the section $ud$, is exactly
\[
  z'-L(v,u)z\in H_{ud},
\]
by convolution from \eqref{F3}. Imposing this for all $d$, in horizontal identifications reducing to the identity at $u=0$, the vector case of \eqref{F5} forces $z'=L(v,u)z$ over $R((u))$. For the variable used in each multiplication include copies identifying it in all $E_{ud}$, shifted so that they are full at index $1$ and require $H_{ud}$ at $2$; these make every retained $E$-variable zero at step $2$ (the shift is $i+1$, using $F^{-i}E=E$), and a copy imposing membership in $H_{ud}$ at step $1$ uses shift $i$.

Fix a line over $R$ with primitive generator $v_0$ in the output $U$ and lift $v_0$ to $x\in H$ by \eqref{F3}. Take a basis of $E$ over $R$ and use the columns of $B$ in it as unknown vector variables. For each regular basis vector $h$ of $H_{ud}$ let $\underline h_b$ be the scalar approximation to its $b$-th horizontal coordinate, and impose
\begin{equation}\label{F6}
  \sum_b\underline h_bB_b=h'+\vartheta^{M+1}b',\qquad h'\in H_{ud},
\end{equation}
with separate $E$-variables $h',b'$ for each test, all retained through saturation. Output the approximation to $Bx$ followed by $\pi$. A \emph{regular lift} is a vector of the active solution space over the localization at $u$ all of whose retained coordinates are regular; this is saturation of the constraints. For a regular lift, \eqref{F6} gives $\cL_{ud}(B)=0\bmod u^{M+1}$, and \eqref{F5} forces $\pr(B)=0\bmod u$, on every base thickening. Conversely $B=I$ lifts with $h'=h$ and regular $b'$, and its output is $v_0$ on reduction. So the effective image after reduction is $Rv_0$. Projecting away $b'$ before saturation would allow every $B$.

\emph{The reservoir and the unit row.} Take the sum over a basis of the prescribed direct summand of $U$, and include a reservoir $\pi\colon E\to U$ with its variable full at $0$ and tested on every $H_{ud}$ at $1$ via shift $i$. It contributes exactly $U$ through step zero and zero at step one. At the natural Hodge position the displacements are zero, the projected carriers are genuine units, and the structural maps use the original copies and rational maps; the reservoir alone gives strict surjectivity in each natural step since $E\to U$ is a Hodge quotient. For $U=V\oplus Q$ choose the summand by $q=\Pi_+(X)v_+$, an algebraic equation in the chosen de~Rham frames because $Q$ is the constant copy of the coordinate space; its use in a horizontal Betti frame is the comparison matrix, whose entries are not treated as algebraic constants. The top symmetric step in degree $D$ is $\Sym^D$ of the graph, mapped isomorphically onto $\Sym^DV$ by projection, and restriction to the unit and $Q$ reads the numerical coordinate map in degree $D$.

The passage from this filtered calculation to the arithmetic operators, with the cost of each projected kernel, is not made here; it is made by the constructions of \S\S\ref{sec:coefficient}--\ref{sec:letters}.

\subsection{The additional smoothing}\label{subsec:smoothing}
Suspend the additional relative face once and multiply by $\Gm$. The same construction gives an even-dimensional affine model of dimension $h=m+2$, with $H^m$ of the pair represented in degree $h$ with two compensating twists. Write $Z'$ for its completion with an ample divisor supported on the whole boundary, and $D'$ for a high multiple of it. On $Z'\times\mathbb P^1$ smooth the section $g_0=s_{D'}v_0v_1$ of $\mathcal O(D')\boxtimes\mathcal O(2)$ by
\[
  g_0+wg_1+w^2g_2(w),
\]
with $g_1$ transverse on every central stratum. At $g_1=0$ on the central support there are analytic coordinates in which the family is $\prod z_i^{a_i}=wy$, since the first derivative section is a free transverse coordinate; on a small polydisc the nearby fibre contracts by scaling the $z_i$, so the vanishing-cycle complex has zero stalk there. Elsewhere at the centre the total space is smooth and the vanishing-cycle complex shifted by $h$ is perverse \cite{BBD}; its extension from the complement of $g_1=0$ is by zero. That complement in the proper central fibre is affine by ampleness, so Artin vanishing for compact supports gives zero cohomology of the unshifted complex in degree $h-1$. Thus specialization is injective on $H^h$. The local coordinate check also gives smoothness for small $w\neq0$, uniformly near each ordinary parameter.

On the reduced central fibre exchange the two ends of $\mathbb P^1$. The boundary times $\mathbb P^1$ has invariant cohomology and its complement is two copies of the affine model, so the exact sequence with compact supports identifies the minus part with the compactly supported middle cohomology of the affine model. It survives projection to the primitive part on the nearby smooth fibre: every ambient class there is the specialization of an exchange-invariant central restriction, the ambient subspace is nondegenerate by hard Lefschetz, and injectivity excludes an intersection with the specialized minus part. Specialization is the standard map to nearby cohomology, horizontal in the regular parameters and a morphism of limiting mixed Hodge structures \cite{Sch73}; the algebraic specialization to nearby cycles gives the étale version, with image in the inertia invariants.

For the projective motion write $h=2a$ and take a smooth complete intersection $T'$ of dimension $a$ in $Z'$. At $w=1$ impose $T'\times\{0\}$ and $T'\times\{\infty\}$. A general section is smooth along them by counting values and gradients, and elsewhere by Bertini. The difference of the two cycles is primitive, and its square is $2(-n)^a\int_{T'}c_1(\mathcal O(D'_0))^a\neq0$ for $D'=nD'_0$. The system separates a two-jet and first jets at two points with distinct projections to $Z'$; for two points over the same base point, singularity at both forces the three value coefficients to vanish and imposes $2h$ independent first-derivative equations, leaving codimension $h+1$. So the projective discriminant has generic simple nodes, and the meridian argument of \S\ref{subsec:whole} gives irreducibility on the primitive part.

Use a general Lefschetz pencil $a'+tb'$ on compact generating loops. The polynomial
\[
  (1-w)g_0+wg_*+w(w-1)\bigl(a'+g_0-2g_*+D''(w-2)b'\bigr)/2
\]
has the prescribed values at $w=0$ and $w=1$; at $w=2+t/D''$ it converges uniformly on the fixed loops to the pencil as $D''\to\infty$, and its derivative at $0$ divided by $D''$ tends to $b'$. Fix the path in the $w$-line from the deep end to $w=1$ and on to the pencil region, since transport depends on its homotopy class. This supplies the geometric start and the spanning loops, simultaneously at finitely many ordinary fibres.
\section{The exact correction at the common end}\label{sec:clock}

From now on $k$ is a positive integer scale tending to infinity, $r=\log k$, and $\mathcal R=k\sqrt r$. The letter $T$ is a path coordinate with ends $0$ and $\beta$. A homogeneous polynomial test of fixed degree $D$ is a linear row $B(\beta)$ on the marked symmetric column with unit, including the permitted endpoint projection.

\subsection{Scales}\label{subsec:scales}
Fix a small constant $\varepsilon_0$ with $0<\varepsilon_0\le10^{-6}$, and exponents
\[
  1-\varepsilon_0<\sigma<1-2\varepsilon_0/3,\qquad \delta=1-600\varepsilon_0,\qquad K'=\lceil k^{800\varepsilon_0}\rceil,\qquad 0<d<a<b<\varepsilon_0/10 .
\]
A depth $S$ means modulus $\exp(-S)$ at infinity. The initial chart of the arc uses $|T|=\exp(-c_*k^a)$ with $0<c_*<-\log|\beta|_p$, and the common end uses $T=\beta$. The exponents $a,b,d$ are chosen generically in boxes fixed before $k$ (\S\ref{sec:subgroup}).

\subsection{Hypotheses and statement}
We use the following hypotheses on the ordinary system.
\begin{enumerate}[label=(CE\arabic*)]
\item $z(T)$ is the actual horizontal column in a split unit frame, with $z(0)=s$, and $\varepsilon(z(T)^{\otimes D})=1$ for the distinguished unit row $\varepsilon$. After restriction of scalars to $\Q$ the Taylor coefficients are rational with positive complex radius; on the selected $p$-disc the whole column has radius $>1$. The polynomial $B(T)$ is rational, with algebraic interpolation at $\beta$. The monic minimal polynomial $G$ of $\beta$ is separable and $G(0)\neq0$, and $0<|\beta|_p<1$.
\item At the roots of $G$ in the closed $p$-disc, vanishing of the tested numerical row implies vanishing of $f(T)=B(T)z(T)^{\otimes D}$. The coefficients satisfy exponential bounds at each fixed place and the factorial recursion outside a fixed finite set (\S\ref{subsec:exactpoly}).
\item The scalar gates have Taylor modes in their own Kummer argument and use the value of a polynomial $P$ in $T$ and the small displacement arguments. The final comparison never differentiates a gate in $T$ before putting $T=\beta$.
\end{enumerate}

\begin{proposition}\label{prop:E}
Under \textup{(CE1)--(CE3)}, suppose $f(\beta)=0$. Then all quotient-clock inputs, outputs, ties and verticals can be removed, and a single replacement of the unit coefficient on the ordinary scalar list has the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Its difference from the old coefficient has value exactly zero at the common end in every conjugate chart. So the resulting physical Kummer gates, their inverses and their modes are equal there, for every sufficiently small displacement argument.
\item At the complex arc the ideal first-step row kills the whole original marked line after a change of the scalar graph by a perturbation smaller than $\exp(-Ck)$, for every fixed $C$, and simultaneously for a finite list of rows.
\item The new polynomials satisfy the fast and slow slope bounds \eqref{F15} for the positive lists and the upper $p$-trace at the original place.
\item The common and marked subgroups of this presentation are full preimages along one homomorphism, \eqref{F19}--\eqref{F20}.
\end{enumerate}
\end{proposition}

Without the hypothesis $f(\beta)=0$: if $f(\beta)\neq0$, every polynomial vanishing at $\beta$ and congruent to $f$ modulo $T^{k+1}$ grows exponentially in $k$ on the disc of the $p$-trace, \eqref{F14}.

Items (1)--(3) are proved in \S\ref{subsec:exactpoly} and item (4) in \S\ref{subsec:preimage}. The proposition does not assert the measured comparisons; they are supplied in \S\S\ref{sec:oneoperand}--\ref{sec:letters}.

\subsection{A polynomial that separates the two cases}\label{subsec:exactpoly}
Put
\begin{equation}\label{F13}
  q=f/G,\qquad C_k=G\sum_{j=0}^k[T^j]q\cdot T^j ,
\end{equation}
keeping the whole product, including the terms of degrees $k+1,\dots,k+\deg G$. It is the unique polynomial of degree at most $k+\deg G$ congruent to $f$ modulo $T^{k+1}$ and divisible by $G$, by the Chinese remainder theorem; so when $f$ has rational Taylor coefficients, $C_k$ has rational coefficients. The complex germ defining $f$ is the ordinary germ at zero, and no vanishing at a complex $\beta$ is used.

For a series $H$ analytic on a closed disc write $\|H\|_\rho$ for its $p$-adic Gauss norm at radius $\rho$. Division by $T-\gamma$ of an analytic function vanishing at $\gamma$ inside the disc of convergence leaves an analytic function on that disc, with $j$-th coefficient $\sum_{h\ge0}f_{j+1+h}\gamma^h$. Apply this once at each root of $G$ in the closed unit disc; the other roots have norm $>1$. So $q$ has radius $>1$, and the $\|C_k\|_1$ are bounded independently of $k$. Conversely, for every polynomial $P_k$ of arbitrary degree vanishing at $\beta$ and congruent to $f$ modulo $T^{k+1}$, and for $|\beta|_p<\rho\le1$,
\begin{equation}\label{F14}
  |f(\beta)|_p\le(|\beta|_p/\rho)^{k+1}\max(\|f\|_\rho,\|P_k\|_\rho),
\end{equation}
by evaluating the tail of $f-P_k$ at $\beta$. If $f(\beta)\neq0$, the right side forces $\log\|P_k\|_\rho\ge(k+1)\log(\rho/|\beta|_p)+\log|f(\beta)|_p$ for large $k$, with the same radius $\rho=e^{-b'}$ used in the $p$-trace. A finite valuation changes only the additive constant, so no uniformly subexponential correction exists on this disc. This is the place where a spurious comparison is excluded: the bound uses the actual horizontal germ.

\emph{The choice of the parameter.} For a finite system over a normal number field $K$ use a place extending the selected one, and fix every finite coefficient needed for the tested row, enlarging $K$ first. Replace $\xi$ by $\alpha T$ for an element $\alpha$ primitive over $\Q$ with $|\alpha|_p>1$ close enough to $1$ that the $p$-adic radius is still $>1$; after enlarging the ramification, $\alpha$ has valuation $-1$ in units of a local uniformizer. At the other primes of $K$ above $p$ require $\alpha$ small enough to fit the common initial power series and the prescribed ordinary auxiliary trivializations; in particular, for every sheet $\rho$ over such a prime, $v_p(\rho(\alpha))-v_p(\alpha)$ exceeds the largest valuation of a singular parameter value of the $\rho$-sheet. These requirements define a translate of a full fractional ideal lattice by approximation, which is not covered by the finitely many proper subfields. Put $\beta=1/\alpha$. Exactly the conjugates in the selected local orbit of embeddings have $|\beta'|_p\le1$. On restricting the system to $\Q$ include all sheets and use rational coordinates; at $\beta$ recover the selected column at $\xi=1$ by the algebraic projection to its sheet. Any algebraic row over $K$ on that projection is interpolated in the basis $1,\beta,\dots,\beta^{[K:\Q]-1}$. The resulting $f$ has rational coefficients, and its other zeros in the closed disc are forced by continuity of the local embeddings; no infinite sum is conjugated by an abstract automorphism. For a list of systems take the common extension and one $\alpha$. For the unit adjoin a single separate split constant before forming powers.

For a rational ordinary system $z'=A(T)z$ regular at zero, outside a finite set of primes the expansion coefficients of $A$ and $z(0)$ are integral, and the recurrence $(j+1)z_{j+1}=\sum_{l=0}^jA_lz_{j-l}$ makes $j!\,z_j$ integral by induction; this persists in tensor powers by the multinomial formula. At each exceptional prime the same calculation with exponential bounds on the $A_l$ gives at most exponential growth, since $v(j!)=O(j)$, and complex analytic existence gives the archimedean bounds. Dividing by $G$ preserves integrality off a fixed set, since $G(0)$ is a unit there; at the exceptional places use the geometric expansion of $1/G$ near zero, and at the selected place the bound proved above. Thus for $j\le k+\deg G$ there are local constants $b_w\ge0$ and slopes $a_w(k)\ge0$ with
\begin{equation}\label{F15}
  \log^+|[T^j]C_k|_w\le b_w+ja_w(k),\qquad \sum_wn_wb_w=O_D(1),\qquad \sum_wn_wa_w(k)=O_D(1+\log^2(2k)),
\end{equation}
with the product-formula weights $n_w$ on any later common number field: for good rational primes $q\le k+\deg G$ use $\log q/(q-1)$, and zero beyond. At the chosen $p$-adic readings a fixed bound replaces the slope. Neither a global height bound for $C_k(\beta)$ nor any $p$-adic division in a growing field is needed.

\emph{The corrected row.} Put $X=T+D_0(T)u'$ with $u'=e'-1$ the second scalar displacement, of depth $k^\delta$, and $D_0$ an integral common denominator divisible by $T$ and nonzero at $\beta$. Write $\Pi_D$ for the transport from the horizontal (Betti) coordinates to the de~Rham coordinates in the chosen chart, with $\Pi_D'=(C/D_0)\Pi_D$ for a polynomial matrix $C$, and $\varepsilon$ for the unit projection, as a row in the de~Rham slot of the map $\alpha$ of \S\ref{subsec:preimage}. The ideal ordinary scalar row on the arc is
\begin{equation}\label{F16}
  B(T)\Pi_D(T)\Pi_D(X)^{-1}-f(T)\varepsilon .
\end{equation}
It kills $\Pi_D(X)s^{\otimes D}$ by the definition of $f$. On the common chart take only its first term, with $T=\beta$. These are different assignments of ideal flags to the same family of physical polynomials. On the physical system take
\begin{equation}\label{F17}
  P_k(T,u')=B(T)\sum_{j=0}^{K'}P_j(T)\frac{(u')^j}{j!}-C_k(T)\varepsilon ,
\end{equation}
with $P_0=1$ and $P_{j+1}=D_0P_j'-jD_0'P_j-CP_j$; indeed $(\Pi_D^{-1})^{(j)}=\Pi_D^{-1}P_jD_0^{-j}$. On both charts $|u'|=\exp(-k^\delta)$. Complex Cauchy estimates on ordinary neighbourhoods bound the error of the transfer truncation by $\exp(-K'k^\delta/2)$ for large $k$, and for $|T|=\exp(-c_*k^a)$ on the arc the Taylor tail in \eqref{F13} is at most $\exp(-c_*k^{1+a}/2)$, by a fixed disc for $q$. The unit correction in \eqref{F17} is identically zero at $T=\beta$, after any embedding of the data and for all $u'$.

For each coordinate $P$ of \eqref{F17} use the regular Kummer argument
\begin{equation}\label{F18}
  E_P(v)=\sum_{h=0}^{K'}(vP)^h/h!,\qquad |v|_\infty=\exp(-k^\sigma).
\end{equation}
The physical path starts at $1$ and moves $z$ from $1$ through $-1$ to $E_P$ without net turn, with the formal root in $v$ of constant term $1$ at the end. For $N=\ell^\nu$, the label order, and $G$ the translation on the dual labels, use the equivariant frame $z^{[G]}=\sum_{i=0}^{N-1}z^{i/N}N^{-1}\sum_{j=0}^{N-1}\zeta_N^{-ij}G^j$; its inverse has negative exponents and both extend meromorphically on the root cover. On the complex circles $|vP|\le\exp(-k^\sigma/2)$, so $\log E_P$ differs from $vP$ by at most $\exp(-K'k^\sigma/3)$ for large $k$, by comparison with the exponential series and the logarithm at $1$. With the previous bounds this gives every fixed exponential tolerance. At $\beta$ the arguments are the same polynomials in all remaining variables as in the uncorrected list; so the projectors, the powers $E_P^{i/N}$, their inverses and the Taylor matrices in the scalar argument are equal there. The correction is made before forming \eqref{F18}, so no cancellation between distinct infinite sums is used. This proves (1) and (2) of \Cref{prop:E}.

\emph{Costs.} The entries of the transfer part of \eqref{F17} have degree $O_D(K'+1)$ and summed log coefficient maxima $O_D(K'\log(2K'))$, inductively, since differentiation in the recurrence multiplies by integers $O_D(j+1)$ and multiplication by fixed polynomials has fixed cost. In a monomial of $v$-degree $h\ge1$ in \eqref{F18} at most $h$ factors come from \eqref{F17}; charge the transfer maxima per factor and \eqref{F15} only per actual total $T$-degree of the correction. At infinity the number of choices of exponents of each factor is polynomial in $k$, and the factorials at finite places cost at most $\sum_{q\le K'}\log q/(q-1)$ per $v$-order. So the summed $v$-slope is $O_D(k^{1000\varepsilon_0})$ and the extra summed $T$-slope $O_D(\log^2(2k))$, with no new negative powers. For an $N$-th root with $N=\ell^\nu$, the coefficients $\binom{\pm i/N}h$ are integral away from $\ell$ and cost at most $h(\nu+1/(\ell-1))\log\ell$ at $\ell$. Integral exponents from differentiating the root in its own variable add a fixed number of terms per Taylor mode, or an archimedean binomial bound $\exp(O(h+D_s))$ for $D_s$ such modes: use $\binom{i/N}jE_P^{i/N-j}$ for $j<D_s$, and $\binom jl(E_P-1)^{j-l}$ for translation. The inverse uses the same bounds, and root projectors cost $O_k(1)$ summed over places. So the additional summed intercept is $C_k^*+O_D(D_s(1+\nu)+\log(2D_s))$, with $C_k^*$ independent of the mode counts. Ordered products with a fixed number of factors change only the fixed constants, by convolution.

At the $p$-trace, $|T|_p\le\exp(-b')$ with $0<b'<-\log|\beta|_p$, \eqref{F13} has bounded norm and the transfer part contributes at most $\exp(O_D(K'\log(2K')))$ on the unit polydiscs. So for $|v|_p$ of depth comparable to $k^{\sigma-a}$ with $a<\varepsilon_0/10$, $E_P-1$ lies in the maximal ideal, uniformly in the trace variable, and since $\ell\neq p$ the fractional powers use the principal root. There is no new finite pole in $T$ from a coefficient of a given $v$-order. At $T=\beta$ the unit term of \eqref{F17} is absent before these operations, so no valuation of a truncation of $q$ evaluated at $\beta$ enters. This proves (3) of \Cref{prop:E}.

\subsection{One preimage throughout}\label{subsec:preimage}
Let $W'$ be the constrained space of the first-step presentation, with image $W$, and let
\[
  \pi\colon W'\to V_D,\qquad \alpha\colon W'\to\Sym^D(1\oplus Q)
\]
be the projection to the varying output and the map to the constant de~Rham register $Q$ with the unit (\S\ref{subsec:kummer}), with the whole kernel included. Work on a saturated lattice in $W'$ and the image lattice on $V_D$, and reduce all wires at one common width over $\Z_\ell$, using intersection lattices for subspaces before reduction. Clear $\alpha$ by a single integer $d_0$; no factor of $d_0$ is cancelled modulo a band. Assume that the full arithmetic changes on $W'$ descend through $\pi$, carry the defining kernel to itself, and act on the $\alpha$-coordinate inputs by their true common scalar character. The independence of this character from the moving system is the point of using $Q$ and the unit.

Use one scalar gate \eqref{F18} per entry of \eqref{F17} on the high input $d_0\alpha(w)_j$, also for an identically zero entry if padding is convenient. Denote its low output by $o_{ij}$ and adjoin one free unit $O_i$ of index zero per row. With all ordinary witness equations in force impose
\begin{equation}\label{F19}
  \sum_jo_{ij}+O_i=0 .
\end{equation}
Write $Z$ for the resulting subgroup before any constraint on $\pi(w)$, and $Z(S)$ for the further condition $\pi(w)\in S$, for any subgroup $S$ of the common finite output module. All choices are made on the direct sum of the full wires; so $Z(0)$ retains all lifts in the kernel, all the low outputs allowed by the equations, and the spares. A change of ordering of \eqref{F18} acts through the Tate character on its high input and trivially on its unit: conjugating a primitive root of unity by the power $c$ in the projectors $N^{-1}\sum_{j=0}^{N-1}\zeta_N^{-ij}g^j$ replaces $g$ by $g^{c^{-1}}$, with $g$ the translation on the dual alphabet; the root in $v$ has constant term $1$, and there is no free additive change. This is the inverse-transpose convention on the same coefficients. Equality at $\beta$ holds for every such ordering. Under the compatible changes the groups $Z(S)$ are carried to $Z(S')$, where $S'$ is the changed subgroup of $V_D$.

The projection $Z\to V_D$ is onto at each finite width: lift an element to $W'$, set the scalar high inputs by the ties, and set the low outputs and the spares to zero. Hence
\begin{equation}\label{F20}
  Z(S)\cap Z(S')=Z(S\cap S'),\qquad Z(S)+Z(S')=Z(S+S'),
\end{equation}
the second by splitting the projection and absorbing the remaining kernel into either summand. These identities hold through any number of repeated raw scalar wires and at small primes, and the same $Z(0)$ occurs for every line. This proves (4) of \Cref{prop:E}. \qed

\emph{The flags at the first position.} Use the shifted top step of the presentation, with image in $W$ projecting isomorphically to $V_D$ and reading $\alpha=\Pi_D(X)\pi$ there. The high scalar input and the active graph have step one, and the latter reads the chosen coefficient times the common nonzero $U=-v/(2\pi i)$; step zero is full, and at step one the spare in \eqref{F19} is absent. So modulo the kernel the equation is exactly \eqref{F16} at the ideal arc and $B(\beta)\Pi_D(\beta)$ at the common chart; in the second case the chart correction by $\Pi_D(X)^{-1}$ eliminates $X$. At the arc the lifted line of $s^{\otimes D}$ survives, including its unit coordinate. At the common chart impose $H_D\subset L_D\subset V_D$, with $B(\beta)\Pi_D(\beta)$ zero on $H_D$ and of rank $l$ on $L_D/H_D$, of dimension $t$; a list of rows is allowed. In the difference of the two preimages exactly $t-l$ directions have index one and $l$ have index zero. The raw top kernel is the same for each inverse image, since an element with $\pi=0$ at the top has $\alpha=0$, so zero high inputs, low outputs and spares; at lower steps the projection is onto and its kernel does not depend on $S$.

The resulting length inequalities for the ideal states are \eqref{F21} below. They are proved in \S\ref{subsec:fixedchain}, from the two-flag assignments of \S\ref{sec:subgroup}; the integer markers used there are the only markers that enter.
\section{A comparison with one varying operand}\label{sec:oneoperand}

This section proves the comparison inequality \eqref{F23} for the presentation of \S\ref{subsec:preimage}, assuming finitely many measured comparisons between the receiver and ideal states. It uses no length at a finite place. The measured comparisons are supplied in \S\ref{sec:letters} (\Cref{prop:supply}).

\subsection{Statement}\label{subsec:Fstatement}
Deliver the whole primary and its scalar gates as one presentation $X$ at the receiver, with one row space for each measurement; all measured volumes are on single lists, including the constraint rows of the presentation, and the ordered copies are taken together from the start. Write $O$ for the origin on the same row space, and $x$ (common) and $x'$ (arc) for the ideal points at infinity; they need not coincide. The input from \S\ref{sec:clock} is the following finite data.
\begin{itemize}
\item On the active finite abelian group $A$ a decreasing chain $B_0\supset\dots\supset B_m$ and a subgroup $U\subset B_0$ containing $B_m$; put
\begin{equation}\label{F22}
  P_i=(U\cap B_{i-1})+B_i,\qquad 1\le i\le m .
\end{equation}
Use $B_m=Z(0)$, $B_i=Z(\ell^{l_i}\Lambda_L)$ and $U=Z(\langle v\rangle)$ with $v$ primitive, where the $l_i$ start at $0$ and end at the common band width. The $P_i$ and $B_i$ are available for the common tests; $U$ is available on the marked list and need not be known in the common frame when the tests are specified.
\item In a uniform product description of the dual alphabet let $e_S$ heat exactly the letters that determine restriction to $S$, including every repeated real coordinate; passive letters are unchanged. The normalized squared speed is $\log|S|/r$ in signal units (\Cref{lem:counts}(5)). Put
\[
  Q=\sum_{i=1}^me_{B_i},\qquad R=\sum_{i=1}^me_{P_i}+e_{B_m}.
\]
Each is a nested reading, defined by its own filtration of statistics. Write $H_W(t)$ for the positive reading with these temperatures multiplied by $t$; the ordinary physical time for $t$ is $\sqrt2kt$. Spectator and idle slots are matched throughout.
\item At each fixed $t>0$ compare three directed pairs, in both orientations: at the receiver compare $X$ with $H_Q(2t)$ and with $H_R(t)$ by the common tests, and $X$ with $H_{e_U}(2t)$ by the marked test; also compare with $O$, and the pure corners with each other and with $O$. The readings of $U$ at the two ends of that comparison are related by the prescribed changes of ordering, and the reading at infinity on the marked test is that of $U'=Z(\langle s'\rangle)$.
\end{itemize}
Write $F_{XY}(h)$ for the gain from joining $Y$ lowered by $h$ to $X$, in volume units per output divided by the signal scale. For every fixed finite mesh of $h\ge0$ we require convergence to the gains at infinity for the common and pure tests, and an upper bound for the marked tests; upper bounds squeezed by a small displacement of the ideal pair are allowed (\S\ref{subsec:corners}). The pure tests include the changes of sorting below. All comparisons, clipping levels and sortings are made in one receiver per direction, with a common complex limit for the terminal chain. No inference from separate comparisons with independent samples is used.

\begin{proposition}\label{prop:F}
For $m$ bounded independently of $k$, with the ideal readings and graded states of \cite[\S\S B, D]{AC}, these hypotheses give
\begin{equation}\label{F23}
  |U'|_{\mathrm{arc}}\le\sum_{i=1}^m\bigl(|P_i|_{\mathrm{common}}-|B_i|_{\mathrm{common}}\bigr)+|B_m|_{\mathrm{common}},
\end{equation}
where $|\cdot|$ is the normalized complex length (length divided by the cap width).
\end{proposition}

The implication uses no advance knowledge of the rank inequality, and in particular no error per digit of an unknown line.

\subsection{The finite-place metric}\label{subsec:valuation}
The only input from local theory is \cite[Theorem~A.1]{AC} (\S\ref{subsec:inputsAC}): contraction on a single leg, products, soft sums, scalars, movement and continuity.

Fix $k$, the replica number, the receiver and the local functional, with parameter $\mu$; put $\lambda=(n_rB)^{-1/2}$ and $\mu=k^a\lambda$. Physical shifts use the absolute value extending the rational one. First fix $B$. Put the independent row leg of dimension $d$ at $(h,0)$ and the ordinary inputs at $(0,y_i)$, $|y_i|\le V=O_k(\lambda)$. Each source is a product of identity wires to these sites and an independent copy index at the origin, and the scored matrices act on the sources to give the rows. Put
\begin{equation}\label{F24}
  f(L)=d\lim_{h\to\infty}\bigl(P(L;h)-h\log d\bigr),\qquad f(\emptyset)=0 ,
\end{equation}
for lists $L$ with independent rows. The function inside decreases by movement; moving all sources to the origin at a fixed cost, keeping a nonzero square minor and inverting on the hub at a fixed cost bounds the limit below by the two-site value. A tensor sum at a fixed placement costs at most the largest log value plus $W$ times the log of the number of terms ($W$ the mean width), by external direct sum and folding integral maps; so the cost per tensor power is zero in the limit for polynomially many terms at fixed $h$.

A row change $G$ adds $\mu\log|\det G|$ to $f$. Reduce to diagonal entries $g_j$ by elementary divisors, since the two integral automorphisms are free. In the $l$-th power project to the frequencies $p_j$ of the hub letters; there are at most $\exp(lH(p))$ words, $H$ the Shannon entropy. Move the projected hub to $0$ on that smaller leg, at cost at most $lhH(p)$, where the log value is at most $lP(L;0)$. There are polynomially many projections, each a contraction, so by the sum estimate the best one realizes the value per power up to $o_l(1)$ at fixed $h$. The diagonal change adds $l\mu\sum_jp_j\log|g_j|$. With or without it, the maximizing frequencies satisfy $H(p)\ge\log d-O(1/h)-o_l(1)$, so both maxima use frequencies tending to the uniform law, first as $l\to\infty$ and then as $h\to\infty$.

For independent lists of sizes $d_j$ the totals are additive in the cloud limit, after division by the measured rank: use disjoint tags at all sites for the direct sum; for $b$ blocks the exact direct-sum formula uses width $h+\theta$ with $0\le\theta\le2V$, and expansion as $h\to\infty$ gives a discrepancy at most $2V(\sum_jd_j)\log b$. One may put the tags at the origin only, at additional cost $O(V\log b)$ per row and site, by copying a basis tag diagonally and moving the copies; for the reverse, move the tags to the origin and identify equal indices. These are integral contractions. The same argument allows a direct sum over a finite group of arbitrary size at fixed $k$.

A presentation $X$ has inputs as above and independent rows $(C_X,D_X)$, first the equations and then the $d$ outputs; unused rows are discarded. Put
\[
  v(X)=\bigl(f(C_X,D_X)-f(C_X)\bigr)/(d\mathcal R).
\]
All finite constructions are made with independent copies, using the same functional at every occurrence, before the cloud limit. A join keeps $D_X+D_Y$ on disjoint inputs with both sets of equations; a meet adds the equation $D_X-D_Y=0$ and keeps $D_Y$. These rows are independent, by the two surjections. Direct additivity and the determinant-one change from $(D_X,D_Y)$ to $(D_X-D_Y,D_Y)$ give
\begin{equation}\label{F25}
  v(X\vee Y)+v(X\wedge Y)=v(X)+v(Y).
\end{equation}

Adjoining cannot lower $v$: replace $D_Y$ in the joined output by $zD_Y$ with the same equations; for a unit $z$ the value is unchanged (scale the $Y$ copy on its origin tag and undo the equation scale on the hub). In the $l$-th power extract the value at $z=0$ by interpolation at $1+pi$, $i=0,\dots,l$, whose denominators are $\pm p^li!(l-i)!$; the extra log cost per power is at most $\mu(1+1/(p-1))\log p+o_l(1)$. Take $h\to\infty$ after $l$, then $B\to\infty$. At $z=0$ the total is that of $X$ and the separate $C_Y$, which cancels. This proves monotonicity at every prime and ramification. The indeterminate occurs only in a new direct sum of two evaluated arrays.

Say $X$ \emph{transmits} to $Y$ if an integral contraction $M$ on the origin copies of identical ordinary inputs satisfies
\[
  C_YM=NC_X,\qquad D_YM=D_X+HC_X ,
\]
with the scores on the matrices so that these identities are literal. Then $v(X\vee Y)=v(Y)$: replace $y$ by $y-Mx$ on the sources and undo the constraint and output cross terms on the hub by triangular row changes of determinant one. The operations are functorial for transmissions, and the join and meet are the least upper and greatest lower bounds for this preorder. On a bounded interval divide out arrows of zero $v$-difference; by \eqref{F25} this is a congruence, the lattice identities hold, the modular inclusion is an equality, and zero increase under an inclusion gives equality. Positive translations $X[t]$ multiply $D_X$ by a scalar with $\mu\log|\cdot|=t\mathcal R$ up to rounding of size at most $\mu\log p$; they increase $v$ by $t$, preserve meets and joins for simultaneous shifts, and $X$ transmits to its positive shifts. The same finite identities hold before the limits up to $o_B(1)$.

\subsection{A bounded midpoint inequality}\label{subsec:midpoint}
On the interval $O[-A]\le X,Y\le O[A]$ define $F_{XY}(h)=v(X\vee Y[-h])-v(X)$. These functions are nonnegative, decreasing and $1$-Lipschitz, and convex: $X\vee Y[-h+u]$ and $X[u]\vee Y[-h]$ meet above $X\vee Y[-h]$ with join $(X\vee Y[-h])[u]$, and \eqref{F25} applies. $F_{XY}$ vanishes above $2A$ and equals $v(Y)-v(X)-h$ below $-2A$. So $F_{XY}(h)=\mathbb E(\xi-h)_+$ for a probability law on $[-2A,2A]$, with mean $v(Y)-v(X)$, and the law for $(Y,X)$ is that of $-\xi$. Put
\begin{equation}\label{F26}
  d^2(X,Y)=\mathbb E\xi^2=2\int_0^{2A}\bigl(F_{XY}(u)+F_{YX}(u)\bigr)\,du .
\end{equation}
For any $Z$ in the interval, $F_{XY}(u+v)\le F_{XZ}(u)+F_{ZY}(v)$ by inserting $Z[-u]$ into the join; integrating in both orientations at $u=\theta h$, $v=(1-\theta)h$ and minimizing over $\theta\in(0,1)$ gives the triangle inequality. Two elements within each other's shifts by $\pm\delta$ are at distance at most $\delta$.

For a mesh $\delta>0$ put $C_\delta(t)=\bigvee_{j\in\Z}X[j\delta]\wedge Y[2t-j\delta]$; for bounded $t$ finitely many $j$ suffice, and a mesh change moves it by at most the sum of the two meshes, so $C(t)=C(0)[t]$ in the completion. By \eqref{F25}, $v(X[a]\wedge Y[b])=v(X)+\mathbb E\min(a,b+\xi)$; for $a$ increasing and $b$ decreasing the new term meets the earlier join in $X[a_{\mathrm{prev}}]\wedge Y[b]$, so $v$ of the join is given by the pointwise maximum of these minima, and $v(C(t))=(v(X)+v(Y))/2+t$. The two relative laws from $X$ and $Y$ to $C(0)$ are $\xi/2$ and $-\xi/2$.

Fix $Z$ in the interval and put $V(P)=v(P\vee Z)-v(Z)$, which is submodular by \eqref{F25}. With $G(a,b)=V(X[a]\wedge Y[b])$,
\[
  V(C_\delta(t))\le\sum_j\bigl(G(j\delta,2t-j\delta)-G((j-1)\delta,2t-j\delta)\bigr).
\]
Integrate from $-\infty$ to $M>10A$; at $b=2t-j\delta$ the sum telescopes, and by monotonicity the result is at most $\tfrac12\int G(2M-b,b)\,db$. Let $\delta\to0$. A translated single point contributes $\int_{-\infty}^MV(P[t])\,dt=M^2/2+M(v(P)-v(Z))+d^2(P,Z)/2$. Below $b=M$ majorize $G$ by $V(Y[b])$, above by $V(X[2M-b])$; outside $|b-M|\le2A$ these are equalities, and inside both operands dominate $Z$, so $G=v(X)-v(Z)+\mathbb E\min(2M-b,b+\xi)$, with crossing at $M-\xi/2$. The area lost from the majorant is a triangle of height $|\xi|$ and base $|\xi|/2$, of mean $d^2(X,Y)/4$ before the factor $\tfrac12$. The quadratic and linear terms cancel, giving
\begin{equation}\label{F27}
  d^2(C(0),Z)\le\tfrac12\bigl(d^2(X,Z)+d^2(Y,Z)\bigr)-\tfrac14d^2(X,Y).
\end{equation}
Only this calculation on bounded stops is used.

\subsection{The three corners on one finite placement}\label{subsec:corners}
Write $U_i=U\cap B_i$. Choose coordinates on the characters of $B_m$ and extend upwards: once a character on $B_i$ is known, its restriction to $U_i$ is known; choose a symbol extending that restriction to $U_{i-1}$, depending only on the restriction to $U_i$; the two compatible characters define one on $P_i$, since the common subgroup is exactly $U_i$; a second symbol extends it to $B_{i-1}$. All restriction maps to subgroups are onto with equal fibres by finite abelian duality, so each choice uses a fixed uniform alphabet; extend from $B_0$ to $A$ last. This is a bijection with a product of finite sets. Restriction to $U$ reads $B_m$ and the first symbols, and restriction to $P_i$ reads $B_i$ and the first symbol at the $i$-th step. Hence
\begin{equation}\label{F28}
  e_U+Q=R :
\end{equation}
each character digit of $B_m$ is counted $m+1$ times, the first symbol at step $i$ acquires exactly one more unit in $R$ than in $Q$, and the second none. No Smith basis splitting $U$ inside $B_0$ is used.

At infinity use the positive orthant of the ordinary templates for this finite product set \cite[Theorem~B.13, \S\S D1--D2]{AC}. Every sorting preserving the successive partitions gives the same ideal state: this is the last sentence of \Cref{prop:nested}. The three corners are
\[
  U_t=H_{e_U}(2t),\qquad Q_t=H_Q(2t),\qquad R_t=H_R(t).
\]
There are at most $2m+2$ symbol alphabets, each of order $\ell^j$ with $j=O_D(1+\log k)$ here, and the number of tables is polynomial in $1+\log k$ for bounded $m$. The sorting used on the label in a terminal comparison may differ from the canonical one by an element $g$ of the group $\Gamma$ preserving the nested partitions. Include one zero-threshold comparison of a canonical pure presentation $P$ against its permutations, on the common origin index $g\in\Gamma$, comparing $P$ with $gP$ in each block with the same copy of the index on both sides, and the reverse test. The total gain per repeated rank in \eqref{F24} is the mean of the gains, by direct additivity. For a permutation $g$ the volume is unchanged and $G(g)=F_{P,gP}(0)$ is symmetric under inversion and satisfies $G(g)\le G(h)+G(h^{-1}g)$; so $\sup G\le2\operatorname{mean}G$. At infinity the ideal gain is zero, and an approximation of $P$ within $\delta$ costs at most $2\delta$ by \eqref{F26}. If the averaged comparison transfers, all gains on the orbit tend uniformly to zero at $p$, and the intermediate inequality allows any of the associated sortings in a finite-threshold test. Only the finite label permutation, repeated on the ordinary copies, is needed, so $\Gamma$ is fixed through the cloud limit. All cold slots, including idle modes, are put in fixed positions first, and no sorting of a negative heat or of $X$ is used.

\emph{Stopping.} For fixed $M$ put $[Y]_M=(Y\vee O[-M])\wedge O[M]$ and $e_M(Y)=F_{YO}(M)+F_{OY}(M)$. The first operation increases $v$ by $F_{YO}(M)$ and the second decreases it by $F_{OY}(M)$, and replacing an endpoint in a gain changes it by at most $e_M$ of that endpoint. So the truncation error, beyond integrating the gains over $[0,2M]$, is at most $8M(e_M(Y)+e_M(Z))$ for a pair $Y,Z$. At infinity the reference has a relative law of finite second moment, and $M\,\mathbb E(|\xi|-M)_+\le\mathbb E(|\xi|^21_{|\xi|>M})$; for families use uniform square tails, for instance an $L^2$-excess bound at $M/2$, since $M(u-M)_+\le(u-M/2)_+^2$. If gains are bounded above separately through two approximating endpoints at distances $\delta_1,\delta_2$ from the ideal pair, allocate thresholds $\theta h$, $(1-2\theta)h$, $\theta h$ with $0<\theta<1/2$; integrating the three bounds gives the upper estimate $d^2_{\mathrm{ideal}}/(1-2\theta)+(\delta_1^2+\delta_2^2)/\theta$. This needs the two outer gain functions simultaneously, or common integrable majorants. For the pure and common lower bounds use the finite-interval procedure before taking $M$ large, with $1$-Lipschitz meshes. In this order all pure squared distances are reproduced in the stopped metrics, and the three distances from $X$ have the required signs.

Apply \eqref{F27} to $U_t$, $Q_t$ and $Z=R_t$. In the limit its right side is zero by \eqref{F28} in the Euclidean pure coordinates, so $R_t$ is within vanishing distance of the midpoint, also in the zero-speed case. Apply \eqref{F27} again with $Z=X$. All four terms are bounded at fixed $t$ by the transferred comparisons, and the triangle inequality gives
\begin{equation}\label{F29}
  d^2(x,H_R(t))\le\tfrac12\bigl(d^2(x',H_{e_{U'}}(2t))+d^2(x,H_Q(2t))\bigr)-t^2\|e_U-Q\|^2 ,
\end{equation}
for subsequential limits of the normalized log orders. The velocities are in the simultaneous set coordinates, and $\|e_{U'}\|=\|e_U\|$. Only the three squared distances on the left and in the parentheses involve a non-pure operand; the direction of the lower comparison is essential.

\subsection{The limit at infinity and the rank test}\label{subsec:ranktest}
Work on the centred, capped ideal states, with the grade of a subwire $S$ supplied by the quotient of dual labels \cite[Propositions~B.11, D.8, D.11, Theorems~B.12, B.13, D.9]{AC}. For a positive orthant put
\[
  V_x(W)=\lim_{t\to\infty}\frac{t^2\|W\|^2-d^2(x,H_W(t))}{2t},
\]
with value zero for a velocity of norm zero. The finite-time value lies below its limit by at most $d^2(x,O)/(2t)$, by convexity of the squared distance after subtracting the known quadratic. The function is homogeneous and concave in the velocities, and concave and $\|W\|$-Lipschitz in $x$. A single step gives $\mu_x(S)=T_c|S|_x$ in the shifted caps, by the definition of length, with $T_c=1/2$. With a common origin baseline the linear velocity term cancels by \eqref{F28}.

For the upper estimate in the nested formula, let $B$ be the largest subgroup in the flag and $x_s$ the ray from $x$ asymptotic to $H_{e_B}(s)$. For a flag supported there, $H_W(t)$ splits as $B$ and a cold complement. The function $V_{x_s}(W)-s\langle e_B,W\rangle$ is concave in $s$ and bounded by $\|W\|d(x,O)$ in absolute value, so it increases weakly. Project onto split products along the restriction to $B$; this cannot decrease $V$, since the reference is split and the projection fixes products \cite[Proposition~D.8]{AC}. Undoing the translation by $s$ in the $B$ coordinate changes $V$ by exactly $-s\langle e_B,W\rangle$, since the positive $B$-templates lie in the full $B$ parallel set and the translation on this factor is a line translation with that velocity component; the complementary constant contributes zero by the centred product formula. By \cite[Proposition~D.8, Theorem~D.9]{AC} the translated projections give the $B$-grade, so $V_x(W)\le V_{x|B}(W)$. For a two-stage restriction $C\subset B$ the induced and direct restrictions have the same value, both being universal among arrows landing in $C$. Inside $B$ the full $B$-velocity contributes exactly its own summand. Induction, and the opposite bound by concavity, give
\[
  V_x\Bigl(\sum a_ie_{C_i}\Bigr)=\sum a_i\mu_x(C_i)
\]
for nested $C_i$ and $a_i\ge0$, on a bounded number of steps, uniformly for bounded $d(x,O)$.

Subtract $t^2\|R\|^2$ in \eqref{F29} and divide by $-2t$; by \eqref{F28} the quadratic terms cancel. Taking $t$ large after the fixed-time comparisons gives $\mu_{x'}(U')+V_x(Q)\le V_x(R)$, and the nested formula gives \eqref{F23}. This proves \Cref{prop:F}. \qed

\emph{Several auxiliary directions.} Now let $t$ denote the number of independent auxiliary directions, and impose the following frame hypotheses, supplied in \S\ref{subsec:criterionproof} and \S\ref{subsec:received}: primitive representatives of the actual image of $s'$ in $\Lambda_L$; the lattice before reduction with its projection onto $\Lambda_L/\Lambda_H$, in which the images of the $t$ vectors span over $\Q_\ell$ and have joint index of bounded valuation $j$ after the common change on the left; and at the representative endpoint a basis of $\Lambda_H$ together with these $t$ columns. No primitivity on the quotient is assumed. With the common map \eqref{F20},
\[
  (U\cap B_{i-1})+B_i=Z(\ell^{l_{i-1}}\langle v\rangle+\ell^{l_i}\Lambda_L),
\]
since $v$ is primitive upstairs. At a width-$h$ congruence on a fixed degree-one representation the tensor change differs from the identity by $\ell^h$ on the original tensor lattice, expanding one factor at a time; fixed rational bases cost at most a fixed $j_0$, and saturation preserves divisibility inside $L$. Taking $l_i-l_{i-1}\le h-j_0$ makes the displayed subgroups fixed before the unknown congruence. With $\sigma_j=g_j\gamma$ (\S\ref{subsec:received}) the common left changes in the terminal vectors are $\rho_\beta(\delta')\rho_\beta(\gamma)^{-1}$; choosing $\gamma g_j$ instead would invalidate the common minor bound.

At infinity sizes on subgroups are supermodular: the map $D/(D\cap C)\to(D+C)/C$ is an arrow for the induced grades, so the first size is at most the second. For one interval add also $H_i^+=Z(\ell^{l_{i-1}}\Lambda_H+\ell^{l_i}\Lambda_L)$. Its increment over $B_i$ dominates the increment from $Z(\ell^{l_i}\Lambda_H)$ to $Z(\ell^{l_{i-1}}\Lambda_H)$, by saturation and supermodularity. Working modulo $B_i$, the sum of the $t$ cyclic groups and this increment maps to $B_{i-1}/B_i$ with kernel of order at most $\ell^j$ per real copy, by Smith reduction of the columns; adding the groups successively, the product of all intersection orders equals the kernel order, and a lost intersection has graded length at most the cap width times its normalized log order. So the total lost length is $o(1)$ for bounded $m$. Summing \eqref{F23} over the $t$ receivers and telescoping in $i$ gives
\begin{equation}\label{F30}
  t\bigl(|U'|_{\mathrm{arc}}-|Z(0)|_{\mathrm{common}}\bigr)\le|Z(L_D)|_{\mathrm{common}}-|Z(H_D)|_{\mathrm{common}} ,
\end{equation}
with the same ideal $x$ for all $t$ comparisons, even if the finite-place functionals differ. Combined with \eqref{F21} this gives
\begin{equation}\label{F31}
  2\eta l\le2bnDt+(t+1)C_D\zeta .
\end{equation}

\begin{corollary}\label{cor:F31}
If the common grid, the flags and the estimates for the tests are supplied, \eqref{F31} excludes $l\ge1$.
\end{corollary}

\begin{proof}
Fix $D$ and bound $t$ by $N_D$. Choose a short positive interval of small $b$ with $2bnDN_D<\eta_*/2$, where $\eta\ge\eta_*>0$, and fix the raw rank bound $C_D$. Offer more than $2(N_D+1)C_D/\eta_*$ disjoint subintervals with separated $d<a<b$ in each, and choose generic grid points in all. Since $\zeta=\eta_d-\eta_b$ has sum at most one over the subintervals, some subinterval gives a right side $<\eta_*$, against a left side at least $2\eta_*$ when $l\ge1$. The third-position error is charged only after \eqref{F30}.
\end{proof}

A grid whose depth exponents are forced to coincide, or whose lower bound on $\eta$ depends on how far the interval has been shrunk, would not suffice without a separate estimate.
\section{The coefficient test off the singular specialization}\label{sec:coefficient}

This section removes every variable restriction before the terminal test. The degree $D$ is fixed; the rank of the algebraic systems and the number of gates may depend on $D$, and are bounded as $k$ grows.

\subsection{Statement}
Use \S\ref{subsec:whole} at both tips $0$ and $\beta$, which are ordinary tips of the systems used on every sheet, by (R1) of \S\ref{sec:criterion} and the choice of $\alpha$ in \S\ref{subsec:exactpoly} (\Cref{def:ordinary}; see \Cref{prop:tips} for $E_0$ at $7$), and set $X=T$ throughout: drop the displaced argument $X$ of \eqref{F17}, take $0<|T|=\exp(-c_*k^a)$ on the initial chart and $T=\beta$ on the common chart, and use only the terminal entries $B_i(T)-C_{i,k}(T)\varepsilon$. The intended de~Rham flag on the coefficient carrier is the first-step graph of \S\ref{subsec:kummer} at $X=T$. Keep the moving hyperplanes at nonzero displacements $u$ of depth $k^\sigma$, and impose all the preservation equations there exactly in the assigned first step. For their coefficients use the Taylor polynomials of the horizontal frames through degree $K'$, with denominators cleared by a polynomial change of hyperplane parameter, and encode each coefficient in the displacement of an ordinary Kummer family whose high and low coordinates are tensored with the actual $E$ of \S\ref{subsec:whole}. A fixed number of displacements serves for a growing approximation order. The physical matrices carry the truncated values; in the assigned flags the substitutions are exact by the first-position perturbation tolerance, before any incidence constraint is imposed.

\begin{proposition}\label{prop:G}
Given the realizations of \S\ref{sec:geometry}, the moving first flag admits this replacement, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item On the assigned first flags only full preimages are used, with the whole raw kernel of each map. The resulting projection is exactly the prescribed graph, with a prescribed number of effective lines and controlled sections, and its raw step kernels have the same dimensions on the two charts, also when a scalar coefficient vanishes. In particular the specialization and saturation of \eqref{F6} are not needed.
\item The central operations on the other flags are the original rational ones, compatible with the weights. On raw products every equation involving $T$ can be postponed to the terminal subgroup test, and scalar and geometric slots use the same type of pure motion with starts independent of the marked parameter.
\item On the two physical lists the slopes added by the substitutions are within the bounds of the single-row method (\S\ref{sec:rows}); at $p$ the return permutations at the central parameters use the original ordering systems.
\item The two bare volumes in each direction of the marked test can be compared by determinants alone on the variable part, \eqref{F37}--\eqref{F38}.
\end{enumerate}
\end{proposition}

Approximate incidences do not suffice: in a space of dimension two with exact moving lines spanned by $(1,d/(n-d))$, $d=0,\dots,3$, imposing that a matrix carries the line of slope $\sum_{i=1}^j(d/n)^i$ to the exact line, with all four equations retained, has no nonzero solution for $j\ge2$, since the two sets of four points have different cross-ratios. A coefficient $P=0$ must also be allowed, which is why every gate below has a common nonzero pivot.

\subsection{A bounded number of ordinary scalar parameters}\label{subsec:scalarparams}
Take the hyperplane systems of \S\ref{sec:geometry} over the ordinary parameter line, after a finite field extension, with de~Rham bases over the semilocal ring of the tips $0,\beta$. Along direction $d$ write the parameter of motion as $y$, centred at $y=0$. Choose frames, a basis $h_j$ of $F^{1-i}$ near $y=0$ and a rational connection matrix in $y$, and clear their denominators by a fixed polynomial $D(T,y)$ with $D(T,0)$ nonzero at both tips, shrinking the ordinary open when necessary. The horizontal coordinate vector at $Y$, in the de~Rham fibre at $y=0$, of $h_j(T,Y)$ is
\[
  \sum_{n\ge0}Y^n(\nabla_y^nh_j)(T,0)/n! ,
\]
since differentiation after parallel transport back to zero is the covariant derivative; this is a convergent identity uniformly near both tips. With $\nabla=\partial_y+C/D$ and $h=P_0/D$, the numerators of the iterates over $D^{n+1}$ satisfy $P_{n+1}=D\partial_yP_n+CP_n-(n+1)D_yP_n$. Take a polynomial $\Delta(T)$ divisible by every $D(T,0)$ and nonzero at the two tips, evaluate at $Y=u\Delta(T)$ and multiply $h_j$ by $D(T,0)$. The coefficients through order $K'$ form the polynomial vectors
\begin{equation}\label{F32}
  H_{j,k}(T,u)=\sum_{n=0}^{K'}u^n\bigl(\Delta(T)/D(T,0)\bigr)^nP_n(T,0)/n! ;
\end{equation}
the exact vectors $H_j$ use all $n$. The directions $d$ run over the integer grid $\Gamma$ of \eqref{F5}, as unnormalized vectors including $d=0$, and the point evaluated is $u\Delta(T)d$ with the same $\Delta$ for every $d$. The common change of parameter is by a unit, so the inverse estimates of \Cref{lem:5arch} hold up to fixed constants. For the lifts $x$ of the desired de~Rham vectors only regular rational functions of $T$ at $y=0$ are needed; multiply each lift by a common polynomial unit at the tips so that its coordinates are polynomials.

Let $|u|=\exp(-k^\sigma)$ and let $v$ be of the same depth, independent variables shared across the respective gates. For a scalar coordinate $P_k$ of a vector \eqref{F32}, of a cleared lift or of the constant $1$, set
\begin{equation}\label{F33}
  s_k=\sum_{h=1}^{K'}(vP_k)^h/h!,\qquad \hat s=\exp(vP)-1 ,
\end{equation}
where $P$ is the exact analytic coordinate. The Kummer endpoint is $\omega(1+s_k)$ with a fixed algebraic root of unity $\omega\neq1$ of order prime to $p\ell$, using the torsion splitting at $s=0$; so $s=0$ is ordinary even when $P$ vanishes. On either complex chart the difference in \eqref{F33} is at most $\exp(-cK'k^\sigma)$, by the uniform positive radius and Taylor remainders. This persists up to fixed constants in the ambient flags of a regular family near $s=0$, and up to polynomial factors in $k$ after the weight scalings of a deep smoothing; it is $o(\exp(-Ck))$ for every fixed $C$. On the assigned first flags use $\hat s$, with logarithm exactly $vP$ in the local branch; on the physical operators use $s_k$. In the terminal scalar equations use the same recipe with $P_k=B_i(T)-C_{i,k}(T)\varepsilon$, entry by entry; their comparison to the arc uses the additional error $\exp(-ck^{1+a})$ of \S\ref{subsec:exactpoly}, and at $\beta$ the correction is absent.

For each $n$ the coefficient in \eqref{F32} has degree $O(n+1)$ in $T$, and the sum over places of the log-positive coefficient maxima through $K'$ is $O(K'\log(2K'))$, by the recurrence (fixed polynomials at finite primes, factorials costing at most $\log(K'!)$, differentiation costing $O(\log(n+2))$ per step at infinity). Powers in \eqref{F33} cost at most this per positive $v$-order, plus the factorial bound and the count of choices at infinity; for the terminal entries charge \eqref{F15} only per actual $T$-degree. So the summed slopes are $O_D(k^{1000\varepsilon_0})$ per positive $v$-order and $O_D(\log^2(2k))$ in $T$ for the correction, and the $u$-order has no new large cost. At $p$ the same holds with the Gauss norm on $|T|_p\le\exp(-b')$, using \eqref{F13} in the terminal entries; since $k^{\sigma-a}$ dominates $K'\log(2K')$, all displacements lie strictly inside every fixed small $p$-neighbourhood of zero, with $|v|_p$ of depth $k^{\sigma-a}$ up to bounded factors.

The parameter $Y$ has one factor $u$ and every $s_k$ a factor $v$, so in any fixed order of $u,v$ only finitely many terms of a regular expansion in the old moving coordinates enter. A pole of a geometric coefficient at an excluded value of $T$, of order at most $A+H\cdot j$ at order $j$, grows after substitution at most to $A+H(i_u+i_v)$ at orders $i_u,i_v$; the polynomial substitutions have no finite poles. The substitutions are made on endpoint values after the Taylor matrices have been formed, and the substituted functions are never differentiated in $T$ through a growing order.

\subsection{Exact linear algebra at the assigned first position}\label{subsec:G1}
The underlying variables of $E$ and its powers are on the central carriers in the Betti frame. Write $U_1=V\oplus Q$, with the extra unit, and $\tau\colon E_\dR(T,0)\to E_B(T,0)$ for the complex change to the horizontal Betti frame; the $y$-transport of \eqref{F32} has already brought the de~Rham coordinates to $y=0$. The step $H_d$ in the Betti carrier is spanned by the $\tau H_j$ for the direction $d$. The comparison $\tau$ and its inverse are bounded near each ordinary tip, and no entry of $\tau$ is used as an algebraic scalar.

Let $L$ be a copy of $E$ with its flag for one direction. Before shifts use two Kummer extensions with pivot $1$ and coefficient $P$; in the horizontal basis their upper steps are spanned by $f+\lambda_0e$ and $f+\lambda_0Pe$, with $\lambda_0=v/(2\pi i)$. Tensor $L$ with each, impose equal upper coordinates $w$, and keep both lower coordinates $z,z'$. At step $j$ the exact conditions are
\begin{equation}\label{F34}
  w\in F^{j-1}L,\qquad z-\lambda_0w\in F^jL,\qquad z'-\lambda_0Pw\in F^jL ,
\end{equation}
by tensor convolution, since the upper-step line splits the filtration of the Kummer extension. With $z=z'=0$ the kernel is $F^jL$ if $\lambda_0\neq0$. At the first position $j=1-i$ this gate projects onto the equation $z'-Pz\in H_d$, and every $z$ lifts by $w=z/\lambda_0$. Imposing it for the same $z,z'$ on all $d$, with independent witness coordinates, the equation becomes $z'=Pz$, since $\bigcap_dH_d=0$ at nonzero small $u$ (\Cref{lem:5arch}(ii)). At step $j-1$ it imposes no condition. If $P=0$ the same pivot and the same dimensions work. At the undisplaced natural flag it becomes the pair of copies of the natural filtration with the upper witness separate.

A lower unit projection from the pivot alone has effective step one and no step two at the first position, and index zero at the natural position; use its tensor powers and, for negative shifts, the dual inclusion with the induced filtration. The raw kernels in a positive shift are obtained by \eqref{F34} with one copy, and the only small inverse on the split quotient is $1/\lambda_0$. Every effective flag and kernel dimension below follows by strictness for induced and image filtrations: a basis adapted to the subspace, its kernel and the flag extends to the whole space, and its tensor products exhibit the statements with convolution degrees.

Put \eqref{F34} at step $1$ by shifting by $i$, with the same shift on a membership test in $H_d$, and add a copy of each $E$-variable on all $d$ shifted by $i+1$, so that at step $1$ it is full and at step $2$ the variable vanishes by the intersection test; do this also for the output variables of the multiplications. Sums of $E$-variables are introduced as new variables with an equality on the fixed carrier, with no complex coefficient.

For one prescribed de~Rham line choose $x$ lifting its generator, cleared as in \S\ref{subsec:scalarparams}, and take the columns of a matrix $B\colon E_\dR(T,0)\to E_B(T,0)$ as variables, labelled by the algebraic basis. For every $H_j$ in \eqref{F32} use the multiplier \eqref{F34} for every scalar entry on the corresponding column, and require the sum to lie in $H_d$ for its own direction $d$; repeat for $x$ and take $\pi_E$ as output. So at step $1$
\[
  B(H_j)\in H_d\ \text{for all }j,d,\qquad \text{output}=\pi_EBx ,
\]
that is, $B\tau^{-1}$ preserves every $H_d$, so it is scalar by \Cref{lem:5arch}(iii). Conversely $B=\tau$ satisfies every condition, with the multiplier lifts of \eqref{F34}. So there is exactly one effective output dimension, giving the prescribed line; in the visible variables this projection has no kernel, and all invisible kernels remain on the raw domain of the gates.

At step $0$ and below only the rational identifications, sums and output projections remain in the visible variables, since every gate then allows the whole visible input; at steps $\ge2$ every visible variable vanishes. For the invisible variables at each step the kernel before incidence is the direct sum of the single-gate kernels, by first specifying the visible variables satisfying the incidence and then lifting to every independent gate; their dimensions do not depend on the chart. This fails if an upper witness is erased before the kernel is computed.

Take the direct sum over a basis of the prescribed graph $q=\Pi_+(T)v_+$; it is a direct summand in de~Rham coordinates over the two tips. Add the reservoir of \S\ref{subsec:kummer}: one independent $E$-variable tested on every $d$ for membership in $H_d$ at step $1$, with output $\pi_E$. It contributes nothing at step $1$ and all of $U_1$ at step $0$. At the centre of the displacements the scalar extensions are split, all incidences are ordinary morphisms, and the reservoir alone maps strictly onto $U_1$ in the natural Hodge and weight filtrations; so the output has its full natural flag there, and likewise for kernels by exactness for morphisms of mixed Hodge structures.

\emph{Frame estimates.} The left inverse of the injective map testing membership in all $H_d$ has norm at most $K|u\Delta(T)|^{-M}$ by \Cref{lem:5arch}(i) for vectors, uniformly for $T$ on the initial chart and at $\beta$; on $\End(E)$ modulo scalars the same bound holds after the bounded change $\tau$, with constant $Km_\Delta^{-M}\|\tau\|\|\tau^{-1}\|$ times the frame condition numbers, where $m_\Delta=\min|\Delta|$ on $\cU_0\cup\cU_\beta$; it is uniform there and independent of $k$. A small residual in the membership tests with free auxiliary columns changes each multiplication output by at most $O(|u|^{-M})$ times its residual; correcting each sum by the sum of those changes and its own residual, $B$ is within $O(|u|^{-M})$ times the new residual of a scalar multiple of $\tau$. At higher steps the visible variables are controlled by the vector test; at step zero the remaining visible equations are constant. On the invisible parts choose the split sections of \eqref{F34} and of the shifts, costing fixed powers of $1/|v|$ and bounded Hodge frame changes. Altogether the cost is $\exp(O_D(k^\sigma))$. The output at step $1$ has a bounded inverse in scalar coordinates, since its basis is regular at both tips. These estimates are archimedean. This proves (1) of \Cref{prop:G}.

\subsection{The raw tensor witnesses}\label{subsec:raw}
A shift of index $+1$ by a genuine twist means tensoring by $\Q(-1)$. Each factor $E$ and each Kummer variation in \eqref{F34} is available as a subquotient of a deep pure smoothing, with algebraic maps to the numerator, quotient and kernel in all realizations, after the corresponding Tate adjustment: for $E$ use \S\ref{subsec:smoothing}; for the Kummer variation use the pair $(\Gm,\{1,\omega(1+s)\})$, the split centre and the relative construction of \S\S\ref{subsec:pairs}, \ref{subsec:smoothing}, which realizes its degree-one cohomology as the extension of $\Q(-1)$ by a unit. At the central parameter the splitting is the rational torsion turn, and the étale realization uses the compatible $\ell$-power roots of $\omega$. So both central linear projections are available over a fixed finite extension on the Kummer system. For $H^m(A)(i)$ in even degree, $H^m(A)(m/2)$ comes from a weight-zero smoothing by the dual of the specialization with compact supports; the remaining index $m/2-i$ is a Tate adjustment, realized by fixed powers of geometric subquotients (for instance the middle degree on $\Gm^2$ with the middle twist, of type $(1,1)$). This genuine Tate line differs from the projected Kummer shifts of \S\ref{subsec:G1}, which are zero at the centre.

Let the vanishing parameter of these deep motions be $w$ with $|w|=\exp(-C_wk)$ at infinity. On the fixed root chart the untwisted limiting flags are those of the limiting mixed structures, depending analytically on the other ordinary variables, by the local monomial form of \S\ref{subsec:smoothing}, the regular singular connection and the limiting mixed Hodge structure on nearby cycles \cite{Sch73}. Writing $z$ for the normalized logarithmic coordinate and $N$ for the monodromy logarithm, removing $\exp(zN)$ gives an error at most a fixed multiple of $|w|^{1/e}$ on a smaller chart, $e$ the fixed root degree, and restoring it costs a fixed polynomial in $k$. Choose $C_w$ after the required exponential tolerance in the grid. The normal chains are $N$-stable, the logarithms act by zero on the quotient, and the quotient is strict at the untwisted limit; so the restored flags have exactly the indicated images.

For each summand form the tensor product of the pure carriers with their Tate corrections, take the image of the tensor of the numerator subspaces and the tensor quotient maps, and make tensor projections to lower lines and their dual inclusions only in the indicated order. Pull every incidence of \S\ref{subsec:G1} back along the whole quotient map. This gives a fixed subspace $J$ of a finite direct sum $R_1$ of pure products and a surjection $J\to U_1$. Taking $J^{\otimes D}\subset R_1^{\otimes D}$ and projecting by the symmetrizer on the image gives $W=\Sym^DU_1$, a subquotient with exactly the convolution filtration of the effective flags: for one step use bases adapted to $J$, its kernel and $R_1$, whose tensors split inclusion and quotient with their filtrations; the symmetrizer preserves the induced filtration and splits in characteristic zero. So every kernel dimension is the difference of two filtration dimensions, also on the off-diagonal ordered summands. Use the intersection lattice in the rational subspace and the image lattice on output, keeping the whole kernel; $1/D!$ is never used to project a finite band.

For the first presentation tensor with a genuine $+1$ and a projected Kummer shift $-D$ at the fast depth of \eqref{F33}. Its first flag is the required graph power shifted by $1-D$; at the second and the last positions it is natural$+1$. In the second position the changes from all fast displacements to zero have norm $O(\exp(-ck^\sigma))$ up to a fixed polynomial in $k$, and in the last one may freeze $T$ to zero on the arc, since $a>d$. All changes are made on the raw analytic families. For the frames of the deep chains scale weight $j$ by $\ell^{-j\lfloor\log_\ell k/2\rfloor}$; $N$ lowers weight by two, so $\exp(zN)^{\pm1}$ are uniformly bounded there. Split each constant rational chain against its weight filtration, and use the Deligne splitting at the central point for the strict mixed Hodge maps; the adapted bases are triangular toward lower weights with bounded blocks, and stay bounded with bounded inverse in the moving coordinates. At the first position incidence conditioning costs $\exp(O_D(k^\sigma))$ by \S\ref{subsec:G1}; at the second the central maps are strict; at the last their zero-displacement version applies at the tip. So the raw kernel counts of the first presentation agree on the two charts outside the unused position.

An independent tensor of pure input systems means a single geometric variation on the tensor representation, with the product of initial cycles and the monodromy of each factor available separately; translates of the product span it, because the lists of generating loops can be used one at a time. Genuine duals use the algebraic polarization, and the initial intersections have nonzero self-pairings by \S\ref{subsec:smoothing}. Distinct summands of the final direct sum use their own complete wires. This proves (2) of \Cref{prop:G} for the first presentation.

\subsection{The other two presentations}\label{subsec:copies}
Use an even-degree realization of $U_1$ as a central subquotient of a weight-zero smoothing $M$ followed by one true Tate index $t'$, now on $U_1$ itself rather than its endomorphism test. The shallow depth is $k^b$, with $d<a<b<\sigma$ fixed separated generic exponents. Use sections
\begin{equation}\label{F35}
  g_{w_s}(T)+w_s^L(1-w_s)^2D_i(T),\qquad |w_s|=\exp(-k^b),
\end{equation}
where the $D_i$ are algebraic sections of the high system whose restrictions at the two tips range over nonempty open subsets of the complete systems, and $L$ is large enough to preserve the first nonzero discriminant order on both ordinary charts. To compare at $w_s=0$, first put $L-1$ and a further variable $D$ near zero, then $D=w_sD_i$. On this enlarged chart, after a fixed root, the unipotent untwisted limiting flags extend holomorphically, and the finite orderings are étale: away from the central divisor the family is smooth by the monomial charts, and the ramification along that divisor is killed by its inertia index. All central restrictions coincide since $D=0$ there; this gives equality of the central orderings as representations and of the central untwisted Hodge data, with one common root determination. The base $w_s=1$ and a fixed compact set of loops are preserved by taking the sections small there.

Let $h$ be the highest index of the Hodge filtration of $M$. For each small $w_s\neq0$ and each tip, the sum of the top spaces over a small open set of \eqref{F35} is $M$: otherwise a covector annihilating them kills all monodromy translates of the top space, against the irreducibility of \S\ref{subsec:smoothing}. Choose finitely many sections giving full span at both tips. For $T=\beta$ a nonzero leading coefficient gives an inverse of cost $\exp(O(k^b))$; on the circle near $T=0$ the first coefficient not identically zero in $T$ has finite order, costing $O(k^a)$, and dominates since $b>a$. So the highest spaces have joint right inverses of size $\exp(O(k^b))$ on both charts. For a further factor $N'$ shared by all summands, on positions one and two sum the independent tensor choices; at each index $j$
\begin{equation}\label{F36}
  \sum_{i_1,\dots,i_D}F^j\bigl(M_{i_1}\otimes\dots\otimes M_{i_D}\otimes N'\bigr)=M^{\otimes D}\otimes F^{j-Dh}N' ,
\end{equation}
the inclusion by the top-index bound and the converse by the joint right inverses. Only the sum is restricted by the central numerator condition on $M^{\otimes D}$; before it the kernel at each step has known dimension by subtraction. Using the same index in all positions would not give \eqref{F36}.

Use $N'$ to supply the genuine index $Dt'+1$ and a projected Kummer index $-Dh-Dt'$ at displacement of depth $k^b$, and an additional projected shift $-D-1$ at fast depth on copy $2$ only. In position $1$ the effective flags on $W$ are uniform through $-D$ on copy $2$ and through $1$ on copy $3$; in position $2$ both are uniform through $1$; at the last position all displacements are set to zero, the two shallow normal frames are untwisted and the sum splits on one copy, giving natural$+1$. On kernel frames in \eqref{F36} use orthonormal bases inside the step kernels followed by sections; the combined frame has inverse bounded by a fixed power of the section and map bounds, with cost $\exp(O(k^b))$ on position $2$ and $\exp(O(k^\sigma))$ on position $1$.

\emph{Markers.} A deep weight $j$ contributes $j/2$ before a block translation and a shallow weight $j$ contributes $bj/2$. Writing $w'\le0$ for an unshifted weight of $W$, copy $1$ has marker $w'/2+1$ and copies $2,3$ have $b(w'/2-Dt')+Dt'+1$. Translate their raw bands by $\mu_0-1$ and $\mu_0-(1-b)Dt'-1$, rounded to whole digits, with $\mu_0=1$; this gives $\mu_0+w'/2$ and $\mu_0+bw'/2$. Rounding by a fixed number of digits per block changes normalized log orders by $o(1)$ and does not change any algebraic or Galois character.

Impose $w_1+w_2=w_3$ on the three outputs and project to $w=w_3$. The flag at each step is $(F_1+F_2)\cap F_3$ and the kernel is $F_1\cap F_2$. Since copy $1$ is full through $1-D$ and vanishes above $1$ at the first position, the combined first flag is that of copy $1$; at the second step copies $2$ and $3$ agree and the result is uniform through $1$; at the last it is natural$+1$. The kernels are the lower uniform flag, the deep natural$+1$ flag truncated at $1$, and natural$+1$. For lifts use $(w,0,w)$ at the first position and $(0,w,w)$ at the others. At the last step the kernel $(z,-z,0)$ has a bounded frame via the second coordinate, the ratio to the first being $k^{(1-b)w'/2}\le1$, and the marker filtration on the image is that of the shallow copy.

Realize the scalar gates of \eqref{F19} by the same relative Kummer family, with the values \eqref{F33} for the terminal rows, using its whole preimage in a deep pure carrier. At the split centre the low unit has marker zero and the upper line has weight two and deep marker $1=\mu_0$; the true twist of $W$ gives the high $\alpha$-coordinate the same character and marker. Use the full kernel of the geometric quotient to each scalar Kummer family as well as all witnesses in \eqref{F19}; these kernels have the same Hodge numbers on both charts by strictness and contribute equally to both subtractions. Inverting a pivot in the nonzero terminal tests costs at most $\exp(O_D(k^\sigma))$. This completes (2) and (3) of \Cref{prop:G}.

\subsection{Determinants on the bare lists}\label{subsec:bare}
Fix arithmetic presentations of the pure starts with their constant modes and equations, padded with origin slots. Tensor the finitely many preparations by keeping the rectangle through each last kept position and imposing all equations there except on the kept rectangle; this is an arithmetic construction, with \cite[Proposition~B.11]{AC} giving its meaning at infinity. All preparations with fixed arguments precede this product. Every public motion is an invertible matrix on the kept rows, including all modes. All the conditions \eqref{F19}, \eqref{F34}, \eqref{F36} and those on $J$ and $\pi$ are used only to define a subgroup of the final label group; the witness coordinates stay active in the output with their actual weights, and only their linear images enter later constraints. So the only nonconstant matrices left before the measurement are final invertible motions.

For one motion between coordinates $z_0,z_1$, on $D_c$ ordinary Taylor modes, the evaluation operator is
\begin{equation}\label{F37}
  U=M_{z_1}(F)\,\mathrm{Tr}_{z_1-z_0}\,M_{z_0}(F^{-1}),
\end{equation}
where $M_z(F)$ is truncated multiplication in absolute Taylor coefficients at $z$ (block lower triangular with blocks $F_{a-b}(z)$) and $\mathrm{Tr}_c$ is the change of polynomial centre, with entries $\binom ji c^{j-i}$ and determinant one. So
\[
  \det U=\bigl(\det F(z_1)/\det F(z_0)\bigr)^{D_c}.
\]
For a product with other kept factors divide the log determinant by the dimension of the whole target. At fixed $k$ the pole orders and norms of the frame values and inverses may depend on the level but are uniform over multiplicities, so the contribution is $O_k(\mu/\mathcal R)=o_B(1)$ per output: the determinant uses only the value, whereas an operator norm could cost $O_k(D_c)$. The formula holds for a tensor system with several independent mode indices, one coordinate motion at a time, and the initial equations $C$ are unchanged. So $f(C)$ and $f(C,D)$ in either sign may be replaced by their stationary values with error $o_B(1)$ per measured rank, at both ends.

For ordered presentations $A,B$ the gain is exactly
\begin{equation}\label{F38}
  d\mathcal R\,F_{AB}(t)=f\bigl((C_A,0),(0,C_{B,t}),(D_A,D_{B,t})\bigr)-f(C_A,D_A)-f(C_{B,t}) ,
\end{equation}
where the subscript $t$ lowers that copy by $t$ in signal units, on its equations and its through-list, the equation scaling cancelling in the difference. Either of $A,B$ may be the primary; the other is a fixed pure reference. The positive joined list retains all public motions. This proves (4) of \Cref{prop:G}: the subtracted terms cancel before any height estimate on them. They still need the constant comparison between the two places, which is supplied in \S\ref{subsec:received}. \qed
\section{Positive-row comparison at bounded aspect}\label{sec:rows}

This section is the arithmetic part for the lists of \S\ref{subsec:bare}. It uses \cite[Theorem~A.1]{AC}, at the fixed field of each $k$, and the retained finite-prime inequality, \Cref{lem:retained}.

\subsection{Format, hypotheses and the row assertion}\label{subsec:format}
Write $\mathcal R=k\sqrt r$, $r=\log k$. For each format use one totally imaginary normal field $K_k$ containing the data, all required finite fibres, roots and mesh units of fixed algebraic origin; it does not depend on the width $B$ of the cloud or on the dyadic replica level $n_r$. Use the law of \cite[Theorem~A.1]{AC} at parameter $B^{-1/2}$. Scaling the local functional and its placement by $z$ and $1/z$ gives parameter $zB^{-1/2}$, with $H$ unchanged (\Cref{lem:rescale}); use $z=1/\sqrt{n_r}$ at infinity and $z=k^a/\sqrt{n_r}$ for the comparison at $p$. The two applications use the same $H$ on the same placed algebraic coefficients. Write $\lambda=(Bn_r)^{-1/2}$ and $\mu=q\lambda$, $q\in\{1,k^a\}$.

A positive list of rank $d$ (here $d$ is a row count) has the following format. There are $\sigma_0$ ordinary input sites at $(0,y_i)$ with $\max|y_i|\le V=O(\lambda k)$, including the origin, and one row hub at $(h,0)$ with $h\ge2\mathcal R$. Types $\alpha$ run over a set of $b$ elements; type $\alpha$ has ordinary wire dimensions $d_{i\alpha}$ with product $d_\alpha$. For a $d\times d_\alpha$ matrix $N$, $T_\alpha(N)$ is the tensor with identity wires from the cloud sites to the hub, the matrix $N$ at the hub and the tag of $\alpha$ at the origin (origin tags are counted in $d_{i\alpha}$), and $T((N_\alpha))=\sum_\alpha T_\alpha(N_\alpha)$. We require
\begin{equation}\label{F39}
  d\le\sum_\alpha d_\alpha\le Cd,\qquad \lambda^2\log d=O(r)+o_B(1),\qquad |s_\alpha|\le C\mathcal R ,
\end{equation}
where $s_\alpha$ is the score of an input block; a scalar implementing a score has $\mu\log|\cdot|=s_\alpha$ up to vanishing rounding. The matrices before scoring are Laurent series $A_\alpha(x)=\sum_IA_{\alpha,I}x^I$ in $J$ arguments, with exponents $I_j\in M_j^{-1}\Z$, $I_j\ge-m_j$, $m_j\ge0$ on the mesh, $M_j$ depending on $k$ only, and coefficients over $K_k$; the same arguments are used in each copy of a tensor power. A \emph{system of local constants} is a choice, at every place $v$, of $b_v\ge0$ and $a_{jv}\ge0$ with
\begin{equation}\label{F40}
  \log^+\|A_{\alpha,I}\|_v\le b_v+\sum_ja_{jv}(I_j+m_j),\qquad \lambda\sum_jS_jm_j\le C_0\mathcal R ,
\end{equation}
with the operator norm at an archimedean place and the maximum norm otherwise. The physical depths are $S_j/q$, $S_j\ge1$, with phases on the roots. Put $\iota_v=1$ if $v\mid\infty$ and $0$ otherwise, fix $C'\ge1$, and
\[
  \mathsf E(q)=\sum_vn_v\Bigl(\mu b_v/\mathcal R+q\sum_j(a_{jv}+C'\iota_v)/S_j\Bigr),\qquad u_{vj}=q(a_{jv}+\iota_v)/S_j,\quad u_v=\sum_ju_{vj}.
\]
The \emph{evaluation} is at $x\in(K_v^\times)^J$ with $|x_j|_v=e^{-S_j/q}$ and scalars $z_\alpha$ with $\mu\log|z_\alpha|_v=s_\alpha$, $T_{\mathrm{ev}}=T((z_\alpha A_\alpha(x)))$; rounding of $|x_j|$ and $|z_\alpha|$ to the value group changes every quantity below by $O(\mu)$ per copy, which is $o_B(1)$. The \emph{coefficients} $C_{l,I,n}$ are the sums of $\bigotimes_{t\le l}T_{\alpha_t}(A_{\alpha_t,I^{(t)}})$ over the sequences with type counts $n$ and $\sum I^{(t)}=I$, so $T_{\mathrm{ev}}^{\otimes l}=\sum_{I,n}x^Iz^nC_{l,I,n}$. Put
\begin{equation}\label{F41}
\begin{gathered}
  G_l(I,n;S')=H(C_{l,I,n};h)+n\cdot s-\lambda S'\cdot I-lh\log d,\\
  E_h(S')=\limsup_l\sup_{I,n}G_l(I,n;S')/l,\qquad E=\lim_{h\to\infty}E_h(S),
\end{gathered}
\end{equation}
and let $u_{v,h}=P_{v,\mu}(T_{\mathrm{ev}};h)-(h+\iota_v\mu/2)\log d$ be the normalized evaluated value.

\emph{Completions.} The positive lists of \S\ref{subsec:bare} are $d$ of the rows of a complete square series $\bar A$ of size $D\le Cd$ (\Cref{lem:counts}), which has a two-sided inverse $\bar B$ in the ring of series, and both carry systems of local constants (\Cref{prop:admissible}). The constants of the list in \eqref{F40} are taken to be those of $\bar A$. For $0<u_0\le1/2$ an archimedean place $v$ is \emph{good} for a series if $q\sum_j(a_{jv}+C'\iota_v)/S_j\le u_0$ and $\lambda b_v\le\mathcal R$ for its constants, and \emph{regular} for the list if for every depth vector $S'$ with $(1-\eta)S\le S'\le\kappa S$ ($0\le\eta<1/2$ and $\kappa\ge2$ fixed) and every $x$ with $|x_j|_v=e^{-S'_j}$ the series $\bar A(x)$, $\bar B(x)$ converge absolutely, are inverse to each other, and satisfy $\lambda\log^+\|\bar A(x)^{\pm1}\|_v\le(1+\kappa C_0)\mathcal R+o_B(1)$.

\begin{theorem}[the row assertion]\label{thm:row}
In this format assume $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))<1$; by \Cref{prop:admissible} and the remark after it this holds on the actual lists for $k\ge k_1$ and $B\ge B_0(k)$. Then there is a deterministic value $E$ per row, in physical signal units before division by $\mathcal R$, independent of $q$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item on the archimedean places good for the completed square and for its inverse, which are regular by \Cref{lem:regular}(b), the integral over these places, with the weights $n_v$, of the capped discrepancy $\min\bigl(1,|u_{v,h}-E|/\mathcal R\bigr)$ of the evaluated log volume per row, in the limit $h\to\infty$, is $O(\mathsf E(1)+1/k)+o_B(1)$; the remaining archimedean places have weight at most $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))$;
\item at the places above $p$ the analogous estimate holds for the integral over those places, their functionals and uniform unit phases, at $q=k^a$, with the bound of \Cref{prop:P}.
\end{enumerate}
The mean is over the normalized places above the target rational place, with their functionals, and uniform root phases. A fixed embedding $\delta$ of the fixed field $F$ costs its reciprocal mass, which is at most $[F:\Q]$ for every $k$ (\Cref{lem:regular}(c)); nothing is claimed at a prescribed embedding of $K_k$, and the extension of $\delta$ is drawn with the normalized weights. The limits are taken in the order $l\to\infty$, $h\to\infty$, $B\to\infty$ at fixed $k$ and $n_r$, then the choices of replicas and $k$. The assertion applies to finite sums of positive rows with bounded coefficients by summing the individual bounds.
\end{theorem}

Selecting a favourable point of a root torus would not control the mean, since the ratio of inner to outer radius for a root of order $M$ can be $e^{-1/M}$; and two summands of a subtraction need not share a maximizing coefficient (already for the scalar polynomials $1$ and $T$). So the sign is kept until \eqref{F38}, one tuple of physical phases is used, and the whole root orbit enters the proof at infinity.

\subsection{Rules}\label{subsec:rules}
Fix a totally imaginary field $K$, a place $v$, a parameter $\theta>0$ and one draw $P=P_{v,\theta}$ of the local functional, with the rules (Ax1)--(Ax6) and (AxH) of \S\ref{subsec:inputsAC}.

\begin{lemma}[sums]\label{lem:sums}
For tensors $T_1,\dots,T_N$ of one format on $\sigma$ sites, $P(\sum T_i)\le L_w(P(T_i))+\iota\theta(\sigma/2)\log N\le\max_iP(T_i)+c_\Sigma\log N$, with $w=W(S)+\iota\theta/2$ and $c_\Sigma=W(S)+\iota\theta(1+\sigma)/2$.
\end{lemma}

\begin{proof}
$\sum T_i$ is the image of $\bigoplus T_i$ under the fold map $(v_i)\mapsto\sum v_i$ at each site, which has norm $1$ at a finite place and $\sqrt N$ at infinity. Use (Ax3), then (Ax2) for the fold divided by $\sqrt N$ at each site, then (Ax1) for the scalar $N^{\sigma/2}$.
\end{proof}

\begin{lemma}[rescaling]\label{lem:rescale}
If $P$ satisfies the rules with parameter $\theta_0$, then $P^z(T;x)=zP(T;x/z)$, for placements $x$, satisfies them with parameter $z\theta_0$ and the same $H$.
\end{lemma}

\begin{proof}
(Ax1) gives $z\theta_0\log|c|$; (Ax2) is unchanged; for (Ax3), $zL_w(a_i/z)=L_{zw}(a_i)$ and $zW(S/z)=W(S)$; for (Ax5), $z(u/z)\log a$; for (Ax6), $zH(C;x/z)=H(C;x)$ by homogeneity, and both inequalities are multiplied by $z$.
\end{proof}

Put $c_k=\log b+\sum_j\log(1/(1-e^{-1/M_j}))$, which depends on $k$ only.

\subsection{Three preliminary bounds}\label{subsec:prelim}
\begin{lemma}\label{lem:MNT}
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(M)}] $H(C_{l,I,n};h)\le lh\log d+C_1l\mathcal R$, with $C_1$ depending on $C,\sigma_0,b$ only.
\item[\textup{(N)}] At every place $w$, $\log F_w(C_{l,I,n})\le lb_w+\sum_j(a_{jw}+\iota_w)(I_j+lm_j)+\iota_wl((\log d)/2+c_k)$.
\item[\textup{(T)}] Let $\tau(I,n)=P(x^Iz^nC_{l,I,n})-l(h+\iota\mu/2)\log d$. If $u_v<1$, then
\begin{align*}
\tau(I,n)&\le G_l(I,n;(1-u_v)S)+l[\mu b_v+C_0u_v\mathcal R+\iota\mu c_k], \tag{$\star$}\\
\tau(I,n)&\le l[C_2\mathcal R+\mu b_v+\iota\mu c_k]-\lambda(1-u_v)\sum_jS_j(I_j+lm_j), \tag{$\star\star$}
\end{align*}
with $C_2=C_1+C+C_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(M) $C_{l,I,n}$ lives on the type sequences with counts $n$, so at a cloud site $i$ its leg has dimension at most $b^l\prod_\alpha d_{i\alpha}^{n_\alpha}$; the sum over sites of the logarithms is at most $\sigma_0l\log b+\sum_\alpha n_\alpha\log d_\alpha\le l(\log d+C')$ by \eqref{F39}. Move every cloud leg to $(\mathcal R,0)$; each moves by $\sqrt{\mathcal R^2+y_i^2}\le\mathcal R+V^2/(2\mathcal R)$, so by (Ax5) the cost is at most $(\mathcal R+V^2/(2\mathcal R))l(\log d+C')$. The result is a matrix of rank at most $d^l$ on two sites at distance $h-\mathcal R$, with $H\le(h-\mathcal R)l\log d$ by (AxH). Adding, $H\le lh\log d+l[(V^2/(2\mathcal R))\log d+(\mathcal R+V^2/(2\mathcal R))C']$, and $V^2\log d/\mathcal R=O(\lambda^2k^2\log d/\mathcal R)=O(\mathcal R)$ by \eqref{F39}.

(N) At a finite place the maximum norm of a tensor product is the product of the maximum norms and a sum has norm at most its largest term; use \eqref{F40} and $\sum_t(I^{(t)}_j+m_j)=I_j+lm_j$. At infinity each term is a matrix with $d^l$ rows and operator norm at most $\prod_t\|A_{\alpha_t,I^{(t)}}\|$, so Euclidean norm at most $d^{l/2}$ times that. The number of terms is at most $b^l\prod_j\binom{N_j+l-1}{l-1}$ with $N_j=M_j(I_j+lm_j)$, and $\binom{N+l-1}{l-1}\le(1-x)^{-l}x^{-N}$ at $x=e^{-1/M_j}$, which is $(1-e^{-1/M_j})^{-l}e^{I_j+lm_j}$.

(T) By (Ax1), $\mu\log|x^Iz^n|_v=-\lambda S\cdot I+n\cdot s$. By (Ax6) and (N),
\[
  \tau\le H(C;h)-lh\log d+n\cdot s-\lambda S\cdot I+l(\mu b_v+\iota\mu c_k)+\lambda\sum_jS_ju_{vj}(I_j+lm_j),
\]
the term $\iota\mu l(\log d)/2$ of (N) having cancelled the half-log in $\tau$. Now $-S_jI_j+S_ju_{vj}(I_j+lm_j)=-S_j(1-u_{vj})(I_j+lm_j)+S_jlm_j$, and since $u_{vj}\le u_v$ and $I_j+lm_j\ge0$ this is at most $-S_j(1-u_v)(I_j+lm_j)+S_jlm_j$. Summing and using \eqref{F40} gives $(\star\star)$ after (M) and $|n\cdot s|\le lC\mathcal R$. Writing $-(1-u_v)S_j(I_j+lm_j)+S_jlm_j=-(1-u_v)S_jI_j+u_vS_jlm_j$ gives $(\star)$.
\end{proof}

\subsection{The upper estimate}\label{subsec:upper}
\begin{lemma}[inequality (42)]\label{lem:42}
At a place $v$ with $u_v<1$, for every $B$ and every $h\ge2\mathcal R$,
\begin{equation}\label{F42}
  u_{v,h}\le E_h((1-u_v)S)+\mu b_v+C_0u_v\mathcal R+\iota\mu c_k .
\end{equation}
The last term is $o_B(1)$ at fixed $k$.
\end{lemma}

\begin{proof}
If $T_{\mathrm{ev}}=0$ the left side is $-\infty$. Otherwise let $(\alpha_0,I_0)$ be the first pair, in a lexicographic order compatible with addition, with $A_{\alpha_0,I_0}\neq0$. The coefficient $C_{l,lI_0,le_{\alpha_0}}$ is $T_{\alpha_0}(A_{\alpha_0,I_0})^{\otimes l}$, since a sum of $l$ exponents each at least $I_0$ equals $lI_0$ only if each equals $I_0$. By additivity of $H$, $E^*:=E_h((1-u_v)S)$ is bounded below; by (M) and \eqref{F40} it is bounded above. Fix $\epsilon>0$ and $l_0$ with $\sup_{I,n}G_l(I,n;(1-u_v)S)\le l(E^*+\epsilon)$ for $l\ge l_0$, and put $\beta_v=\mu b_v+C_0u_v\mathcal R+\iota\mu c_k$.

\emph{Shells.} Let $\omega(I)=\max_j(I_j+lm_j)\ge0$, $S_{\min}=\min_jS_j$, and
\[
  \Lambda=\max\bigl(1,(C_2\mathcal R+|E^*|+2\mathcal R)/(\lambda(1-u_v)S_{\min})\bigr),
\]
which depends on $B$, $h$ and the format but not on $l$. Group $0$ is the set of $(I,n)$ with $\omega\le\Lambda l$, and group $s\ge1$ the set with $\Lambda l2^{s-1}<\omega\le\Lambda l2^s$. The number of pairs with $\omega\le\Lambda l2^s$ is at most $N_s=N_02^{Js}$, $N_0=(l+1)^b(M_{\max}\Lambda l+1)^J$. By $(\star)$ every term of group $0$ has $\tau\le l(E^*+\epsilon+\beta_v)$; by $(\star\star)$ and the choice of $\Lambda$ every term of group $s\ge1$ has $\tau\le l(C_2\mathcal R+\beta_v-(C_2\mathcal R+|E^*|+2\mathcal R)2^{s-1})\le l(E^*+\beta_v-\mathcal R2^s)$.

\emph{Finite partial sums.} Let $T^{(\bar s)}$ be the sum of the terms of groups $0,\dots,\bar s$, and $p_s$ the value of $P$ on the sum of group $s$ minus $l(h+\iota\mu/2)\log d$. By \Cref{lem:sums} inside each group, $p_0\le l(E^*+\epsilon+\beta_v)+c_\Sigma\log N_0$ and $p_s\le l(E^*+\beta_v-\mathcal R2^s)+c_\Sigma\log N_s$. By \Cref{lem:sums} for two tensors, applied from the last group backwards, with $w=W(S)+\iota\mu/2$ and $\kappa_0=2^{\iota\mu\sigma/(2w)}$,
\begin{align*}
  \exp\Bigl(\frac{P(T^{(\bar s)})-l(h+\iota\mu/2)\log d}{w}\Bigr)&\le\sum_{s=0}^{\bar s}\kappa_0^{s+1}e^{p_s/w}\\
  &\le e^{l(E^*+\epsilon+\beta_v)/w}\kappa_0N_0^{c_\Sigma/w}\Bigl[1+\sum_{s\ge1}\exp(sa_0-l\mathcal R2^s/w)\Bigr],
\end{align*}
with $a_0=\log\kappa_0+J(c_\Sigma/w)\log2$. For $l\mathcal R/w\ge a_0+1$ the bracket is at most $2$, since $2^s\ge s+1$, and the bound does not depend on $\bar s$.

\emph{The limit.} The series converges absolutely, because $q(a_{jv}+\iota)/S_j<1$, so $T^{(\bar s)}\to T_{\mathrm{ev}}^{\otimes l}$. By (Ax4) the bound passes to $T_{\mathrm{ev}}^{\otimes l}$, and $P(T_{\mathrm{ev}}^{\otimes l})=lP(T_{\mathrm{ev}})$ by (Ax1). So $u_{v,h}\le E^*+\epsilon+\beta_v+[w\log(2\kappa_0)+c_\Sigma\log N_0]/l$. Since $N_0$ is polynomial in $l$, let $l\to\infty$ and then $\epsilon\to0$.
\end{proof}

The proof is at fixed $h$ and $B$, and uses no lower bound on $E_h$.

\begin{corollary}\label{cor:43}
Suppose \textup{(L)}: $E_h(S)\ge-C_L\mathcal R$. Then
\begin{enumerate}[label=\textup{(\arabic*)}]
\item every $(I,n)$ with $G_l(I,n;S)\ge l(E_h(S)-\mathcal R)$ has
\begin{equation}\label{F43}
  \lambda S\cdot(I+lm)\le l(C_2+C_L+1)\mathcal R ;
\end{equation}
\item for $0\le u\le1/2$, $E_h((1-u)S)\le E_h(S)+2(C_2+C_L+C_0)u\mathcal R$. So the right side of \eqref{F42} is at most $E_h(S)+C(\mu b_v+u_v\mathcal R)+o_B(1)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) As in $(\star\star)$ without the local terms, $G_l(I,n;S)\le lC_2\mathcal R-\lambda S\cdot(I+lm)$. (2) $\tilde E(S')=E_h(S')-\lambda S'\cdot m$ is the decreasing limit over $l_0$ of suprema over $l\ge l_0$ and $(I,n)$ of functions affine in $S'$ with coefficients $-\lambda(I+lm)/l\le0$; so $\tilde E$ is convex and coordinatewise nonincreasing. On the segment from $S$ to $S/2$, convexity gives $\tilde E((1-u)S)-\tilde E(S)\le2u(\tilde E(S/2)-\tilde E(S))$, with $\tilde E(S/2)\le E_h(S/2)\le C_2\mathcal R$ by (M) and $\tilde E(S)\ge-(C_L+C_0)\mathcal R$. Finally $E_h((1-u)S)\le\tilde E((1-u)S)+\lambda S\cdot m$.
\end{proof}

\subsection{Regular places and the discarded mass}\label{subsec:regular}
We now prove that the regularity needed at the complex places is a consequence of the format, with discarded weight that tends to zero as $k$ grows.

\begin{lemma}[Markov]\label{lem:markov}
For a series $X$ with local constants, the archimedean places not good for $X$ have total weight at most $(C'/u_0)\mathsf E^\infty_X$, where $\mathsf E^\infty_X$ is the archimedean part of $\mathsf E_X(q)$.
\end{lemma}

\begin{proof}
Write $\mathsf E^\infty_X=P_1+P_2$ with $P_1=\sum_{v\mid\infty}n_v\mu b_v/\mathcal R\ge\sum_{v\mid\infty}n_v\lambda b_v/\mathcal R$ (as $q\ge1$) and $P_2=\sum_{v\mid\infty}n_vq\sum_j(a_{jv}+C')/S_j$. By Markov's inequality the weight where $q\sum_j(a_{jv}+C')/S_j>u_0$ is at most $P_2/u_0$, and the weight where $\lambda b_v>\mathcal R$ is at most $P_1$. Their sum is at most $(C'/u_0)(P_1+P_2)$, since $C'/u_0\ge2$.
\end{proof}

\begin{lemma}\label{lem:good}
Let $v\mid\infty$ be good for $X$, and $(1-\eta)S\le S'\le\kappa S$ with $0\le\eta<1/2$. For every $x$ with $|x_j|_v=e^{-S'_j/q}$,
\[
  \sum_I\|X_I\|_v|x^I|_v\le\exp\bigl(b_v+\lambda S'\cdot m(X)/\mu\bigr)\prod_j\Bigl(1+\frac{qM_j}{(1/2-\eta)S_j}\Bigr),
\]
so that $\lambda\log^+\|X(x)\|_v\le\mathcal R+\kappa C_0\mathcal R+\lambda c'_k$, with $c'_k=\sum_j\log(1+qM_j/((1/2-\eta)S_j))$.
\end{lemma}

\begin{proof}
Goodness gives $a_{jv}<u_0S_j/q\le S_j/(2q)$, so $S'_j/q-a_{jv}\ge(1/2-\eta)S_j/q$. With $J=I+m(X)\ge0$ on the mesh,
\[
  \sum_I\|X_I\|_ve^{-S'\cdot I/q}\le e^{b_v+S'\cdot m/q}\sum_Je^{-\sum_j(S'_j/q-a_{jv})J_j}\le e^{b_v+S'\cdot m/q}\prod_j\bigl(1-e^{-(1/2-\eta)S_j/(qM_j)}\bigr)^{-1},
\]
and $(1-e^{-t})^{-1}\le1+1/t$. Finally $\lambda b_v\le\mathcal R$ and $\lambda S'\cdot m\le\kappa\lambda S\cdot m\le\kappa C_0\mathcal R$.
\end{proof}

\begin{lemma}[the weight over a fixed embedding]\label{lem:weight}
Let $K$ be totally imaginary, $F\subset K$ and $\delta\colon F\to\C$. The archimedean places of $K$ above $\delta$ have total weight $2/[F:\Q]$ if $\delta\neq\bar\delta$ and $1/[F:\Q]$ if $\delta=\bar\delta$.
\end{lemma}

\begin{proof}
Each archimedean place of $K$ is a pair $\{\tau,\bar\tau\}$ of distinct embeddings and has weight $2/[K:\Q]$, and each embedding of $F$ has exactly $[K:F]$ extensions to $K$. If $\delta\neq\bar\delta$, a place lies over $\delta$ exactly when one of $\tau,\bar\tau$ extends $\delta$, and then the other extends $\bar\delta\neq\delta$; so these places correspond to the extensions of $\delta$, and their weight is $[K:F]\cdot2/[K:\Q]=2/[F:\Q]$. If $\delta=\bar\delta$, the $[K:F]$ extensions are permuted by complex conjugation without fixed points, giving $[K:F]/2$ places of total weight $1/[F:\Q]$.
\end{proof}

\begin{lemma}[regular places]\label{lem:regular}
Let a positive list consist of $d$ of the rows of a complete matrix $\bar A$ of size at most $Cd$ with two-sided inverse $\bar B$ in the ring of series, both carrying systems of local constants with the same constant $C_0$ in \eqref{F40}, and take the constants of the list to be those of $\bar A$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the archimedean places not good for $\bar A$ or not good for $\bar B$ have total weight at most $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))$;
\item at every other archimedean place, on all tori of depths $(1-\eta)S\le S'\le\kappa S$, the two series converge absolutely and are inverse to each other, $\lambda\log^+\|\bar A(x)^{\pm1}\|\le(1+\kappa C_0)\mathcal R+o_B(1)$, the rows of the list have rank $d$, and the list and its omitted rows satisfy \eqref{F40} there; the constants do not depend on the place;
\item for a subfield $F$ of $K_k$ and an embedding $\delta$ of $F$, the places of $K_k$ over $\delta$ have total weight $2/[F:\Q]$ ($1/[F:\Q]$ if $\delta$ is real), for every $k$, $B$ and $n_r$.
\end{enumerate}
By \eqref{F46} and \Cref{prop:admissible} the weight in \textup{(a)} is $O_{\mathfrak L,D,\mathrm{acc}}((1+\log k)^2k^{-a}+k^{1000\varepsilon_0-\sigma})+o_B(1)$ on the actual lists.
\end{lemma}

\begin{proof}
(a) is \Cref{lem:markov} for $\bar A$ and for $\bar B$, at $q=1$. (b) By \Cref{lem:good} the families $(\bar A_Ix^I)$ and $(\bar B_Ix^I)$ are absolutely summable at $v$ on every torus of the range. So $(\bar A_{I'}\bar B_{I''}x^{I'+I''})$ is absolutely summable and may be summed in any grouping: grouping by $I=I'+I''$ gives $1$, since $\bar A\bar B=1$ in the ring of series, and grouping as a product gives $\bar A(x)\bar B(x)$; the same for $\bar B\bar A$. The bound is \Cref{lem:good}, with $\lambda c'_k=o_B(1)$ since $c'_k$ depends on $k$ only. The rows of an invertible matrix are independent, and a set of rows has operator norm at most that of the matrix. (c) is \Cref{lem:weight}.
\end{proof}

\begin{lemma}[the lower bound at a regular place]\label{lem:L}
Let $v\mid\infty$ be good and regular for the list, with $q=1$, $\mu=\lambda$, and write $C_{\mathrm{inv}}=1+\kappa C_0$. Then
\[
  \liminf_{h\to\infty}u_{v,h}\ge-C_{\mathrm{reg}}\mathcal R-o_B(1),\qquad C_{\mathrm{reg}}=C(C_{\mathrm{inv}}+C)+2C(C_2'+1),
\]
where $C$ is the constant of \eqref{F39} and $C_2'$ that of $(\star\star)$ for the omitted rows.
\end{lemma}

\begin{proof}
Write $Z$ for the diagonal matrix of the scores, $\bar T=T(\bar AZ)$ for the completed system with $D$ rows, $\bar P$, $P_1$, $P_2$ for the values of $P$ on $\bar T$, on $T_{\mathrm{ev}}$ and on the omitted list $T(A'Z)$ of $d'=D-d$ rows, and $w=W(S)+\lambda/2$, $t=(h+\lambda/2)/w$. Since $W(S)$ lies between $h$ and $h+2V$ (the convex hull of the sites is a triangle with apex $(h,0)$ and base of length at most $2V$ on the axis $x=0$, and $h\ge2\mathcal R\ge V$), $0\le1-t\le2V/w$.

(a) The identity system $T(1)$ is the direct sum over the types of products of identity wires, and a wire of dimension $a$ between points at distance $\delta\ge h$ has $P=(\delta+\lambda/2)\log a$. So $P(T_\alpha(1))\ge(h+\lambda/2)\log d_\alpha$ and by (Ax3) $P(T(1))\ge w\log\sum_\alpha d_\alpha^t\ge(h+\lambda/2)\log D$, since $t\le1$. Now $T(1)$ is the image of $\bar T$ under $(\bar AZ)^{-1}$ at the hub, so by (Ax1), (Ax2) and \Cref{lem:regular}(b), $P(T(1))\le\bar P+(C_{\mathrm{inv}}+C)\mathcal R$. Hence $\bar P\ge(h+\lambda/2)\log D-(C_{\mathrm{inv}}+C)\mathcal R$.

(b) \Cref{lem:42} applies to the omitted list, which satisfies \eqref{F40} at $v$ by \Cref{lem:regular}(b). Its bound (M) has rank $d'$: $H\le lh\log d'+l\mathcal R(\log^+(d/d')+C_1')$, since the cloud legs keep total log dimension $l(\log d+C')$ while the two-site rank is $d'^l$. So $E_h$ of the omitted list is at most $\mathcal R(\log^+(d/d')+C_2')$, and $P_2\le(h+\lambda/2)\log d'+U_2$ with $U_2=2(C_2'+1)\mathcal R(1+\log^+(d/d'))+o_B(1)$.

(c) $\bar T$ is the sum of the two lists in complementary blocks of the hub, with block embeddings of norm one. By \Cref{lem:sums}, $\bar P\le w\log(e^{P_1/w}+e^{P_2/w})+\lambda\sigma(\log2)/2$. With $P_1=(h+\lambda/2)\log d+u_{v,h}$, (a), (b) and $c_0=(C_{\mathrm{inv}}+C)\mathcal R+\lambda\sigma(\log2)/2$,
\[
  e^{u_{v,h}/w}\ge(D/d)^te^{-c_0/w}-(d'/d)^te^{U_2/w}.
\]
Put $a=d'/d\le C-1$ and $\varphi(t)=(1+a)^t-a^t$. Then $\varphi(1)=1$ and $\varphi'\le c_a=(1+a)\log(1+a)+1$ on $[1/2,1]$, so $\varphi(t)\ge1-2Vc_a/w$. Hence $e^{u_{v,h}/w}\ge1-[2Vc_a+(1+a)c_0+aU_2]/w-O(w^{-2})$, and $u_{v,h}\ge-[2Vc_a+(1+a)c_0+aU_2]-o_h(1)$. Here $V=O(\lambda k)=o_B(\mathcal R)$, $(1+a)c_0\le C(C_{\mathrm{inv}}+C)\mathcal R+o_B(1)$, and $aU_2\le2(C_2'+1)\mathcal R(a+a\log^+(1/a))+o_B(1)\le2C(C_2'+1)\mathcal R+o_B(1)$, since $a+a\log^+(1/a)\le a+1/e\le C$.
\end{proof}

The dangerous term $(1-t)\log D$, of size $V\log D$, does not occur: only the entropy constant $c_a$ of the split of $D$ into $d$ and $d'$ multiplies $1-t$. The determinant formula \cite[Lemma~B.2]{AC} is not needed.

\begin{corollary}\label{cor:L}
If $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))<1$, some archimedean place is good for $\bar A$ and $\bar B$, hence regular, and \textup{(L)} holds: $E_h(S)\ge-(C^{(2)}_{\mathrm{reg}}+3C_0+1)\mathcal R-o_B(1)$ for every hub $h$, where $C^{(2)}_{\mathrm{reg}}$ is the constant of \Cref{lem:L} at depths $2S$, that is, with $C_0$ replaced by $2C_0$ in $C_2'$.
\end{corollary}

\begin{proof}
The archimedean weights sum to $1$, so by \Cref{lem:regular}(a) some place lies outside the bad set. \Cref{lem:42} at that place and depths $2S$, where $\lambda(2S)\cdot m\le2C_0\mathcal R$ and $u_v\le1/2$, with \Cref{lem:L} at depths $2S$, gives $E_h((1-u_v)2S)\ge-(C^{(2)}_{\mathrm{reg}}+1+C_0)\mathcal R-o_B(1)$. Since $(1-u_v)2S\ge S$ and $\tilde E$ is coordinatewise nonincreasing, $E_h(S)\ge\tilde E(S)\ge\tilde E((1-u_v)2S)\ge E_h((1-u_v)2S)-2C_0\mathcal R$. $E_h(S)$ is nonincreasing in $h$, so the bound holds at every $h$.
\end{proof}

$E_h(S)$ depends only on the algebraic coefficients, so one such place suffices, and it need not lie over the embedding used later; if it is wanted over the fixed embedding $\delta$ of $F$, the same holds as soon as the discarded weight is below the weight of the places over $\delta$, which is $2/[F:\Q]$, or $1/[F:\Q]$ if $\delta$ is real (\Cref{lem:regular}(c)).

\emph{Monotonicity in $h$.} $E_h(S)$ is nonincreasing in $h$: moving the hub leg of $C_{l,I,n}$, of dimension $d^l$, from $h'$ to $h<h'$ costs at most $(h'-h)l\log d$ by (Ax5). With (L) the limit $E=\lim_hE_h(S)$ exists, and $\Delta_h:=E_h(S)-E_{h+2g}(S)\to0$.

\subsection{The retained inequality and the estimate above \texorpdfstring{$p$}{p}}\label{subsec:atp}
Here $v\mid p$, so $\iota=0$, $c_\Sigma=W(S)\le h+2V$, and \Cref{lem:sums} has no fold cost. Let $Q_v$ be the residue cardinality, $e_v$ the ramification index and $b_v^*=(\log p/e_v)Q_v/(Q_v-1)^2$, the mean of $-\log|x-y|_v$ for a Haar unit $x$ and a fixed unit $y$ (the probabilities of congruence modulo the successive powers of the maximal ideal are $Q_v^{1-j}/(Q_v-1)$). Choose the field at $k$ so that the needed powers of $p$ with these absolute values are available after rounding, and
\[
  b_v^*\max_jM_j\le k^{-3},
\]
which is possible by adding a high radical and taking a normal closure, the finite root orders having been fixed before.

\emph{Unit phases.} Write $x_j=(\rho_j\xi_j)^{M_j}$ with $|\rho_j|_v=e^{-S_j/(qM_j)}$ fixed and $\xi_j$ a unit, and multiply type $\alpha$ by a unit $\zeta_\alpha$ at its tag. Put
\[
  \Phi(\xi,\zeta)=\xi^{Mlm}\sum_{I,n}\rho^{MI}z^n\xi^{MI}\zeta^nC_{l,I,n}=\sum_{e,n}\Phi_{e,n}\xi^e\zeta^n,\qquad e_j=M_j(I_j+lm_j)\in\Z_{\ge0}.
\]
$\Phi(\xi,\zeta)$ is $T_{\mathrm{ev}}(\xi)^{\otimes l}$ multiplied by the unit scalar $\xi^{Mlm}$ and a diagonal unit matrix at the tag site, operations whose inverses also have norm one; so $P(\Phi(\xi,\zeta))=l(u_{v,h}(\xi)+h\log d)$ for all units. For degree ceilings $N=(N_j)$ let $\Phi_N$ be the sum of the terms with $e_j\le N_j$ for all $j$.

\begin{lemma}[the floor bound]\label{lem:floor}
Let $u_v\le1/2$ and $\mu b_v\le\mathcal R$. Fix $C_{\mathrm{fl}}>0$ and put $N_j=\lceil C_1'l\mathcal RM_j/(\lambda S_j)\rceil$ with $C_1'\ge2(C_2+C_{\mathrm{fl}}+3)$. There is $l_0$, depending on $B$, $h$ and the format, such that for $l\ge l_0$ and all units $\xi,\zeta$
\[
  P(\Phi-\Phi_N)-lh\log d\le-l(C_{\mathrm{fl}}+1)\mathcal R,\qquad P(\Phi_N)-lh\log d\le l\max(u_{v,h}(\xi),-C_{\mathrm{fl}}\mathcal R)+(h+2V)\log2 .
\]
\end{lemma}

\begin{proof}
A term outside $\Phi_N$ has $e_j>N_j$ for some $j$; define its shell index $s\ge1$ by $2^{s-1}<\max_je_j/N_j\le2^s$. Then $\lambda S_j(I_j+lm_j)>C_1'l\mathcal R2^{s-1}$ for some $j$, and $(\star\star)$ with $u_v\le1/2$ and $\mu b_v\le\mathcal R$ gives $\tau\le l\mathcal R(C_2+1-C_1'2^{s-2})\le-l(C_{\mathrm{fl}}+2)\mathcal R2^{s-1}$. Shell $s$ has at most $N_0'2^{Js}$ terms, $N_0'=(l+1)^b\prod_j(N_j+1)$. By \Cref{lem:sums} inside each shell and backwards over the shells, with $w=c_\Sigma=W(S)$,
\[
  \exp\bigl((P(\text{partial tail})-lh\log d)/W\bigr)\le\sum_{s\ge1}N_0'2^{Js}\exp(-l(C_{\mathrm{fl}}+2)\mathcal R2^{s-1}/W)\le\exp(-l(C_{\mathrm{fl}}+1)\mathcal R/W)
\]
for $l\ge l_0$, uniformly in the number of shells and in the units; (Ax4) gives the first inequality. For the second, $\Phi_N=\Phi-(\Phi-\Phi_N)$, and \Cref{lem:sums} for two tensors gives $P(\Phi_N)\le\max(P(\Phi),P(\Phi-\Phi_N))+W\log2$.
\end{proof}

So the truncated power is bounded by the weight $\mathrm{Wt}(\xi)=\max(u_{v,h}(\xi),-C_{\mathrm{fl}}\mathcal R)$, which is continuous because $e^P$ is.

\begin{lemma}[weighted Fekete nodes]\label{lem:fekete}
Let $\omega$ be continuous on the units of $K_v$, $N\ge1$ and $c>0$. Choose units $x_0,\dots,x_N$ maximizing $\prod_{i<j}|x_i-x_j|_v\exp(-\sum_i\omega(x_i)/c)$. For a polynomial $f=\sum_{e\le N}f_e\xi^e$ with coefficients in a $K_v$-vector space, $f_e=\sum_ib_{e,i}f(x_i)$ with scalars satisfying $\omega(x_i)+c\log|b_{e,i}|_v\le\int\omega+cNb_v^*$ for all $e,i$.
\end{lemma}

\begin{proof}
The maximum exists by compactness and is positive. $b_{e,i}$ is the coefficient of $\xi^e$ in $\prod_{j\neq i}(\xi-x_j)/\prod_{j\neq i}(x_i-x_j)$; the numerator has integral coefficients, so $|b_{e,i}|\le\prod_{j\neq i}|x_i-x_j|^{-1}$. Replacing $x_i$ by any unit $\xi$ does not increase the maximized quantity, so $\log\prod_{j\neq i}|x_i-x_j|-\omega(x_i)/c\ge\log\prod_{j\neq i}|\xi-x_j|-\omega(\xi)/c$. Integrating over Haar units turns the right side into $-Nb_v^*-\int\omega/c$.
\end{proof}

\begin{lemma}\label{lem:feketeJ}
Let $\omega$ be continuous on the $J$-fold product of the units and $f$ a polynomial of degree at most $N_j$ in $\xi_j$. There are nodes and scalars with $f_e=\sum_\nu b_{e,\nu}f(x_\nu)$, over $\prod_j(N_j+1)$ nodes, and $\omega(x_\nu)+c\log|b_{e,\nu}|_v\le\int\omega+cb_v^*\sum_jN_j$ for all $e,\nu$.
\end{lemma}

\begin{proof}
Apply \Cref{lem:fekete} in $\xi_1$ to the marginal $\omega_1(\xi_1)=\int\omega\,d\xi_2\cdots d\xi_J$; for each node $x_{i_1}$ apply it in $\xi_2$ to $\omega_2(\xi_2)=\int\omega(x_{i_1},\xi_2,\cdot)\,d\xi_3\cdots d\xi_J$, whose mean is $\omega_1(x_{i_1})$; and so on. The $j$-th step gives $\omega_j(x_{i_1\dots i_j})+c\log|b^{(j)}|\le\omega_{j-1}(x_{i_1\dots i_{j-1}})+cN_jb_v^*$. Adding the $J$ inequalities, the intermediate terms cancel; $b_{e,\nu}$ is the product of the $b^{(j)}$.
\end{proof}

\begin{lemma}[extraction]\label{lem:extract}
In the setting of \Cref{lem:floor}, for every $(I^*,n^*)$ with $M_j(I^*_j+lm_j)\le N_j$ for all $j$,
\[
  \frac{P(C_{l,I^*,n^*})+n^*\cdot s-\lambda S\cdot I^*}l-h\log d\le\int\max(u_{v,h}(\xi),-C_{\mathrm{fl}}\mathcal R)\,d\xi+\frac{\mu b_v^*(\sum_jN_j+bl)}l+o_l(1),
\]
with $o_l(1)=(h+2V)(\log2+\log[(l+1)^b\prod_j(N_j+1)])/l$, the integral being over Haar unit phases.
\end{lemma}

\begin{proof}
Apply \Cref{lem:feketeJ} to $(\xi,\zeta)\mapsto\Phi_N(\xi,\zeta)$, with weight $\mathrm{Wt}$ in $\xi$ (constant in $\zeta$), degrees $N_j$ and $l$, and $c=\mu/l$. The coefficient $\Phi_{e^*,n^*}$ is $\sum_\nu b_\nu\Phi_N(x_\nu)$, so by \Cref{lem:sums}, (Ax1) and \Cref{lem:floor}
\[
  P(\Phi_{e^*,n^*})\le lh\log d+l\Bigl[\int\mathrm{Wt}+c\,b_v^*\bigl(\textstyle\sum_jN_j+bl\bigr)\Bigr]+(h+2V)(\log2+\log\#\text{nodes}).
\]
Finally $P(\Phi_{e^*,n^*})=P(C_{l,I^*,n^*})+n^*\cdot s-\lambda S\cdot I^*$ by (Ax1).
\end{proof}

By \Cref{cor:43}(1) a coefficient within $\mathcal R$ of the supremum in \eqref{F41} lies inside the ceilings once $C_1'\ge C_2+C_L+1$, and the middle term divided by $\mathcal R$ is $O(qk^{-3}\sum_j1/S_j)+o_B(1)+O(1/l)$.

\begin{proposition}\label{prop:P}
Assume the format and \textup{(L)}, let $\Sigma$ be the set of places over $\infty$, $2$ and $p$, $g=q\sqrt r$, and $C_{\mathrm{fl}}\ge\max(C_L,C_2)+1$. Then
\[
  \sum_{v\mid p}n_v\,\mathbb E\int\min\bigl(1,|u_{v,h}(\xi)-E_h(S)|/\mathcal R\bigr)d\xi\le C_5\Bigl(\mathsf E(q)+q/k+qk^{-3}\sum_j1/S_j\Bigr)+4\Delta_h/\mathcal R+o_B(1).
\]
Letting $h\to\infty$ gives the estimate of \Cref{thm:row}(ii) with the deterministic value $E$.
\end{proposition}

\begin{proof}
\emph{Step 1, the retained inequality.} Take $l$ large and $(I,n)$ with $G_l(I,n;S)$ at hub $h+2g$ at least $l(E_{h+2g}(S)-o_l(1))$, and put $C=C_{l,I,n}$. Let $\mathsf B_w(C)$ be the right side of (N) and $\mathrm{Def}_w=H(C;h)+\mu\mathsf B_w(C)-P_w(C;h)$, which is $\ge0$ by (Ax6) and (N). \Cref{lem:retained}, applied to $C$ with hub dimension $d^l$ and $L=\max(l\log d,\sum_i\log(\text{site dimensions}))$, gives
\begin{equation}\label{F44}
  \sum_{v\in\Sigma}n_v\bigl(\mathbb EP_v(C;h)-H(C;h)\bigr)+\mu\sum_{v\notin\Sigma}n_v\log F_v(C)\ge\mu L/2-w_\Sigma\bigl(\mathsf M+2g(L-l\log d)\bigr)-\mu^2(\log2)L/(2g),
\end{equation}
with $\mathsf M=H(C;h)+2gl\log d-H(C;h+2g)$ and $w_\Sigma\le3$. So
\[
  \sum_{w\in\Sigma}n_w\mathbb E[\mathrm{Def}_w]\le\mu\sum_wn_w\mathsf B_w(C)-\mu L/2+w_\Sigma(\mathsf M+2g(L-l\log d))+\mu^2(\log2)L/(2g).
\]
(i) The archimedean part $l(\log d)/2$ of $\sum n_w\mathsf B_w$ cancels against $L/2\ge l(\log d)/2$. (ii) $\mu l\sum n_wb_w\le l\mathcal R\mathsf E(q)$. (iii) $\mu\sum_j\sum_wn_w(a_{jw}+\iota_w)(I_j+lm_j)\le\mathsf E(q)\lambda S\cdot(I+lm)\le\mathsf E(q)l(C_2+C_L+1)\mathcal R$ by \Cref{cor:43}(1). (iv) $\mu lc_k=l\cdot o_B(1)$. (v) $\mathsf M\le l(\Delta_h+o_l(1))$ by the definitions of $E_h$ and $E_{h+2g}$. (vi) $0\le L-l\log d\le C'l$ (proof of (M)), so $2g(L-l\log d)\le2C'lq\sqrt r$, which is $l\mathcal R\cdot O(q/k)$. (vii) $\mu^2L/(2g)\le q^2\lambda^2l(\log d+C')/(2q\sqrt r)$, which is $l\mathcal R\cdot O(q/k)$ by \eqref{F39}. Hence
\begin{equation}\label{F45}
  \sum_{w\in\Sigma}n_w\mathbb E[\mathrm{Def}_w]/(l\mathcal R)\le C(\mathsf E(q)+q/k)+3\Delta_h/\mathcal R+o_B(1)+o_l(1).
\end{equation}
The sum of $\mu n_w\log F_w$ over $w\notin\Sigma$ was bounded by the sum of $\mu n_w\mathsf B_w$.

\emph{Step 2, a good place $v\mid p$} ($u_v\le1/2$, $\mu b_v\le\mathcal R$). Put $\mathrm{Wt}_v=\max(u_{v,h},-C_{\mathrm{fl}}\mathcal R)$. By \Cref{lem:42} and \Cref{cor:43}(2), $\mathrm{Wt}_v\le E_h(S)+\eta_v$ with $\eta_v=C_4(\mu b_v+u_v\mathcal R)+o_B(1)$; here $-C_{\mathrm{fl}}\mathcal R\le E_h(S)$. By \Cref{lem:extract}, with $\kappa_v=\mu b_v^*(\sum_jN_j+bl)/l$,
\[
  \bigl(P_v(C)+n\cdot s-\lambda S\cdot I\bigr)/l-h\log d\le\int\mathrm{Wt}_v\,d\xi+\kappa_v+o_l(1).
\]
The left side equals $G_l/l+\mu\mathsf B_v(C)/l-\mathrm{Def}_v/l\ge E_{h+2g}(S)-o_l(1)-\mathrm{Def}_v/l$, by the monotonicity in $h$. So $\int(E_h(S)+\eta_v-\mathrm{Wt}_v)\,d\xi\le\eta_v+\Delta_h+\mathrm{Def}_v/l+\kappa_v+o_l(1)$ with a nonnegative integrand, and $\int|\mathrm{Wt}_v-E_h(S)|\,d\xi\le2\eta_v+\Delta_h+\mathrm{Def}_v/l+\kappa_v+o_l(1)$.

\emph{Step 3, sum.} Take expectations, multiply by $n_v$, sum over the good $v\mid p$ and divide by $\mathcal R$. The terms are bounded by $\sum n_v\eta_v/\mathcal R\le C_4\mathsf E(q)+o_B(1)$, $\sum_{v\mid p}n_v\kappa_v/\mathcal R=O(qk^{-3}\sum_j1/S_j)+o_B(1)$, $\Delta_h/\mathcal R$, and \eqref{F45}. The places with $u_v>1/2$ or $\mu b_v>\mathcal R$ have total weight at most $2\mathsf E(q)$ by Markov's inequality, and the capped integrand is at most $1$ there. Let $l\to\infty$.

\emph{Step 4, the floor.} Since $E_h(S)\le C_2\mathcal R$ and $C_{\mathrm{fl}}\ge C_2+1$, a phase with $u_{v,h}(\xi)<-C_{\mathrm{fl}}\mathcal R$ has both $|u_{v,h}-E_h|\ge\mathcal R$ and $|\mathrm{Wt}_v-E_h|\ge\mathcal R$; so the two capped integrands agree for every $\xi$.
\end{proof}

A fixed lower discrepancy on the actual list is therefore detected even when a smaller value elsewhere is below the floor.

\subsection{Additivity at fixed hub}\label{subsec:additivity}
Fix the format, including $B$ and $h$, and a finite place $v_0$ of $K$. For $\theta>0$ take the rules at $v_0$ with parameter $\theta$ (\Cref{lem:rescale}), evaluate at $x^{(\theta)}$ with $\theta\log|x^{(\theta)}_j|_{v_0}=-\lambda S_j$ and at scalars with $\theta\log|z^{(\theta)}_\alpha|_{v_0}=s_\alpha$, up to rounding by $O(\theta)$, with independent Haar unit phases on the finest roots, and put $U_\theta=P_{v_0,\theta}(T^{(\theta)}_{\mathrm{ev}})-h\log d$. A bound written $O_{\mathrm{fix}}$ may depend on the format, $B$, $h$, $d$ and the series, but not on $\theta$ or $l$.

\begin{proposition}\label{prop:D}
Assume the series is not identically zero and $\sum_wn_wb_w<\infty$, $\sum_wn_wa_{jw}<\infty$. Then $U_\theta\to E_h(S)$ in probability as $\theta\to0$, jointly in the functional and the phases.
\end{proposition}

\begin{proof}
$E_h(S)$ is finite, as in \Cref{lem:42}. By $(\star\star)$ without local terms, a pair with $G_l(I,n;S')\ge l(E_h(S')-1)$, $S/2\le S'\le S$, has
\[
  \lambda S\cdot(I+lm)\le O_{\mathrm{fix}}(l). \tag{D1}
\]
\emph{Upper bound for every draw.} Here $u_{v_0}=q_\theta\sum_ja_{jv_0}/S_j=O_{\mathrm{fix}}(\theta)$ with $q_\theta=\theta/\lambda$. \Cref{lem:42} gives $U_\theta\le E_h((1-u_{v_0})S)+\theta b_{v_0}+C_0u_{v_0}\mathcal R+O(\theta)$. By (D1), $G_l(I,n;(1-u)S)\le G_l(I,n;S)+u\,O_{\mathrm{fix}}(l)$ on the near-maximal pairs, so $E_h((1-u)S)\le E_h(S)+O_{\mathrm{fix}}(u)$. Hence $U_\theta\le E_h(S)+c_1\theta$ for every draw and all phases. \hfill (D2)

\emph{Lower bound in mean.} Fix $\epsilon>0$, take $l$ large and $(I,n)$ with $G_l(I,n;S)\ge l(E_h(S)-\epsilon)$, $C=C_{l,I,n}\neq0$. By (Ax6) at parameter $\theta$ at every place, the shortfalls $H+\theta\log F_w-\mathbb EP_{w,\theta}$ are nonnegative with weighted sum at most $\theta\sum_wn_w\log F_w(C)$; keeping only the one at $v_0$, $\mathbb EP_{v_0,\theta}(C)\ge H(C)-(\theta/n_{v_0})\sum_{w\neq v_0}n_w\log^+F_w(C)\ge H(C)-\theta O_{\mathrm{fix}}(l)$, by (N), (D1) and the hypothesis. Apply \Cref{lem:extract} at $v_0$ with parameter $\theta$, a floor $F$ with $-F<E_h(S)-1$ and ceilings $N_j=O_{\mathrm{fix}}(l)$ containing $(I,n)$ by (D1): for every draw,
\[
  \bigl(P_{v_0,\theta}(C)+n\cdot s-\lambda S\cdot I\bigr)/l-h\log d\le\int\max(U_\theta(\xi),-F)\,d\xi+\theta b_{v_0}^*O_{\mathrm{fix}}(1)+O(\theta)+o_l(1).
\]
Taking expectations and letting $l\to\infty$, $E_h(S)-\epsilon-c_2\theta\le\mathbb E[\max(U_\theta,-F)]$. \hfill (D3)

\emph{Conclusion.} By (D2) the variable $D_\theta=E_h(S)+c_1\theta-\max(U_\theta,-F)$ is nonnegative for small $\theta$, and by (D3) its mean is at most $\epsilon+(c_1+c_2)\theta$. So $\max(U_\theta,-F)\to E_h(S)$ in probability, and since $E_h(S)>-F+1$, $U_\theta=\max(U_\theta,-F)$ on the event $\max(U_\theta,-F)>E_h(S)-1$.
\end{proof}

\begin{corollary}\label{cor:D}
For two lists of this format evaluated at the same arguments, with separate types, and for their tensor product, $E_h^{(1\otimes2)}(S)=E_h^{(1)}(S)+E_h^{(2)}(S)$; the same holds for any finite list and for the product over a finite set of root rotations.
\end{corollary}

\begin{proof}
On the same functional and phases, $U^{(1\otimes2)}_\theta=U^{(1)}_\theta+U^{(2)}_\theta$ pointwise, by (Ax1) and additivity of $h\log d$. The three sequences converge in probability to the three constants (\Cref{prop:D}), and limits in probability are unique. A rotation of a root by a root of unity in $K$ preserves the Haar law of the phases, so each rotated list has the same $E_h$.
\end{proof}

The auxiliary place carries no period: it proves an identity between quantities defined from $H$ alone. The hypothesis of finite weighted sums is \eqref{F40} with $\mathsf E(q)$ finite, as in \eqref{F46}.

\subsection{Root rotations at infinity}\label{subsec:rotations}
Here $v\mid\infty$, $q=1$, $\mu=\lambda$, and the phases are uniform angles on the finest roots $y_j$, $x_j=y_j^{M_j}$. ``Outer'' means depths $S$ and ``inner'' depths $S+1$.

\begin{lemma}\label{lem:Binf}
The first inequality of \Cref{lem:floor} holds at $v\mid\infty$ with the centring $l(h+\lambda/2)\log d$: for ceilings $N_j=\lceil C_1'l\mathcal RM_j/(\lambda S_j)\rceil$ with $C_1'\ge2(C_2+C_{\mathrm{fl}}+4)$, the sum of the terms with $e_j\ge N_j$ for some $j$ has $P-l(h+\lambda/2)\log d\le-l(C_{\mathrm{fl}}+1)\mathcal R$ for $l\ge l_0$.
\end{lemma}

\begin{proof}
As for \Cref{lem:floor}, with $(\star\star)$ including $\iota\mu c_k=o_B(1)\le\mathcal R$, and \Cref{lem:sums} with its fold constant $\kappa_0$ and exponent $c_\Sigma/w$, both fixed.
\end{proof}

\begin{lemma}[Fourier extraction]\label{lem:Cinf}
Let $\hat u$ be the supremum of $u_{v,h}$ over the inner torus. For $(I^*,n^*)$ with $M_j(I^*_j+lm_j)<N_j$ for all $j$ (by \Cref{cor:43}(1) this holds for every coefficient within $\mathcal R$ of the supremum in \eqref{F41}, since $C_1'>C_2+C_L+1$),
\[
  \frac{P(C_{l,I^*,n^*})+n^*\cdot s-\lambda S\cdot I^*}l-(h+\lambda/2)\log d\le\max(\hat u,-(C_{\mathrm{fl}}+1)\mathcal R)+\lambda\sum_jI^*_j/l+o_l(1).
\]
\end{lemma}

\begin{proof}
Evaluate on the inner torus at the $N_j$-th roots of unity in $\xi_j$ and the $(l+1)$-th roots of unity in each $\zeta_\alpha$. The discrete Fourier sum with the character of $(e^*,n^*)$ is $\Phi^{\mathrm{in}}_{e^*,n^*}$ plus the aliases, the coefficients with $e=e^*+(N_jt_j)_j$, $t\ge0$, $t\neq0$, $n=n^*$. The node average has $P$ at most the maximum over the nodes plus $c_\Sigma\log(\#\text{nodes})$, since the weights have modulus at most $1$, and at each node $P(\Phi^{\mathrm{in}})=l(u_{v,h}+(h+\lambda/2)\log d)\le l(\hat u+(h+\lambda/2)\log d)$. The alias sum is bounded by \Cref{lem:Binf}. Combine by \Cref{lem:sums}, and note $P(\Phi^{\mathrm{in}}_{e^*,n^*})=P(C)+n^*\cdot s-\lambda(S+1)\cdot I^*$.
\end{proof}

\begin{proposition}\label{prop:Pinf}
Assume the format and \textup{(L)}, and let $v\mid\infty$ with $u_v\le1/2$, $\lambda b_v\le\mathcal R$. Let $N=\prod_jM_j$ and $\kappa_*=((1-e^{-1})/(1+e^{-1}))^J$. Then
\[
  \int\min\bigl(1,|u_{v,h}(\theta)-E_h(S)|/\mathcal R\bigr)d\theta\le C_6\kappa_*^{-1}\Bigl[\eta_v/\mathcal R+\Delta_h/\mathcal R+\mathrm{Def}^{\mathrm{rot}}_v/(lN\mathcal R)+\sum_j1/S_j\Bigr]+o_l(1),
\]
over the outer torus, where $\mathrm{Def}^{\mathrm{rot}}_v$ is the deficit of Step~1 of \Cref{prop:P} for a near-maximal coefficient of the $l$-th power of the rotation product. Taking expectations, summing over $v\mid\infty$ with the weights $n_v$ and using \eqref{F45} for the rotation product gives, on the good places, a capped mean discrepancy $O(\mathsf E(1)+1/k)+O(\Delta_h/\mathcal R)+o_B(1)$.
\end{proposition}

\begin{proof}
\emph{Step 1, the rotation product.} Let $T^{\mathrm{rot}}(y)=\bigotimes_\omega T_{\mathrm{ev}}(\omega y)$ over the $N$ tuples $\omega$ of $M_j$-th roots of unity. A rotation multiplies each coefficient by a root of unity, so \eqref{F40} is unchanged, and (M), (N), (T) and \Cref{cor:43}(1), which use only \eqref{F40} and the count of compositions, hold for powers of $T^{\mathrm{rot}}$ with the same constants per slot ($lN$ slots). By \Cref{cor:D}, $E_h$ of $T^{\mathrm{rot}}$ is $NE_h(S)$ at every hub. So \Cref{lem:Cinf} and Step~1 of \Cref{prop:P} apply to $T^{\mathrm{rot}}$ with all quantities divided by $N$. Put $\tilde U(x)=N^{-1}\sum_\omega u_{v,h}(\omega y)$, a function of $x$ only, and $\hat u^{\mathrm{rot}}$ its supremum over the inner torus. For a near-maximal coefficient at hub $h+2g$, as in Step~2 of \Cref{prop:P},
\[
  \max(\hat u^{\mathrm{rot}},-(C_{\mathrm{fl}}+1)\mathcal R)\ge E_{h+2g}(S)-\mathrm{Def}^{\mathrm{rot}}_v/(lN)-C\mathcal R\sum_j1/S_j-o_l(1), \tag{I1}
\]
the term $\lambda\sum_jI^*_j/(lN)$ being bounded by \Cref{cor:43}(1).

\emph{Step 2, upper bound.} By \Cref{lem:42} and \Cref{cor:43}(2) for each rotated copy on the outer torus, $\tilde U\le E_h(S)+\eta_v$ there.

\emph{Step 3, Poisson.} The family $y\mapsto(\prod_jy_j^{M_jNm_j})T^{\mathrm{rot}}(y)$ is a convergent power series in $y$ on the closed outer polydisc, so by the plurisubharmonicity in (Ax4) the function $V=\tilde U+\lambda\sum_jm_j\log|x_j|$ is plurisubharmonic in $y$; it is invariant under the rotations, hence a plurisubharmonic function of $x$. For a point $x_{\mathrm{in}}$ of the inner torus the iterated Poisson inequality gives $V(x_{\mathrm{in}})\le\int KV\,d\theta$ over the outer torus with a kernel $K\ge\kappa_*$ of mass one, since each radius ratio is $e^{-1}$. With $\Theta=E_h(S)+\eta_v-\lambda S\cdot m$, an upper bound for $V$ on the outer torus, $\Theta-V(x_{\mathrm{in}})\ge\kappa_*\int(\Theta-V)\,d\theta=\kappa_*\int(E_h(S)+\eta_v-u_{v,h})\,d\theta$, since $\tilde U$ and $u_{v,h}$ have the same mean over the outer torus. Choose $x_{\mathrm{in}}$ with $\tilde U(x_{\mathrm{in}})=\hat u^{\mathrm{rot}}$.

\emph{Step 4.} If $\hat u^{\mathrm{rot}}\ge-(C_{\mathrm{fl}}+1)\mathcal R$, (I1) gives $E_h(S)-\hat u^{\mathrm{rot}}\le\Delta_h+\mathrm{Def}^{\mathrm{rot}}_v/(lN)+C\mathcal R\sum_j1/S_j+o_l(1)$, and with $\lambda\sum_jm_j\le C_0\mathcal R/S_{\min}$,
\begin{align*}
  \int|u_{v,h}-E_h(S)|\,d\theta&\le\int(E_h(S)+\eta_v-u_{v,h})\,d\theta+\eta_v\\
  &\le\kappa_*^{-1}\bigl[\eta_v+\Delta_h+\mathrm{Def}^{\mathrm{rot}}_v/(lN)+C'\mathcal R\textstyle\sum_j1/S_j+o_l(1)\bigr]+\eta_v.
\end{align*}
If $\hat u^{\mathrm{rot}}<-(C_{\mathrm{fl}}+1)\mathcal R$, (I1) and $E_{h+2g}(S)\ge-C_L\mathcal R$ give $\mathrm{Def}^{\mathrm{rot}}_v/(lN)\ge\mathcal R-C\mathcal R\sum_j1/S_j-o_l(1)$, and the capped integrand is at most $1$.
\end{proof}

Averaging over the rotations replaces the radius ratio $e^{-1/M_j}$ of the root variable, whose Poisson kernel is not bounded below uniformly in $M_j$, by the ratio $e^{-1}$ of $x_j$.

\subsection{Proof of the row assertion}\label{subsec:rowproof}
\begin{proof}[Proof of \Cref{thm:row}]
By hypothesis $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))<1$. By \Cref{cor:L}, (L) holds, so $E=\lim_hE_h(S)$ exists. Part (ii) is \Cref{prop:P} with $h\to\infty$. For part (i), let $\mathcal G$ be the set of archimedean places good for $\bar A$ and $\bar B$; they are good for the list and regular (\Cref{lem:regular}(b)). On $\mathcal G$, \Cref{prop:Pinf} with \eqref{F45} gives the capped mean discrepancy $O(\mathsf E(1)+1/k)+O(\Delta_h/\mathcal R)+o_B(1)$; the global quantity $\mathsf E(1)$ enters through \eqref{F45}, whose right side is the place-sum over all places, and $\mathsf E_A(1)\le\mathsf E_{\bar A}(1)$. On the other places the capped integrand is at most $1$, and their weight is at most $(C'/u_0)(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))$ by \Cref{lem:regular}(a). Let $l\to\infty$, $h\to\infty$ and $B\to\infty$. For the conditional statement over $\delta$, $\sum_{v\mid\delta}(n_v/w(\Sigma_\delta))X_v\le[F:\Q]\sum_{v\mid\infty}n_vX_v$ for $X_v\ge0$, by \Cref{lem:regular}(c).
\end{proof}
\section{Realizing the positive rows}\label{sec:realize}

This section realizes the positive rows of \eqref{F38} on the actual systems and proves the coefficient estimate \eqref{F46}, the trace bound \eqref{F50} at $p$, and the identification \eqref{F51}--\eqref{F52} of the comparison received.

\subsection{The carrier, charts and orderings}\label{subsec:carrier}
Use $\ell=2$ (the route at $p=7$). Use the lattice of each pure geometric system, its dual if needed, and products with the tensor lattice before taking image lattices; for a rational primitive projector with a fixed denominator use an image or intersection lattice and keep the kernel; enlarge the band by a fixed number of digits before projecting where a fixed index occurs. Choose all formal data over one fixed number field $F$ before taking levels; its degree may depend on $D$. Enlarge $F$ to contain the rational presentations, the tips, the cycle classes and their fields of definition, the algebraic path vertices, the smoothing base points, $\omega$ and the fixed digit characters; one may include $\sqrt2$, $\sqrt5$, $i$ and $\zeta_5$. At each $k$ use a level $\ell^\nu$, $\nu=O_D(1+\log k)$, covering the required bands, and a normal field $K_k$ as in \S\ref{subsec:format}; it may contain arbitrarily many algebraic points of the finite orderings.

For a motion take the last pure products of \S\S\ref{subsec:raw}--\ref{subsec:copies} before the incidences. Each is a polarized weight-zero integral variation over a product of regular parameter opens, each factor with its own $w$, ordinary parameter where needed, and auxiliary hyperplane or Kummer parameter, all kept independent before substituting \eqref{F32}--\eqref{F35}. In the $w$-family start at $w=1$ over a fixed ordinary point $o$ with zero displacement and the cycle of \S\ref{subsec:smoothing}, allowing separate private loops on each factor at this start. For the public motions of a factor move $1$ to the required $w$ over $o$, move $o$ to $T$ at zero displacement and that $w$, then move the ordinary auxiliary coordinates to their endpoints, carrying the other factors constantly on each line. A Kummer factor may start at an ordinary fixed point different from its zero-displacement tip, with a fixed regular intermediate point if needed, and the same determination is used at a shared vertex. Powers of a tensor use independent geometric slots, with the same parameter values wherever specified.

All base points with prescribed transverse derivatives in \S\ref{subsec:smoothing} have ordinary neighbourhoods. After shrinking away from the listed tips use polynomial denominators invertible there; at $w=0$ invert $w$ and take the discriminant and chart denominators with the common powers of $w$ removed, whose leading coefficients are units near the tips and at $o$, by smoothness for small $w\neq0$. The full open may be taken principal in an affine space of the independent parameters. At intermediate vertices choose the ordinary point generic and distinct from the approached values. On each complex line the number of punctures is bounded independently of $k$; insert finitely many harmless punctures to make the line hyperbolic. All endpoints have separated regular disks of radii at least $\exp(-Ck)$. The high-degree substitutions are made at the endpoints of these lines.

On a finite ordering cover with right action write $\lambda_0g$ for a reordered frame and $\tau(g)=g^{-t}$ for the dual permutation on the letters, including two real copies and repetitions. Use a matrix $F_0$ on the cover with
\begin{equation}\label{eq:F0equiv}
  F_0(\lambda_0g)=\tau(g^{-1})F_0(\lambda_0).
\end{equation}
On a product take the tensor action and the resulting permutation of the repeated strings; its acting finite group at fixed $k$ does not depend on $B,n_r$. The matrix and its inverse can be chosen regular on the torsor after adding a fixed passive multiplicity: on one orbit the descended permutation bundle is projective over a localization of a polynomial ring, has a free trivial summand by averaging, and its complement is stably free (extend a finite presentation over the polynomial ring, take a finite free resolution and localize; short exact sequences split successively); adding $m$ trivial lines frees the complement, and a common passive multiplicity frees every block, with finitely many transitive sets. Use separate frames from a finite list of blocks on the orbit decomposition. The norms of $F_0$ and $F_0^{-1}$ on compact regular sets and the orders at excluded divisors may depend on $k$ but not on $B,n_r$, and the passive multiplicity has $\lambda^2$ times log size tending to zero.

Use absolute Taylor modes on each public motion, with $\lambda D_c\in[\rho\sqrt r,2\rho\sqrt r]$ for a fixed small $\rho>0$, and the fixed doubling for private loops. Formula \eqref{F37} has inverse with the endpoints reversed, and respects changes of ordering by the two constant dual permutations on the left and the inverse on the right, on every mode; so internal changes cancel on chains.

\subsection{Uniform coefficient estimates for the full motions}\label{subsec:coeffest}
Constants may depend on the ordinary systems, $D$, the fixed depths and the fixed preparation accuracy, but not on $B$ or $n_r$. Use
\[
  S_w=C_wk,\qquad S_{w_s}=k^b,\qquad S_u=S_v=k^\sigma,\qquad S_T=c_*k^a\ (\text{arc only}),
\]
with the exponents of \S\ref{subsec:scales}; bounded relative changes of the depths preserving the strict comparisons are allowed. Physical roots are used only for the punctures.

First take a basic finite ordering system in independent variables. All representations used on its lattice are formed before repetition, and the orders of their finite images divide products of orders of fixed-size matrix groups modulo $\ell^\nu$; the residual image modulo $\ell$ has bounded size. Near a centre in characteristic zero split its cover after a fixed residual root in the one punctured variable $w$, by normalization after killing the inertia and purity; at a regular centre no root is needed. On passing to local absolute values the cover splits on geometric polydiscs about the centre with logarithmic losses of finite sum: at all but finitely many primes the étale chart equations, their inverses and inverse Jacobians are integral with étale reduction, so the implicit expansions converge inside the open unit polydisc, and at the other places use fixed positive radii.

For the deeper levels, at a finite place base change to a completed algebraic closure, work on closed polydiscs with radii in the value group, and use the coordinate algebra of a closed polydisc with the puncture coordinate inverted. Use a central series of the congruence kernel with steps of order $\ell$, after restricting over the residual splitting; there are $O_D(1+\nu)$ steps. If the image at one stage factors through a cyclic power cover of the puncture, the next image is an extension of a cyclic group by a central cyclic group, hence abelian, and every character of order $\ell^j$ is represented by an $\ell^j$-th root of a unit of the algebra (Kummer theory with zero Picard group: the Tate algebra is factorial by Weierstrass preparation, and so is its localization). Its units after inverting $w$ are $cw^m(1+f)$ with $\|f\|<1$ and $f$ without constant term. Shrinking the radii by $|\ell|^{j+2}$ splits the principal-unit root by the binomial expansion; at primes other than $\ell$ there is no loss. After all steps the logarithmic loss is $O_D((1+\nu)^2)$ at $\ell$ and zero at the other finite places beyond the residual costs. Apply this separately to each one-puncture system before pulling back products. At infinity the polydisc minus one coordinate divisor already has cyclic fundamental group.

Each function in a finite matrix block or its inverse is integral over the base open; after multiplication by a fixed-level power of the puncture it is integral over a neighbourhood of the centre, and after splitting it extends there by normality. Its norm and the norm of the inverse have local constant bounds with summed log-positive costs $C_k$ independent of repetition, and outside a finite set at this $k$ the equations can be taken integral. Since $F_0^{-1}$ is also regular on the torsor, the same argument applies verbatim to it. Equivariance and the finite list of block frames make these estimates uniform in multiplicity.

Take divided Taylor derivatives in independent variables first. At a regular coordinate the $i$-th derivative of $X^j$ divided by $i!$ is $\binom jiX^{j-i}$ or zero; at a puncture the coefficient on $w^{h/M}$ is $\binom{h/M}i$ with new exponent $h/M-i$. At a prime not dividing $M$ the binomial is integral; at a prime dividing $M$ use the denominator $M^ii!$, with summed logarithmic cost at most $i(\log M+\sum_{l\mid M}\log l/(l-1))$; the same bounds hold for $\binom{-h/M}i$. At infinity use Cauchy estimates on a smaller fixed radius, or the bound $2^{O(i+1+|h|/M)}$. Taylor translation coefficients $\binom ji(z_1-z_0)^{j-i}$, $0\le i\le j<D_c$, have bounded centres and no growing pole. This gives before substitution a summed slope $O_D((1+\nu)^2)$ per physical order and a summed intercept $C_k+O_D(D_c(1+\nu)^2+\log(2D_c))$ for a fixed number of motions, in both orientations; operator norms at infinity cost at most a fixed power of the mode count, so only its logarithm is charged.

Now use \eqref{F32}--\eqref{F35}. A shifted ordinary coordinate replaced by $Y$ has a factor $u$, and every order of a shifted Kummer coordinate brings at least that order in $v$ or $w_s$. Use \eqref{F15} only per actual $T$-order; on the common chart the correction \eqref{F13} has disappeared as a function of the fast variables. So for the matrices with their inverses, and the fixed number of sums, products and restrictions described, one may take
\begin{equation}\label{F46}
\begin{gathered}
  m_w,m_{w_s}\le C_k+O_D(D_c),\quad \text{all other }m_i=0;\qquad \sum_vn_vb_v\le C_k+O_D(D_c(1+\nu)^2+\log(2D_c));\\
  \sum_vn_va_{iv}\le O_D\bigl((1+\nu)^2+1_{i=v_{\mathrm{fast}}}k^{1000\varepsilon_0}+1_{i=T}\log^2(2k)\bigr),
\end{gathered}
\end{equation}
where $v_{\mathrm{fast}}$ is the displacement $v$ of \eqref{F33}. Convolution of fractional orders costs $O_k(1)$ per fixed factor plus a fixed constant per unit of physical order, as in \Cref{lem:MNT}(N). With $\lambda D_c/\mathcal R=O(1/k)$ and $B\to\infty$ first, \eqref{F40} and \eqref{F46} give at the common tips, including $p$ with $q=k^a$, errors
\[
  O_D\bigl(k^{a-b}(1+\log k)^2+k^{a-\sigma+1000\varepsilon_0}\bigr)+o_B(1),
\]
and at infinity on the arc an additional $O_D(k^{-a}(1+\log k)^2)$. The same series estimates give the unscored operator and inverse bounds on the larger and smaller regular complex tori, since summing the shifted positive orders on radii strictly inside convergence costs $O_k(1)$, and the negative orders have the budget in \eqref{F40}.

\subsection{Admissibility of the lists}\label{subsec:admissible}
For series $X,Y$ with local constants $(b^X,a^X,m^X)$ and $(b^Y,a^Y,m^Y)$:
\begin{enumerate}[label=(O\arabic*)]
\item $XY$ has pole orders $m^X+m^Y$ and local constants $b_v=b^X_v+b^Y_v+\iota_v\sum_j\log M_j$, $a_{jv}=\max(a^X_{jv},a^Y_{jv})+\iota_v$: each term of $(XY)_I=\sum_{I'+I''=I}X_{I'}Y_{I''}$ is bounded by $b^X_v+b^Y_v+\sum_j\max(a^X_{jv},a^Y_{jv})(I_j+m^X_j+m^Y_j)$; at a finite place the sum is bounded by its largest term, and at an archimedean place the number of terms is $\prod_j(M_j(I_j+m^X_j+m^Y_j)+1)$, with $N+1\le Me^{N/M}$.
\item $X\otimes Y$ has the constants of (O1), since $(X\otimes Y)_I=\sum_{I'+I''=I}X_{I'}\otimes Y_{I''}$ and $\|P\otimes Q\|=\|P\|\|Q\|$ at every place.
\item A block diagonal series whose blocks have constants $(b,a,m)$ has those constants; for blocks of finitely many types take the maximum, and a direct sum of blocks of one type counts as one leaf of that type.
\item A constant matrix $c$ over $K$ has $b_v=\log^+\|c\|_v$, $a=m=0$; a monomial unit matrix and its inverse have $b_v=0$; an elementary integral operation $1+N$ ($N$ a partial permutation matrix, $N^2=0$) and its inverse have $b_v=\iota_v\log2$.
\item $(XY)^{-1}=Y^{-1}X^{-1}$, $(X\otimes Y)^{-1}=X^{-1}\otimes Y^{-1}$, $(\bigoplus X^{(i)})^{-1}=\bigoplus(X^{(i)})^{-1}$ when the inverses exist.
\end{enumerate}
So $\mathsf E_{XY}(1)\le\mathsf E_X(1)+\mathsf E_Y(1)+\lambda\sum_j\log M_j/\mathcal R$, the last term being $o_B(1)$.

\begin{lemma}[closure]\label{lem:closure}
Let $\mathfrak G$ be a set of square series closed under inversion, each member with local constants satisfying $\mathsf E_G(1)\le\epsilon$ and $\lambda\sum_jS_jm_j(G)\le C_1\mathcal R$. Let $\bar A$ be built from members of $\mathfrak G$ by a tree of at most $\mathfrak n$ operations \textup{(O1)--(O3)}, a direct sum over $t$ block types counting as $t-1$ operations, together with multiplications by monomial unit matrices and elementary integral operations. Then $\bar A$ has a two-sided inverse $\bar B$, built from the inverses by the mirrored tree, and both carry local constants with $\mathsf E(1)\le(\mathfrak n+1)\epsilon+o_B(1)$ and $\lambda\sum_jS_jm_j\le(\mathfrak n+1)C_1\mathcal R$.
\end{lemma}

\begin{proof}
Induct on the tree with (O1)--(O5): a tree with $\mathfrak n$ operations has at most $\mathfrak n+1$ leaves, $\mathsf E(1)$ and the pole budgets add over the leaves, and each product or elementary operation adds $o_B(1)$.
\end{proof}

The generators of the completed squares of \S\ref{subsec:counts}, with their inverses, are: (G1) a frame block $F_0$ on the finite torsor, with inverse $F_0^{-1}$ regular on the same torsor (\S\ref{subsec:carrier}); (G2) truncated multiplication $M_z(F)$ on $D_c$ (or $2D_c$) modes, with inverse $M_z(F^{-1})$, since $M_z(FG)=M_z(F)M_z(G)$: the coefficient of order $n<D_c$ of $FG$ is $\sum_{i\le n}F_iG_{n-i}$; (G3) the change of centre $\mathrm{Tr}_c$, with inverse $\mathrm{Tr}_{-c}$; (G4) the public motion \eqref{F37}, with inverse $U^{-1}=M_{z_0}(F)\mathrm{Tr}_{z_0-z_1}M_{z_1}(F^{-1})$, the motion with the endpoints exchanged; (G5) the substituted endpoint values \eqref{F32}--\eqref{F35} and the scalar data \eqref{F18}, with the same data in the reversed motion; (G6) the private word \eqref{F57}, a constant, with inverse by reversed shears, using $A$ and $B$ but never $A^{-1}$ or $B^{-1}$; (G7) label permutations and the pairing phase (monomial unit matrices); (G8) the row operation of a join or a meet (elementary integral); (G9) origin tags of a direct sum and the index of a mean over $\Gamma$ (a relabelling). The estimate \eqref{F46} holds for (G1)--(G5) and their inverses by \S\ref{subsec:coeffest}, for (G6) at the fixed private vertices by the same argument (\S\ref{subsec:transportbound}), and (G7)--(G9) are (O4). Completions are as follows: a leaf is an identity; for a join or a meet the completion is (G8) composed with $\bar A_X\oplus\bar A_Y$; for a product it is $\bar A_X\otimes\bar A_Y$ with rows reordered by a permutation; clips and mesh fractions are iterated joins and meets of shifted copies; a mean over $\Gamma$ is a direct sum of permuted copies; a public motion appended to the output is a left factor $\operatorname{diag}(1,U,1)$; the joined list of \eqref{F38} consists of the equation rows and summed output rows of (G8) composed with $\bar A_A\oplus\bar A_B$, the list $(C_A,D_A)$ of rows of $\bar A_A$, and the list $C_B$, padded by $d$ origin inputs with identity equations, of rows of $\bar A_B\oplus1_d$.

\begin{proposition}\label{prop:admissible}
Let $\mathfrak L$ be a finite ordinary list of columns to which the construction applies and for which \S\ref{subsec:coeffest} gives \eqref{F46}. Fix $D$ and a finite accuracy menu. Then every list of \eqref{F38}, in both signs, built in \S\ref{sec:letters} from $\mathfrak L$ is $d$ of the rows of a completed square $\bar A$ of size at most $Cd$ with two-sided inverse $\bar B$ in the ring of series; $\bar A$ and $\bar B$ are composites of the generators by at most $\mathfrak n$ operations, $\mathfrak n$ depending on $\mathfrak L$, $D$ and the accuracy but not on $k,B,n_r$; and
\[
  \mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1)\le2(\mathfrak n+1)\epsilon_k+o_B(1),\qquad \epsilon_k=C_{\mathfrak L,D,\mathrm{acc}}\bigl((1+\log k)^2k^{-a}+k^{1000\varepsilon_0-\sigma}\bigr),
\]
with $a,\sigma,\varepsilon_0$ chosen after $\mathfrak L$ and before $k$. On lists without the arc variable $T$ the first term improves to $(1+\log k)^2k^{-b}$. The number $N_k$ of lists in the menu at one $k$ is at most a fixed power of $1+\log k$.
\end{proposition}

\begin{proof}
The first assertions are \Cref{lem:closure} applied to (G1)--(G9) with the completions listed. For $\epsilon_k$ insert \eqref{F46} at $q=1$, $\mu=\lambda$ into $\mathsf E(1)$ for one generator: the intercept gives $\lambda(C_k+O_D(D_c(1+\nu)^2+\log(2D_c)))/\mathcal R$, where $\lambda C_k/\mathcal R$ and $\lambda\log(2D_c)/\mathcal R$ are $o_B(1)$ and $\lambda D_c(1+\nu)^2/\mathcal R\le2\rho\sqrt r(1+\nu)^2/(k\sqrt r)=O((1+\log k)^2/k)$; the slopes give $\sum_jO_D((1+\nu)^2+1_{j=v_{\mathrm{fast}}}k^{1000\varepsilon_0}+1_{j=T}\log^2(2k))/S_j$ with the depths of \S\ref{subsec:coeffest}; the archimedean allowance gives $\sum_jC'/S_j$. Since $0<a<b<\sigma<1$, the total is as stated. The count $N_k$ comes from \S\ref{subsec:received} and \S\ref{subsec:selection}.
\end{proof}

So for every such $\mathfrak L$ there is $k_1(\mathfrak L,D,\mathrm{menu})$ such that for $k\ge k_1$ and $B\ge B_0(k)$ the hypothesis of \Cref{cor:L} holds for every list of the menu. The list enters only through constants fixed before $k$: $[F:\Q]$, the constants of \eqref{F39} and \eqref{F46}, the count $\mathfrak n$, $J$, the $M_j$, the exponent boxes and the exponent of $N_k$.

\subsection{One trace, including all initial returns}\label{subsec:trace}
We use the following geometric hypothesis, which holds for $E_0$ at $7$ (\S\ref{sec:columns}: \Cref{prop:tips} and \S\ref{subsec:tate}, \S\ref{subsec:graph}).
\begin{hypothesis}\label{hyp:cont}
The subquotients at zero displacement giving the original system $V$ and the unit are maps of the local systems on an ordinary open of the $T$-line containing $0$ and $\beta$. On the geometric $p$-disc used below, the projected original system has unique continuation at each required auxiliary level, with the prescribed continuation $\iota$, including all its fixed maps.
\end{hypothesis}
The horizontal constant copies, scalar and Kummer central Tate characters are retained. On lattices take enough extra levels for each fixed rational map; all arithmetic orders concern these lattices.

Put $t_*=-\log|\beta|_p$ and choose $0<c_*<t_*$ and $0<b'<t_*-c_*$, with a closed radius $\exp(-b')$ in the value group avoiding the norms of the fixed exceptional $T$-values other than the two tips. On the fixed independent algebraic charts take the simultaneous finite orderings tangential at $w=w_s=0$ on the chosen root scales, with zero displacements, including those at fixed vertices, and form the joint cover, with the same order for copies of the same data and the induced orders on tensor powers, subquotients and unit factors. Normalization and killing the finite normal inertia give an étale cover of the ordinary $T$-open, by purity on the regular charts. Normalize the affine line in this algebra; call the resulting curve $\mathsf C$. It is finite flat over the line, being finite and torsion free over a polynomial ring in one variable, and étale at the two tips. After the poles of \S\ref{subsec:coeffest} are removed, formal étaleness gives coefficients in all smaller variables on $\mathsf C$ over the ordinary open, the same at both ends. Fixed-$k$ selectors $w_*$ regular on $\mathsf C$ are chosen by the Chinese remainder theorem, one for each geometric point $P_*$ over $\beta$, with value one there and zero at the other points over $\beta$; include them, the fibres and the orderings in $K_k$ before any sample.

Over the completed algebraic closure of $\Q_p$ take the connected component $\mathsf C_0$ above the closed disc through the prescribed ordered germ at $0$ in the sampled embedding; it is a nonzero finite flat summand, so it has a point $P_*$ over $\beta$. By \Cref{hyp:cont}, every such $P_*$ gives exactly $\iota$ on the projected system in the transported marking, and every return over $0$ fixes that marking: the induced projected section is locally constant in the trivialization away from finitely many excluded points, removing them does not disconnect the curve, and a bounded idempotent extends across a puncture by the Laurent expansion. The extra coordinates on the larger cover need not act trivially on return, but they preserve the zero-displacement chains, their maps and the equations on the central carriers, by construction of the joint cover. All regular families $T\mapsto E(T,0)$, the smoothing chains, the rational maps and the tensors defining $J$ are used before the scalar displacements, and their central equations use only equalities, sums, fixed rational maps, vertical subspaces and central copies; the coefficients $H_j(T,u)$ enter only through \eqref{F33}. Hence the return preserves $Z(0)$, $Z(\langle s'\rangle)$ and all zero and auxiliary input equations on the initial chart.

For the $l$-th power of the positive joined list in \eqref{F38} write $R_{l,I,n}$ for its algebraic coefficient array on $\mathsf C$. Choose a polynomial $D_1(T)$ nonzero at both tips and zero at all excluded finite values, independent of $k$. There is $A=A(l,I)\ge0$ with $D_1^AR_{l,I,n}$ regular on $\mathsf C$ and
\begin{equation}\label{F47}
  A\le lA_0+\sum_ih_i(I_i+lm_i),\qquad A_0=C_k+O_D(D_c),\qquad h_i=O_D(1).
\end{equation}
Indeed, near each exceptional $a'$ take the independent smaller radii $c|T-a'|^H$ at a complex place, $H$ larger than the orders of the leading chart denominators, before substitution; the frame blocks and inverses after multiplying by initial puncture powers have bounds $C_k|T-a'|^{-C_k}$, Cauchy on the root discs gives order $Hi$ for a physical power $i$, divided derivatives need only $H$ per extra order, translation polynomials add no pole, and the substitutions add no pole and introduce no term of old order $j$ at new total shifted order below $j$ (\S\ref{subsec:scalarparams}). At a ramified point over $a'$ both valuations are multiplied by the ramification index, and the same clearing works at $p$.

At the Gauss boundary of the $p$-disc the estimate of \S\ref{subsec:coeffest} in the remaining variables holds over the completed geometric Gauss field, which avoids the exceptional polynomials, with fixed denominator valuations and radii; the congruence calculation applies with $|\ell|_p=1$. With the cost of \eqref{F47} and of restoring $D_1(\beta)^{-A}$, the trace
\begin{equation}\label{F48}
  W(T)=\operatorname{Tr}_{\mathsf C_0/\mathrm{disc}}\bigl(w_*D_1(T)^AR_{l,I,n}\bigr)/D_1(\beta)^A
\end{equation}
has entrywise log bound $C_{k,p}+lB_1+\sum_ib_i(I_i+lm_i)$ on that boundary, with $B_1=C_{k,p}+O_D(D_c(1+\nu)^2+\log(2D_c))$ and $b_i=O_D((1+\nu)^2+1_{i=v_{\mathrm{fast}}}k^{1000\varepsilon_0})$; the trace costs at most the maximum of the conjugates.

The trace is analytic by finite flatness and \eqref{F47}. Write $W(T)=\sum_jW_jT^j$; the Gauss estimate adds $b'j$ to the bound for $\log\|W_j\|_p$. The coefficient $W_j$ at the initial end is a $K_k$-linear combination of the ordered list coefficients $C^{r'}_{l,(I,h'),n}$, $0\le h'\le j$, on the finitely many returns $r'$ at zero (take the Taylor series of the trace at the split fibre and multiply each series by the selector and clearing factor). For $H$ at a fixed hub, scalar invariance, disjoint sum and folding bound $H(W_j)$ by the largest of these values plus $O_{h,k}(\log(2+j+l))$. At $\beta$ exactly the desired ordered coefficient survives.

Evaluate the full power on the ordering $P_*$ and the small physical root phases, with the same scalar values and orderings in all $l$ slots, and apply the inequality $P\le H+\mu\log F$ of (Ax6) to $W_j$. Relative to \eqref{F41} for a return, the difference in the radial $T$-cost is
\begin{equation}\label{F49}
  \lambda S_Th'-\mu(t_*-b')j\le-\mu(t_*-b'-c_*)j .
\end{equation}
For the remaining orders \eqref{F48} gives the error of \S\ref{subsec:coeffest}; use \eqref{F43} for each return with $T$ unchanged. The strictly negative $j$-slope absorbs the logarithmic folding error: leave half of it for a geometric tail and a small fraction of the other depths as in \Cref{lem:42}, and sum the shells. This gives for the marked positive row at $p$ an \emph{upper} bound by the largest deterministic return value per row, with normalized error
\begin{equation}\label{F50}
  O_D\bigl(k^{a-b}(1+\log k)^2+k^{a-\sigma+1000\varepsilon_0}\bigr)+o_B(1).
\end{equation}
Take $l\to\infty$ before $h\to\infty$; the finite maximum commutes with the decreasing hub limit. The family of returns over which the maximum is taken is the finite set of initial determinations at $0$ on the fixed component $\mathsf C_0$, with all $T$-independent orders included in the joint cover as constant factors (both visits of every private path, and one order for each identified vertex), fixing all constant vertices and their maps, the actual scalar ties, the unit and the preimage of the initial line. Preserving the initial line alone does not suffice, and no additional change of a constant input is allowed. This family does not depend on the local functional or the phases, and a maximizing member is chosen before sampling, at each width, threshold and direction. 

\emph{Why this family.} (i) \emph{Trivializations over $F$.} The ordering torsor of bases of a finite locally constant module is defined over $F$ with constant right group. For each transitive set of the finite product group the permutation bundle of \S\ref{subsec:carrier} descends to $F$, and the averaging, the finite free resolution and the passive multiplicity of \S\ref{subsec:carrier} are carried out over $F$, before any repetition, on the principal open. So $F_0$ and $F_0^{-1}$ are given by functions over $F$, although their values may require $K_k$. Every conjugate over $F$ of an evaluated matrix is given by the same functions with the ordering changed as in \eqref{eq:F0equiv}, and at each $k$ and mode count the right side of \eqref{F37} is the truncation of these same functions. (A trivialization chosen separately over each residue extension would not have this property.)
(ii) \emph{The constant factors on $\mathsf C_0$.} In the joint algebra defining $\mathsf C$ all $T$-independent orders are constant factors, including both visits of every private path and one order for each identified vertex. The formal root in the fast scalar argument of \eqref{F18} has constant term $1$, so its coefficients lie over the constant field and are polynomial in $T$; its intermediate determination at $-1$ is constant and cancels in \eqref{F37}. An embedding over $F$ at $p$ permutes the constant factors. The characteristic functions of their individual choices are idempotents which are constants over the algebraic closure, hence constant on the connected component $\mathsf C_0$. Therefore the matrices of all private preparations, stationary helpers, spare positions and constant twists, and the initial orders, are identical on any two returns lying on $\mathsf C_0$. The central maps of the moving parts commute with the returns by functoriality at zero displacement: at each fixed level by étaleness of the charts, and at a puncture in the formal bases after roots of the normal parameters. The compatible section of the tensors defining $J$ on the original system is constant in these bases on $\mathsf C_0$, which controls the image of the initial line; the inverse images are controlled by the same maps. No condition of trivial monodromy on the nonconstant kernel is used. So each member of the family, read as a right change of order on the original labels, preserves every constant datum entering \eqref{F38}, and gives a comparison of the same positive expression, to which \Cref{thm:row} applies at infinity: its completed square is $\bar AP$ for a constant permutation matrix $P$ (G7), with inverse $P^{-1}\bar B$, and $P$ leaves every coefficient norm unchanged, so the local constants, $\mathsf E(1)$, the pole budget and the goodness of every place are those of $\bar A$ and $\bar B$; the hypothesis of \Cref{thm:row} holds for it by \Cref{prop:admissible} and the remark after it, and its error terms are those of the prescribed member.
(iii) \emph{Independence and limits.} After any embedding the members are the finite matrices on the fixed initial labels satisfying these conditions in the transported diagrams. So the family is a priori finite and independent of the local functional, the phases, the width and the replicas. The limit in $h$ of the maximum over this finite family is the maximum of the limits, and no cost proportional to its size enters a probability estimate.
(iv) \emph{The constant roots at $\delta'$.} Under $\delta'$ there is a change of the constant roots: for $\zeta\mapsto\zeta^c$ the projector $N^{-1}\sum_j\zeta^{-ij}g^j$ becomes the projector of label $i$ for $g^{c^{-1}}$, that is, of label $ic$ for $g$, so in the frame of \eqref{F18} the root of label $i/c$ is now paired with the projector of label $i$ (\S\ref{subsec:preimage}). This is the inverse conjugation on the two scalar labels, with the same change of high order as the quotient, and the ordinary input changes on the private paths cancel after the full path is formed. So these changes transport all ties, and the maximizing member has no further action on the constants. At $p$ the endpoint identity uses $P_*$ on $\mathsf C_0$, so the same holds there.

\emph{Fields, radial laws and the order of the limits.} Fix $k$. The finite fields of definition do not depend on the Taylor mode counts, the width or the replica level. At an ordinary point of a finite étale cover the formal section through a given residue point has coefficients over the residue field, by uniqueness of its lift over every infinitesimal thickening. Since $\mathsf C$ is étale over $0$ and over $\beta$ (\S\ref{subsec:trace}), this applies at every point over the two tips. So all coefficients of \eqref{F48}, the selectors and the initial and terminal choices lie in one finite normal field contained in $K_k$ (\S\ref{subsec:format}). At each width use the law of \cite[Theorem~A.1]{AC} for the totally imaginary normal field $K_k$, which contains this field, rescaled as in \Cref{lem:rescale}, as in \Cref{thm:row}. In each application of the product inequality the hub half-logarithm and the term $\mu L_c/2$ of \Cref{lem:retained} are taken with the same calibration. Physical unit phases are uniform for one common denominator per variable, enlarged before $K_k$. At $p$ no unit distribution is used for $T$, which equals $\beta$ on every marked row. If two embeddings $\sigma_i,\sigma_j$ induce the same place, laws, phases and scalars are transported by the continuous isomorphism of completions, which preserves norms, the sum rules and Haar measure. Conditioning on $\sigma_j$ costs at most $[F:\Q]k^{\kappa n_0^2}$ (\S\ref{subsec:received}). With $\kappa$ fixed first, a common saving exponent smaller than $\min\{a,\,b-a,\,\sigma-1000\varepsilon_0-a,\,1-a\}$ on the fixed boxes survives this cost and every fixed power of $1+\log k$. The limits are taken in the order of \Cref{thm:row}, and the width subsequence of \S\ref{subsec:selection} is chosen before \cite[\S H4c]{AC} is used. At infinity only this single positive row needs the lower estimate of \Cref{thm:row}, with no union bound over returns and no maximum inside an angular integral. The trace argument is one-sided: it gives no lower bound for the numerator at the $p$-adic point, and none is used.

\subsection{Which comparison is received}\label{subsec:received}
Write $\lambda_0,\lambda_\beta$ for geometric frames of the central systems at the two tips, with their orders on products and kernels, and fix identifications with the complex determinations once. With vector frame change $g$ on $A$, the permutation $\tau(g)$ on the dual sends the statistic of restriction to $S$ to that of restriction to $gS$, since $(\xi\circ g^{-1})|_{gS}$ carries exactly the information of $\xi|_S$.

At $p$ compare all entries in a common completion for each chosen embedding $\sigma$ over $F$. The marked curve uses $\sigma\lambda_0$ as initial order, and its determination at $P_*$ is $(\sigma\lambda_\beta)b$ with one $b$ on all raw products. On the original projected system the induced vector map is
\begin{equation}\label{F51}
  b_V=\rho_\beta(\sigma)^{-1}\iota\,\rho_0(\sigma),
\end{equation}
since $\iota\lambda_0$ in these coordinates is $\lambda_\beta$ times the transport matrix, a right change at zero multiplies on the right, and the use of $\sigma\lambda_\beta$ multiplies on the left by the inverse; the same $\iota$ is used at every test, on the exact finite quotients after the level margins. On the constant carriers use their constant identifications; the labels of $Q$ are trivial and the true Tate factor of the $\alpha$-input acts by a common unit. By \eqref{F37}, at the $p$-endpoint the marked through-list is the common one followed by $\tau(b^{-1})$, a pointwise identity of matrices on the same phases: specialize $T$ to $\beta$ in each independent coefficient using $P_*$; the divided derivatives taken in the independent parameters at the vertex coincide with those on the common chart by uniqueness of the germ at the ordered point; $C_k(\beta)$ has disappeared before the final scalar parameter is inserted; at shared vertices identical determinations are used, so internal ordering changes cancel; and a private loop at a constant vertex, closed in its starting order, is conjugated. Multiplying by $\tau(b)$ gives the common primary against a pure tester of the statistic of $bU'$, and by the central equations, the full filtered chains and the character ties of \S\S\ref{sec:clock}, \ref{sec:coefficient} and \S\ref{subsec:trace},
\[
  bU'=Z\bigl(\langle\rho_\beta(\sigma)^{-1}\iota\rho_0(\sigma)s'\rangle\bigr)
\]
up to a common unit, on the whole raw group. Different choices of $P_*$ can change the sorting of that tester; \S\ref{subsec:corners} handles this by the $\Gamma$ test.

At the sampled extension $\delta'$ of the fixed embedding of $F$, drawn with the normalized weights over $\delta$, undo the frame changes by $\tau(\rho_\beta(\delta'))$ on the common terminal order, and at the initial chart undo $\tau(\rho_0(\delta')^{-1})$ and any extra terminal change of the maximizing return. The fixed starting cycles and the scalar units have trivial source labels. On all private operations ordinary cold letters admit arbitrary permutations, and a partial hot step on the separate source is unchanged since the source is fixed pointwise. Preparations built from these operations by copies, simultaneous shear, equal-output constraints, dual signs and scalar shifts change only by the output permutation, with isometric changes on the ordinary inputs and equations: this holds for a single shear by equivariance of the addition, for a join by applying the same output change to both summands, for a meet by applying it also to the difference equation, and for replicas and products by the diagonal action. So the complex comparison is to one prescribed arc operand and its tester. The two subtracted terms in each sign of \eqref{F38} have the stationary comparison by \eqref{F37}, \eqref{F46} and \Cref{thm:row} on the stationary lists. Multiplying the positive-row estimate by its row count divided by the output count is bounded at each accuracy by \eqref{F39}. This is why \eqref{F50} suffices in both directions against the marked tester, while the common positive row needs the two-sided \Cref{thm:row}.

To supply the simultaneous finite list of \S\ref{subsec:ranktest}, choose $g_j$ over $F$ with independent columns and put $\sigma_j=g_j\gamma$, with $\gamma$ in the kernel modulo $\ell^h$ on the degree-one module over the common endpoint (with the scalar character if needed), $h=\lfloor\kappa\log_\ell k\rfloor$. On the initial object $\rho_0(\sigma_j)s'$ is a scalar unit times $s'$, so the vector after undoing the complex terminal order is, up to a scalar unit,
\begin{equation}\label{F52}
  \rho_\beta(\delta')\rho_\beta(\gamma)^{-1}\rho_\beta(g_j)^{-1}\iota s',
\end{equation}
whose first two factors are common. The tables for \eqref{F22} are prepared with the unperturbed $\rho_\beta(g_j)^{-1}\iota s'$ and intervals of length at most $h-j_0$, and the common $\gamma$-perturbation changes none of those subgroups. The actual $U$ at $p$ is determined by \eqref{F51}, and its joint character table with $Q$ and $R$ has the prescribed ranks; only the pure orderings involving $U$ may be unknown, and the single sorting test per table covers them. The cost of conditioning on $\sigma_j$ is at most $[F:\Q]k^{\kappa n_0^2}$, by the order of the matrix ring modulo $\ell^h$, where $n_0$ is the fixed degree-one rank; take $\kappa n_0^2$ smaller than a quarter of all the positive error exponents in \eqref{F46} and \eqref{F50}, uniformly on the fixed boxes. There are finitely many $j$ and a power of $1+\log k$ choices of tables, exponent mesh points and thresholds at fixed accuracy, and boundedly many intervals, since the whole band has width $O_D(1+\log k)$.
\section{Fixed subgroup measurements on the complex inputs}\label{sec:subgroup}

This section computes the sizes of the fixed subgroups on the ideal complex states, and proves the length inequalities \eqref{F21}.

\subsection{Removing changes of digit origin}\label{subsec:legendre}
We give a variant of \S\ref{subsec:copies} that avoids translating the whole initial arithmetic system of copies $2$ and $3$. The unshifted ambient pure systems have weight zero and the same band endpoints; nonintegral normal weights remain only on the fixed endpoint chains.

Use the Legendre family with parameter $w/2$, so that $w=1$ is regular, with two independent copies, and put $R=H^1\otimes H^1(1)$. At the starting pair $(1,1)$ use the diagonal with its two horizontal and vertical terms subtracted, in the middle Künneth summand; it gives a vector of type $(0,0)$, the invariant symplectic tensor, with trivial source character. Over the two independent punctured lines its translates span $R$: the cycles above the pairs of colliding branch points at Legendre parameters $0$ and $1$ have intersection $\pm1$, each full local turn is the square of a simple braid and acts by a Picard--Lefschetz transvection of absolute entry $2$, and the translates of the symplectic tensor by $1$, $U$, $L$ and $UL$, with $U=\begin{pmatrix}1&2\\0&1\end{pmatrix}$ and $L=\begin{pmatrix}1&0\\-2&1\end{pmatrix}$, span a sublattice of index $16$ (the determinant of the four vectors $PJ$, $J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}$, is $-16$). Only finite index is needed.

At $w=0$ the nodal fibre has a rational graph line in $H^1$ of weight zero, fixed by inertia, with a true unit character after the two branches are defined (by normalization of the split special curve, the difference at the two preimages of the node lies in the cokernel of the constant map); in the smoothing it is the invariant covector killing the pinched cycle, the bottom of the weight filtration of the rank-one nilpotent, and the map from the special curve is the graph inclusion by proper specialization. The same holds for the $\ell$-adic orderings, by the split nodal normalization and the invariant-cycle map. The tensor of the two lines in $R$ is the central $\Q(1)$. This rational line has induced index $-1$ at every sufficiently near nonsingular point, including the two active shallow positions: $F^{-1}$ is full, and modulo $F^0$ its generator has the nonzero image of the tensor of two real nonzero covectors in $H^1/F^1$, neither in $F^1$ since $F^1$ and its conjugate are transverse. In a bounded sector a vector spanning $F^1$ may be written $(z,1)$ in a fixed frame beginning with the graph covector, with $z=O(1+|\log w|)$, so the four elementary tensor frame vectors and their inverse matrix have polynomial logarithmic growth (their determinant is $\det(e,f)^2=1$). At the last position the line has weight $-2$ and index $-1$; the positive twist uses the dual quotient.

For \eqref{F36} supply the genuine part of index $Dt'$ by these factors at depth $k^b$, leaving the true index $+1$ at depth $C_wk$, with the projected shifts unchanged; take all $R$ factors on independent geometric coordinates and their central line or dual quotient only in the final preimage. Then the marker on an output of weight $w'$ before the $+1$ twist is
\[
  b(w'/2-Dt')+bDt'+1=1+bw'/2 ,
\]
the copies agree on the genuine target Tate character, and no block translation is used. The higher-index and kernel claims of \S\S\ref{subsec:raw}--\ref{subsec:copies} remain valid with the raw kernels of these factors computed by strictness, with identical step counts on the two charts. So all physical measurements are on pure products of bounded rank with the natural band, including the true scalar line.

\subsection{A coordinate meet prices the normal shifts}\label{subsec:meet}
We seek only sizes on a fixed chain of structural subgroups $P$. The full system has a lattice $\Lambda$, used twice in real coordinates, and a prescribed saturated $P$; the grade on $P$ is restriction in vector conventions. Let $X$ be the physical state and $|\cdot|$ the normalization of \eqref{F21}. Use the centred object lattice, the full-pad convention and resolving bands of \cite[\S\S D7--D9, E3--E8, G]{AC}, \cite[\S\S5, 9]{MON} and \cite[Proposition~9.1]{PS}. On an interval of states whose endpoint length difference is retained by a band, \cite[Lemma~D.13]{AC} identifies lengths of increments, meets, joins and defects there. On the full pad, integrated real changes act by isometries, commute with simultaneous product changes, preserve the orders and defects when applied in common, and the vector length increment for a real change $H$ is $\log|\det H|/r$ in size units ($2\log|\det_\C H|/r$ for a complex change) \cite[Theorem~E.6, Proposition~E.10]{AC}, in the inverse-dual convention; a positive vector multiplication by $\ell$ shifts the label origin one digit down and increases size. On finite bands the only exact basis changes used are integral unimodular ones.

Intersecting a subgroup with a label window and projecting to it need not commute (the diagonal of a plane projected to the first coordinate is onto, and meets that coordinate in zero), and a triangular $G$ not preserving $P$ can exchange the high and low contributions; so the hypothesis $G(P)=P$ below is essential.

\begin{proposition}\label{prop:H}
Suppose, in a basis in which $P$ is a coordinate subspace, the physical input is
\begin{equation}\label{F53}
\begin{gathered}
  X=GDZ,\qquad D=\operatorname{diag}(\ell^{-d_i}),\quad d_i\in\Z,\quad |d_i|=O(\log k),\\
  G(P)=P,\qquad \|G\|+\|G^{-1}\|=O(1),\qquad A\le Z\le B ,
\end{gathered}
\end{equation}
where $G$ acts by the real form of a complex change on the two copies and $A,B$ are the unmarked repeated extremes at indices $-N,N$ (equality in \eqref{F53} up to vanishing signal distance on the resolved intervals suffices). With $m_i=\lim d_i\log\ell/r$ along a common subsequence,
\begin{equation}\label{F54}
  |X|_P=|Z|_P-2\sum_{i\in P}m_i .
\end{equation}
\end{proposition}

So the only adapted-frame statement needed on $Z$ has marker zero, and \cite[Proposition~9.1]{PS} is used only with integer markers.

\begin{proof}
\emph{Bounded isomorphisms.} On a product of identical Maxwell nodes a bounded invertible matrix with bounded inverse fixes the object in the macroscopic order: the unitary factors act by the defining symmetry, and the bounded singular values and inverses cost $o(1)$ by \cite[Lemma~E.12]{AC}; a matrix of norm at most one gives the inequality into the product. In a triangular change sending a lower node to a higher one the shear has zero limiting cost for bounded coefficients: for two identical nodes its squared displacement is at most a fixed multiple of $\log(1+|c|^2)$ by the Maxwell rotation of $(1,c)$, with the scalar $\sqrt{1+|c|^2}$, and the shear test \cite[Proposition~D.6]{AC}; division by $r$ suffices. For different ordered nodes use the arrow between them and composition, in the two rectangle orientations separately and then on their joins. So a uniform dilation $t=\ell^{\lceil M\log_\ell k\rceil}$, $M$ a large positive integer, gives $t^{-1}A\le GDZ\le tB$ (for instance $\|t^{-1}GD\|\le1$ bounds the upper end and $\|t^{-1}D^{-1}G^{-1}\|\le1$ the lower), using contractions in vector conventions. The extreme products are integer marker shifts on constant flags, and a common resolving band for them exists by \cite[Proposition~9.1(1)]{PS} with larger fixed bounds; on these intervals macroscopically equal inputs have macroscopically equal outputs by the full-pad isometry, integral shears and the coordinate permutation commute with simultaneous digit restrictions, small displacement of the addition gives small defect on a resolving band, and \cite[Proposition~D.6]{AC} gives the converse.

Let $K$ be the complementary coordinate block, and put $C=(tB_P)\otimes(t^{-1}A_K)$ and $C'=D^{-1}C$. On this product $G^{-1}$ acts trivially in the macroscopic order: its two diagonal blocks are bounded isomorphisms, and after undoing the two scalar changes its only other block is a shear from $A_K$ to $B_P$ with coefficient $O(t^{-2})$; this is where $G(P)=P$ is used. So $(GD)^{-1}C=C'$, a coordinate product whose $P$ component dominates $B_P$ and whose $K$ component is below $A_K$.

For $z$ between lower and upper products $L$ and $H$ put $W=H_P\otimes L_K$. On the resolving band
\[
  z\wedge W=(z|P)\otimes L_K :
\]
for the inclusion into $z$ add the two inclusion arrows; in reverse, project the meet to $K$, which lands in $L_K$, insert that coordinate back into $z$ and subtract it; what remains has image in $P$, hence factors through $z|P$. Apply this to $X,C$ and to $Z,C'$, enlarging the opposite bounding components if necessary. Comparing through the invariant defect $|X|-|X\wedge C|$,
\[
  |X|_P-|Z|_P=|X|-|Z|+|C'_K|-|C_K| .
\]
By the full-pad determinant rule the two terms on the right are $-2\sum_Vm_i$ and $2\sum_Km_i$ ($V=P\cup K$), since a common resolving band retains every increment of the enlarged interval and $G$ contributes $o(1)$. This proves \eqref{F54}.
\end{proof}

\emph{Application to the actual lattice.} Start with a saturated rational flag of structural subspaces, fix an integral unimodular basis splitting it, and inside it choose a rational (hence bounded real) basis splitting both the flag and the increasing filtration by normal marker weight, by lifting bases of the successive graded intersections; order it so that this second matrix $G$ preserves the coordinate flag. Each block has deep and shallow weights $j_f,j_s$, and
\[
  d_i=j_f\lfloor(\log_\ell k)/2\rfloor+j_s\lfloor b\log_\ell k/2\rfloor ,
\]
with $b$ away from the finitely many crossing values of these weights. A marker-preserving change has moving entries bounded by fixed multiples of $k^{m_{\mathrm{target}}-m_{\mathrm{source}}}$ with nonpositive exponent, and likewise its inverse. So the resulting frames respect the coordinate structural flag, all later comparisons of the moved flags take place on $Z$, and \eqref{F54} is used only at the end. All the fractional markers in \eqref{F21} are sums of the actual $d_i$ contributions.

\subsection{Four positions on the unmarked carrier}\label{subsec:fourpos}
Use one grid with a range $[-N,N]$ containing every index on the raw pure list, with its two orientations. The inputs are \cite[Proposition~9.1]{PS} and \cite[Lemmas~9.1--9.3]{MON}. Take $\varepsilon_0\le10^{-6}$ and $\sigma\in(1-\varepsilon_0,1-2\varepsilon_0/3)$, using the larger exponent range with upper small parameter $\varepsilon_0/3$, and $b,d$ in the small ranges, in boxes strictly interior to those ranges; the countable exceptional sets for the grid are avoided after the choices. Write $\eta=\eta_\sigma$, with $\eta\ge\eta_*(1-\varepsilon_0/3)>0$, uniformly as the small boxes shrink.

On the unmarked interval $[A,B]$ put
\[
  I_j=A\vee\exp(-k^j)B,\qquad K_j=\exp(k^j)A\wedge B,\qquad j=\sigma,b,d .
\]
By \cite[Lemma~9.1]{MON} at each scale, $x\mapsto(x\wedge I_j,x\wedge K_j)$ is a lattice isomorphism $[A,B]\to[A,I_j]\times[A,K_j]$; so $I_j\wedge K_j=A$, $I_j\vee K_j=B$, and $I_j,K_j$ are complementary central elements of $[A,B]$. The centre of a bounded lattice is a Boolean sublattice, and direct decompositions correspond to central elements \cite{Bir67}. Since $I_\sigma\le I_b\le I_d$ by scalar contraction in vector convention, the four elements
\[
  I_\sigma,\qquad I_b\wedge K_\sigma,\qquad I_d\wedge K_b,\qquad K_d
\]
are pairwise disjoint central elements with join $B$, so $[A,B]$ is the product of the four intervals below them, and $x=(x\wedge I_\sigma)\vee(x\wedge I_b\wedge K_\sigma)\vee(x\wedge I_d\wedge K_b)\vee(x\wedge K_d)$. Lengths add over the factors. With $Y(F)$ the single-flag object, assign one flag per factor by projection and join. The coefficients of their index sums, in units of $2$, are
\begin{equation}\label{F55}
  \eta,\qquad \eta_b-\eta,\qquad \zeta=\eta_d-\eta_b,\qquad 1-\eta_d ,
\end{equation}
by evaluating each increment from the same bottom on $Y(F)$ by differences of the active increments of \cite[Theorem~5.2]{MON} at the three scales; they are nonnegative, since $\eta$ is nonincreasing in the exponent, and they telescope to $1$. The zeroth term is $2J_b\dim$ for the band end $J_b$. All these identities pass through the common resolving band by \cite[Lemma~D.13]{AC}.

For exactness on the coordinate subgroup $P$, in each factor using the projection at $j$ meet also with $B_P\otimes A_K$; the calculation after \eqref{F53} replaces this meet by the subgroup residue and the fixed bottom on the complement. For example the second entry is the meet of the active assignment at $b$ with the lower flag at bottom and $K_\sigma$; meet it with $B_P\otimes A_K$, using the active adapted frame for $b$ in the first and extreme coordinate frames in the second, and apply \cite[Proposition~9.1(4) and the paragraph closing it]{PS} with repeated flags; rejoining gives the coordinate restriction formula on this entry, and its stability follows by writing it as the meet of the dormant assignment at $\sigma$ with $I_b$, which needs no adapted frame. The other entries are treated in the same way at their edges. The successive frame bounds required are $\exp(O(k^\sigma))$, $\exp(O(k^b))$, $\exp(O(k^d))$, $k^{o(1)}$, and the successive allowed perturbations $\exp(-C_0k)$, $\exp(-ck^\sigma)$, $\exp(-ck^b)$, $\exp(-ck^d)$, with $C_0$ large and $c>0$ fixed. For the third position use no adapted frame: replace it successively by the two extreme flags, whose assignments admit coordinate frames and bound the actual one; their total size difference is at most $4N\dim\cdot\zeta$, which also bounds the loss on any one $P$. This gives the constant $C_D$ in \eqref{F21}, depending on the raw dimensions and the index range, not on the boxes or the accuracy.

\emph{The unmarked inputs.} Work in a sector with bounded turns and use the regular extension of the untwisted flag at $w=0$. In a rational splitting of the monodromy weight the Hodge norms and inverse norms, relative to the frame with columns scaled by $Y^{-j/2}$ in degree $j$, are bounded as $Y=-\log|w|/(2\pi)\to\infty$: by the limiting mixed Hodge structure of a polarized one-variable variation \cite{Sch73} the logarithm lowers weight by two and the primitive forms polarize its strings; in a real splitting of weight the normalized form tends to its opposite-weight pairing, terms below vanish by orthogonality and terms above have negative total powers of $Y$. The limit of the normalized flag is the graded Hodge flag acted on by $\exp(i\,\mathrm{gr}_{-2}N_0)$; in each primitive string the two generators in the rank-two model are $X+iZ$ and $X-iZ$, the two flags are opposite and the metric is nondegenerate \cite[\S9.3a]{MON}. This is uniform on small compact ordinary charts and tensors over the independent shallow and deep degenerations.

The actual pure state at the complex end is the grid in a Hodge-orthonormal frame \cite[Theorem~G.12, Lemma~G.13]{AC}. In the coordinates of $Z$ that frame and its inverse are bounded, so it gives the unmarked single-flag assignment of the current Hodge flag: split the grid into the two oriented joins, compare each oriented flag with an orthonormal adapted frame (the difference is block triangular into higher steps with bounded entries and inverse), apply the Maxwell calculation of the proof of \Cref{prop:H} to each orientation, and rejoin; refining by the Fitting projections leaves the same assignment when the four entries agree. On the first factor discard the deep holomorphic remainders by choosing $C_w$ large, and for \eqref{F33} use the exact exponentials of the analytic coefficients, including the correction of \S\ref{subsec:exactpoly} on the arc, with errors below $\exp(-C_0k)$; the shallow variations \eqref{F35} are retained. On factor two freeze only the fast arguments at zero. On the last factor freeze all displacements at zero, $T$ at its tip and the shallow lift at its normal value, using $b>d$ and $a>d$. The normal exponentials are retained, bounded with bounded inverse in the moving coordinates.

The frame conditions on the remaining structural subspaces are \Cref{lem:5arch}, \eqref{F34}--\eqref{F36} and the central strictness assertions, with \eqref{F53} accounting for relative positions. On positions one and two all fixed rational coordinate changes cost polynomial factors in $k$; use the exact split sections of \S\ref{subsec:G1} on position one, and on position two the top-space sections of \eqref{F36} and the centre of the deep system before the shallow sum is cut. On the last position choose simultaneous adapted bases of the deep and shallow normal chains by strictness, using the Deligne splitting and the bounded normal exponentials; the new $R$ line or dual quotient has the same property, the projected shifts have type zero on their lower outputs, the addition $w_1+w_2=w_3$ uses the lifts $(0,w,w)$ with kernel from $(z,-z,0)$ and ratio $O(k^{(1-b)w'/2})$, and $\alpha$ and the true high tie are morphisms at the centre vanishing on strictly lower weights with the same marker on their weight-one-index component. These give tempered adapted frames on the actual $P$, including all lifting kernels.

\subsection{The fixed-chain test}\label{subsec:fixedchain}
At the common end take $P$ successively $Z(0)$, $Z(H_D)$ and $Z(L_D)$, with saturated lattices, and at the marked end $Z(\langle s'\rangle)$ and $Z(0)$. Inverse images of saturated subspaces under homomorphisms to free image lattices are saturated, and so are the kernels in \eqref{F19}; use intersection lattices for the raw subspace and the free image of each projection, with a fixed clearing for the visible ties. Lattices of fixed finite index differ by a bounded number of digits, and one enlarged level with the two enclosing scalar lattices bounds both wire losses \cite[Lemma~5.1]{MON}. The resulting fixed images are used everywhere in \eqref{F20} and \eqref{F22}.

The filtration of $P$ at each assigned position is the exact preimage filtration, and the contribution of the terminal effective directions is found by subtracting the zero kernel. The strict deep quotient maps have kernel Hodge and weight ranks determined by their central diagrams, the same on the two charts; products of projections before a constraint have the tensor step ranks; \eqref{F34} fixes the step ranks of the hidden witnesses; at step one the visible columns are unique modulo their output, the reservoir gives zero, and the raw kernel is the sum of the independent gate kernels; at step zero the visible equations have constant ranks; at and above step two all visible variables vanish; in \eqref{F36} the kernel of the sum is computed before the common membership test. So for the zero-projection subgroup the marker dimension list and the three computed step sums agree at the two tips, since the central Hodge numbers of the subobjects and kernels are constant over the connected ordinary open.

For the initial inclusion the marked generator has step at least $1$ in the first two factors and step $1$ in the last, and lifts with marker $1$ (for the first step by the corrected analytic row \eqref{F16} killing the horizontal solution, and at the last by the actual cycle at $0$ and the retained unit). For the common quotient $L_D/H_D$ of rank $t$, the first index sum is $t-l$, since the top graph has exactly the $l$ independent tests on $L_D/H_D$ (\S\ref{subsec:preimage}); the second is $t$; the last is at most $t$, by Hodge symmetry on a subquotient of weights $\le0$ before twisting. For the marker the image of the raw lattice has the shallow scale $1+bw'/2$ on a pre-twist piece of weight $w'$, the deep term having smaller or equal scale on nonpositive weights; the low spares and outputs have marker zero and the scalar high terms vanish on strictly negative weights; and at the common end the section with zero $Q$-entries shows that no further marker cost is needed. So the marker loss relative to $1$ is at most $bnD$ per common quotient direction, where the weights lie in $[-2nD,0]$.

Now apply \eqref{F54} and \eqref{F55}, subtracting the zero costs before comparing sizes. With $\mu_0=1$ and
\[
  L_*=2(J_b-\mu_0)+2\eta_b+2(1-\eta_d),
\]
the marked line contributes at least $2\eta+2(\eta_b-\eta)+2(1-\eta_d)+2(J_b-\mu_0)$ outside the third position, and the common quotient at most $2\eta(t-l)+2(\eta_b-\eta)t+2(1-\eta_d)t+2(J_b-\mu_0)t+2bnDt$; the third position is charged $C_D\zeta$ in each. This gives
\begin{equation}\label{F21}
\begin{gathered}
  |Z(\langle s'\rangle)|_{\mathrm{arc}}-|Z(0)|_{\mathrm{common}}\ge L_*-C_D\zeta,\\
  |Z(L_D)|_{\mathrm{common}}-|Z(H_D)|_{\mathrm{common}}\le tL_*+2bnDt-2\eta l+C_D\zeta ,
\end{gathered}
\end{equation}
for the ideal states, where $s'$ is a primitive multiple of $s^{\otimes D}$. The number of terms charged against $\zeta$ does not depend on $h$ or on the number of digit intervals in \eqref{F22}, which allows $b$ to be chosen after $D$. No unknown varying cyclic direction is measured by an adapted algebraic frame at the common end.

These are measurements of ideal states. That the actual preparations give these states from finitely priced arithmetic inputs on the same sample is \S\ref{sec:letters}.
\section{Preparing the pure letters: the register calculus}\label{sec:letters}

This section and the next supply the measured comparisons of \S\ref{subsec:Fstatement}. Here we prove the recentering of register states that moves the type-zero upper step to bottom $0$ with vanishing error, including the carry on the upper word of a cyclic label. All statements are at a fixed $k$, after the cloud limit, in the register spaces of \cite[\S\S B, D1]{AC} with the inputs (S1)--(S4), (T1)--(T4), (E1), (E2) of \S\ref{subsec:inputsAC}. The label radix is $\ell=2$.

\begin{lemma}\label{lem:S3}
A unitary $U$ acting on one register preserves centred points (the centred points are those with zero centre, where $\mathrm{cen}$ is the affine $1$-Lipschitz map of \cite[Theorem~B.12]{AC} to a common real Hilbert space, vanishing at every origin and additive on products).
\end{lemma}

\begin{proof}
By (S2) and (S3), $d(UA\otimes C,UA'\otimes C')=d(A\otimes C,A'\otimes C')$ and $d(UA,UA')=d(A,A')$, so $b(UA,UA';C,C')=b(A,A';C,C')$ for the pairing $b$ of \cite[Theorem~B.12]{AC}, defined by the polarized distance formula. Hence $\langle\mathrm{cen}\,UA'-\mathrm{cen}\,UA-\mathrm{cen}\,A'+\mathrm{cen}\,A,\ \mathrm{cen}\,C'-\mathrm{cen}\,C\rangle=0$ for all $C,C'$. Take $A=O$, so $UA=O$ and both centres vanish, $A'=P$, $C=O$, and $C'=UP$, then $C'=P$. This gives $\langle\mathrm{cen}\,UP-\mathrm{cen}\,P,\mathrm{cen}\,UP\rangle=0=\langle\mathrm{cen}\,UP-\mathrm{cen}\,P,\mathrm{cen}\,P\rangle$, so $\mathrm{cen}\,UP=\mathrm{cen}\,P$.
\end{proof}

For a register whose label group at each position is a finite abelian group $A$, $F_A$ denotes the unitary character matrix of $A$, taken at every position, and $R,Q,w$ without subscript refer to the alphabet $A^{\mathrm{positions}}$. A \emph{forward} template is an $R(b,t)$ with $b\le t$; its interval is $[b,t]$, with first and last taps $b$ and $t$.

\subsection{CAT(0) geometry}\label{subsec:cat0}
Let $\cX$ be a complete CAT(0) space and $\gamma\colon\R\to\cX$ a unit-speed geodesic line, with rays $\gamma^\pm$ from $\gamma(0)$ and Busemann functions $B_\pm(y)=\lim_{s\to\infty}(d(y,\gamma(\pm s))-s)$. The following facts are standard; see \cite{BH99}: (P0) is in Chapters~II.1--II.2 (uniqueness of geodesics, local geodesics, the angle comparison, convexity of fixed-point sets); (P1)--(P2), asymptotic rays and Busemann functions, are in Chapter~II.8; (P3) is the flat strip theorem and the product decomposition of the parallel set of a line, in Chapter~II.2; and (P5) is the circumcentre lemma, in Chapter~II.2.
\begin{enumerate}[label=(P\arabic*),start=0]
\item Geodesics are unique; a local geodesic is a geodesic. If two segments $[z,x],[z,y]$ make Alexandrov angle $\theta$ at $z$, then $d(x,y)^2\ge d(z,x)^2+d(z,y)^2-2d(z,x)d(z,y)\cos\theta$. Fixed-point sets of isometries are closed and convex.
\item From every $y$ there are unique unit-speed rays $\rho_y^\pm$ asymptotic to $\gamma^\pm$, and for two points $u\mapsto d(\rho_y^+(u),\rho_{y'}^+(u))$ is convex and bounded, hence nonincreasing.
\item $B_\pm$ are convex and $1$-Lipschitz, $B_\pm(\gamma(u))=\mp u$, $B_++B_-\ge0$, Busemann functions of asymptotic rays differ by a constant, and $B_+(\rho_y^+(u))=B_+(y)-u$.
\item The union $P(\gamma)$ of the lines parallel to $\gamma$ is closed and convex and splits isometrically as $Y\times\R$ with $\gamma=\{y_\gamma\}\times\R$; on it $B_\pm(y_0,u)=\mp u$; and $y\in P(\gamma)$ if and only if $B_+(y)+B_-(y)=0$.
\item The end contractions $\tau^\pm_s(y)=\rho_y^\pm(s)$ are $1$-Lipschitz; on $P(\gamma)=Y\times\R$ they are $(y_0,u)\mapsto(y_0,u\pm s)$, inverse isometries. If an isometry $g$ carries $\gamma^+$ to a ray asymptotic to $\gamma^+$ then $g\tau^+_s=\tau^+_sg$. If $\cX\subset\cX'$ is an isometric embedding of complete CAT(0) spaces with $\gamma\subset\cX$, then $\tau^\pm_s$ on $\cX'$ restricts to $\tau^\pm_s$ on $\cX$.
\item A bounded set has a unique circumcentre. If a group $G$ of isometries satisfies $d(gx,x)\le\delta$ for all $g$, the circumcentre $x^*$ of $Gx$ is $G$-fixed with $d(x^*,x)\le\delta$, and $x^*$ lies in every closed convex $G$-invariant set containing $x$.
\item A convex function on $[0,\infty)$ that is constant $=\alpha$ on a nondegenerate $[0,\epsilon]$ and constant $=\beta$ on $[T,\infty)$, $\epsilon\le T$, has $\alpha=\beta$.
\end{enumerate}

\begin{proof}[Proofs of the less standard items]
(P3, $\Leftarrow$) By (P2), $B_+(\rho_y^+(u))=B_+(y)-u$, so $B_-(\rho_y^+(u))\ge-B_+(\rho_y^+(u))=u+B_-(y)$, and $\le u+B_-(y)$ since $B_-$ is $1$-Lipschitz. So $B_-(\rho^+_y(u))=B_-(y)+u$ and likewise $B_-(\rho^-_y(u'))=B_-(y)-u'$. Hence $d(\rho_y^+(u),\rho_y^-(u'))\ge u+u'$, the two rays form a line through $y$, asymptotic to $\gamma$ at both ends, and the distance between the two lines is a bounded convex function on $\R$, hence constant. The converse is computed in the flat strip. (P4) The first claims follow from (P1) and the uniqueness of asymptotic rays; for the restriction, the $\cX$-geodesic from $y$ to $\gamma(\pm N)$ is the $\cX'$-geodesic, and the ray is their limit. (P5) The ball of radius $\delta$ about $x$ contains the orbit, so the circumradius is at most $\delta$ and $x$ belongs to the ball about $x^*$. (P6) Secant slopes are nondecreasing; the slope on $[0,\epsilon]$ is $0$, so $\beta\ge\alpha$; the slope on $[T,T+1]$ is $0$ and is at least $(\beta-\alpha)/(T-\epsilon)$ when $\epsilon<T$, so $\beta\le\alpha$.
\end{proof}

\subsection{Working rules from the control rule}\label{subsec:rulesF}
\begin{enumerate}[label=(F\arabic*),start=0]
\item \emph{Cancelling a spectator.} If an isometry $g\otimes1$ fixes $x\otimes s$, then $g$ fixes $x$: $d(gx,x)=d(gx\otimes s,x\otimes s)=0$ by (S2).
\item \emph{Relabelling.} A permutation $\pi$ of the alphabet fixes every forward template $R(I)$, and every unitary $V$ fixes every wire $Q(u)$. Indeed, with a fresh register $R'(I)$ on the same interval and label $a$, the constant family $\pi_a=\pi$ is a label permutation of $R(I)$ controlled by $R'(I)$, so $1\otimes\pi$ fixes $R'(I)\otimes R(I)$ by (T3)(i), and (F0) gives $\pi R(I)=R(I)$; for the wire use (T3)(ii) with a register on an interval containing $u$ and $V_a=V$. In particular $F_AQ(t)=Q(t)$, negation fixes forward templates, and the exchange of two equal factors fixes their product.
\item \emph{A diagonal phase at a shared tap.} Let $R_1(I_1),R_2(I_2)$ be forward templates with a common point $u\in I_1\cap I_2$ and $\varphi(i,l)$ a function of the two labels with values $N$-th roots of unity, taken position by position. Then $D_\varphi=\sum\varphi(i,l)|i\rangle\langle i|\otimes|l\rangle\langle l|$ fixes $R_1(I_1)\otimes R_2(I_2)$.
\item \emph{Addition from a longer interval.} If $I'\subset I$, the map $(a,b)\mapsto(a,b+a)$ fixes $R(I)\otimes R(I')$, by (T3)(i) with $\pi_a(b)=b+a$.
\item \emph{Joint control of even permutations.} Let $R_1(I_1),\dots,R_n(I_n)$ and $R(I')$ be forward templates with $I'\subset I_j$ for all $j$, and let the alphabet $\Omega$ of the last register have at least five elements. For every family of even permutations $\pi_{a_1\dots a_n}$ of $\Omega$, the map $(a_1,\dots,a_n,b)\mapsto(a_1,\dots,a_n,\pi_{a_1\dots a_n}(b))$ fixes the product.
\item \emph{Evenness at dyadic alphabets.} If $|X|$ is even and there are at least two positions, every position-wise product $\bigotimes_p\pi_p$ of permutations of $X$ is an even permutation of $X^{\mathrm{positions}}$, since $\pi\otimes1$ has sign $\operatorname{sgn}(\pi)^{|X|^{n-1}}$ on $n$ positions.
\end{enumerate}

\begin{proof}[Proof of \textup{(F2)}]
Write $\varphi(i,l)=e(-\sum_ja_j(i)b_j(l)/N)$ with integer-valued $a_j,b_j$, $j\in\mathcal J$, where $e(x)=e^{2\pi ix}$ (take $\mathcal J$ the set of values of $i$, $a_j(i)=1_{i=j}$, $b_j(l)=-N\arg\varphi(j,l)/2\pi$). Adjoin a wire $Q(u)$ with alphabet $(\Z/N)^{\mathcal J}$ at each position, with clock and shift matrices $X_j,Z_j$, $Z_jX_j=e(1/N)X_jZ_j$. Put $\mathcal A=\sum_i|i\rangle\langle i|\otimes\prod_jX_j^{a_j(i)}$ and $\mathcal B=\sum_l|l\rangle\langle l|\otimes\prod_jZ_j^{b_j(l)}$. By (T3)(ii), $\mathcal A$ fixes $R_1(I_1)\otimes Q(u)$ and $\mathcal B$ fixes $R_2(I_2)\otimes Q(u)$, so both fix $R_1\otimes R_2\otimes Q(u)$, and so does their commutator. Since $X^aZ^bX^{-a}Z^{-b}=e(-ab/N)$, the commutator is $D_\varphi\otimes1$, and (F0) applies.
\end{proof}

\begin{proof}[Proof of \textup{(F4)}]
The maps fixing the product form a group $\mathcal G$ of functions from the control labels to $\mathrm{Sym}(\Omega)$ under pointwise product, and by (T3)(i) it contains every function of a single $a_j$. For $n=2$, $\sigma,\tau\in\mathrm{Alt}(\Omega)$ and labels $a^0,a'^0$, the pointwise commutator of $a\mapsto\sigma^{[a=a^0]}$ and $a'\mapsto\tau^{[a'=a'^0]}$ equals $[\sigma,\tau]$ at $(a^0,a'^0)$ and $1$ elsewhere. Since $\mathrm{Alt}(\Omega)$ is perfect for $|\Omega|\ge5$, every even permutation is a product of commutators, so $\mathcal G$ contains every function supported at one point with even value, and these generate all $\mathrm{Alt}(\Omega)$-valued functions. Induct on $n$.
\end{proof}

The argument does not give odd permutations: the sign of the value is a homomorphism from the subgroup generated by singly controlled functions to $\{\pm1\}$-valued functions, whose values on the generators have the form $u(a)v(a')$, and a doubly controlled transposition has sign $-1$ at exactly one pair, which is not of that form when both alphabets have at least two elements. By (F5), at radix $2$ every controlled permutation used below, acting position by position, is even; the alphabets $\Omega$ used have at least three positions, so $|\Omega|\ge8$.

\subsection{The line on a finite abelian register}\label{subsec:line}
\begin{lemma}\label{lem:line}
Let $A$ be a finite abelian $\ell$-group, written as a product of cyclic groups, and for real $t$ put
\begin{equation}\label{eq:line}
  r_t(b)=R(b,t)\ \ (b\le t),\qquad r_t(b)=F_AR(t,b)\ \ (b\ge t).
\end{equation}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $r_t$ is a complete geodesic line of speed $\sqrt{w_A}$.
\item The lines $r_t$, $t\in\R$, are pairwise parallel, and $r_t(b)$ is the point of $r_t$ nearest to $r_{t'}(b)$.
\item A group isomorphism $A\to A'$ carries $r^A_t$ to $r^{A'}_t$, and every automorphism of $A$ fixes $r_t$ pointwise.
\item For a product, $r_t^{A\times A'}(b)=r_t^A(b)\otimes r_t^{A'}(b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The two branches agree at $b=t$ since $F_AQ(t)=Q(t)$ by (F1). Each branch is a geodesic ray of speed $\sqrt w$: the first by (T1), the second as the image under the isometry $F_A$ of the (T1)-geodesic $b\mapsto R(t,b)$. The path through $Q(t)$ gives $d(R(t-s,t),F_AR(t,t+s'))\le\sqrt w(s+s')$, and by (P0) it remains to prove
\[
  d(R(t-s,t),F_AR(t,t+s'))\ge\sqrt w(s+s')\qquad(s,s'>0). \tag{$*$}
\]
\emph{Products.} If $(*)$ holds for $A$ and $A'$, it holds for $A\times A'$: by (T2) the forward templates are products, $F_{A\times A'}=F_A\otimes F_{A'}$, so \eqref{eq:line} for $A\times A'$ is the product of the two paths, and (S2) adds the squared distances. This proves (4) and reduces $(*)$ to cyclic $A$.

\emph{Base.} For $A=\Z/\ell$, $(*)$ is (T4).

\emph{Induction for $A=\Z/mn$}, with $m,n$ smaller nontrivial powers of $\ell$. Write the input label $i+mj$ and the frequency $l+nh$, $0\le i,h<m$, $0\le j,l<n$. The pairing exponent is $ih/m+jl/n+il/(mn)$ modulo $1$. So, with the input alphabet ordered by $(i,j)$ and the output alphabet by $(h,l)$,
\[
  F_{mn}=(F_m\otimes1)\cdot D\cdot(1\otimes F_n),\qquad D=\operatorname{diag}e(il/(mn))\ \text{on the labels }(i,l).
\]
By (T2), $R_{mn}(b,t)=R_m(b,t)\otimes R_n(b,t)$. Apply the isometry $F_m^{-1}\otimes1$ to the two points of $(*)$; they become
\[
  x=\bigl(F_m^{-1}R_m(t-s,t),R_n(t-s,t)\bigr),\qquad Dy,\quad y=\bigl(R_m(t,t+s'),F_nR_n(t,t+s')\bigr).
\]
Let $z=(R_m(t,t+s'),R_n(t-s,t))$. The segment $[z,x]$ changes the first factor only, along the image under $F_m^{-1}$ of the part of $r^{(m)}_t$ between parameters $t+s'$ and $t-s$ (here $F_m^{-1}R_m=F_mR_m$ since $F^{-1}=F\circ$negation and negation fixes forward templates); by induction it is a geodesic of length $\sqrt{w_m}(s+s')$, with initial part $b\mapsto R_m(t,b)$, $b$ from $t+s'$ down to $t$. The segment $[z,y]$ changes the second factor only, along $r^{(n)}_t$ from $t-s$ to $t+s'$, a geodesic of length $\sqrt{w_n}(s+s')$ with initial part $b\mapsto R_n(b,t)$. The angle at $z$ between them is $\pi/2$, by (S2). And $D$ fixes $z$ and both initial parts: every point there is a product of two forward templates, on the labels $i$ and $l$, whose intervals share the tap $t$, and $D$ is a diagonal phase in $(i,l)$ with values $mn$-th roots of unity, so (F2) applies. So $[z,Dy]=D[z,y]$ has the same germ at $z$ as $[z,y]$, the angle at $z$ between $[z,x]$ and $[z,Dy]$ is $\pi/2$, and by (P0)
\[
  d(x,Dy)^2\ge d(z,x)^2+d(z,Dy)^2=(w_m+w_n)(s+s')^2=w_{mn}(s+s')^2 .
\]
This is $(*)$ for $\Z/mn$, and proves (1).

(2) For $b\le\min(t,t')$, (T1) gives $d(r_t(b),r_{t'}(b'))^2=w[(b-b')^2+(t-t')^2]$, and for $b\ge\max(t,t')$ the same holds after removing $F_A$. So two lines are at bounded distance at both ends, hence parallel (P3), and the nearest point of $r_{t'}$ to $r_t(b)$ is $r_{t'}(b)$ on the negative side, hence everywhere by the flat strip.

(3) Let $\varphi\colon A\to A'$ be an isomorphism and $P_\varphi$ the induced relabelling. It maps forward templates to forward templates ((T2) and (F1) for the composite alphabet bijection), and $P_\varphi F_A=F_{A'}P_{\hat\varphi}$ with $\hat\varphi$ the dual relabelling of the characters. So $P_\varphi F_AR_A(t,b)=F_{A'}P_{\hat\varphi}R(t,b)=F_{A'}R_{A'}(t,b)$. For $A=A'$ automorphisms fix $r_t$ pointwise.
\end{proof}

The lines for $\Z/4$ and for $(\Z/2)^2$ share the negative ray and differ beyond $Q(t)$: the argument does not identify cyclic Fourier with digitwise Fourier.

\subsection{The two caps}\label{subsec:caps}
Let $A$ be as in \Cref{lem:line}. Fix the bottom $0$ and caps $0<\epsilon<T_c$. Put $c_t=R(0,t)$ for $t\ge0$, $c=c_\epsilon$ and $h=c_{T_c}$. Let $\gamma$ be the line $r_\epsilon$ with unit-speed parameter and $\gamma(0)=c$, with Busemann functions $B_\pm$. On a pair of registers with labels $(a,b)$ put $L(a,b)=(a,b+a)$ and $U(a,b)=(a+b,b)$. A centred state $x$, possibly with spectators, is \emph{capped to error $e$} if $d(L(x\otimes c),x\otimes c)\le e$ and $d(U(x\otimes h),x\otimes h)\le e$, and \emph{exactly capped} if $e=0$ \cite[Definition~D.5]{AC}.

\emph{Step 0.} $B_+(c_t)=B_-(c_t)=0$ for $t\ge0$: $c_t=r_t(0)$ lies on a line parallel to $\gamma$ whose nearest point on $\gamma$ is $\gamma(0)$ (\Cref{lem:line}(2)), and (P3) applies.

\emph{Step 1.} For $i=1,2$ let $B_i^\pm$ be the Busemann functions of the line $\gamma$ placed in slot $i$ of the pair of registers, the other slot at $c$, based at $c\otimes c$. Then on the pair space
\begin{equation}\label{eq:busemann}
  B_2^-\circ L=B_1^-\circ U,\qquad B_1^+\circ L=B_2^+\circ U .
\end{equation}
Indeed let $\sigma=LU^{-1}$, so $\sigma(a,b)=(a-b,a)$; then $\sigma=S\circ\kappa$ with $\kappa(a,b)=(a,a-b)$ and $S$ the exchange, and $\kappa=(\text{negation in slot }2)\circ L^{-1}$. $\sigma$ fixes $c\otimes c$, since $\kappa$ is a controlled permutation between equal intervals and $S$ exchanges equal factors. \emph{Negative end:} for $b\le0$ the interval $[b,\epsilon]$ contains $[0,\epsilon]$, so $\kappa$ fixes $R(b,\epsilon)\otimes c$ by (T3)(i) and $\sigma(R(b,\epsilon)\otimes c)=c\otimes R(b,\epsilon)$; so $\sigma$ carries the negative ray of slot $1$ onto that of slot $2$ and fixes the base point, giving $B_2^-\circ\sigma=B_1^-$. \emph{Positive end:} for $b\ge\epsilon$ consider $Q(\epsilon)\otimes F_AR(\epsilon,b)$. $L^{-1}$ acts on it as $(1\otimes F_A)D'(1\otimes F_A)^{-1}$, where $D'$ is the pairing phase between the label of the wire and that of $R(\epsilon,b)$; $D'$ is a unitary on $Q(\epsilon)$ controlled by $R(\epsilon,b)$, whose interval contains $\epsilon$, so it fixes $Q(\epsilon)\otimes R(\epsilon,b)$ by (T3)(ii). Hence $L^{-1}$, and negation in slot $2$, fix $Q(\epsilon)\otimes F_AR(\epsilon,b)$, so $\kappa$ does and $\sigma(Q(\epsilon)\otimes F_AR(\epsilon,b))=F_AR(\epsilon,b)\otimes Q(\epsilon)$. The ray $b\mapsto Q(\epsilon)\otimes F_AR(\epsilon,b)$ is at constant distance $\sqrt w\epsilon$ from the positive ray of slot $2$, and its image at the same distance from that of slot $1$. So $\sigma$ carries the positive end of slot $2$ to that of slot $1$, and by (P2) $B_1^+\circ\sigma$ and $B_2^+$ differ by a constant, which is $0$ since $\sigma$ fixes $c\otimes c$.

\emph{Step 2.} If $x$ is exactly capped, then $L$ fixes $x\otimes c_t$ for $0\le t\le\epsilon$ and $U$ fixes $x\otimes c_t$ for $t\ge T_c$. For the first, take the registers $x,c,c_t$ with labels $(a,b,e)$: $b\mapsto b+a$ fixes the product (the lower cap test with a spectator), $e\mapsto e+b$ fixes it by (F3) since $[0,t]\subset[0,\epsilon]$, and their commutator is $e\mapsto e-a$ with $b$ unchanged; by (F0) $(a,e)\mapsto(a,e-a)$ fixes $x\otimes c_t$, hence so does $L$. For $U$ take $c_t,h,x$ with $t\ge T_c$: adding the label of $c_t$ to that of $h$ is free by (F3), adding the label of $h$ to that of $x$ is the upper cap test, and the commutator adds the label of $c_t$ to that of $x$.

\begin{lemma}[exact caps]\label{lem:caps}
If $x$ is centred and exactly capped, then $B_+(x)=B_-(x)=0$; so $x$ lies on a line parallel to $\gamma$, in the cross-section $Y\times\{0\}$ of $P(\gamma)$ through $c$.
\end{lemma}

\begin{proof}
Put $f_1(t)=B_2^-(L(x\otimes c_t))=B_1^-(U(x\otimes c_t))$ and $f_2(t)=B_1^+(L(x\otimes c_t))=B_2^+(U(x\otimes c_t))$ for $t\ge0$, using \eqref{eq:busemann}. Both are convex, since $t\mapsto x\otimes c_t$ is a geodesic, $L$ is an isometry and Busemann functions are convex. A Busemann function of slot $i$ sees only slot $i$: by (S2), $d(x\otimes c_t,\gamma(u)\otimes c)^2=d(x,\gamma(u))^2+d(c_t,c)^2$, and $\sqrt{D^2+\delta^2}-D\to0$; so $B_1^\pm(x\otimes c_t)=B_\pm(x)$ and $B_2^\pm(x\otimes c_t)=B_\pm(c_t)=0$. On $[0,\epsilon]$, $L$ fixes $x\otimes c_t$ (Step~2), so $f_1=0$ and $f_2=B_+(x)$; on $[T_c,\infty)$, $U$ fixes $x\otimes c_t$, so $f_1=B_-(x)$ and $f_2=0$. By (P6), $B_-(x)=0$ and $B_+(x)=0$; then (P3).
\end{proof}

\begin{lemma}[approximate caps]\label{lem:capsapprox}
If $x$ is centred and capped to error $e$, there is, in a spectator extension, a centred exactly capped $x^*$ with $d(x,x^*)\le4e$. The constant does not depend on $\epsilon$, $T_c$, $A$, the number of positions or the spectators.
\end{lemma}

\begin{proof}
For $m\ge0$ let $\cX_m$ be the space of the registers $h^m,x,c^m$ ($m$ fresh copies of $h$, the registers of $x$, $m$ fresh copies of $c$), and $\iota_m\colon\cX_m\to\cX_{m+1}$, $y\mapsto h\otimes y\otimes c$, isometric by (S2). The union is CAT(0), since every triangle lies in one $\cX_m$ and geodesics are unique; let $\cX_\infty$ be its completion, a subspace of the spectator-completed space of (S4), and $X$ the image of $x$. Let $G_m$ be the group of integer matrices $g=\begin{pmatrix}1&0&0\\ \beta&1&0\\ \Delta&\alpha&1\end{pmatrix}$ acting on label vectors $(h_1,\dots,h_m;a;c_1,\dots,c_m)$: the label $a$ of $x$ receives $\beta\cdot h$, and the labels of the $c$'s receive $\Delta h+\alpha a$. The $G_m$ act by isometries (S3) compatibly with $\iota_m$, so $G_\infty=\bigcup G_m$ acts on $\cX_\infty$.

\emph{Claim: $d(gX,X)\le4e$ for $g\in G_\infty$.} Write $A_\alpha\colon c\mapsto c+\alpha a$, $B_\beta\colon a\mapsto a+\beta\cdot h$, $C_\Delta\colon c\mapsto c+\Delta h$; then $g=C_{\Delta-\alpha\beta}A_\alpha B_\beta$, so $d(gX,X)\le d(CX,X)+d(A_\alpha X,X)+d(B_\beta X,X)$. $C_\Delta$ fixes $X$ by (F3), since $[0,T_c]\supset[0,\epsilon]$. For $A_\alpha$, pass to $m+1$ copies and write $(\alpha,0)=(\alpha,1)-e_{m+1}$; both vectors are primitive, a primitive $v$ equals $We_1$ for some $W\in\GL_{m+1}(\Z)$, and $A_v=\hat WA_{e_1}\hat W^{-1}$ with $\hat W$ acting on the labels of the $c$'s. $\hat W$ fixes $X$, since $\GL_{m+1}(\Z)$ is generated by elementary matrices, sign changes and permutations, which fix $c^{\otimes(m+1)}$ by (F3) and (F1). So $d(A_vX,X)=d(L(x\otimes c),x\otimes c)\le e$ and $d(A_\alpha X,X)\le2e$; likewise $d(B_\beta X,X)\le2e$ with the copies of $h$ and the upper cap test.

By (P5) the orbit has a $G_\infty$-fixed circumcentre $x^*$ with $d(x^*,X)\le4e$, centred since the centred points are closed, convex and $G_\infty$-invariant ((S1), (S3)). For $y\in\cX_m$ with $d(y,x^*)\le\delta$, the element of $G_{m+1}$ adding $a$ to the label of the new copy of $c$ fixes $x^*$, so it moves $y$ by at most $2\delta$; by (S2) this displacement is $d(L(y\otimes c),y\otimes c)$ for an external fresh $c$. So $d(L(x^*\otimes c),x^*\otimes c)\le4\delta$; let $\delta\to0$. The same works for $U$ and $h$.
\end{proof}

\begin{corollary}\label{cor:caps}
If $x$ is centred and capped to error $e$, it is within $4e$ of the cross-section $Y\times\{0\}$ of $P(\gamma)$, in a spectator extension, and $d(\tau_s^+\tau_s^-x,x)\le8e$, $d(\tau_s^-\tau_s^+x,x)\le8e$ for every $s\ge0$.
\end{corollary}

\begin{proof}
\Cref{lem:caps} for $x^*$, and (P4): $\tau^\pm_s$ are inverse on $P(\gamma)$ and $1$-Lipschitz.
\end{proof}

\subsection{The carry on the upper word, and nested readings}\label{subsec:carry}
The end contractions $\tau_s^\pm$ are those of (P4) for $\gamma=r_\epsilon$; by \Cref{lem:line}(2) the lines $r_\epsilon$ have the same two ends, so $\tau_s^\pm$ do not depend on $\epsilon$. An upper word is not a quotient statistic: on $\Z/\ell^{2h}$ the labels $0$ and $1$ have the same upper word while their translates by $\ell^h-1$ do not, and multiplication by $1+\ell^h$ changes the upper word of $u+\ell^hv$ by $u$. The argument below prices only a permutation controlled by one carry bit.

Let $A$ be cyclic of order $mn$, a power of $\ell$, with labels $y=y_0+my_1$, $0\le y_0<m$, $0\le y_1<n$, $n>1$, and let ``low'' and ``high'' be the registers with alphabets $[m]$ and $[n]$, so $R_A(b,t)=R_{\mathrm{low}}(b,t)\otimes R_{\mathrm{high}}(b,t)$ by (T2). For $0<\epsilon<T_c$ and $\beta\le0$ put
\[
  E_\epsilon^{(\beta)}=R_{\mathrm{low}}(\beta,\epsilon)\otimes R_{\mathrm{high}}(\beta,T_c),\qquad E_\epsilon=E^{(0)}_\epsilon ,
\]
a state of the register with label group $A$; write $w_\ell$ for the squared template speed of one radix digit, and $c=R_A(0,\epsilon)$, $h=R_A(0,T_c)$.

\begin{proposition}[the carry]\label{prop:carry}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The lower cap test is exact: $L$ fixes $E_\epsilon\otimes c$.
\item The upper cap test moves $E_\epsilon\otimes h$ by at most $e_U=2q_\ell\sqrt{w_\ell}(T_c-\epsilon)$, where $q_2=2$.
\item $\tau_s^-E_\epsilon=E_\epsilon^{(-M)}$ for $s=\sqrt{w_A}M$ and every $M\ge0$.
\item $d(\tau_s^+E^{(-M)}_\epsilon,E_\epsilon)\le8e_U$ for every $M\ge0$.
\item With $\mathrm{step}^{(\beta)}=R_{\mathrm{low}}(\beta,0)\otimes R_{\mathrm{high}}(\beta,T_c)$, $d(\tau_s^+\mathrm{step}^{(-M)},\mathrm{step}^{(0)})\le16q_\ell\sqrt{w_\ell}T_c$ for every $M\ge0$.
\item For a product of $\nu$ cyclic coordinates the bounds in \textup{(2), (4), (5)} are multiplied by at most $\nu$.
\end{enumerate}
\end{proposition}

In signal units $w_\ell=\log\ell/r$, so (5) reads at most $32T_c\sqrt{\log2/r}$ at radix $2$: an error $O(r^{-1/2})$, uniform in $M$.

\begin{proof}
(1) $L$ adds $y=y_0+my_1$ to the label $b$ of $c$: this is $b\mapsto b+y_0$, controlled by ``low'', followed by $b\mapsto b+my_1$, controlled by ``high''; both controlling intervals contain $[0,\epsilon]$, and (T3)(i) applies twice.

(2) Let $x=x_0+mx_1$ be the label of $h$. In split coordinates $U=A_1\circ A_0\circ K$ with $K\colon y_1\mapsto y_1+\kappa\bmod n$, $\kappa=1_{x_0+y_0\ge m}$, $A_0\colon y_0\mapsto y_0+x_0\bmod m$ and $A_1\colon y_1\mapsto y_1+x_1\bmod n$, where $\kappa$ is computed from the original $y_0$. $A_0$ and $A_1$ are permutations of ``low'' and ``high'' controlled by $h$, whose interval $[0,T_c]$ contains both of theirs, so they fix $P=E_\epsilon\otimes h$ by (T3)(i), and $d(UP,P)=d(KP,P)$. Translation by $1$ on $\Z/n$ is $(y\mapsto1-y)\circ(y\mapsto-y)$, and each involution is a product of at most $\lfloor n/2\rfloor$ disjoint transpositions; at $\ell=2$ each forms one list of at most $(n/\ell)\lfloor\ell/2\rfloor$ transpositions. So $K=K_{\iota_1}\circ\dots\circ K_{\iota_q}$, $q\le q_\ell$, where $K_\iota$ applies the involution $\iota$ to $y_1$ when $\kappa=1$; no $K_\iota$ changes $\kappa$. Fix one list $\iota$ and a bijection $\phi\colon[n]\to[n/\ell]\times[\ell]$ putting each transposition inside one fibre $\{j\}\times[\ell]$; then $\iota=\phi^{-1}\circ((j,\delta)\mapsto(j,\sigma_j(\delta)))\circ\phi$ with involutions $\sigma_j$ of $[\ell]$. The relabelling $\hat\phi$ of ``high'' fixes $P$ (F1), so $d(K_\iota P,P)=d(K'P,P)$ where $K'$ maps $(j,\delta)$ to $(j,\sigma_j(\delta))$ when $\kappa=1$. By (T2), $R_{\mathrm{high}}(0,T_c)=R_{[n/\ell]}(0,T_c)\otimes R_{[\ell]}(0,T_c)$ in the relabelled coordinates; let $P'$ be $P$ with the last factor replaced by $R_{[\ell]}(0,\epsilon)$, so $d(P,P')=\sqrt{w_\ell}(T_c-\epsilon)$ by (T1) and (S2). $K'$ fixes $P'$: for each value of $(x,j)$ the map $(y_0,\delta)\mapsto(y_0,\sigma_j(\delta)^{\kappa(x_0,y_0)})$ is a bijection of $[m]\times[\ell]$; by (T2) the registers $y_0$ and $\delta$ of $P'$, both on $[0,\epsilon]$, form one register on $[0,\epsilon]$ with alphabet $[m]\times[\ell]$, and the registers $x$ and $j$, both on $[0,T_c]$, form one register on $[0,T_c]$; so $K'$ is a label permutation of the first controlled by the second, and (T3)(i) applies. Hence $d(K'P,P)\le d(K'P,K'P')+d(P',P)=2\sqrt{w_\ell}(T_c-\epsilon)$, and summing over the $q$ lists gives (2).

(3) $\beta\mapsto E^{(\beta)}_\epsilon$, $\beta\le0$, is a geodesic ray of speed $\sqrt{w_{\mathrm{low}}+w_{\mathrm{high}}}=\sqrt{w_A}$ from $E_\epsilon$ ((T1), (T2), (S2)), at constant distance $\sqrt{w_{\mathrm{high}}}(T_c-\epsilon)$ from the negative ray $R_A(\beta,\epsilon)$ of $\gamma$; by the uniqueness in (P1) it is $\rho^-$ from $E_\epsilon$.

(4) By (1), (2) and \Cref{cor:caps} with $e=e_U$, $d(\tau^+_s\tau^-_sE_\epsilon,E_\epsilon)\le8e_U$; use (3).

(5) $d(\mathrm{step}^{(\beta)},E^{(\beta)}_\epsilon)=\sqrt{w_{\mathrm{low}}}\epsilon$ for $\beta=-M$ and $\beta=0$ (T1), and $\tau^+_s$ is $1$-Lipschitz and independent of $\epsilon$; so the left side is at most $8e_U+2\sqrt{w_{\mathrm{low}}}\epsilon$ for every $\epsilon\in(0,T_c)$. Let $\epsilon\downarrow0$.

(6) For $A=\prod A_i$ the upper cap test is the composite of the coordinate tests, and the carries of different coordinates act on different registers.
\end{proof}

This gives nothing for a general unit acting on the upper word.

\begin{proposition}[nested subgroup statistics]\label{prop:nested}
Let $G$ be a finite abelian $2$-group used as label group, $G=K_0\supset K_1\supset\dots\supset K_q=0$ a chain of subgroups, and $\Sigma_j$ a set of coset representatives of $K_{j-1}/K_j$ in $K_{j-1}$. Every $g\in G$ is uniquely $t_1+\dots+t_q$ with $t_j\in\Sigma_j$, and $(t_1,\dots,t_j)$ determines $g\bmod K_j$. Let $\tau_1\ge\dots\ge\tau_q\ge0$ and, for $\beta\le0$, $Y^{(\beta)}=\bigotimes_jR_{\Sigma_j}(\beta,\tau_j)$. Then $\tau_s^+Y^{(-M)}=Y^{(0)}$ exactly, for $s=\sqrt{w_G}M$ and every $M\ge0$. The same holds for any other choice of symbol coordinates compatible with the nested partitions, and two such choices give the same states $Y^{(\beta)}$.
\end{proposition}

\begin{proof}
First let all $\tau_j\ge\epsilon>0$ and $T^*>\tau_1$. \emph{Lower cap $\epsilon$:} $L$ adds $g=t_1+\dots+t_q$ to a fresh label on $[0,\epsilon]$ by $q$ successive permutations, the $j$-th controlled by $\Sigma_j$, whose interval contains $[0,\epsilon]$; (T3)(i). \emph{Upper cap $T^*$:} $U$ adds a fresh label $\psi=u_1+\dots+u_q$ on $[0,T^*]$. In symbol coordinates the sum is computed from the hot end: $t'_j$ is the representative of $t_j+u_j$ plus the carry from the symbols $1,\dots,j-1$, so $t'_j=f_j(t_1,\dots,t_j;\psi)$ with $f_j$ a bijection in $t_j$ for fixed other arguments. Apply these for $j=q,q-1,\dots,1$, each with the old values of the hotter symbols. The $j$-th step is a permutation of the register $\Sigma_j$ on $[0,\tau_j]$, controlled jointly by $\Sigma_1,\dots,\Sigma_{j-1}$ and $\psi$, whose intervals all contain $[0,\tau_j]$; it acts position by position, so it is even (F5), and (F4) applies. So $Y^{(0)}$ is exactly capped, lies in $P(\gamma)$ by \Cref{lem:caps}, where $\tau^\pm$ are inverse (P4), and as in \Cref{prop:carry}(3) $\tau^-_sY^{(0)}=Y^{(-M)}$. Hence $\tau^+_sY^{(-M)}=Y^{(0)}$. For times $\tau_j<\epsilon$ replace $\tau_j$ by $\epsilon$ and let $\epsilon\downarrow0$; both sides move by at most $\sum_j\sqrt{w_{\Sigma_j}}\epsilon$. Two choices of symbol coordinates differ by a triangular relabelling, which fixes $Y^{(\beta)}$ for every $\beta$ by the same use of (F4).
\end{proof}

In \Cref{prop:nested} the carry runs from hot symbols to cold ones and is free; in \Cref{prop:carry} it runs from the cold low word to the hot high word and costs $e_U$. This is the whole difference between a subgroup statistic and an upper word.

\subsection{Recentering, energy and realization}\label{subsec:recenter}
Fix $k$ and a finite list $\mathcal R_0$ of registers with label groups that are products of cyclic $2$-groups, let $\cX$ be the centred space of $\mathcal R_0$ with spectators (S4), and $\gamma$ the product line of the registers of $\mathcal R_0$, each at its own speed. For $M>0$ put $\rho_M=\tau_s^+$, with $s$ the length of $\gamma$ between bottoms $-M$ and $0$. A state has \emph{caps $[0,H]$ at bottom $-M$ to error $e$} if it passes the two tests of \S\ref{subsec:caps} against $R(-M,0)$ and $R(-M,H)$ to error $e$.

\begin{proposition}\label{prop:recenter}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\rho_M$ is $1$-Lipschitz on $\cX$.
\item $\rho_MR(-M,t)=R(0,t)$ for $t\ge0$; in particular the lower anchor $R(-M,0)$ goes to $Q(0)$. Every nested product $Y^{(-M)}$ of \Cref{prop:nested} goes to $Y^{(0)}$, and the upper step goes to within $16q_\ell\sqrt{w_\ell}H$ of the upper step (\Cref{prop:carry}(5)).
\item If $x,x'$ have caps $[0,H]$ at bottom $-M$ to errors $e,e'$, then $d(x,x')-8(e+e')\le d(\rho_Mx,\rho_Mx')\le d(x,x')$; the loss does not depend on $M$.
\item $\rho_M$ commutes with every label isomorphism and every automorphism of a label group, $\rho_M(x\otimes y)=\rho_Mx\otimes\rho_My$ for states on disjoint sublists, and $\rho_M$ commutes with spectator extension.
\item For a finite tuple $X=(X_i)$ of boundary data on the holes of a fixed finite cover, with all lifts, related by label automorphisms under the deck group, $J(\rho_MX)\le J(X)$: the degree-normalized transport energy does not increase.
\item A finite diagram of states $\rho_Mx_a$, with finitely many distances, cap and exchange tests, tensor products, label permutations on the finite-bottom registers, fixed geodesic operations and hole energies, is realized within any tolerance at every sufficiently high dyadic replica level.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) (P4). (2) $R(-M,t)=r_t(-M)$ lies on $r_t$, which is parallel to $\gamma$ and synchronized with it (\Cref{lem:line}(2)); on the parallel set $\tau^+$ is translation (P4), so the image is $r_t(0)=R(0,t)$. The other clauses are \Cref{prop:nested} and \Cref{prop:carry}(5). (3) The upper bound is (1). By \Cref{lem:capsapprox} there are exactly capped $x^*,x'^*$ in one spectator extension $\cX_\infty$, built with copies of the two anchors common to both states, with $d(x,x^*)\le4e$ and $d(x',x'^*)\le4e'$; they lie in $P(\gamma)$ by \Cref{lem:caps}, where $\rho_M$ is an isometry, and $\rho_M$ on $\cX_\infty$ restricts to $\rho_M$ on $\cX$ (P4). So $d(\rho_Mx,\rho_Mx')\ge d(x^*,x'^*)-4(e+e')\ge d(x,x')-8(e+e')$. (4) A label isomorphism carries $\gamma$ to the corresponding line and an automorphism fixes $\gamma$ pointwise (\Cref{lem:line}(3)); use (P4). For a product, $u\mapsto\rho^+_x(a_1u)\otimes\rho^+_y(a_2u)$, with $a_i$ the two speed fractions, is a unit-speed ray (S2) at bounded distance from the positive ray of the product line, so it is the ray from $x\otimes y$ by (P1); a spectator extension is the case of a reference point on a constant line. (5) Fix $N>s$ and let $\Gamma$ be the constant tuple with value $\gamma(N)$ at every hole and lift; it is a legitimate datum, since label automorphisms fix $\gamma(N)$. $X$ and $\Gamma$ are bounded by an origin bound depending on $N$. By (E1), $J$ is convex along the geodesic of tuples from $X$ to $\Gamma$ and $J(\Gamma)=0$, so $J(([X_i,\gamma(N)]_{s/N})_i)\le(1-s/N)J(X)$. As $N\to\infty$ the point $[X_i,\gamma(N)]_{s/N}$ tends to $\tau^+_sX_i$ for each of the finitely many $i$, these points stay within $s$ of the $X_i$, and $J$ is continuous on finite tuples (E1). So $J(\rho_MX)\le J(X)$; the covering degree is the same on both sides. (6) This is (E2), \cite[\S H4c]{AC}, whose hypotheses are checked in \Cref{tab:C2}.
\end{proof}

At radix $2$ each conclusion is also a clause of \cite[Lemma~H.2]{AC} and \cite[\S H4c]{AC} in their dyadic setting: (3) and (4) are H.2(1)--(2), \Cref{prop:carry}(5) is H.2(3) (an $O(1)$ move of the upper-digit step, $O(r^{-1/2})$ in signal units), and (5) is H.2(4).

\emph{The bottom limit.} The states of \cite[\S D2]{AC} have bottom $-\infty$. A state of the diagram is given by representatives $x^{(M)}$ with bottom $-M$ and cap errors $e(M)\to0$, with no rate. By (3) the distances between the $\rho_Mx^{(M)}$ converge to the distances between the states, since the loss is independent of $M$; by (2) the anchors and templates have the literal finite-bottom templates as images. So the family $\rho_M$ defines the recentered diagram in a pointed limit of finite-bottom systems; no uniqueness of the limit is used.

\emph{Where the states come from.} The grid Maxwell states in Hodge-orthonormal frames are localized points of the pad \cite[Theorems~G.9, G.12]{AC}; their canonical restrictions to a band are within $Ce^{-cn}$ of capped states on the band of radius $n$ \cite[Definition~E.1]{AC}, so they are capped to an error tending to zero in the inner band limit, which is the case of (3). They are centred: the anchors are centred \cite[Theorem~B.13(2)]{AC}, unitary relabellings preserve centres (\Cref{lem:S3}), the centred points are closed and convex (S1), and the centre of a $W$ map is harmonic \cite[\S C4, after Theorem~C.5]{AC}. At a fixed $k$ the integral monodromy acts by automorphisms of the label group at every position, which is the case of (4) and (5).

\begin{table}[ht]
\centering\small
\caption{Hypotheses of the cited results and where they are met.}\label{tab:C2}
\begin{tabular}{p{0.38\textwidth}p{0.55\textwidth}}
\hline
Hypothesis & How it is met \\
\hline
\cite[Theorem~G.12]{AC}: integral polarized variation of pure Hodge structure on a hyperbolic curve of finite type, Hodge types in the grid range, uniform in bounded rank, and for canonical restrictions to any common digit band & The carriers are the cohomology of smooth projective families over the regular open (\S\ref{sec:geometry}) with lattice modulo torsion and geometric polarization, restricted to a line, with tensors, duals and twists; $\mathbb P^1$ minus $N_p\ge3$ points with $N_p\le N_0$ independent of $k$; weight zero gives types $(i,-i)$, and the grid range $N\ge\max|i|$ is fixed before $k$; the hyperbolic area is $2\pi(N_p-2)$. Used on the bands of \Cref{lem:holes} and \S\ref{subsec:transportbound}(2). \\
\Cref{lem:holes}: a line with at most $N_0$ punctures, disjoint regular coordinate disks of radii $2e^{-C_1k}$ & \S\ref{subsec:carrier} gives disks of radius at least $e^{-Ck}$ at every endpoint; take $C_1\ge C+1$. \\
\cite[Theorem~C.29]{AC}: finite branched cover of a closed surface trivializing a flat unitary register bundle; two disjoint coordinate disks away from branching; modes $-L,\dots,-1$ prescribed at one point; meromorphic extension obeying the monodromy with other poles in a fixed divisor; modes $0,\dots,M-1$ read at the other; $\lambda L,\lambda M$ in a compact subinterval of $(0,\infty)$; $\lambda\log^+\|T\|$ bounded & The label action is by permutation matrices through the finite group of \S\ref{subsec:carrier}; the holes are the coordinate disks of radius $b_0=e^{-C_2k}$; $FP/(z-z_0)^{D_c}$ with $\deg P<D_c$ has the prescribed negative modes and is equivariant; the poles of $F$ lie over the punctures with orders fixed at $k$ and $\deg P<D_c$ gives decay at infinity; $L=M=D_c$ with $\lambda D_c\in[\rho\sqrt r,2\rho\sqrt r]$; $\log\|T\|\le CkD_c+C_k+O(\log2D_c)$ by \eqref{F46}. The dimension $d$ includes the passive registers and excludes the mode and sheet indices. \\
\cite[Lemma~C.28]{AC}: composition, zero-leak block injections and projections, scalar mode cost & \eqref{F56}: the first term is the \cite[Theorem~C.29]{AC} bound divided by $\mathcal R$, the second the scalar cost; on $2D_c$ modes the leak bound does not grow and only the scalar cost doubles. \\
\cite[Lemma~H.2]{AC}, \cite[\S H4c]{AC}: fixed $k$; dyadic label groups; capped states; a finite diagram of recentered states; any tolerance at every sufficiently large dyadic level & $\ell=2$ at $p=7$; the states are capped up to an error vanishing in the inner band limit and centred (above); the map used is $\tau^+$, with the properties of \Cref{prop:recenter}; the diagram consists of endpoints, tests and products (distances) and holes (energies). \\
\cite[\S B10, \S H10a]{AC}: $\sqrt2\in K$; laws of \cite[Theorem~A.1]{AC} on a totally imaginary $K$ fixed through the $B$ limit; countably many tests & $K_k$ contains $F\ni\sqrt2,i$ and does not depend on $B,n_r$ (\S\ref{subsec:format}); the tests are countable at $k$ (\S\ref{subsec:selection}). \\
\hline
\end{tabular}
\end{table}
\section{Preparing the pure letters: preparations, counts and the sample}\label{sec:prep}

\subsection{The finite preparations and the transport bound}\label{subsec:transportbound}
The inputs at infinity concern families of pure states: \Cref{prop:recenter} for the recentering and the finite diagram, the energy of holes (\Cref{lem:holes}), the tail bound for capped endpoints (\Cref{lem:capA}) and the meromorphic transport (\Cref{prop:merotransport}). Fix a bounded number of ranks, Hodge types and independent hyperbolic lines, with an integral weight-zero polarized variation on each line. On the active strings use the finite-order label action, on modes and auxiliaries the identity. Metric comparisons are after recentering, with one representative per shared endpoint. For a given accuracy and all large $k$, at each fixed $k$ one may work at every sufficiently high dyadic level for the finite list of endpoints, cap tests, spectator exchanges, tensor products, the distances determining the comparison triangles, and holes on all sheets (\Cref{prop:recenter}(6)). Additions on labels always include their repetitions on the strings.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item At a line vertex the ideal object is the Hodge grid state in an orthonormal Hodge frame on the physical lattice, canonically cut to the whole band. It is centred and capped, and its distance to the lower anchor $O$ is bounded in signal units by \cite[Theorem~D.12]{AC}. Endpoints with common spectators have uniformly vanishing squared tails relative to their anchors: the cap tests give small displacement under the signed exchange through the two anchors; exchanging the operative block with the corresponding block of each of $m$ fresh anchors and averaging dilutes the distance to the anchored product by $\sqrt m$, using centred products; and the distance-to-interval bound then gives \Cref{lem:capA}. The comparisons of the signed exchanges to the products with the actual spectator lists swapped are included.
\item On each line the hypotheses give a field of Lipschitz constant at most $\exp(C_0k)$ and transport energy $o(r/k)$ times the area \cite[Theorem~G.12]{AC} (\Cref{tab:C2}); the local horizontal pair is the Higgs entry and its adjoint, giving the paired antidiagonal form of \cite[Theorem~G.9]{AC} in the ordered representation, with inverse dual on the labels. The area is bounded by the puncture count of \S\ref{subsec:carrier}. For holes of radius $\exp(-C_2k)$ with $C_2$ large, \Cref{lem:holes} applies on both orientations of the ordered pair: the degree-normalized transport energy of their centre data is at most $\epsilon_kkr$ in raw units, $\epsilon_k\to0$, and the recentering and product realization do not increase it (\Cref{prop:recenter}(5)). The realized hole values are canonical band restrictions of the field values and are capped by the band interval. At fixed $k$ take the auxiliary finite realization error in squared signal energy below $k^{-3}$.
\item Take the frame of \S\ref{subsec:carrier} and the operator \eqref{F37} with $\lambda D_c\in[\rho\sqrt r,2\rho\sqrt r]$, $0<\rho\le1$, with common radii on the line through the two vertices. The lifted label bundle is unitary and trivialized on a finite cover of degree independent of the cloud width, and each arithmetic frame is meromorphic there with the bounds \eqref{F46}; the extra divisor is outside the enlarged disks. For the meromorphic extension of \cite[Theorem~C.29]{AC} use
\[
  F(z)P(z)/(z-z_0)^{D_c},\qquad \deg P<D_c,
\]
with $P$ found by triangular inversion from the negative modes at $z_0$; after including the powers of the disk radius this gives $J_{z_0}FP$, with $J$ taking the $D_c$ Taylor coefficients, and no pole depending on $D_c$ elsewhere, since the rational scalar part decays at infinity. At $z_1$ keep the first $D_c$ nonnegative modes, multiply by $(z-z_0)^{D_c}$ and undo the disk radius. This is exactly \eqref{F37}, with mode changes of log norm at most $CkD_c+C_k+O(\log(2D_c))$, also for the inverses, by the binomial theorem, the separation of the disks and Cauchy estimates (\Cref{prop:merotransport}). So $\lambda$ times each log norm is bounded at fixed $k$, and $\lambda D_c$ lies in a fixed compact interval in the cloud limit.
\item \cite[Theorem~C.29]{AC} bounds the leak divided by the register dimension and mode count by the raw energy divided by $2\pi\lim\lambda D_c$, and \cite[Lemma~C.28]{AC} applies with all passive registers in the dimension and all injections, projections and scalar changes on modes at their stated costs. The replica normalization introduces no gain: dividing $\lambda$ and the volume gaps by $\sqrt{n_r}$ divides the energy bound by $n_r$, and the covering degree was already divided out. So the two gains for \eqref{F37}, using also the reversed operator, are bounded in signal units by
\begin{equation}\label{F56}
  C(\epsilon_k/\rho+\rho)+o(1).
\end{equation}
The mode changes cost $O(k\lambda D_c/\mathcal R)$. The determinant at constant vertices has zero limiting mean. The chain $Ux,UO,O,y$ has the two outer squared tails above and bounded support for the middle after the cloud limit, by the two operator-norm bounds, so $d^2\le2T_A^2+2A$ times the summed gains, with $T_A$ the $L^2$ excess at $A$ of the relative law (since $u^2\le2(u-A)_+^2+2Au$ for $u\ge0$); the excess can be made small at a fixed $A$ independently of $\rho$. Choose this stop first, then $\rho$ small, then $k$ large. So the operator and its inverse transport the ideal states to arbitrary signal accuracy, also with $2D_c$ modes at fixed ratio.
\end{enumerate}
The variation on a tensor of several factors is an actual pure variation of its own rank with its own orthonormal frame, and the grid state on it uses the grid at the tensor Hodge indices on the full lattice.

\subsection{Recovering a pure start by compressed loops}\label{subsec:loops}
Let $X_0$ be the recentered unknown pure object of a starting fibre, at signal distance $b_0$ from cold, with lattice of dimension $h$. Choose algebraic cycles $v_i$ whose translates span over $\Q$ on the private motions (\S\S\ref{subsec:smoothing}, \ref{subsec:raw}, \ref{subsec:legendre}), on both real copies, with loops acting on one tensor factor at a time and duals through the algebraic polarizations; enlarge the fixed field once and clear the fixed denominators. So a map from a separate integral type-$(0,0)$ lattice with columns $\sum_ia_{ij}v_i$ has fixed source pointwise and is a Hodge arrow; its self and product shears have small displacements in signal units by \cite[Proposition~9.1]{PS} with zero markers at the fixed point; on the coefficient arrays it is a permutation of the two label strings; and under a changed embedding the starting frame change fixes every scaled $v_i$, so the matrix acts covariantly.

Include a finite list of based loops $g$ closed under inverses witnessing spanning. There are integers $a_{gij}$ such that both sets of $h$ columns $v_j^\pm=\sum_{g,i}a_{gij}g^{\pm1}v_i$ are bases over $\Q$: for either sign the determinant is a nonzero polynomial in the coefficients, so their product does not vanish on the whole integer grid. Enlarge the level margins by the two elementary divisor bounds. Here $g$ on vector columns is the integral monodromy, and on the string basis its induced label permutation $\tau(g)$.

Subdivide the private loops into short segments with algebraic vertices in the regular open; the chart radii can be chosen independently of $k$. Use the same algebraic frame at every shared vertex. Across a segment $z_0\to z_1$ use twice the mode length, insert $D_c$ trailing zeros, keep the first $D_c$ modes at the other end, and follow with the inverse scalar translation of length $D_c$; the block is $A_1=\mathrm{Tr}_{z_0-z_1}\,\pr\,U_{2D_c}\,\mathrm{in}$. For a polynomial $P$ of length $D_c$ at $z_0$ multiply by the Taylor inverse of $F$ truncated through $2D_c-1$ and truncate; the result $Q$ has $FQ$ with the same first $2D_c$ coefficients as $P$. On a smaller disc of fixed radius $r_0$ the norm of $FQ$ for unit input is at most $C_kC^{D_c}$, the constants in the base depending on chart radii only, and the term of order $j\ge2D_c$ contributes at most $C_kC^{D_c}(2/r_0)^j|z_1-z_0|^{j-i}$ to row $i<D_c$ at $z_1$. For segments short enough the error is $O_k(\exp(-cD_c))$. So the compressed product $A$ around a loop is $\tau(g)$ and the opposite product $B$ is $\tau(g^{-1})$, each to exponential accuracy. On one origin index with two equal mode sectors use the word
\begin{equation}\label{F57}
  W_g=\begin{pmatrix}1&A\\0&1\end{pmatrix}\begin{pmatrix}1&0\\-B&1\end{pmatrix}\begin{pmatrix}1&A\\0&1\end{pmatrix}\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\end{equation}
which is $\operatorname{diag}(A,B)$ when $AB=BA=1$. Both \eqref{F57} and its exact inverse by reversed shears differ exponentially little from the corresponding ideal block permutations; no inverse of a compressed block is used.

The leak into the repeated state of the off-diagonal map on each segment is bounded by \eqref{F56} with ratio at most two, by \cite[Lemma~C.28]{AC} for injection and projection and the mode cost of the translation; composition across the fixed subdivision adds the costs. For a shear, enlarging its target sector by the off-diagonal image costs at most duplication of identical inputs with norm $\sqrt2$, negligible in the cloud limit, so its gain is bounded by the leak divided by the repeated rank. Apply the tail argument of \S\ref{subsec:transportbound} to the whole invertible operator and its inverse. So each loop word fixes the unknown repeated state up to arbitrarily small signal error, while all matrices in \eqref{F57} are arithmetic; it acts by isometry on presentations, also with an unchanged factor \cite[the paragraph after the proof of Proposition~B.11]{AC}.

On an independent second register use the type-zero point $Y$ of rank $h$. Let $E$ be the product of the cold first register and the exact upper step on the second at bottom zero, $P=X_0\otimes Y$, $O$ the joint cold origin and $a_0=d(O,E)$. By \Cref{prop:carry}, \Cref{prop:recenter} and Hodge symmetry,
\[
  d(Y,\mathrm{step})=o(1),\qquad b_0^2\le a_0^2+o(1):
\]
for the second apply \cite[Theorem~D.12]{AC} against cold on the capped group, then the isometric recentering; the sum of the defects against cold is the length above cold \cite[Proposition~D.11]{AC}; the pure weight-zero state has the same size as the step, its Hodge index sum being zero; and the bound is attained by the step of height $T_c$.

For each $g$ conjugate the cycle addition with columns $\sum_ia_{gij}v_i$ by $W_g$, and let $U_0$ be the product. It almost fixes $P$ and fixes $O$ in the cloud limit, and its matrices and inverses are exponentially close to the exact permutations $V$ given by the two spanning additions with columns $v_j^\pm$ in the two sectors (addition on the second label by the transposed columns applied to the first is conjugated by $\tau(g)$ to addition by the transposes of the $g$-translates: the inverse-dual sign of \eqref{F51}). The separate source of every addition remains fixed. For $E_u=[O,E]_u$, $0\le u\le1$, the old and new hot words under each sector permutation are independent: conditioning on the second label, the added vector is uniform on an image containing $\ell^j$ times the lattice, every coset has uniform upper digits once the cold part has at least $j$ digits, and sorting by the two hot words gives independent coordinates with uniform residual fibres. By the pure apartment, including the cold origin in all unused positions,
\[
  d^2(E_u,VE_u)=2u^2a_0^2 ,
\]
also if the sector sortings differ \cite[Proposition~B.11, Theorem~B.12]{AC}. At fixed $k$ and level let $W=V^{-1}U_0$. Both $W-1$ and $W^{-1}-1$ have strictly negative scaled upper log norm in the cloud limit, by the exponential error and $\liminf\lambda D_c>0$, so $W$ fixes a small order interval about $O$. Approximate $E$ by its clipped version within $e$ at fixed stops $\pm L$; for small $u$ the segment fraction from $O$ to the clipped point lies in that interval, within $ue$ of $E_u$. Hence $d(E_u,U_0E_u)\ge\sqrt2ua_0-2ue$, and by convexity of the displacement along the segment and $U_0O=O$,
\begin{equation}\label{F58}
  d(E,U_0E)\ge\sqrt2a_0-2e .
\end{equation}
No realization error is divided by the small number $u$. Now heat $E$ to $E(Z)$, with hot speed multiplied by $Z>1$. CAT(0) convexity at $E$ between $O$ and $E(Z)$ and \eqref{F58} give $d^2(U_0E,E(Z))\ge(1+Z^2)a_0^2-o_Z(1)$; also $d(P,U_0E)\le b_0+o(1)$ and $d^2(P,E(Z))=b_0^2+(Z-1)^2a_0^2+o_Z(1)$ by the centred product rule and the cap test. So
\begin{equation}\label{F59}
  d^2\bigl(P,[U_0E,E(Z)]_{1/Z}\bigr)\le b_0^2-a_0^2+a_0^2/Z^2+o_Z(1)\le a_0^2/Z^2+o_Z(1).
\end{equation}
Fix $Z$ large before the approximation errors. To remove $Y$, place the estimate on $j$ independent second slots, pad the others by origins and take successive means with fractions $1/i$; on the ideal products this leaves $X_0$ unchanged with second-slot distance at most $d(Y,O)/\sqrt j$ from the cold array \cite[Theorem~B.12]{AC}, approximation errors entering by convexity. The cold auxiliary positions are kept in the word. Auxiliary spectators are used only to compare ideal points, with the same reference on both sides of every arithmetic operation, so they contribute no unpriced input.

\subsection{Pricing the ordinary inputs}\label{subsec:counts}
At infinity the templates of \cite[Theorem~B.13]{AC} and \Cref{lem:interval} are used; at $p$ their literal presentations are kept. Dimensions include both real copies and the repetitions $Bn_r$; a mode index is one common origin index.
\begin{itemize}
\item To prepare $R(b,t)$, $b\le t$, use \Cref{lem:interval}: only digitwise shear, exchange and the pairing phase (a root of unity with a fixed radix character) occur on the physical arrays, with bounded norms and inverses and no dependence on $T$, and the ordinary times are in $\{2b-t,b,t,2t-b\}$. Dilute the companion $Q((b+t)/2)$ onto idle copies by averaging as for \eqref{F59}. This supplies $E$, $E(Z)$, the positive comparison corners and their permutations.
\item A fraction $u$ on a segment from $X$ to $Y$ is approximated by clipping to stops $\pm L$ and the join on a finite mesh of $X[uz]\wedge Y[-(1-u)z]$, by the two-point law \cite[Lemma~B.6, Theorem~B.7 and its proof]{AC}; templates and the data \eqref{F57} have uniform quadratic tails (\Cref{lem:interval}). First choose $j,Z$, then a finite approximation for each tolerance.
\item Each leaf is an ordinary input type as in \eqref{F39}. Ordinary time for a one-sided signal time $u$ is $\sqrt2ku$, since the squared speed of one template coordinate is $\lambda^2\log d/2$. At a scalar shift add its score to every leaf of that copy.
\item Keep complete invertible matrices with rows $(C,D,E')$: equations, output and discards. A join uses both constraint lists and the sum output, keeping a second output among the discards; a meet keeps the difference as an equation and one output; a product uses the Kronecker product, keeps as prefix the whole rectangle through $(C,D)$ in each factor and imposes all but its $D\times D$ corner as equations (the product presentation at infinity, by \cite[Proposition~B.11]{AC}). Appending the invertible public motions changes the output alone. Each completed matrix has an inverse in the ring of series, the inverses of its factors in reverse order, and \Cref{lem:regular} applies to every list of \eqref{F38} built from any finite ordinary list of columns for which \S\ref{subsec:coeffest} gives \eqref{F46}.
\end{itemize}

\begin{lemma}[counts]\label{lem:counts}
Let $N_X$ be the number of rows of a presentation $X$, equal to its number of input columns, $d_X$ its number of output rows, and $a(X)=N_X/d_X\ge1$ its aspect.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $a(\mathrm{leaf})=1$; $a(X\vee Y)=a(X\wedge Y)=a(X)+a(Y)$ for operands of equal output size; $a(X\otimes Y)=a(X)a(Y)$; $a$ is unchanged by a shift, by an invertible motion on the output and by a direct sum of copies indexed at an origin register; a clip $(Y\vee O[-M])\wedge O[M]$ has aspect $a(Y)+2$; a mesh join over $\nu$ points of $X[uz]\wedge Y[-(1-u)z]$ has aspect $\nu(a(X)+a(Y))$.
\item A presentation built from leaves by a tree of $\mathfrak n$ such operations, with meshes of at most $\nu$ points, has aspect at most $(2\nu+2)^{\mathfrak n}$.
\item For operands $A,B$ of output size $d$, the joined list of \eqref{F38} has $N_A+N_B-d$ rows and $N_A+N_B$ inputs; $(C_A,D_A)$ has $N_A$ rows and inputs; $C_B$ has $N_B-d$ rows and $N_B$ inputs. After padding the last by $d$ origin inputs with identity equations, every list has inputs/rows at most $2$ and rows/$d$ at most $2C_{\mathrm{acc}}$.
\item $\lambda^2\log d_{\mathrm{out}}=O_D(r)+o_B(1)$, and the same for the row count of each list.
\item The sites of a list lie in a finite set of ordinates of size $O(\lambda k)$, and the scores are at most (the largest shift in the menu)$\cdot\mathcal R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For a join the rows are the equations of both, the sum output and the discards, which include a second output, on disjoint inputs, so $N=N_X+N_Y$ with output $d$; for a meet $D_X-D_Y$ becomes an equation and $D_Y$ the output, again $N=N_X+N_Y$; for a product the complete matrix is the Kronecker product with $N_XN_Y$ rows and output $d_Xd_Y$; a shift multiplies scores, a motion changes the output rows only, and a direct sum over an index multiplies $N$ and $d$ by its size; the clip is two operations with the origin, of aspect $1$; the mesh join is a $\nu$-fold join of meets. (2) Put $K=2\nu+2$ and induct on $\mathfrak n$: if the operands of the last operation use $\mathfrak n_1+\mathfrak n_2+1=\mathfrak n$ operations, a product has aspect at most $K^{\mathfrak n-1}$, a join or meet at most $2K^{\mathfrak n-1}$, a mesh join at most $2\nu K^{\mathfrak n-1}$, a clip at most $3K^{\mathfrak n-1}$. (3) The joined list has the $N_A-d$ equations of $A$, the $N_B-d$ of $B$ and $d$ output rows; since $N_A,N_B\ge d$, $(N_A+N_B)/(N_A+N_B-d)\le2$; for $C_B$ after padding the ratio is $(N_B+d)/N_B\le2$; the rows of each list number at most $N_A+N_B\le2C_{\mathrm{acc}}d$, and the padding changes the total by zero in the cloud limit by direct additivity. (4) The active register has alphabet $\ell^{2\rho_0\nu}$ per position for a lattice of rank $\rho_0$ in two real copies on a band of $\nu=O_D(1+\log k)$ digits at $Bn_r$ positions, so $\lambda^2\log d=2\rho_0\nu\log\ell=O_D(r)$; helper copies and tensor factors multiply this by a constant; the mode and sorting indices contribute $\lambda^2\log D_c$ and $\lambda^2\log|\Gamma|$, which tend to $0$. (5) In signal units the squared speed of an alphabet with $\mathsf L=\lambda^2\log d$ is $\mathsf L/r$ per unit of signal time, and one template coordinate has raw squared distance $(\mathsf L/2)t^2$ for ordinary time $t$ \cite[Theorem~B.13(3)]{AC}; signal distance is raw distance divided by $\mathcal R$, so $(\mathsf L/r)u^2=(\mathsf L/2)t^2/(k^2r)$ and $t=\sqrt2ku$. A site sits at ordinate $\lambda t=O(\lambda k)$ for bounded $u$, the times coming from the finite menu (\Cref{lem:interval} uses $2b-t,b,t,2t-b$); a shift by $t$ in signal units is a score $t\mathcal R$.
\end{proof}

So \eqref{F39} holds for every list of \eqref{F38}, in both signs, and passing to the normalization of \eqref{F38}, per output and per $\mathcal R$, multiplies an error by at most $2C_{\mathrm{acc}}$. The unscored complete matrices and their inverses use only the constant private data \eqref{F57}, fixed-order digit permutations and phases, integral row additions, products and the public matrices \eqref{F37}; ordered tensor products of boundedly many matrices multiply operator norms at infinity, and the maximum bounds products at the other places; the estimates of \S\ref{subsec:coeffest} apply to the private data at the fixed vertices. So \eqref{F46} and the completion estimates of \Cref{lem:regular} apply to exactly these rows.

For the same-system requirement use one active alphabet for all raw summands, with a fixed number of origin helper copies on each label; every symbol decomposition of \S\ref{subsec:corners} is sorted by a permutation of the active label, and its symbol lengths add to at most the full band width. If two product descriptions need different alignments of helpers, choose one canonical alignment per size table and include its pure comparison with the other (zero ideal gain). Keep the whole primary, not an approximation for each corner.

\subsection{All choices on one sample}\label{subsec:selection}
Fix the tested degree and rows, the ordinary geometric list, the private vertices and $F$ first. Choose the raw rank and grid width, the lower bound for $\eta$ and the finite disjoint small boxes as in \Cref{cor:F31}, with slack between $d,a,b$, excluding marker crossings. Inside each box use meshes at most $1/\log k$ with $O(\log k)$ points per exponent at each $k$. Take $\kappa$ as in \S\ref{subsec:received}. All finite product and ordering level requirements are met through $\ell^\nu$, $\nu=O_D(1+\log k)$. For every fixed tolerance the comparison includes finitely many fixed times, both directions, the pure sorting checks and origin tests, the thresholds and stops of \S\ref{subsec:corners} and the approximations of \S\S\ref{subsec:transportbound}--\ref{subsec:counts}; use a countable list of choices with tolerances tending to zero, and for the $j$-th finite menu require its total error bound after conditioning below $1/j$ when $k\ge k_j$. The field at $k$ is chosen for the whole finite menu before sampling.

At a given $k$ all the estimates of \S\S\ref{sec:rows}--\ref{sec:realize} after the cloud limit have the same probability bounds at every fixed replica. Sum them on the fixed menu by Markov's inequality, including the factor for the congruence at $p$ and the finitely many embeddings and $g_j$ of \eqref{F52}. At infinity the sample is an extension $\delta'$ of the fixed embedding $\delta$ of $F$, drawn once at $k$ with the normalized weights of the places over $\delta$; by \Cref{lem:regular}(c) a mean over all archimedean places is multiplied by at most $[F:\Q]$ on this conditioning, for every $k$. Include among the events that $\delta'$ is good for every completed square of the menu and its inverse; by \Cref{lem:regular}(a) and \Cref{prop:admissible} this fails with probability at most $[F:\Q](C'/u_0)N_k\max(\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1))$, where $N_k$ is a fixed power of $1+\log k$; since $\mathsf E_{\bar A}(1)+\mathsf E_{\bar B}(1)$ depends on $B$ through $D_c$, the event is checked at each width with the same bound. The negative powers in \eqref{F46} and \eqref{F50} survive these costs and any fixed power of $\log k$. With a slowly decreasing error target, for each fixed level the cloud limsup of the failure probability is at most $\delta_k\to0$, with the same $\delta_k$ for every dyadic level.

Use $\delta'$ and $\gamma$ as above, with the whole tuple of embeddings $\sigma_j=g_j\gamma$ at $p$, and one local functional at a repeated place; conditional on the embedding a place has its law of \cite[Theorem~A.1]{AC}, and the marginal of each $\sigma_j$ is uniform on its coset, so the failure bound follows by the individual embedding costs, even when the places coincide. Couple the same unit phases at every occurrence of a root at the same place, and uniform complex root angles separately, and take all these choices once for all widths and replicas at $k$; only the base functionals vary with the width. The simultaneous complex template tests of \cite[\S B10]{AC} apply to this same sample. Two conditionings at infinity are in play: the row estimates are conditioned on the places over $\delta$, at the cost $[F:\Q]$, independent of $k$; the template tests hold with probability tending to one in the cloud limit conditionally on each single archimedean place of $K_k$, since $K_k$ is fixed through that limit and each place has fixed positive weight; there are finitely many places over $\delta$ at a given $k$, so they also hold with conditional probability tending to one, and their failures are absorbed in the $o_B(1)$ of the failure bound. The tests are countable at $k$: take widths on which increasing finite sets of them meet decreasing tolerances with summable failure, couple the widths on one probability space by fixing the base choices, and then almost surely the complex template conditions hold eventually for each test to each precision.

For the remaining pressure tests, on that space write one bit per dyadic level at each width for success on its whole menu. Pass to a subsequence along which the indicators of every finite bit string $s$ converge weakly in $L^2$, with limits $f_s$; then $f_s\ge0$, $f_\emptyset=1$, $f_s=f_{s0}+f_{s1}$ almost everywhere, and $f_s$ vanishes where $s$ occurs only finitely often. Use these masses to sample an infinite string over each point, so that almost surely each prefix of it occurs infinitely often there. Each digit succeeds with probability at least $1-\delta_k$, hence so does every union of success events in a tail and their decreasing intersection. Fix a point with infinitely many successful levels, all prefixes recurring, and the template property, pass to widths realizing increasingly long prefixes at this point, and take a cloud limit on them. This gives admissible complex template data and unboundedly many arithmetic successes in the same space, without independence among the bits. Form the stabilized data and take the grid limit in $k$ with these choices. Take the finite geometric witnesses of \cite[\S H4c]{AC} at every sufficiently high level for the selected ideal comparisons (\Cref{prop:recenter}(6)), and choose a successful level beyond the resulting bound; the maximizing returns used at infinity take values in a finite set at $k$. Use this rule on increasing accuracies, with the diagonal choice of tolerances. The errors of the ideal preparation are chosen in distance before the fixed-threshold metric argument, and only the arithmetic estimates per positive row are multiplied by the bounded aspect.

\begin{proposition}\label{prop:supply}
Under the geometric hypotheses of \S\ref{sec:geometry} and \Cref{hyp:cont}, the construction provides the comparisons required in \S\ref{subsec:Fstatement}, on one sample.
\end{proposition}

\begin{proof}
For common positive rows, \Cref{thm:row} and \eqref{F38} compare the two gains on the same prescribed measurements, the value $E$ being independent of $q$. For the marked rows use \eqref{F50} and the two stationary subtractions. The ordering comparison of \S\ref{subsec:received} identifies the received $X$ in both signs and on both charts, and the $\Gamma$ tests supply uniform sorting errors. At infinity the distances to an ideal comparator change fixed-threshold gains by at most the sum of the two distance errors, by the intermediate inequality and \eqref{F26}, uniformly over the return permutations fixing the statistic; for each fixed stop and mesh choose these errors first. For the tails of the actual $X$ use its comparison with $O$ and \Cref{lem:capA}, as in \S\ref{subsec:corners}. All of this holds on the single sample selected above.
\end{proof}
\section{The rank criterion}\label{sec:criterion}

\subsection{Statement}
Fix the prime $p$ and the embedding $\iota$, and let $k_0=\iota(\Qbar)$. The criterion uses the following ordinary data at the given place.
\begin{enumerate}[label=(R\arabic*)]
\item A simultaneous finite list of the systems of \Cref{prop:model} with parameter $\xi$, over a number field, with $\xi=0$ and $\xi=1$ ordinary tips (\Cref{def:ordinary}) on every sheet. The objects on the projected list have weights in $[-2n,0]$, $n\ge1$, with a split unit among the inputs, and all the maps defining them are included. At $\xi=0$ there is one rational Hodge class $s$ of type $(0,0)$, defined in de~Rham over a number field, fixed in the auxiliary ($\ell$-adic) realization after a fixed finite extension, and projecting to $1$; the three descriptions correspond. At $\xi=1$ there is a rational morphism $A$ onto the desired output, respecting the three realizations, with the unit also read on the output.
\item The actual numerical output $Y$ is $A$ applied to the horizontal solution with start $s$. There are regular algebraic de~Rham frames in which the solution has $p$-adic radius $>1$, and the projected auxiliary local systems at each finite level have the unique identified geometric continuation $\iota$ on a slightly enlarged unit disc, compatibly with the numerator and quotient maps where the continuation is used (\Cref{hyp:cont}). It suffices to have these conditions at the chosen place, with sufficiently small initial radii at the other places over $p$.
\item At a fixed $D$ put $A_D=\Sym^DA$. $C_D$ is a rational subobject of the terminal symmetric power in the three realizations (de~Rham over $k_0$, Hodge in Betti, invariant in the auxiliary realization) with the prescribed comparisons, containing $Y^{\otimes D}$ after extending coefficients, and
\begin{equation}\label{F60}
  \spn\{\rho_{\mathrm{out}}(g)A_D\iota s^{\otimes D}\}=(C_D)_{\Q_\ell},
\end{equation}
for $g$ in the global Galois group over the fixed enlarged field of \S\ref{subsec:carrier}, after every fixed finite enlargement over which $A_D$ and the marks are defined.
\end{enumerate}
Surjectivity in \eqref{F60} on each of two factors is not sufficient: the span of the diagonal pairs $(u,u)$ lies in the graph of the identity.

\begin{theorem}[the rank criterion]\label{thm:criterion}
Under \textup{(R1)--(R3)}, at the radix $\ell=2$ (that is, for $p\neq2$),
\begin{equation}\label{F61}
  \dim_{k_0}\spn\{\text{entries of }Y^{\otimes D}\}=\dim C_D .
\end{equation}
\end{theorem}

In this paper the criterion is applied only to the elliptic and mixed Tate systems of \S\S\ref{sec:columns}--\ref{sec:general}, where (R1) is \S\S\ref{subsec:ordinaryline}--\ref{subsec:graph} with \Cref{prop:tips} and \Cref{prop:tipsgen}, (R2) is \S\ref{subsec:tate}, \S\ref{subsec:graph} and \cite[Lemma~4.4]{PI}, and (R3) is \S\ref{subsec:bracket}.

The geometric inputs from \S\ref{sec:geometry} used are \Cref{prop:model}, \eqref{F3} and \Cref{lem:5arch}, the reservoir and unit row of \S\ref{subsec:kummer}, and the smoothing of \S\ref{subsec:smoothing}; the filtered calculation of \S\ref{subsec:kummer} is not used beyond these, since \S\ref{sec:coefficient} replaces its saturation.

\subsection{Proof}\label{subsec:criterionproof}
\begin{proof}[Proof of \Cref{thm:criterion}]
Let $V$ be the direct sum with all sheets after \S\ref{subsec:exactpoly}, with a single separate split unit. Use the selected sheet in $A$, killing every other sheet or combination not needed. The de~Rham scalar register $Q$ has dimension $\dim V_+$, carries the trivial type and is never identified arithmetically with the varying $V_+$. At the first position the graph inside $V\oplus Q$ has the equation $q=\Pi_+(T)v_+$ with free unit input, where $\Pi_+$ changes the horizontal Betti coordinates to the chosen de~Rham basis. On its power with unit projection $\varepsilon$, the map $\alpha$ of \S\ref{subsec:preimage} is the symmetric power of the map keeping the unit and $Q$; at zero displacement the projection to $V$ has a rational section with $q=0$. Neither direction uses the entries of a complex or $p$-adic change of basis as arithmetic labels.

Choose the degree $D$ and a putative missing row in the de~Rham dual of $C_D$ over $k_0$ first. Extend the row to the whole terminal output by a linear form over $k_0$ and compose with $A_D$. Enlarge the ground field for $s$, $A$, the row and the ordinary coordinates. The conjugate discs and tips of \S\ref{subsec:exactpoly} are legitimate: at the chosen completion the other sheets over the same place have parameter of norm one at $T=\beta$, and those over the other places have parameter small enough (\S\ref{subsec:exactpoly}) that all the original systems are regular; regularity at a conjugate characteristic-zero point is a field property, and $\alpha$ can be chosen to avoid any further finite list of undesired algebraic values on the other sheets. The projected $p$-continuation uses no auxiliary detector pole. Use the rational Taylor row $B(T)$ and correct it exactly by \eqref{F13}. The hypothesis of vanishing is on the actual row at $\beta$: \eqref{F14} applies if one attempted to change that row to one vanishing only on a spurious reading.

Put $H_D=\ker A_D$ and $L_D=A_D^{-1}C_D$ in $\Sym^DV$; $A_D$ maps $L_D$ onto $C_D$. Both are subobjects at the common end and use their saturated lattices in the fixed system. The index sum on $L_D/H_D$ before the genuine shift is at most $0$; it is half the sum of the weights with multiplicities, by the symmetry on each pure grade. The comparison identifies the row on this quotient with the chosen nonzero row, so $l=1$ already suffices. At zero the line $\Q s^{\otimes D}$ is a subobject of index zero. So the conditions for \eqref{F21} are those of \S\ref{subsec:fixedchain}, with the unit and the same $\beta$, and the coefficients on the other sheets are retained, also when the terminal row is zero there.

By \eqref{F60} take $t=\dim C_D$ auxiliary elements, with inverses if needed, giving a basis in the quotient. In integral lattices their index has one finite valuation $j$, independent of the subsequent $k$; these are the frame hypotheses of \S\ref{subsec:ranktest}. The arithmetic comparison needs these elements only modulo the growing congruence in \eqref{F52}, with the same $\gamma$, and pays for it (\S\ref{subsec:received}). By \Cref{prop:E}, \Cref{prop:F}, \Cref{prop:G}, \Cref{thm:row}, \eqref{F50}--\eqref{F52}, \eqref{F21} and \Cref{prop:supply}, the inequalities \eqref{F30} and \eqref{F31} hold on the single sample of \S\ref{subsec:selection}, and \Cref{cor:F31} rules out the missing row. So $\dim_{k_0}\spn\{\text{entries of }Y^{\otimes D}\}\ge\dim C_D$. The reverse inequality is membership: $Y^{\otimes D}$ lies in $C_D$ after extending coefficients. Adjoining the unit includes all powers through degree $D$.
\end{proof}

When the $C_D$ are the spans of the powers of a marked orbit, \eqref{F61} for all $D$ gives equality of ideals on its image closure, by duality. The proof uses a lower bound on the actual span in \eqref{F60}, the upper flag estimate on that same quotient, and the marked-to-common comparison; it uses no numerical map back to the auxiliary representation.
\section{The elliptic and mixed Tate columns, and the proof of Theorem A}\label{sec:columns}

In this section $p=7$, $\ell=2$, and $E=E_0$.

\subsection{The short Tate input on an ordinary line}\label{subsec:ordinaryline}
Use chronological order within an iterated integral, so the earliest letter is the rightmost, and scale the endpoint to $1$. Write $Z=dt/t$ and $\omega_a=d\log(1-at)$ for nonzero algebraic $a$ with $|a|_p<1$; for such letters the poles $1/a$ satisfy $|1/a|_p>1$, so the path $0\to1$ is short in the sense of (Ch2). A word is \emph{retained} if its first chronological letter is ordinary (not $Z$). Let $O_n$ be the rational span of the length-$n$ ordinary numerical values, over all finite alphabets with these strict inequalities at the fixed embedding, and $O_0=\Q$. The shuffle identity gives $O_iO_j\subset O_{i+j}$.

\begin{proposition}\label{prop:ordinary}
Every retained reading of length $n$ lies in $O_n$, using a finite alphabet for each finite calculation.
\end{proposition}

\begin{proof}
Induct on $n$, and within $n$ on the number of letters $Z$; with no $Z$ there is nothing to prove.

\emph{First permitted change.} Modulo $O_n$ one may change the endpoint to any algebraic $x$ with $|x-1|_p<1$: in the path composition all nonempty suffixes along the new segment are ordinary after affine parametrization, including the pullback of $Z$, and the shorter retained prefixes are covered by induction; this composition holds for the convergent primitives by solving their triangular differential equations on the segment.

\emph{Second permitted change.} Modulo $O_n$ one may move the nonzero parameters affinely, provided each change is strictly smaller in norm than the parameter and each change of a nonzero difference is strictly smaller than that difference; equal parameters move together. With the moving integration variable $t$, the motion parameter $r$, a dot for $d/dr$, $H_a=-t\dot a/(1-at)$ and $H_Z=0$, one has $\partial_r\omega_a=d_tH_a$ and
\begin{equation}\label{F62}
  H_a\omega_b-H_b\omega_a=(\partial_r\log a-\partial_r\log(a-b))\omega_a+(\partial_r\log(a-b)-\partial_r\log b)\omega_b,\qquad H_aZ=(\dot a/a)\omega_a ,
\end{equation}
on a common denominator; at equality the left side of the first identity is zero. In the integral, integration by parts puts exactly these adjacent combinations on merged letters. The initial term is zero, also if the next letter is $Z$, since $H_a$ vanishes at zero; the terminal factor is $\partial_r\log(1-a)$ for an ordinary last letter and zero for $Z$; retention persists; and all scalar forms in $r$ are ordinary or zero by the strict inequalities. So the differentiated system is triangular with coefficients of length one in $r$; iterate down to shorter values and use the shuffle product. All operations take place on slightly enlarged discs.

\emph{The reduction.} Let $s\ge1$ be the number of ordinary positions. Choose $2s+1$ disjoint blocks of $\lceil\log_2p\rceil$ sites each, with weights $c_i=1,2,4,\dots$ in each block (all units), and use $z_j\in\F_p$ to select the sites of block $j$ by the binary expansion of its representative in $\{0,\dots,p-1\}$. Choose algebraic $\delta$ with $\max|a|_p<|\delta|_p<1$ and $d_i=\delta\xi_i$ for units $\xi_i$ with pairwise different reductions (a finite ramified and residue extension is allowed). On $\sum z_j=1$ set
\[
  f(t)=\sum_{i\ \mathrm{selected}}c_it/(1-d_it).
\]
The constant term of $f/t$ is a unit, the others are strictly smaller on a slightly enlarged disc, and $f(1)\equiv1$; so $f^*Z$ is $Z$ plus ordinary forms with integer multiplicities. The pullback of $\omega_a$ is $\sum_{i\ \mathrm{selected}}(\omega_{e_i(a)}-\omega_{d_i})$, by factoring $1-af$, where the reciprocal roots $e_i(a)$ are the roots of $\prod(u-d_i)-a\sum_ic_i\prod_{j\neq i}(u-d_j)$. In $u/\delta$, $a/\delta$ each root at $a=0$ is simple modulo the maximal ideal, so $e_i(a)=d_i+c_ia+\delta\sum_{r\ge2}h_{ir}(a/\delta)^r$ with $|h_{ir}|_p\le1$; the change of this tail between $a,b$ has norm at most $|a-b|_p\max(|a|_p,|b|_p)/|\delta|_p$, and distinct sites are at distance $|\delta|_p$. So the second change replaces every $e_i(a)$ by $d_i+c_ia$, with the required coincidences and differences, and the terms correcting $Z$ disappear by induction on the number of $Z$. After this replacement the class modulo $O_n$ is a sum of functions each depending on at most $s$ blocks: each of the $s$ chosen positions contributes one selected site and one of two letters whose parameters no longer depend on the other sites. This defines a function $F$ on the whole cube $\F_p^{2s+1}$, vanishing at $0$, equal to the original constant class on $\sum z=1$. For any such sum with values in a rational vector space,
\[
  F(0)=p^{-2s}\sum_{\sum z=1}F(z)\sum_{|I|\le s}\prod_{i\in I}(p1_{z_i=0}-1):
\]
over a cyclotomic extension the inner sum consists of the inverse characters supported in at most $s$ places, each character of $F$ has such support, two of these frequencies differing by a multiple of the all-ones vector coincide by the unused position, and orthogonality on the affine hyperplane proves the formula, which descends to $\Q$. The weight on a constant is one. So the original class vanishes modulo $O_n$.
\end{proof}

The reduction is at fixed length and proves containment of the given numbers in the ordinary span. To identify functions as well, use the injectivity (Ch1) on the short-coordinate algebra and the functoriality of the passage to the punctured line with the puncture at $0$ filled in.

\subsection{The auxiliary and numerical Tate columns on one line}\label{subsec:tate}
Fix a finite ordinary alphabet from \S\ref{subsec:ordinaryline}, or a finite union of ordinary alphabets. Use the affine line with exactly the poles $1/a$ deleted, the paths $0\to\xi$ through a fixed length $n$, and the full empty coordinate. \S\ref{subsec:pairs} gives the geometric model with the auxiliary point $c'$; composition over the truncated group algebra is a morphism in the three realizations, and the mixed Tate realization input is the path construction and the bar comparison \cite{DG05}. At $\xi=0$ the $\Hom$ description has start the identity, a rational class fixed globally. Its weights are $0,-2,\dots,-2n$. The de~Rham frame by words in the ordinary forms is regular, and the horizontal solution from the identity is the iterated primitive with nonempty values zero at $0$, analytic to radius $>1$. By the injection forgetting the puncture $0$ on the dual word spaces, (Ch2) gives exactly these coefficients at $\xi=1$ in the splitting by Tate grades. The resulting vector is $gv$ for the numerical unipotent point $g$ and the degree-zero vector $v$, the action being on the left. The Heisenberg quotient of \S\ref{subsec:heis} is read on this path-space column (not on a basis column of the $3\times3$ model, whose orbit misses $z_3$).

\emph{Unique continuation.} The auxiliary geometric continuation at the prescribed place is unique. Over the completed algebraic closure take a closed disc of radius slightly greater than one with no pole. The global graded Tate pieces are geometrically constant, so the image of geometric monodromy on a finite integral auxiliary tower is an $\ell$-group (the rational action has an invariant flag with identity on the grades; take the saturated flag of a stable lattice). A nontrivial finite $\ell$-group has a cyclic quotient of order $\ell$, and such a cover of the disc is impossible by the Kummer sequence: the one-variable Tate algebra is principal by Weierstrass division, every unit is a constant times a strict principal unit by Weierstrass preparation \cite{BGR84}, and each has an $\ell$-th root since $\ell\neq p$. So the continuation of the initial mark is fixed by the local decomposition group, which preserves the disc and the mark, at every fixed level, with compatible inverse limits.

\emph{Density.} Let $T$ be the image of the mixed Tate unipotent group on this finite representation, keeping the Tate character; the connected global auxiliary closure is $T\rtimes\Gm$. Use the global $\mathrm{Ext}^1$ injection for mixed Tate motives over number fields in the $\ell$-adic realization, with a finite set of bad primes containing those over $\ell$: in index one this is $S$-unit Kummer theory (an $\ell^r$-th root in the field of an $S$-unit is an $S$-unit, so finite generation and passage to the limit give injectivity); for $j\ge2$ it is the injectivity of the rational $\ell$-adic Chern classes on $K_{2j-1}$ of the number field in the Tate eigenspace \cite{Sou79}, the higher $K$-groups having finite rank and restricting injectively to finite extensions by trace. The projection to $\Gm$ is dense by cyclotomy. Conjugate a Levi into the grading over the algebraic closure of the coefficient field. If the intersection with $T$ missed a direction of $T^{\mathrm{ab}}$, a nonzero homogeneous functional on the abelianization would vanish there, and the corresponding two-grade extension would split on the global group, against the injection. A Lie subalgebra surjecting onto the abelianization of a nilpotent Lie algebra is the whole algebra. So the global image is dense, after a finite extension reducing a disconnected image to its identity component. For $\mathrm{MT}(\Z)$ compare Hain and Matsumoto \cite[Proposition~7.1, Theorem~9.2 and Proposition~9.6]{HM03}, who realize the $\ell$-adic mixed Tate category over $\Z$ through a weighted completion of the Galois group, in which the Galois image is Zariski dense and whose graded unipotent Lie algebra is free on generators $\sigma_3,\sigma_5,\dots$; the argument above gives the density over every number field.

In a graded auxiliary frame, Frobenius in the decomposition group acts on the $j$-th Tate grade by $Q_r^{-j}$, $Q_r$ the residue cardinality; its unipotent part is removed by conjugation in $T$, solving in ascending degrees with the factors $1-Q_r^{-j}\neq0$, with any lift. So the fixed vector with prescribed degree-zero projection is unique and is a translate of $v$; it is the vector delivered by $\iota$, and its global orbit is dense in $T\cdot v$, since the grading fixes $v$. The numerical vector lies in the same rational variety in its de~Rham frame. The orbit $T\cdot v$ is closed with rational polynomial coordinates: choose homogeneous complements to the Lie stabilizer of $v$ in each degree and use products of exponentials in increasing degree followed by a stabilizer element; recursive comparison of degrees gives unique polynomial inverse coordinates, the new unknowns in the $j$-th grade entering linearly by an action injective on the complement. Its powers span rational subrepresentations, stable under $T$ and the grading, which give subobjects in the three realizations.

\subsection{The graph of the Frobenius endomorphism}\label{subsec:graph}
Work with homology. For an integral geometric special endomorphism $b'$ of the reduction put $f=1+pb'$, of degree $1+p\operatorname{tr}b'+p^2\deg b'$, prime to $p$; at $7$ take $b'=\pi$, of degree $337$ (\Cref{lem:E0}(d)). After a finite extension the kernel of $f^\vee$ lifts, by finite étaleness of the torsion of order prime to $p$ on $E$: take the inverse image of the special subgroup under the bijection on geometric points and lift it, over a finite extension. Quotient $E$ by it and identify the special quotient with the special $E$ by $f^\vee$; the dual isogeny $\phi_f\colon E_f\to E$ reduces to $f$ with this identification, using the algebraic quotient over a number field and its integral good model.

Choose smooth integral Weierstrass equations with the same special equation in these markings (an isomorphism of the reductions is an admissible change with unit leading scalar, which lifts), and use all five coefficients for the affine chord from $E_f$ at $\xi=0$ to $E$ at $\xi=1$. The discriminant is a unit on the reduction of the chord. Over the smooth affine coefficient scheme with the discriminant inverted choose the Lie frame of the universal vector extension on a chart containing the tips and the small disc (the invariant differential and a splitting of the complementary line), and the dual frame in homology; the connection is the dual Gauss--Manin connection. There are $u_*$ with $|u_*|_p<1$ dominating all coefficient differences and $\lambda$ with $|u_*|_p<|\lambda|_p<1$ in a finite extension, so that all coordinate slopes divided by $u_*$ are integral. Apply \cite[Lemma~4.1, Remark~4.2]{PI} to $u=u_*\xi$: the horizontal transport $L_f$ and its inverse have $p$-adic radius at least $|\lambda/u_*|_p>1$. With $c_j=(\sigma_j^{-1})^\vee$ the covariant comparisons and $D_f=\Lie(\phi_f^\natural)$, the solution in the $\Hom$ system from the moving source to the constant target satisfies
\begin{equation}\label{F63}
  L_f(1)=c_1^{-1}c_0,\qquad c_1D_f=f_*c_0,\qquad D_fL_f(1)^{-1}=c_1^{-1}f_*c_1 .
\end{equation}
At each $\ell$-power level the same disc carries the unique torsion sections of \cite[Lemma~4.4]{PI} for the prescribed geometric reductions, compatible with addition, transition maps and local automorphisms by uniqueness; so the auxiliary section at the end is the actual action of $f$ on the identified torsion. At the other completions over $p$ first shrink around the initial regular point: on a small disc the auxiliary systems of an elliptic family are constant at all $\ell$-power levels, since the residual finite étale cover is trivialized on a small disc by the implicit function theorem and the higher levels have geometric image an $\ell$-group, to which the cyclic-cover argument of \S\ref{subsec:tate} applies.

The terminal map $A$ subtracts the unit times the identity from each $\Hom$ output and divides by $p$; this rational operation has the same meaning in both comparisons, is a Hodge and global auxiliary morphism on the terminal fibre, and keeps its whole kernel. The product of the initial isogeny markings, the path identity and the split unit is one vector in the direct sum, the image of $1$, and its symmetric powers have one common source. The scalar in the comparison of special algebraic classes in codimension $r$ is the normalization $\nu_0^r$ of \cite[Lemma~15.20]{PI}, with the inverse normalization on the trace, so a graph acting on $H_1$ has its usual action. By \Cref{prop:PE}, the trace and determinant chart gives the whole pure field: $P_E=k_0(c,t)$, with $c\neq0$; the Mumford--Tate group is $\GL_2$, and the algebraic polarization gives the corresponding homological group on this generator.

\subsection{The two tips are ordinary}\label{subsec:tips}
\begin{proposition}\label{prop:tips}
For $E_0$ at $7$ with the Heisenberg data, the points $T=0$ and $T=\beta$ are ordinary tips (\Cref{def:ordinary}) of every system that \S\ref{sec:coefficient} feeds to \S\ref{subsec:whole}, on every sheet; so \Cref{prop:model}, \eqref{F3}, \eqref{F5} and \Cref{lem:5arch} hold on neighbourhoods $\cU_0$ and $\cU_\beta$.
\end{proposition}

\begin{proof}
The inputs of $V$ are the elliptic chord of \S\ref{subsec:graph} from $E_f$ ($\xi=0$) to $E_0$ ($\xi=1$); the ordinary path systems of \S\ref{subsec:tate} on $\mathbb A^1\smallsetminus\{1/a\}$, $|a|_7<1$, as $\Hom(c'P0,c'P\xi)$ with $c'$ outside the closed unit disc and away from the poles; and the constant unit, $Q$ and Tate lines. After $\xi=\alpha T$ each is replaced by the sum of its conjugates $\rho$ at $\xi_\rho=\rho(\alpha)T$. No other $T$-dependent input enters $V$: the Kummer gates, the smoothings in $w$ and $w_s$ and the Legendre factor of \S\ref{subsec:legendre} have their own parameters and are not inputs of $V$ on the $T$-line, and no double-cover presentation of special classes is used, since every special class lifts through $f=1+7\pi$. Let $S_\rho$ be the set of singular $\xi$-values of the $\rho$-sheet (the zeros of the conjugate discriminant, the conjugate poles $\rho(1/a)$ and the conjugate auxiliary point $\rho(c')$); then $S_{g\rho}=g(S_\rho)$ for $g\in\Gal(\Qbar/\Q)$.

At $T=0$ every sheet sits at $\xi=0\notin S_\rho$: the fibre is the conjugate of $E_f$, an elliptic curve, so its discriminant is nonzero; $0$ is not a pole since $1/\rho(a)\neq0$ and the letter $Z$ has been removed (\S\ref{subsec:ordinaryline}); $c'\neq0$; and the coalescence of $0\to\xi$ at $\xi=0$ is absorbed by the $\Hom$ description, whose start is the identity (\S\ref{subsec:pairs}). The constant inputs are constant.

At $T=\beta$, after transport by Galois the condition at any conjugate of $\beta$ is $\rho(\alpha)/\iota_7(\alpha)\notin S_\rho$ for all $\rho$, which we check in $\Cp$. For $\rho$ inducing the selected place the ratio has norm one, and the selected sheet is regular on $|\xi|_7\le1$: the chord has constant reduction $y^2+y=x^3-x$, so $\Delta(a(\xi))\equiv37\equiv2\pmod7$ coefficientwise and its Newton polygon has only negative slopes, so $S$ has $v_7<0$; the poles $1/a$ have $v_7\le-1$ and $c'$ lies outside the disc; and sheets over the same place differ by an element of the decomposition group, which preserves $|\cdot|_7$. For $\rho$ inducing another place over $7$ the conjugate chord need not have constant reduction there and $S_\rho$ can meet the closed unit disc, but $0\notin S_\rho$, and by the choice of $\alpha$ in \S\ref{subsec:exactpoly}, $v_7(\rho(\alpha))-v_7(\iota_7(\alpha))$ exceeds $\max_{s\in S_\rho}v_7(s)$. So $T=\beta$ is ordinary on every sheet and conjugate. The model of \Cref{prop:model} and the choices of \S\ref{subsec:whole} are open conditions made simultaneously on the listed fibres, so they exist at the two tips, and the resulting $A$ and $E$ are smooth over analytic neighbourhoods of $0$ and $\beta$.
\end{proof}

\subsection{What the rank criterion gives}\label{subsec:bracket}
The two projections of the Zariski closure of the joint auxiliary group are $\GL_2$, by Serre's open image theorem for the non-CM curve $E_0$ \cite{Ser72}, and $T\rtimes\Gm$, by \S\ref{subsec:tate}, after every fixed extension. The successive derived groups give $\SL_2\times1$ inside the joint closure, since the mixed group is solvable and $\SL_2$ is perfect (equivalently, by Goursat's lemma, the common quotient of a reductive group and a connected solvable group is a torus); so $1\times T$ is present too, with the common Tate determinant, and the scalar torus acts trivially by conjugation on the pure matrices. Hence the actual continued vector has dense orbit in
\begin{equation}\label{F64}
  X_E\times(T\cdot v),
\end{equation}
where $X_E$ is the trace-determinant orbit of \Cref{prop:PE}. This uses no a priori numerical dimension of the pure field.

The power span of \eqref{F64} is rational and satisfies (R3): use the rational representation of $\GL_2$ times the graded mixed Tate group on the terminal endomorphism blocks and path space before imposing the shared character; on the pure side \eqref{F64} uses the rational trace-determinant equations, and on the mixed side the rational orbit of \S\ref{subsec:tate}, stable under the grading. The span is a subrepresentation on each side, its mixed Tate components are subobjects, and the pure multiplicity spaces are stable under the Hodge action; under the comparison in any two frames the resulting subspaces correspond, since all frame changes lie in the indicated groups after identifying the tensor functors, and the pure conditions are invariant under arbitrary $\GL_2$ frame changes. So rational Betti, algebraic de~Rham and the auxiliary descriptions hold on the same span. The numerical tuple lies in \eqref{F64} by \eqref{F63} and \S\ref{subsec:tate}. So \eqref{F60} holds. The hypotheses (R1) and (R2) hold by \S\S\ref{subsec:ordinaryline}--\ref{subsec:tips} and \Cref{prop:tips}, with \Cref{hyp:cont} given by the ordinary open of \Cref{prop:tips}, which contains $0$ and $\beta$ and on which the geometric subspaces of \Cref{def:ordinary} are maps of local systems, for its first sentence, and by the unique continuations of \S\ref{subsec:tate} and \S\ref{subsec:graph}.

\begin{theorem}\label{thm:main}
For $E_0$ at $7$ and $k_0=\iota(\Qbar)\subset\Cp$, \eqref{F61} holds for the joint power spans $C_D$ of \eqref{F64} at every $D$, and
\begin{equation}\label{F65}
  \trdeg_{k_0}B=4,\qquad \trdeg_BB(z_{35})=1,\qquad \trdeg_{k_0}k_0(c,t,z_3,z_5,z_{35})=5,
\end{equation}
where $B=P_E(z_3,z_5)=k_0(c,t,z_3,z_5)$.
\end{theorem}

\begin{proof}
Apply \Cref{thm:criterion} at every $D$. Any polynomial over $k_0$ can be homogenized with the unit, and it vanishes on the numerical vector if and only if it vanishes on \eqref{F64}. In particular the field of the ordinary column has full relative transcendence degree $\dim(T\cdot v)$ over $P_E$. Passing to polynomials in the ordinary readings contracts the ideal. By \Cref{prop:ordinary}, every finite collection of retained Tate readings lies in the field of the ordinary column of some such list.

For the logarithms take the Heisenberg quotient of \Cref{def:heis}, read on the path-space column. The mixed Tate input needed is this quotient with independent generators of degrees $3$ and $5$ and surviving central bracket, supplied by the freeness of $\Lie U$ \cite{DG05,Bro12}. With $A=E_{32}$ and $C=E_{21}$, $AC=E_{31}$ and $CA=0$, the group law in the $31$ entry adds $yx'$, and $\exp(yA+xC+zE_{31})_{31}=w=z+yx/2$ with $y=z_3$, $x=z_5$, $z=z_{35}$ (\eqref{eq:heis}). Use a fixed clearing in the integral lattices. This quotient is unramified at $7$. Its three coordinates are algebraically independent over $k_0$ by (Ch1) on one actual system, and the branch direction acts trivially. By (Ch3) on the directed union, each is a polynomial over $\Q$ in short coordinates and the Kummer coordinate of $7$; evaluating at the branch $\log7=0$, which does not change their values since the quotient is unramified at $7$, and using (Ch2) after rescaling to $[0,1]$, each is a polynomial over $k_0$ in finitely many retained readings, hence by \Cref{prop:ordinary} in finitely many ordinary values. Suppose a polynomial relation $\Phi(c,t,z_3,z_5,z_{35})=0$ held, with $\Phi$ nonzero over $k_0$. Clearing the denominators nonzero at the actual point, it is an equation on the product \eqref{F64}. Restrict its pure argument to the actual point $(c,t)$, which lies in $X_E$ by \eqref{F63}. The three coordinate polynomials have dense image in affine three-space, since their values are already independent over $k_0$ on the Tate factor, and density is geometric, hence holds over the extension of $k_0$ by the pure coefficients. So all coefficients of $\Phi$, as a polynomial in the three Tate coordinates with coefficients polynomial in $(c,t)$, vanish at the actual $(c,t)$; equivalently the product ideal contracts to the pure ideal on these three free coordinates. The chart $c\neq0$ of $X_E$ has coordinates $(c,t)$ and is free in them (by \eqref{eq:chart}), and by \eqref{F61} at every $D$ the actual point is generic in $X_E\times(T\cdot v)$, so its pure part is generic in $X_E$; hence a polynomial in $(c,t)$ over $k_0$ vanishing at the actual point is zero. So every coefficient of $\Phi$ is zero, $\Phi=0$, and $c,t,z_3,z_5,z_{35}$ are algebraically independent over $k_0$. This is \eqref{F65}.
\end{proof}

\begin{proof}[Proof of Theorem~B]
\Cref{thm:main} gives the algebraic independence and the two transcendence degrees; $P_E(z_3,z_5)=k_0(c,t,z_3,z_5)$ by \Cref{prop:PE}. By \Cref{rem:zeta}, $z_3$ and $z_5$ are nonzero rational multiples of $\zeta_7(3)$ and $\zeta_7(5)$.
\end{proof}

\begin{remark}\label{rem:germ}
The actual horizontal germ is used in \eqref{F61} through \eqref{F13}--\eqref{F14}: the hypothesis of vanishing is on the actual row at $\beta$, and \eqref{F14} bounds the corrected row only for the actual germ. A pure comparison changed by an arbitrarily small numerical amount, with the same filtered data, changes neither the germ nor the lifted isogenies, so an equation true only at that alteration cannot have the required jet and bounded correction. A $\Q$-dependent column of motivic origin (for instance a repeated letter, or a curve with complex multiplication) shrinks the orbit in \eqref{F64}, so \eqref{F60} gives the smaller $C_D$ and the argument yields the correct smaller count.
\end{remark}
\section{Elliptic curves at odd ordinary primes}\label{sec:general}

\subsection{Setting}\label{subsec:gensetting}
Let $p$ be an odd prime, $\iota\colon\Qbar\hookrightarrow\C_p$ an embedding, $v$ the place of $\Qbar$ that it induces, and $k_0=\iota(\Qbar)$. Let $E$ be an elliptic curve over $\Qbar$ without complex multiplication, with $|j(E)|_v\le1$, whose reduction at $v$ (over a finite extension) is ordinary. Choose a number field $K$ over which $E$ has a model with good reduction at $v$ (it may be ramified at $p$), let $\kappa_v$ be the residue field, $q=\#\kappa_v$, $\bar E$ the reduction, and $\pi_q$ the $q$-Frobenius endomorphism of $\bar E$, with $a_q=\operatorname{tr}\pi_q$; ordinarity means $p\nmid a_q$.

Let $V_\dR$ be de~Rham homology of the model over $k_0$, $c_E$ the covariant Berthelot--Ogus comparison as in \S\ref{sec:setup}, and $F$ the matrix of $c_E^{-1}(\pi_q)_*c_E$ in a $k_0$-basis of $V_\dR$; so $\operatorname{tr}F=a_q$ and $\det F=q$. Put $c=F_{21}$ and $t=-F_{11}/c$. Let $P_E$ be the field generated over $k_0$ by the readings of all special tensors of $E$ at $v$, in the normalization of \cite[Lemma~15.20]{PI} \cite[\S13]{PI}.

A \emph{retained Tate reading} at $\iota$ is a number $\tau=\int_0^1w$, where $w$ is a word in $Z=dt/t$ and the forms $\omega_a=d\log(1-at)$ with $a\in\Qbar^\times$, $|\iota(a)|_p<1$, whose first chronological letter is some $\omega_a$, evaluated by its convergent power series. For a number field $F'$ let $A_{F'}=\mathcal O(U_{F'})$ be the graded coordinate algebra of the pro-unipotent radical of the motivic Galois group of mixed Tate motives over $F'$ \cite{DG05}, and for $L\in\C_p$ let $u_{v,L}$ be the $p$-adic period point with the branch $\log p=L$ (the point $u_{v,\log}$ of \cite[\S2]{Chen}, written $u_L$ in \cite[Lemma~6.2]{Chen}). For $\mathrm{MT}(\Z)$, which is unramified at $v$, let $u_v\in U(\Q_p)$ be the crystalline period point of \cite[\S2]{Chen} for $F=\Q$, and let $z_3,z_5,z_{35}$ be the logarithmic coordinates of its image in $H(\Q_p)$, viewed in $\C_p$ (\Cref{def:z} with $u_v$ in place of $u_7$). By \Cref{rem:zeta} with $p$ in place of $7$, $z_3\in\Q^\times\zeta_p(3)$ and $z_5\in\Q^\times\zeta_p(5)$.

Four uses of the word \emph{ordinary} are kept apart. \emph{Ordinary reduction} of $E$ at $v$ means $p\nmid a_q$. An \emph{ordinary tip} is a point of a base over which every input family is smooth projective with relative simple normal crossings boundary and faces and the path endpoints are distinct from one another and from the poles (\Cref{def:ordinary}). An \emph{ordinary letter} is a form $\omega_a$ with $|a|_p<1$, as opposed to $Z$. An \emph{ordinary input} (or wire, or type) of the presentation calculus is a product of identity wires at the cloud sites with its own tag, as in \eqref{F39}, as opposed to a heated template.

\subsection{Statement}
\begin{theorem}\label{thm:Aprime}
In the setting of \S\ref{subsec:gensetting}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $c\neq0$, $P_E=k_0(c,t)$, and $\trdeg_{k_0}P_E=2$.
\item For retained Tate readings $\tau_1,\dots,\tau_n$ at $\iota$, the fields $P_E$ and $k_0(\tau_1,\dots,\tau_n)$ are linearly disjoint over $k_0$; in particular
\[
  \trdeg_{k_0}P_E(\tau_1,\dots,\tau_n)=2+\trdeg_{k_0}k_0(\tau_1,\dots,\tau_n).
\]
\item Let $S$ be a finite set of values $f(u_{v,L})$, $f\in A_{F'}$ for number fields $F'$, at the $p$-adic period point with an algebraic branch $L\in\Qbar$ of $\log p$ (for instance $L=0$; values at $u_v$ of motives unramified at $v$ are included). Then $P_E$ and $k_0(S)$ are linearly disjoint over $k_0$, and $\trdeg_{k_0}P_E(S)=2+\trdeg_{k_0}k_0(S)$.
\item For the coordinates $z_3,z_5,z_{35}$ of the Heisenberg quotient (\Cref{def:heis}) defined in \S\ref{subsec:gensetting}, $\trdeg_{k_0}P_E(z_3,z_5)=4$ and $\trdeg_{k_0}P_E(z_3,z_5,z_{35})=5$.
\end{enumerate}
\end{theorem}

Part~(1) follows from \cite[Theorem~A, Theorem~13.2]{PI} (\S\ref{subsec:proof1}) and does not use \S\S\ref{sec:geometry}--\ref{sec:columns}. The algebraic branch in~(3) cannot be replaced by an arbitrary branch: it fails for the transcendental branch $\log p=c$ (\Cref{rem:branch}). The five values at $7$ of Theorem~B are the case $E=E_0$, $p=7$ of~(4), and \S\ref{sec:columns} is the proof in that case; this section gives the changes for general $E$ and $p$.

\begin{remark}\label{rem:branch}
For a transcendental branch the conclusion of (3) can fail: with the branch $\log p=c$, the value of the Kummer coordinate of $p$ at $u_{v,c}$ is $c$ by (Ch4), so for $S=\{c\}$ the field $k_0(S)=k_0(c)$ lies in $P_E$; since $c$ is transcendental over $k_0$ by (1), the elements $1,c$ of $k_0(S)$ are linearly independent over $k_0$ but not over $P_E$.
\end{remark}

\subsection{Proof of (1) and the pure orbit}\label{subsec:proof1}
Since $E$ has no complex multiplication, its Mumford--Tate group is $\GL_2$. The eigenvalues $\lambda_1,\lambda_2$ of $\pi_q$ satisfy $\lambda_1/\lambda_2+\lambda_2/\lambda_1=(a_q^2-2q)/q$, which has negative $p$-adic valuation since $p\nmid a_q$ and $p\mid q$; so it is not an algebraic integer and $\lambda_1/\lambda_2$ is not a root of unity; so $\lambda_1,\lambda_2$ are multiplicatively independent (if $\lambda_1^a\lambda_2^b=1$ then $a+b=0$, both having absolute value $\sqrt q$ at every complex embedding, and then $(\lambda_1/\lambda_2)^a=1$ forces $a=0$). Hence the identity component of the Zariski closure of the powers of $\pi_q$ is the centralizer torus $H$ of $\pi_q$, of dimension $2$, and $g\mapsto g^{-1}(\pi_q)_*g$ identifies $H\backslash\GL_2$ with the variety $X_E$ of matrices with trace $a_q$ and determinant $q$. The function $g\mapsto(g^{-1}(\pi_q)_*g)_{21}$, with $(\pi_q)_*$ written in a $k_0$-frame of $V_\cris$, is a nonzero left-$H$-invariant regular function on $\GL_2$ over $k_0$ (a regular semisimple conjugacy class lies in no Borel subgroup), so $c\neq0$ by \cite[Theorem~13.2(a)]{PI}, in every algebraic frame. The argument of \Cref{prop:PE}, with $\pi_q$ in place of $\pi$, gives $P_E=k_0(c,t)$, and \cite[Theorem~13.2(b)]{PI} gives $\trdeg_{k_0}P_E=4-2=2$.

\subsection{The changes in the proof of the rank criterion}
The proof of \Cref{thm:main} in \S\ref{sec:columns} applies to $(E,p)$ with the following changes; every other step of \S\S\ref{sec:clock}--\ref{sec:criterion} sees $p$ only through $|\beta|_p$ (\S\ref{sec:clock}, \eqref{F14}, and $t_*$ in \S\ref{subsec:trace}), $e_v$ and $Q_v$ (\S\ref{subsec:atp}), and the set $\Sigma\supseteq\{\infty,2,p\}$ (\Cref{lem:retained}), and sees the radix only as $\ell=2$, which holds for every odd $p$.
\begin{enumerate}[label=(\alph*)]
\item \emph{The isogeny.} $f=1+p\pi_q$ has degree $1+pa_q+p^2q\equiv1\pmod p$ and $\ge(p\sqrt q-1)^2>0$, so it is an isogeny of degree prime to $p$, and $\ker f^\vee$ lifts by finite étaleness of the torsion of order prime to $p$. The prime $\ell=2$ may divide $\deg f$; this is harmless, since it is absorbed by the primitive multiple $s'$ of \eqref{F21} and the index $j$ of \S\ref{subsec:criterionproof}. Alternatively replace $\pi_q$ by $\pi_q+n$, $n\in\Z$, with $n$ odd if $a_q$ is even: then $\deg(1+p(\pi_q+n))=(1+pn)^2+(1+pn)pa_q+p^2q\equiv(1+n)(1+a_q)+1\pmod 2$ is odd and $\equiv1\pmod p$, and $A$ subtracts $(1+pn)$ times the identity before dividing by $p$.
\item \emph{The chord, the frames and the transport \eqref{F63}.} \cite[Lemma~4.1, Remark~4.2, Lemma~4.4]{PI} hold at every prime and every ramification, with the smooth affine base $\operatorname{Spec}\mathcal O[a_1,\dots,a_6][1/\Delta]$; all five Weierstrass coefficients are used, as is needed in characteristic $3$, and \cite[Lemma~4.4]{PI}, which assumes $p\nmid N$, is used at $N=2^\nu$, which is prime to $p$ since $p$ is odd.
\item \emph{Ordinary tips on all sheets} (R1): \Cref{prop:tipsgen} below.
\item \emph{Radius and continuation} (R2): choose $|\alpha|_p<\min(|\lambda/u_*|_p,\min_a|1/a|_p)$; the unique continuations are \cite[Lemma~4.4]{PI} for the elliptic system and \S\ref{subsec:tate} for the Tate system, both using $\ell=2\neq p$, and the small-disc argument of \S\ref{subsec:graph} at the places $w\neq v$ over $p$, about which nothing is assumed.
\item \emph{The pure field.} By the eigenvalue-ratio argument above, the special classes are generated by the graphs of $\pi_q=(f-1)/p$, Künneth and the polarization \cite[Lemma~15.19(a)]{PI}, and $f$ lifts through $\phi_f$; so no double-cover presentation of special classes is needed.
\item \emph{The joint closure.} The $2$-adic image of the Galois group of a number field of definition is Zariski dense in $\GL_2$ after every finite extension \cite{Ser72}; with \S\ref{subsec:tate} and Goursat's lemma the joint closure contains $\SL_2\times T$, as in \S\ref{subsec:bracket}.
\item \emph{The Tate side.} $\ell=2\neq p$; the factors $1-Q^{-j}$, $Q=p^{r'}\ge3$, are nonzero in positive degree (they need not be $2$-adic units; the index $j$ absorbs this).
\item \emph{Membership} (R3): $\operatorname{tr}F=a_q$ and $\det F=q$, so $F\in X_E$, and the Tate vector is $g\cdot v\in T\cdot v$.
\item \emph{The geometry and the estimates.} \S\ref{sec:geometry}, \Cref{thm:row}, \Cref{prop:admissible} and \Cref{lem:5arch} are free of $p$, $E$ and the list; the root $\omega$ of \eqref{F33} has order prime to $2p$.
\end{enumerate}

\begin{proposition}\label{prop:tipsgen}
In the setting of \S\ref{subsec:gensetting}, for the systems of \S\S\ref{subsec:ordinaryline}--\ref{subsec:graph} built from $(E,p)$ and a finite ordinary alphabet, the points $T=0$ and $T=\beta$ are ordinary tips on every sheet, and \eqref{F5} and \Cref{lem:5arch} hold on neighbourhoods $\cU_0$ and $\cU_\beta$.
\end{proposition}

\begin{proof}
The inputs of $V$ are the elliptic chord from $E_f$ ($\xi=0$) to $E$ ($\xi=1$), the ordinary path systems on $\mathbb A^1\smallsetminus\{1/a\}$, $|a|_p<1$, as $\Hom(c'P0,c'P\xi)$ with $c'$ outside the closed unit disc and away from the poles, and the constant unit, $Q$ and Tate lines. After $\xi=\alpha T$ each is replaced by the sum of its conjugates $\rho$ at $\xi_\rho=\rho(\alpha)T$, and no other $T$-dependent input enters $V$ (the Kummer gates, the smoothings and the Legendre factor have their own parameters and are not inputs of $V$ on the $T$-line). Let $S_\rho$ be the set of singular $\xi$-values of the $\rho$-sheet (the zeros of the conjugate discriminant, the conjugate poles $\rho(1/a)$ and the conjugate auxiliary point $\rho(c')$). At $T=0$ every sheet sits at $\xi=0\notin S_\rho$, as in \Cref{prop:tips}. At $T=\beta$ take first $\rho$ over the selected place $v$. The ratio $\rho(\alpha)/\iota(\alpha)$ has norm one, and the selected sheet is regular on $|\xi|_p\le1$: the chord has constant reduction, so $\Delta(a(\xi))=\sum_ic'_i(u_*\xi)^i$ with $|c'_i|\le1$ and $c'_0=\Delta(E_f)$ a unit, so every singular value has $|\xi|_p\ge1/|u_*|_p>1$; the poles $1/a$ and the point $c'$ lie outside the disc; and the decomposition group preserves $|\cdot|_p$. For $\rho$ over the other places $w\mid p$, about which nothing is assumed, the ratio is smaller than every $|s|_w$, $s\in S_\rho$, by the choice of $\alpha$ in \S\ref{subsec:exactpoly}. So both tips are ordinary on every sheet, and the choices of \Cref{prop:model} and \S\ref{subsec:whole} exist there.
\end{proof}

\subsection{Proof of (2)--(4)}
With these changes, \Cref{thm:criterion} applies to $(E,p)$ and the joint power spans of $X_E\times(T\cdot v)$ at every $D$, so the numerical point is a generic point over $k_0$ of the irreducible variety $X_E\times(T\cdot v)$.

\begin{lemma}\label{lem:lindisj}
Let $X,Y$ be irreducible affine varieties over $k_0$ and $(x,y)$ a generic point of $X\times Y$ over $k_0$ with coordinates in a field $\Omega\supset k_0$. Then $k_0(x)$ and $k_0(y)$ are linearly disjoint over $k_0$ in $\Omega$.
\end{lemma}

\begin{proof}
Evaluation at $(x,y)$ is injective on $k_0[X\times Y]=k_0[X]\otimes_{k_0}k_0[Y]$, so the multiplication map $k_0[x]\otimes_{k_0}k_0[y]\to\Omega$ is injective, that is, $k_0[x]$ and $k_0[y]$ are linearly disjoint over $k_0$. Linear disjointness passes to the fields of fractions: a relation $\sum_ia_ib_i=0$ with $a_i\in k_0(x)$ linearly independent over $k_0$ and $b_i\in k_0(y)$ not all zero becomes, after multiplying by a common denominator $d\in k_0[x]$ of the $a_i$ and $e\in k_0[y]$ of the $b_i$, a relation with $da_i\in k_0[x]$ still linearly independent over $k_0$ and $eb_i\in k_0[y]$ not all zero; its tensor $\sum_ida_i\otimes eb_i$ is nonzero, against injectivity.
\end{proof}

\emph{Proof of (2).} Both $X_E$, closed in $M_2$, and $T\cdot v$, closed in the affine space of columns (\S\ref{subsec:tate}), are affine. By \Cref{lem:lindisj}, the field generated by the entries of $F$, which is $P_E$ by (1), and the field generated by the Tate column are linearly disjoint over $k_0$. Each $\tau_i$ is a polynomial over $k_0$ in a finite list of ordinary values by \Cref{prop:ordinary}, and these lie in the field of the Tate column of a finite ordinary alphabet; subfields of linearly disjoint fields are linearly disjoint. The transcendence degree formula follows.

\emph{Proof of (3).} Let $f\in A_{F'}$. By (Ch3), in the coordinate algebra of the directed union $f$ is a polynomial $P(s_1,\dots,s_m,\ell(p))$, with algebraic coefficients, in short coordinates $s_i$ and the Kummer coordinate $\ell(p)$; this is an identity of coordinate functions and does not involve the branch. Evaluation at $u_{v,L}$ is a ring homomorphism, so $f(u_{v,L})=P(s_1(u_{v,L}),\dots,s_m(u_{v,L}),\ell(p)(u_{v,L}))$. By (Ch4), $s_i(u_{v,L})=s_i(u_{v,0})$ and $\ell(p)(u_{v,L})=L$. Since $L\in k_0$, $f(u_{v,L})$ lies in $k_0[s_1(u_{v,0}),\dots,s_m(u_{v,0})]$; this is the only place where the algebraicity of $L$ is used. By (Ch2), after the substitution $t\mapsto xt$, which turns $d\log(t-a)$ into $d\log(1-(x/a)t)$, with $|x/a|_p<1$, and $dt/t$ into $dt/t$, each $s_i(u_{v,0})$ is a retained Tate reading at $\iota$. So $k_0(S)$ is contained in the field generated by finitely many retained readings, and (2) gives the linear disjointness of $P_E$ and $k_0(S)$, since a subfield of a field linearly disjoint from $P_E$ is linearly disjoint from $P_E$. The transcendence degree formula follows.

\emph{Proof of (4).} The coordinates $z_3,z_5,z_{35}$ are values of $\mathcal O(U)$ for $\mathrm{MT}(\Z)$, unramified at $v$, so (3) applies with any branch; they are algebraically independent over $k_0$ by (Ch1). So $\trdeg_{k_0}P_E(z_3,z_5)=2+2$ and $\trdeg_{k_0}P_E(z_3,z_5,z_{35})=2+3$. \qed
\appendix
\section{Comparison lemmas}\label{sec:appendix}

This appendix proves the comparison lemmas used in \S\S\ref{sec:rows}, \ref{sec:letters} and \ref{sec:prep}, in the presentation calculus of \cite[\S B]{AC} after the cloud limit, with the radix $\ell=2$. On a common row space $v$ is the total log volume divided by the row count, $[s]$ is an additive shift of log size, and for presentations $X,Y$ the relative law $\xi_{XY}$ is defined by $F_{XY}(s)=v(X\vee Y[-s])-v(X)=\mathbb E(\xi_{XY}-s)_+$, with $d(X,Y)^2=\mathbb E\xi_{XY}^2$ \cite[\S B3]{AC}.

\subsection{Tails}
\begin{lemma}\label{lem:tails}
Put $T_l(X,Y)^2=\mathbb E(|\xi_{XY}|-l)_+^2$ and $g(X,Y)=F_{XY}(0)+F_{YX}(0)$. For $l,m\ge0$,
\begin{equation}\label{eq:tails}
\begin{gathered}
  |v(X)-v(Y)|\le d(X,Y),\qquad F_{XZ}(s+t)\le F_{XY}(s)+F_{YZ}(t),\\
  T_{l+m}(X,Z)^2\le4\{T_l(X,Y)^2+T_m(Y,Z)^2\},\qquad d(X,Y)^2\le2T_l(X,Y)^2+2l\,g(X,Y).
\end{gathered}
\end{equation}
A midpoint contracts the average of the two input errors, join contracts in the product metric, and the distance to the order interval between $Y[-l]$ and $Y[l]$ is $T_l(X,Y)$, convex and $1$-Lipschitz in $X$.
\end{lemma}

\begin{proof}
Shifting both arguments gives $F_{XY}(s)=F_{YX}(-s)+v(Y)-v(X)-s$; comparing slopes, $\xi_{YX}\sim-\xi_{XY}$, $\mathbb E\xi_{XY}=v(Y)-v(X)$ and $g=\mathbb E|\xi_{XY}|$, which gives the first bound by Cauchy--Schwarz. For the second insert $Y[-s]$ into the join on the left: the increase due to $Z[-s-t]$ over $X\vee Y[-s]$ is at most that over $Y[-s]$, since the increase over $B$ from joining $A$ is $v(A)-v(A\wedge B)$. For the third use $2\int_l^\infty(F_{XY}+F_{YX})(s)\,ds=T_l^2$ in both directions of the triangle, with thresholds $l+u$, $m+u$ and total $l+m+2u$; the change of variables costs a factor $2$ (we use $4$). For the fourth write $|\xi|=(|\xi|-l)_++\min(l,|\xi|)$ and use $\min(l,|\xi|)^2\le l|\xi|$. For midpoints with one common end, CAT(0) comparison gives at most half the distance of the other ends; insert the intermediate midpoint with one changed end and add. For joins, in $(X\vee X')\vee(Y\vee Y')[-s]$ adjoin $Y[-s]$ and $Y'[-s]$ in order; the two increases are at most $F_{XY}(s)$ and $F_{X'Y'}(s)$; integrate in both directions. Clip $X$ by joining with $Y[-l]$ and meeting with $Y[l]$; the two-chain rule \cite[Lemma~B.6]{AC} gives the claimed distance to this point; for $C$ in the interval, $F_{YC}(l)=F_{CY}(l)=0$, so the second bound dominates $F_{XY}(s+l)$ and $F_{YX}(s+l)$ by the tails against $C$ at $s$. The interval is closed, and the mesh formula for the midpoint of two of its points, the join of $A[v/2]\wedge B[-v/2]$, $-2l\le v\le2l$, shows that the interval is convex.
\end{proof}

\subsection{The energy of two small holes}
\begin{lemma}\label{lem:holes}
Let the base be a projective line with at most $N_0$ punctures, with regular points added if necessary to make it hyperbolic, and let $a,b$ have disjoint regular coordinate disks of radii $2e^{-C_1k}$ in bounded affine charts. For $C_2$ large enough the realized degree-normalized energy of the two holes of radius $e^{-C_2k}$, with their centre data, is at most $\epsilon_k'kr$ in raw units, $\epsilon_k'\to0$. The assertion holds for a fixed finite list of such pairs at each $k$, at all sufficiently large dyadic replica numbers, the threshold depending on the list and on $k$.
\end{lemma}

\begin{proof}
\emph{Open ends.} Fix a band $I$ and let $y_I$ be the canonical restriction to $I$ of the field of \cite[Theorem~G.12]{AC}; by the band clause of that theorem, $\operatorname{Lip}(y_I)\le e^{C_0k}$ and $J(y_I)\le o(r/k)\operatorname{area}$, uniformly over the variations of bounded rank. At fixed $k$ on a punctured coordinate disk use $s=-\log|z|$ and the angle $\phi$. By inclusion of a punctured disk the hyperbolic metric is at most $C(ds^2+d\phi^2)^{1/2}/s$ for large $s$, so the Dirichlet energy of $y_I$ on $s>s_0$ is $O_k(1/s_0)$, and the same bound up to a factor $2$ holds for the oriented energy. On $I$ the action around the cusp is a finite permutation; use as reference the full cold anchor on that band, fixed by it. In local flat coordinates the distance to this anchor is $O_{k,I}(1+\log s)$, by integrating the radial speed from a fixed circle. On $s_0<s<2s_0$ use the point a fraction $(s-s_0)/s_0$ from the field to that anchor, and beyond $2s_0$ use the anchor. By CAT(0) contraction with the same fraction, and movement of the fraction, the speed in the $s$-direction is at most $C_k/s+C_{k,I}(1+\log s)/s_0$ and in the angular direction at most $C_k/s$; integrating the squares on the cylinder costs $O_{k,I}((1+\log s_0)^2/s_0)$. With $J=\mathcal E+\beta$ and $0\le J\le2\mathcal E$ for the local primitive $\beta$, $\mathcal E$ the Dirichlet energy \cite[Proposition~C.16 and its proof]{AC}, this suffices on the changed piece; the interpolation is equivariant, and after pullback the angular interval is repeated according to the local degree, which cancels on dividing by the total degree. This construction is applied to $y_I$ itself. At fixed $k$ the monodromy around each cusp acts on the labels of $I$ by automorphisms of the label group at every position, a finite permutation which fixes the cold anchor on $I$ (\Cref{lem:line}(3)); so the reference anchor and the interpolation above may be taken on $I$ itself. The cut-off field agrees with $y_I$ for $s<s_0$, its energy is at most $J(y_I)+O_{k,I}((1+\log s_0)^2/s_0)$, and as $s_0\to\infty$ the ends contribute nothing. No limit of band restrictions and no grading is used.

\emph{The two retained disks.} The inclusion of the larger disks bounds the hyperbolic metric on their halves by $O(e^{C_1k})$ times the Euclidean metric, so the Euclidean Lipschitz constant there is $O(e^{(C_1+C_0)k})$. With $b_0=e^{-C_2k}$, collapse the radius $s\le b_0$ to zero, take the radius to $2(s-b_0)$ for $b_0<s<2b_0$, and leave it unchanged outside; this map has Lipschitz constant at most $2$, and its contribution on each changed disk is at most $C\exp(-2(C_2-C_1-C_0)k)$ by the Dirichlet estimate. On the untouched part keep the oriented integral. The total area is $2\pi(N_p-2)$ with $N_p\le N_0$ punctures, so the boundary energy on the band is $o(r/k)$; the other cusps are cut off after choosing the band. Apply \Cref{prop:recenter} to the whole tuple with both holes on every sheet, with further errors below $k^{-20}$ in squared signal units for the finite realization at this $k$; this adds $O(k^{-18}r)$ raw, which is $o(kr)$.
\end{proof}

\subsection{A centred interval from ordinary wires}
\begin{lemma}\label{lem:interval}
For an alphabet of digit strings, at either measuring place, $R(b,t)\otimes Q((b+t)/2)$, $b\le t$, is obtained from ordinary wires by two levels of midpoints, digit permutations and diagonal digit-character phases, in parallel for independent pairs. The ordinary times needed are in $\{2b-t,b,t,2t-b\}$. Forward templates and their products with a bounded number of factors, at bounded signal speed times temperature, have uniformly vanishing quadratic tails against the origin.
\end{lemma}

\begin{proof}
Use digitwise addition, with ordinary squared speed $c=2w$. For $a<a'$ put $m=(a+a')/2$, $\Delta=(a'-a)/2$, $x=Q(a)\otimes Q(a')$, $g(u,v)=(u+v,v)$ and $h(u,v)=(u,v-u)$. The midpoint of $x$ and $gx$ is $z=F_AR(a,m)\otimes R(m,a')$, the first factor being the point $r_a(m)$ of \Cref{lem:line}: Fourier conjugation on the first label makes $g$ a pairing phase and the two intervals forward with the shared tap $m$, so $gz=z$ by (F2), and $2d(x,z)=2\Delta\sqrt c$. For equality with $d(x,gx)$ put $w_L=R(m-L,m)\otimes F_AR(m,m+L)$; Fourier conjugation on the second label shows $h^{\pm1}w_L=w_L$, while $hg(u,v)=(u+v,-u)$ is a signed exchange after $h^{-1}$. So $d(w_L,gw_L)=2L\sqrt c$ and $d(w_L,x)^2=c((L-\Delta)^2+\Delta^2)$, and the triangle inequality gives $d(x,gx)\ge2\sqrt c(L-\sqrt{(L-\Delta)^2+\Delta^2})$; let $L\to\infty$. Uniqueness of midpoints gives the claim; if $c\Delta=0$ it follows from the upper bound. At the finite place the digit Fourier transform and its inverse are integral isometries since $\ell\ne p$.

For the first inner midpoint use $a=2b-t$ and upper time $t$, then exchange, giving $R(b,t)\otimes R(2b-t,b)$ read in the reversed notation (by \Cref{lem:line}(2) the parallel lines $r_t$ form one flat in which $r_t(s)$ has coordinates $(s,t)$; so $R(2b-t,b)=r_b(2b-t)$ sits at $(2b-t,b)$ and $F_AR(t,2t-b)=r_t(2t-b)$ at $(2t-b,t)$); for the second use $a=b$ and upper time $2t-b$ and conjugate the first digit register by Fourier, which fixes the two input wires and replaces the addition by the pairing phase, giving $R(b,t)\otimes F_AR(t,2t-b)$, since the square of the Fourier transform is negation. Averaging these two points in their common apartment, both coordinates of the second factor become $(b+t)/2$. Products work simultaneously: with $L_i=u\Delta_i$ on the nonconstant pairs and $\mathsf A^2=\sum c_i\Delta_i^2$, the three distances used are $2u\mathsf A$, $\mathsf A\sqrt{(u-1)^2+1}$ and $\mathsf A$.

The relative law of an ordinary wire against the origin is Gaussian \cite[\S B2 and Theorem~B.13(1)]{AC}. For a product change one factor at a time and use \eqref{eq:tails} with equal fractions of the threshold; at bounded signal sizes this gives $T_L\le Ce^{-c'L^2}$ for $L\ge1$. Permutations and diagonal phases fix the origin, and convexity of the distance to the shift interval of the origin carries the estimate through the two levels of midpoints. For $R\otimes Q$ compare also with $O\otimes Q$ through $O\otimes O$ by \eqref{eq:tails}, and cancel $Q$ by \cite[the paragraph after the proof of Proposition~B.11]{AC}.
\end{proof}

\subsection{The cap lemma}
\begin{lemma}\label{lem:capA}
In signal units let $x$ be an endpoint with lower and upper anchor tests $c,h$. Suppose $d(x,c)\le B_0$, the two anchor tails relative to the origin are uniformly small at large thresholds, the endpoints are centred in the stabilized space, and the cap and signed exchange tests can be imposed to arbitrarily small error at fixed recentering bounds. Then for every $\delta>0$ a finite list of tests ensures $T_L(x,O)<\delta$ at some fixed $L$, independent of the number of Taylor modes.
\end{lemma}

\begin{proof}
Take $L_0(a,b)=(a,b+a)$ and $U_0(a,b)=(a-b,b)$, testing the first at $P=x\otimes c$ and the second at $P'=x\otimes h$. The path $P,P',U_0P',U_0P$ has two anchor changes and one error of arbitrarily small distance; each anchor change has exactly the tails of $c,h$ by interchange and isometry; use \eqref{eq:tails} with a large threshold on both changes and zero on the error (a path of $j$ edges costs a factor $4^{j-1}$). Now $U_0L_0U_0(a,b)=(-b,a)$, and with the three successive prefix operators on $P$ each increment is an isometric image of a test at $P$; so the exchange has uniformly small excess at a fixed threshold, and negation fixes $c$.

For $m$ fresh anchors take $X=x\otimes c^{\otimes m}$ and $C=c^{\otimes(m+1)}$, and let $X_j$ be the product with $x$ in position $j$ instead of $0$, obtained in the stabilized space by the signed exchange; include the distance from the signed exchange of $X$ to $X_j$ among the tests. Use disjoint identical spectator lists in the $m+1$ positions; an exchange acting only on the finite-bottom registers is compared with the product that also interchanges the two spectator lists, at distance zero in the stabilized space by the permutation-invariant spectator convention \cite[\S D1]{AC}, and at a finite realization this distance is made arbitrarily small by \cite[\S H4c]{AC}. Let $\bar X$ be the successive mean of the $X_j$ with fractions $1/j$; by \cite[Theorem~B.12]{AC} it has $c$ in the first position and the point a fraction $1/m$ from $c$ to $x$ in each other position, so $d(\bar X,C)\le B_0/\sqrt m$. By \Cref{lem:tails} for the interval based at $X$, $T_L(c,x)=T_L(C,X)\le B_0/\sqrt m+\max_jT_L(X_j,X)$. Choose $m$, then the finite cap errors and the threshold, and use \eqref{eq:tails} once with $c,O$; the anchor tails are available by \Cref{lem:interval}, and a small realization error costs at most that error in $T_L$.
\end{proof}

\subsection{Meromorphic transport on the label bundle}
\begin{proposition}\label{prop:merotransport}
Assume the band, variation and disks of \Cref{lem:holes}. At fixed $k$ use the finite label cover and a meromorphic matrix $F$ with left monodromy the permutation action, invertible over the two enlarged disks, with pole divisor and bounds for $F^{\pm1}$ on compact regular sets depending on $k$ and the line but uniform in the representation multiplicities. With $J_a^D$ taking the first $D$ absolute Taylor coefficients put $U_aP=J_a^D(FP)$ for $\deg P<D$, $U=U_bU_a^{-1}$, and $\lambda D\asymp\theta\sqrt r$, $0<\theta\le1$. Then the gate sends the endpoint at $a$ to that at $b$ with arbitrarily small signal distance, with the mode at the origin on both sides: at each fixed accuracy choose $\theta$ small, then $k$ large, then any sufficiently large successful replica level. The claim holds simultaneously for a fixed finite list.
\end{proposition}

\begin{proof}
Obtain the endpoints with the two cap tests, exchanges and both ordered disk tests of \Cref{lem:holes} and \Cref{lem:capA}. The label bundle is unitary since the action is by permutations. Use \cite[Lemma~C.28, Theorem~C.29]{AC}, where $d$ includes any common auxiliary register and omits the mode and sheet counts, in the orthonormal flat label bases. With $b_0=e^{-C_2k}$ and coordinates $(z-a)/b_0$, $(z-b)/b_0$, given negative modes $-D,\dots,-1$ at $a$, solve triangularly for the polynomial $P$ for which $F(z)P(z)/(z-a)^D$ has these modes: the coefficient of mode $i-D$ is $b_0^{i-D}(U_aP)_i$, and the lower negative modes vanish. The same section on the other lifts is prescribed by equivariance; away from them its poles are bounded by the fixed poles of $F$, since $\deg P<D$ also at infinity. At $b$ keep the first $D$ nonnegative modes: multiply by $(b-a+b_0w)^D$ in the coordinate $w$ and rescale the Taylor coefficients by $b_0^{-i}$.

Multiplication by $F^{\pm1}$ on truncated unit-disk Taylor series has log norm $O_k(1)+O(\log(2D))$, by Cauchy on the larger disks; absolute Taylor translation has entries $\binom ji(b-a)^{j-i}$ and inverse the reverse translation; the polar multiplication and its inverse use $\binom Di$ and $\binom{D+i-1}i$, at most $2^{2D}$ for $i<D$, with $|\log|b-a||=O(k)$ on the separated disks. So all forward and inverse changes and the full operator satisfy
\begin{equation}\label{eq:merobound}
  \log^+\|\cdot\|\le CkD+O_k(1)+C\log(2D),
\end{equation}
with $C$ independent of the multiplicities and of $k$, the $O_k(1)$ taken before the cloud limit; so $\lambda\log^+\|\cdot\|$ is bounded as the cloud grows at fixed $k$, and $\lambda D$ stays in a compact subset of $(0,\infty)$.

Write $T$ for the meromorphic mode map and $x,y$ for the two endpoint states amplified by the mode origin. \cite[Theorem~C.29]{AC} gives $\lim\mathcal L(T;x,y)/(dD)\le J_{\mathrm{holes,raw}}/(2\pi\lim\lambda D)$ with $\mathcal L(T;x,y)=V_{\mathrm{tot}}(y+Tx)-V_{\mathrm{tot}}(y)$. At replica number $n_*$, both sides of the bound scale by $1/n_*$ (the leak in the new units is $\mathcal L_0/\sqrt{n_*}$, the factor outside is divided by $\sqrt{n_*}$, and the energy has the same two factors), and after division by $2\pi\lambda D$ the per-mode estimate scales by $1/\sqrt{n_*}$; so there is no replica loss, and the estimate is already divided by the covering degree. The extra mode changes cost at most $Ck\lambda D+o(1)$ per row by \eqref{eq:merobound}. The other direction is the same calculation for $U^{-1}$, starting at $b$. In raw mean units each gap is at most $C\epsilon_k'kr/(\lambda D)+Ck\lambda D$, and after dividing by $\mathcal R$, $g(Ux,y)\le C(\epsilon_k'/\theta+\theta)$, a bound on the first absolute moment; in absolute modes the determinant change has zero limiting mean, since the two triangular multipliers have the constant endpoint matrices on the diagonal and translation has determinant one. For the metric take the chain $Ux,UO,O,y$: the outer links have small quadratic excess at a common fixed threshold by \Cref{lem:capA}, and the middle link has the empirical law of $\lambda\log\sigma_i(U)/\mathcal R$, supported in a fixed interval by \eqref{eq:merobound}. So by \eqref{eq:tails}, $d(Ux,y)^2\le2T_{L'}(Ux,y)^2+2L'C(\epsilon_k'/\theta+\theta)$, with $T_{L'}$ as small as desired at a threshold independent of $\theta$. Choose $\theta$ and $k$ in that order.
\end{proof}

\subsection{The retained finite-prime inequality}
\begin{lemma}\label{lem:retained}
Put a hub of dimension $d$ at $(h,0)$, $h>0$, and cloud legs of dimensions $d_i$ at $(0,y_i)$, $1\le i\le s$, and let $C_h\neq0$ be the resulting placed algebraic tensor over the fixed field. Use \cite[Theorem~A.1]{AC} with parameter $\mu$, and put $L_c=\max(\log d,\sum_i\log d_i)$ and $M_h=H(C_h)+2g\log d-H(C_{h+2g})$ with $g>0$. For a finite set $\Sigma$ of places containing the infinite and dyadic places, with $w_\Sigma=\sum_{v\in\Sigma}n_v$,
\[
  \sum_{v\in\Sigma}n_v\bigl(\mathbb EP_v(C_h)-H(C_h)\bigr)+\mu\sum_{v\notin\Sigma}n_v\log F_v(C_h)\ge\frac\mu2L_c-w_\Sigma\{M_h+2g(L_c-\log d)\}-\frac{\mu^2\log2}{2g}L_c .
\]
In particular all places over $p$ can be retained with $w_\Sigma\le3$.
\end{lemma}

\begin{proof}
By (Ax6) the weighted sum of the nonnegative local shortfalls $H+\mu\log F_v-\mathbb EP_v$ is at most $\mu\sum n_v\log F_v$; retaining only $\Sigma$, the left side is nonnegative. Both functionals are unchanged by translation (the local ones in law).

First suppose $d_i=2^{b_i}$ and $d=2^{\sum b_i}$, and split the hub bits into groups of these sizes. Put an independent copy of the tensor for each $j\in\{1,\dots,m\}^s$, translated by $\sum_ij_i(h+g,-y_i)$, and pair hub group $i$ at $j$ with leg $i$ at $j+e_i$ whenever both are present; the two sites have the same ordinate and are horizontally separated by $g$, and each paired bit occurs once. On a pair of bits $a,b$ keep both and insert a midpoint bit $c$, multiplying its coefficient by $2^{-1}(-1)^{c(a+b)}$, the sign operation in the proof of \cite[Proposition~A.12]{AC}. By (AxH) its increase in $H$ on every input, with arbitrary spectator legs, is at most $g\log2$; its complex operator norm is $2^{-1/2}$, since distinct input columns have different retained bits; at odd finite places its maximum norm is $1$. So (Ax2) and (Ax5) give an increase of at most $g\log2-\mu\log(2)/2$ at infinity and $g\log2$ at the odd finite places. At $2$ supply the two sign matrices on the half gaps, matching with the old endpoint bits and the two midpoint indices (integral contractions); each sign matrix has Smith factors $1,2$, so by the two-site direct-sum rule its value is $(g/2)\log(1+e^{-2\mu\log(2)/g})$, and the factor $1/2$ adds $\mu\log2$. The total increase per bit at $2$ is at most $g\log2+g\log\cosh(\mu\log(2)/g)\le g\log2+\mu^2(\log2)^2/(2g)$.

Write $Z$ for the tensor after all operations, $B_m=(m-1)m^{s-1}\sum b_i$ and $N=m^s$. At unretained places $F_v(Z)\le F_v(C_h)^N$, since the original bits are retained and $2$ is a unit. For a lower bound on $H(Z)$, transform each midpoint bit into $a+b\bmod2$ by the inverse sign operation, supply one shared bit at cost $g\log2$ to send this sum to the ends, and let each end output the other bit; so the augmented tensor restricts to the one with paired bits exchanged. Move unpaired boundary bits by distance $g$ into place, at cost at most $2m^{s-1}g\log d$. Each copy then has all cloud legs moved left by $g$ and the hub right by $g$, so by additivity $H(Z)\ge NH(C_{h+2g})-B_mg\log2-2m^{s-1}g\log d$. Apply the retained product inequality to $Z$ with the local upper bounds just proved, divide by $N$ and let $m\to\infty$; the weights above infinity and above $2$ are each one, and $B_m\log2/N\to\log d$, so the exchange cost and the geometric part of the operation combine to $2g\log d$ at each retained place. This gives the inequality in the balanced case, with no independence of the functional on different copies.

For arbitrary dimensions take tensor powers $q$, pad each cloud leg to the next power of two, and add a dummy cloud leg and pad the hub so that the two log sizes agree at $qL_c+O(s+1)$; coordinate inclusions and retractions cost zero, also for the unretained maximum norms. The shifted margin divided by $q$ tends to $M_h+2g(L_c-\log d)$, and the other terms give the inequality on division and passage to the limit.
\end{proof}

The legs must have their actual ambient sizes: counting repeated taps as independent copies of a whole signal would exceed the error allowed, which is why only ordinary input wires satisfying \eqref{F39} occur.

\subsection{Completions}
\begin{lemma}\label{lem:completions}
Every presentation built from scored template products by joins, meets, products, shifts and invertible arithmetic gates has a completion of its equations and output by discarded rows to an invertible matrix, constructed as follows: for a join keep both equation lists, output the sum and discard the second old output; for a meet keep both lists and the difference of the outputs as equations, and output the first; a gate changes the output block only; for products take the tensor product of the completions, retain the rectangle $(R_1,S_1)\otimes(R_2,S_2)$ and impose all of it except $S_1\otimes S_2$ as equations. All these changes are integral with integral inverses, and the product presentation has exactly the product of the two outputs at infinity. For two final operands the gain is \eqref{F38}.
\end{lemma}

\begin{proof}
For a product impose $R_1\otimes(R_2,S_2)=0$ first, then $S_1\otimes R_2=0$; by \cite[Proposition~B.11]{AC} the output is the product of the two outputs. The join and meet changes are elementary integral row operations. Formula \eqref{F38} follows from the equation subtraction formula for the join and for $A$, cancelling $f(C_A)$; the first matrix in it is completed by the two original completions with the output sum and a discard.
\end{proof}
\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}